\documentclass[11pt]{amsart}

\usepackage{cite,amsmath,amsfonts,amssymb}
\usepackage{mathrsfs,array,booktabs}
\usepackage[T1]{fontenc}
\usepackage{hyperref}
\hypersetup{colorlinks,allcolors=[rgb]{0,0,0},
  pdftitle={Cohomological Jacquet--Langlands transfer and cyclic base change for similitude groups},
  pdfauthor={Arno Kret and Sug Woo Shin}}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{stmaryrd,mathtools}
\SetSymbolFont{stmry}{bold}{U}{stmry}{m}{n}
\usepackage[expansion=false]{microtype}
\usepackage{xurl}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{doi:#1}}}
\newcommand{\arxivref}[1]{\href{https://arxiv.org/abs/#1}{\mbox{arXiv:#1}}}

\allowdisplaybreaks
\theoremstyle{plain}
\newtheorem{thmx}{Theorem}
\renewcommand{\thethmx}{\Alph{thmx}}

\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\numberwithin{theorem}{section}

\newcommand{\tu}[1]{\textup{#1}}
\newcommand{\Ad}{\tu{Ad}}
\newcommand{\Aut}{\tu{Aut}}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}

\newcommand{\Frob}{\tu{Frob}}
\newcommand{\GL}{\tu{GL}}
\newcommand{\GO}{\tu{GO}}
\newcommand{\GSO}{\tu{GSO}}
\newcommand{\GPin}{\tu{GPin}}
\newcommand{\GSpin}{\tu{GSpin}}
\newcommand{\GSp}{\tu{GSp}}
\newcommand{\Gal}{\tu{Gal}}
\newcommand{\Gm}{\mathbb G_{\tu{m}}}
\newcommand{\Hom}{\tu{Hom}}
\newcommand{\Id}{\tu{id}}
\newcommand{\Ind}{\tu{Ind}}
\newcommand{\Int}{\tu{Int}}
\newcommand{\Lie}{\tu{Lie}\,}
\newcommand{\OO}{\tu{O}}
\newcommand{\Out}{\tu{Out}}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Res}{\tu{Res}}
\newcommand{\R}{\mathbb R}
\newcommand{\SL}{\tu{SL}}
\newcommand{\SO}{\tu{SO}}
\newcommand{\SU}{\tu{SU}}
\newcommand{\Spin}{\tu{Spin}}
\newcommand{\Sp}{\tu{Sp}}
\newcommand{\Tr}{\tu{Tr}\,}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ad}{\tu{ad}}
\newcommand{\alg}{\tu{alg}}
\newcommand{\bad}{\tu{bad}}
\newcommand{\BC}{\tu{BC}}
\newcommand{\cA}{\mathcal A}
\newcommand{\cE}{\mathcal E}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cV}{\mathcal V}
\newcommand{\cW}{\mathcal W}
\newcommand{\cusp}{\tu{cusp}}
\newcommand{\der}{\tu{der}}
\newcommand{\diag}{\tu{diag}}
\newcommand{\disc}{\tu{disc}}
\newcommand{\el}{\mathrm{ell}}
\newcommand{\eps}{\varepsilon}
\newcommand{\HE}{\mathcal{HE}}
\newcommand{\hra}{\hookrightarrow}
\newcommand{\ig}{\mathfrak g}
\newcommand{\ih}{\mathfrak h}
\newcommand{\isomto}{\overset{\sim}{\to}}
\newcommand{\lql}{\overline{\Q}_\ell}
\newcommand{\pr}{\tu{pr}}
\newcommand{\ql}{\Q_\ell}
\newcommand{\qq}{\mathfrak q}
\newcommand{\sgn}{\tu{sgn}}
\newcommand{\simil}{\tu{sim}}
\newcommand{\spin}{\tu{spin}}
\newcommand{\std}{\tu{std}}
\newcommand{\surjects}{\twoheadrightarrow}
\newcommand{\vol}{\tu{vol}}
\newcommand{\EP}{\operatorname{EP}}
\newcommand{\Cent}{\operatorname{Cent}}
\newcommand{\Cnorm}{\mathrm C}
\newcommand{\Lnorm}{\mathrm L}
\newcommand{\Adisc}{\mathscr A_{\disc}}
\newcommand{\Acusp}{\mathscr A_{\cusp}}
\newcommand{\tensor}{\mathbin{\boxtimes}}

\DeclareMathOperator{\Stab}{Stab}

\newcounter{bcpart}
\newcommand{\BCpart}[2][\thetheorem]{%
  \par\smallskip\noindent
  \def\thebcpart{#1\textup{(#2)}}%
  \refstepcounter{bcpart}\textup{(#2)}\enspace\ignorespaces}
\newcommand{\BChead}[1]{\par\smallskip\noindent\emph{#1.}\enspace\ignorespaces}

\begin{document}
\title[Cohomological transfer and cyclic base change]{Cohomological Jacquet--Langlands transfer and cyclic base change for similitude groups}
\author{Arno Kret}
\author{Sug Woo Shin}
\date{December 2026}

\begin{abstract}
We prove cohomological Jacquet--Langlands transfer and cyclic base change for symplectic and real-elliptic quasi-split even orthogonal similitude groups over totally real fields $F$.
We keep the full Satake class on the similitude group.
Our stability condition \textup{(ST)} excludes contributions from proper endoscopic groups and proper Levi subgroups.
It can hold even when the classical component group is nontrivial.

If $[F:\Q]$ is even, \textup{(ST)} gives transfer in both directions between a real-elliptic quasi-split group and an inner form compact modulo center at infinity.
All finite components are preserved.
This holds at every cohomological weight and for products with a common multiplier, including CM norm tori.

For base change we allow one classical factor and at most one CM norm torus.
We assume \textup{(ST)}, regular weight and distinct standard infinitesimal coordinates.
For cuspidal representations of $\GSp_{2n}$ with generic classical parameter and trivial similitude component group, we allow any cohomological weight.

We obtain Galois-invariant cuspidal lifts for totally real cyclic extensions of prime degree disjoint from a finite Galois extension depending on the representation.
In degree two we require a totally real quartic lift of the quadratic character.
In the symplectic case above, sufficiently large completions in solvable towers give Iwahori level above $\ell$ after a quadratic twist.

The proofs use ordinary and twisted stabilization.
When \textup{(ST)} fails, the same comparisons give explicit alternatives on proper groups.
\end{abstract}
\maketitle\raggedbottom\tableofcontents

\section{AI notice}

See the AI notice of our preprint~\cite{GSp}, the same notice applies here.

\section{Introduction}\label{s:intro}
Jacquet--Langlands transfer lets us change the group at infinity while keeping the finite components fixed.
Cyclic base change lets us simplify the ramification at selected finite places.
For classical groups, Arthur's classification \cite{ArthurBook} relates both operations to the standard representation and its Galois realizations \cite{ShinWeak}.

For Hodge-type Shimura varieties and spinor $L$-functions one needs the corresponding operations on similitude groups.
Already at a spherical place, twisting by a quadratic character of the multiplier preserves the central character and the restriction to the isometry group, but can change the sign of the spin parameter (Remark~\ref{rem:quadratic-central-ambiguity}).

We therefore compare traces on the similitude groups themselves.
Their dual groups are $\GSpin_{2n+1}$ and $\GSpin_{2n}$.
Ordinary endoscopy leads to products in which classical factors and CM norm tori share a multiplier (Example~\ref{ex:iterated-CM-source}).

The construction of $\GSpin$-valued Galois representations in \cite{GSp} uses both transfers.
When stability fails, the induction in that paper also needs the coefficients and spherical data of the proper endoscopic sources.
For related results see \cite{Sorensen,SorensenHS} on $\GSp_4$ and \cite[Proposition 6.3]{KS-GSp} on transfer at regular weight.

\subsection{Spectral stability and the main results}
Let $F$ be totally real. A classical factor $G$ in the main theorems is one of the quasi-split groups
\[
 \GSp_{2n}\quad(n\geq1),\qquad
 \GSO_{2n}^{D_0/F}\quad(n\geq2,\ \delta_{D_0/F,y}(-1)=(-1)^n\text{ for all }y\mid\infty).
\]
The sign condition is equivalent to real ellipticity (Lemma~\ref{lem:real-discriminant}).
We write $J$ for a product of $r$ such groups and $s$ tori $\Res_{D'_j/F}\Gm$, with $D'_j/F$ CM quadratic, in which all multipliers and norms agree.
We allow $r,s\geq0$ with $r+s>0$ (\S\ref{ss:levi}).

For $H=J$ or an inner form of $J$, fix an irreducible algebraic coefficient $\xi$ of $(\Res_{F/\Q}H)_\R$. Write
\[
   \Acusp(H)_\xi\subset\Adisc(H)_\xi
\]
for the cuspidal and discrete essentially unitary automorphic representations of $H(\A_F)$ cohomological for $\xi$ in C-normalization.
If $H(F_\infty)$ is compact modulo center this means $(\pi_\infty\otimes\xi)^{H(F_\infty)}\ne0$.
A subscript $\omega$ fixes the central character.

For Satake classes we use $\pi^{\Lnorm}\coloneqq \pi|\simil|^{a_H}$, and write $\Acusp^{\Lnorm}$ and $\Adisc^{\Lnorm}$ for the corresponding sets (\eqref{eq:LC}, Definition~\ref{def:BC-common-tensor}).
Thus our $\pi\in\Adisc(H)_\xi$ and $\pi^{\Lnorm}$ are denoted by $\pi^{\Cnorm}$ and $\pi$, respectively, in \cite{GSp,QS}.
We call $\xi$ \emph{regular} if its highest weight is regular dominant on every classical factor at every real place.
We call it \emph{$\std$-regular} if the infinitesimal coordinates in each standard representation are distinct.
This is automatic in type $C_n$.
In type $D_n$, for regular $\xi$ it means $\lambda_{n,y}\ne0$ for all $y\mid\infty$ (\S\ref{ss:normalization}).

\emph{Outer conjugation.}
On even orthogonal factors we work up to the pinned diagram involution $\vartheta$ at each place, including in \textup{(ST)} below.
The matching of weights and local components in Theorem~\ref{thm:BC-JL} and the $\Gal(E/F)$-invariance in Theorem~\ref{thm:BC-base-change} hold literally.

\emph{Stability.}
A \emph{proper spectral source} is a discrete representation on a proper iterated ordinary elliptic endoscopic group $H'$ of $J$, or a term induced from a proper Levi subgroup in the invariant discrete expansion on $J$ or $H'$.
For an inner form we use the quasi-split group $J$ in this definition.
Residual representations on $J$ itself count as discrete representations of $J$ (Example~\ref{ex:st-gsp4}).

Condition \textup{(ST)} excludes any such source with compatible central and infinitesimal characters whose transferred Satake classes agree with the given ones at almost every finite place (Definition~\ref{def:spectral-stability}).
For a single classical factor $G$ this can hold even when $\cS_\phi\ne1$ for the generic parameter $\phi$ of $\ker(\simil_G)$.
Indeed, $x\in\cS_\phi$ with $\alpha(x)\ne1$ gives endoscopy with a nontrivial character.
Thus $\cS_{\widetilde\phi}=\ker\alpha$ can be trivial, as for the dihedral example on $\GSp_2=\GL_2$ in Example~\ref{ex:st-gsp4}.

For a CM quadratic extension $D/F$ with character $\delta_D$, put
\[
 J(G,D)\coloneqq G\times_{\Gm}\Res_{D/F}\Gm
       =\{(g,z):\simil(g)=N_{D/F}(z)\}.
\]
For $J=G$ or $J=J(G,D)$ and $\xi$ regular and $\std$-regular, the classical parameter is a sum $\phi=\boxplus_{i=1}^m\Pi_i$ of distinct self-dual cuspidal representations of $\GL_{m_i}$ with quadratic central characters $\omega_i$ (Corollary~\ref{cor:regular-common-generic}).
By Lemma~\ref{lem:stable-generic-component}(b), \textup{(ST)} is equivalent to the following test.
For every $\varnothing\ne I\subsetneq\{1,\ldots,m\}$ with $\sum_{i\in I}m_i$ even,
\[
 \prod_{i\in I}\omega_i\notin
 \begin{cases}
  \{1\},&J=G,\\
  \{1,\delta_D\},&J=J(G,D).
 \end{cases}
\]

\emph{Jacquet--Langlands transfer.}
Let $H_1,H_2$ be inner forms of $J$ identified as inner twists at every finite place outside a finite set $T$ of finite places.
A \emph{transfer outside $T$} of $\pi_1\in\Adisc(H_1)_\xi$ is a representation
\[
 \pi_2\in\Adisc(H_2)_{\xi,\omega_{\pi_1}},\qquad
 \pi_{2,v}\simeq\pi_{1,v}\quad(v\nmid\infty,\ v\notin T).
\]
For $T=\varnothing$ we simply say \emph{transfer}.
If $[F:\Q]$ is even there is an inner form $J^c$ compact modulo center at infinity and identified with $J$ at all finite places (Proposition~\ref{prop:low-rank-compact-transfer}(a)).
We write $G^c$ when $J=G$.

\begin{thmx}[Stable Jacquet--Langlands transfer]\label{thm:BC-JL}\leavevmode\par\nobreak
\BCpart[\thethmx]{i} Suppose $[F:\Q]$ is even.
Every representation in $\Adisc(J)_\xi$ or $\Adisc(J^c)_\xi$ satisfying \textup{(ST)} admits a transfer to the other group.
The weight $\xi$ is arbitrary.

\BCpart[\thethmx]{ii} Let $H_1,H_2,T$ be as above, with both forms real elliptic and $\xi$ regular.
Suppose $\tau_1\in\Adisc(H_1)_\xi$ satisfies \textup{(ST)}.
Assume there are matching $\omega_{\tau_1,v}^{-1}$-equivariant functions $f_{1,v},f_{2,v}$ at $v\in T$ such that
\[
 \prod_{v\in T}\Tr\sigma_v(f_{1,v})\geq0
 \quad\text{for all }\sigma\in\Adisc(H_1)_{\xi,\omega_{\tau_1}}
 \text{ with }\sigma_f^T\simeq\tau_{1,f}^T,
\]
with strict inequality for $\sigma=\tau_1$. Then $\tau_1$ admits a transfer to $H_2$ outside $T$.

Such functions exist if $H_2$ is quasi-split, or if $H_1$ is quasi-split and $\tau_{1,T}$ is supercuspidal (Proposition~\ref{prop:cuspidal-local}).
\end{thmx}

For base change take $J=G$ or $J=J(G,D)$.

\begin{definition}[Cyclic base change]\label{def:cyclic-base-change}\leavevmode\par\nobreak
\BChead{Cyclic steps and towers} A step $(E/F,\nu)$ consists of a totally real cyclic extension of prime degree and, in degree two, a Hecke character $\nu$ of $F$ with
\[
     \nu^2=\chi_{E/F},\qquad \nu_\infty=1.
\]
Thus $\nu$ has order four.
We omit $\nu$ in odd degree.
A tower of such steps is a finite tower with these choices at every quadratic step.

\BChead{Base change outside $S$} Let $K/F$ be a finite totally real extension and $\sigma\in\Adisc(J)_\xi$.
Put $\xi_K\coloneqq \bigotimes_{\tilde y\mid\infty}\xi_{\tilde y|_F}$.
Let $S\supset S_\infty$ be finite, with $J,\sigma,K/F$ unramified outside $S$.

A base change of $\sigma$ to $K$ outside $S$ is a representation $\sigma_K\in\Adisc(J_K)_{\xi_K,\omega_\sigma\circ N_{Z_J,K/F}}$ spherical outside $S_K$ and satisfying
\[
 c_w(\sigma_K^{\Lnorm})=c_v(\sigma^{\Lnorm})^{f(w/v)}
 \qquad(v\notin S,\ w\mid v).
\]
Here $S_K$ is the set of places of $K$ above $S$ and $f(w/v)$ is the residue degree.
The power is taken in the unramified $L$-group and maps $\widehat J\rtimes\Frob_v$ to $\widehat J\rtimes\Frob_w$, so it gives the restriction of the unramified parameter.
We use the same terminology for $\sigma^{\Lnorm}$ and $\sigma_K^{\Lnorm}$.

\BChead{Cyclic and strong cyclic base change} For cyclic $E/F$, a base change $\sigma_E$ is \emph{cyclic} if $\sigma_E^\gamma\simeq\sigma_E$ for all $\gamma\in\Gal(E/F)$.
A cyclic base change is \emph{strong} if at every finite $w\mid v$ its classical standard Weil--Deligne parameter is the restriction of that of $\sigma_v$.
Here $\sigma$ and $\sigma_E$ must have generic classical parameters.
For such a parameter $\boxplus_i\Pi_i$ the classical standard Weil--Deligne parameter at $v$ is $\bigoplus_i\operatorname{rec}_{F_v}(\Pi_{i,v})$, including monodromy, with $\operatorname{rec}_{F_v}$ the local Langlands correspondence for general linear groups normalized as for Satake classes.
For $J(G,D)$ we require the same compatibility for the $\SO_2^{D/F}$-parameter of $\omega_\sigma|_{\Res^1_{D/F}\Gm(\A_F)}$.
\end{definition}

\begin{thmx}[Stable cyclic base change]\label{thm:BC-base-change}
For each $\sigma$ as in \textup{(i)} or \textup{(ii)} there is a finite Galois extension $N/F$ with the following properties.
Take any step $(E/F,\nu)$ of Definition~\ref{def:cyclic-base-change} with $E\cap N=F$ and any finite $S\supset S_\infty$ containing the ramification of $J,\sigma,E/F$.
In degree two, $\nu$ may ramify outside $S$.

\BCpart[\thethmx]{i} Suppose $\sigma\in\Adisc(J)_\xi$ satisfies \textup{(ST)} and $\xi$ is regular and $\std$-regular.
Then $\sigma$ admits a strong cyclic base change $\sigma_E\in\Acusp(J_E)_{\xi_E}$ outside $S$ satisfying \textup{(ST)}.
The conclusion holds at every step of any such tower disjoint from $N$.

\BCpart[\thethmx]{ii} Let $J=\GSp_{2n}$ and let $\sigma^{\Lnorm}\in\Acusp^{\Lnorm}(J)_\xi$ have generic classical parameter $\phi=\boxplus_i\Pi_i$ with $\cS_{\widetilde\phi}=1$, equivalently \textup{(ST)} by Lemma~\ref{lem:stable-generic-component}.
For arbitrary $\xi$ there is a cyclic base change $\sigma_E^{\Lnorm}\in\Acusp^{\Lnorm}(J_E)_{\xi_E}$ outside $S$.

Moreover, let $K/F$ be a tower as in Definition~\ref{def:cyclic-base-change}, disjoint from $N$, with sufficiently large prescribed completions above $\ell$ (Propositions~\ref{prop:quartic-local-towers} and~\ref{prop:stable-generic-solvable-refinement}).
There is a base change $\tau^{\Lnorm}\in\Acusp^{\Lnorm}(J_K)_{\xi_K}$ of $\sigma^{\Lnorm}$ outside
\[
  S_\infty\cup\Sigma_\ell\cup\operatorname{Ram}(\sigma^{\Lnorm},K/F)
\]
such that $\tau^{\Lnorm}\otimes(\varkappa\circ\simil)$ has Iwahori invariants above $\ell$ for a totally real quadratic Hecke character $\varkappa$ of $K$.
The character $\varkappa$ may ramify away from $\ell$.
\end{thmx}

Both theorems assert existence.
They give neither a canonical correspondence nor a multiplicity formula.
At ramified places even strong base change prescribes only the standard and indicated toric parameters and the central character.

For regular $\xi$ we have $\Adisc(J)_\xi=\Acusp(J)_\xi$ by Corollary~\ref{cor:regular-common-generic}.
At any weight, $\Adisc(J)_\xi\ne\varnothing$ forces the diagonal scalar weight to be parallel by~\eqref{eq:parallel-unitarization}.

\subsection{Outline of the proofs}
For the ordinary comparison, \S\S\ref{sec:notation}--\ref{s:standard-sources} describe the Clifford embeddings and the behavior of standard parameters under restriction and extension.
In \S\ref{s:trace-stabilization} we localize the stabilized trace at a spherical character and exclude terms induced from proper Levi subgroups.

To recover a prescribed finite representation we must show that its character has nonzero coefficient in the trace.
At regular weight the Euler signs agree, so local positivity at $T$ suffices (Propositions~\ref{prop:cuspidal-local} and~\ref{prop:stable-JL-positive}).
For arbitrary weights we compare the real and finite packet signs (Lemma~\ref{lem:AJ-local-euler-sign} and Proposition~\ref{prop:finite-Arthur-sign}).
This rules out cancellation in Proposition~\ref{prop:low-rank-compact-transfer}.

\emph{Cyclic comparison.}
Split places alone leave a quadratic ambiguity in the multiplier (Proposition~\ref{prop:quadratic-local-source-alternative}(c)).
In \S\ref{s:cyclic-bc} we also localize at nonsplit unramified places.
Since $E/F$ is totally real, we have the real convolution of Proposition~\ref{prop:quadratic-simultaneous-transfer}(b) and the equality of split ranks in Lemma~\ref{lem:levi-spectral-support}(b).

In degree two several endoscopic data of full dimension may occur.
The lift $\nu$ lets us descend the auxiliary and proper twisted sources to block groups (Remark~\ref{rem:auxiliary-character-obstruction}).
Lemma~\ref{lem:proper-chain-sign-obstruction} turns each proper contribution into a determinant relation.
Lemma~\ref{lem:stable-generic-field} shows that the cuspidal blocks and all such relations persist in towers, using only Galois representations for general linear groups.

The twisted discrete trace then gives Galois invariance.
Proposition~\ref{prop:stable-generic-cyclic-base-change} proves the cyclic assertions, and Proposition~\ref{prop:stable-generic-solvable-refinement} gives the Iwahori refinement.

\emph{Proper sources.}
Without \textup{(ST)}, Propositions~\ref{prop:ordinary-local-source-alternative} and~\ref{prop:quadratic-local-source-alternative}(b) give alternatives at fixed hyperspecial level.
Section~\ref{ss:packet-selection} also selects ordinary sources spherical at any prescribed finite set of good places.
In Theorem~\ref{thm:BC-base-change}(i) this packet argument rules out determinant relations under \textup{(ST)}.
Part~(ii) starts with the component group condition.

Section~\ref{s:supplements} constructs the finite cochains used here, discusses the parity of the weights on individual factors and proves several results for \cite{GSp}.

\begin{remark}[Trace formula inputs]\label{rem:wfl}
We use Arthur's classification \cite{ArthurBook}, ordinary and twisted stabilization \cite{MoeglinWaldspurgerI,MoeglinWaldspurgerX}, and their applications \cite{ShinWeak,KS-GSp,KS-GSO,Xu-GSpGSO,XuArthurLocal,XuGlobal,TaibiInner,KSZ}.

The global spectral arguments enter in \S\ref{ss:standard-galois}, Proposition~\ref{prop:invariant-stabilization}, Example~\ref{ex:st-gsp4}, Proposition~\ref{prop:actual-stable-localization}(b), and \S\ref{s:jl-packets} after Proposition~\ref{prop:cuspidal-local}.
In \S\ref{s:cyclic-bc} they enter in~\eqref{eq:bc-principal-input}, Proposition~\ref{prop:quadratic-local-source-alternative}, and the exclusion of induced terms along endoscopic chains.
Sections~\ref{ss:derived-iwahori-base-change}--\ref{ss:stable-base-change-towers} and Corollary~\ref{cor:real-adjusted-packet-selection} also use the classification or its consequences.

The Clifford calculations, local descent, real cohomology, restriction and extension arguments, and Grunwald--Wang construction are independent of the global classification and the weighted fundamental lemmas.

We use the local intertwining results of \cite{AGIKMS} and the twisted weighted fundamental lemma required in \cite{ArthurBook} and \cite[\S II.4.4]{MoeglinWaldspurgerI}.
By \cite[Th\'eor\`eme 3.8]{WaldspurgerTwistedFL} the latter reduces to the nonsplit Lie algebra weighted fundamental lemma and its nonstandard variant, which together are hypothesis~\textup{(H1)} of \cite{ShinWeak} (see also \cite[\S0.4]{AGIKMS}).

We apply \cite[Theorems 16.6 and 17.9]{HalleckDube} in sufficiently large positive characteristic, then change characteristic by \cite{WaldspurgerCharChange}.
The result in characteristic zero for sufficiently large residue characteristic suffices for global stabilization \cite[\S1.14]{HalleckDube}.
To remove $V_{\mathrm{ram}}$ in Proposition~\ref{prop:invariant-stabilization} we use only the unweighted spherical fundamental lemma \cite{LMW,LW}.
\end{remark}

\subsection*{Acknowledgments}
We thank J.-L.~Waldspurger for sharing with us his unpublished note on endoscopic data for cyclic base change.
A.K. was supported by the Dutch Research Council (NWO) through Vidi grant VI.Vidi.193.053.
S.W.S. is partially supported by NSF grant DMS-2401353 and NSF RTG grant DMS-2342225.

\section{Notation, real forms, and normalizations}\label{sec:notation}
We specify discriminant extensions and inner forms explicitly.
Otherwise classical groups are split.
Write $H^\circ$ for the algebraic identity component and $H(\R)^0$ for the identity component in the real topology.
We reserve $\xi$ for the coefficient representation and $M$ for a Levi subgroup.

\begin{center}
\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{8.1cm}l@{}}
\toprule
Symbol & Meaning & Reference \\
\midrule
$J,J^0,\widetilde J,J^c$ & Group with a common multiplier, $\ker(\simil_J)$, ambient product and inner form compact modulo center at infinity & \S\ref{ss:levi}, \S\ref{ss:product-extension}, Prop.~\ref{prop:low-rank-compact-transfer}(a) \\
$R,J_1,H_1$ & $\Res_{E/F}J_E$, auxiliary group for $d=2$ and central extension of $H$ & \S\ref{ss:full-twisted-data}, \S\ref{ss:proper-cyclic-descent} \\
$\Adisc(H)_\xi,\Acusp(H)_\xi$ & Discrete and cuspidal representations cohomological for $\xi$ & \S\ref{ss:normalization} \\
$R^H_{\disc,c},I^H_{\disc,c},S^H_{\disc,c}$ & Discrete representation, invariant distribution and stable distribution at $c$ & \S\ref{ss:setup} \\
\addlinespace[3pt]
$\eta_0,\eta=\eta_0\circ t_z$ & Canonical embedding ${}^LH\to{}^LJ$ and its twist by $z$ & \S\ref{ss:weil-central}, Prop.~\ref{prop:clifford-central-comparison} \\
$\eta_{\mathrm{cl}},\eta_{0,\mathrm{cl}},\eta_X$ & Arthur's embedding, classical projection of $\eta_0$ and Xu's lift & \S\ref{ss:packet-selection} \\
$\zeta_1,\iota_1$ & Embedding of a $z$-pair and the inclusion ${}^LH\to{}^LH_1$ & \S\ref{ss:setup}, \S\ref{ss:proper-cyclic-descent} \\
$\eta_1,\kappa_0$ & Composite and reference maps ${}^LH_1\to{}^LJ_1$ & \S\ref{ss:proper-cyclic-descent} \\
$j,\varsigma$ & $j:{}^LH\isomto\cH$ and the local section $\varsigma:U_0\to J_1(k)$ & Prop.~\ref{prop:cyclic-clifford-extension}, \S\ref{ss:cyclic-positivity} \\
\addlinespace[3pt]
$z,\Omega_z$ & Cocycle in the dual center and its automorphic character & Lem.~\ref{lem:dual-central-character} \\
$z_0,\bar z_{\mathrm{cl}}$ & Comparison of $\eta_X$ with $\eta_0\circ\widehat\alpha$ and its classical projection & \S\ref{ss:packet-selection} \\
$z_e,z_\nu,z_1,b,b_1$ & Cocycles on $J_1,H_1$, the correction $z_1$, the splitting cochain $b$ and the image $b_1$ of $z_1$ in $\widehat T$ & \S\ref{ss:proper-cyclic-descent} \\
\addlinespace[3pt]
$K_\delta,K_{\delta,D}$ & Subgroups of $(\Z/2\Z)^b$ indexing products of volume elements & Lem.~\ref{lem:center-hasse} \\
$u,u_e,v_e$ & Central involution in $\widehat H$ and representatives of the components of $Z(\widehat J)^{W_F}$ & Lem.~\ref{lem:center-hasse}, Prop.~\ref{prop:cyclic-clifford-extension} \\
$c,c_e,P_i,\eps_i$ & Spectral datum, central lift of $v_e$, parity operator and odd involution for $V_i$ & \S\ref{ss:weil-central}, \S\ref{ss:setup}, \S\ref{ss:full-twisted-data} \\
\bottomrule
\end{tabular}
\end{center}

\subsection{Fields, Galois groups, and local conventions}\label{ss:fields-galois}
For a number field $F$ write $\A_F$ for the adeles, $\Gamma_F\coloneqq \Gal(\overline F/F)$ and $\Gamma_{F,S}$ for the Galois group of the maximal extension unramified outside $S$.
At a finite place $v$, let $\varpi_v\in\cO_{F_v}$ be a uniformizer and $I_v\subset W_{F_v}$ the inertia subgroup.
Put $q_v\coloneqq \#(\cO_{F_v}/\varpi_v)$ and $|\varpi_v|_v\coloneqq q_v^{-1}$.

Fix a prime $\ell$ and an isomorphism $\iota:\C\simeq\lql$.
Local reciprocity sends $\varpi_v$ to geometric Frobenius $\Frob_v$.
Thus $\varepsilon_\ell(\Frob_v)=q_v^{-1}$ for $v\nmid\ell$.
The Hodge--Tate multiplicity of $h$ is $\dim\operatorname{gr}^h D_{\mathrm{dR}}$ for the decreasing filtration, so $\varepsilon_\ell$ has weight $-1$.

Over totally real $F$, a Hecke character $\chi$ is \emph{totally real} if $\chi_y(-1)=1$ for every $y\mid\infty$.
For finite-order $\chi$ this amounts to $\chi_\infty=1$.

We use geometric reciprocity also for tori and central subgroups.
Our transfer factors are $\Delta_D$ of \cite[\S\S5.1, 5.3]{KottwitzShelstadSigns}, with Whittaker normalization as in \cite[(5.5.1)]{KottwitzShelstadSigns} when specified.
The factors of \cite{MoeglinWaldspurgerI,MoeglinWaldspurgerX,LMW,LW} are of type $\Delta'$ \cite[(5.4.1)]{KottwitzShelstadSigns}.
Since $\Delta_D/\Delta_{IV}=(\Delta'/\Delta_{IV})^{-1}$ by \cite[(5.3.1), (5.4.1)]{KottwitzShelstadSigns}, complex conjugation of test functions transports the results of these papers to $\Delta_D$ for unitary data.

\subsection{Classical similitude and spin groups}\label{ss:global-gsp}
For a nondegenerate alternating form on $V$ of dimension $2n$, a similitude $g$ satisfies $\langle gv,gw\rangle=\simil(g)\langle v,w\rangle$.
For a nondegenerate quadratic space $(V,q)$ of dimension $m$ over a field $L$ of characteristic zero, the condition is $q(gv)=\simil(g)q(v)$.
Write $\GSO(V,q)\coloneqq \Gm\cdot\SO(V,q)\subset\GO(V,q)$ for the algebraic subgroup generated by scalars and $\SO(V,q)$.
We have
\[
\begin{aligned}
 1&\longrightarrow\Sp(V)\longrightarrow\GSp(V)
             \xrightarrow{\simil}\Gm\longrightarrow1,\\
 1&\longrightarrow\SO(V,q)\longrightarrow\GSO(V,q)
             \xrightarrow{\simil}\Gm\longrightarrow1\qquad(m=2n).
\end{aligned}
\]
In both cases $\simil(zI)=z^2$. The scalars form the center of $\GSp(V)$ and, for $m=2n\geq4$, of $\GSO(V,q)$.

\emph{Roots and weights.}
For $\GSp_{2n}$ and split $\GSO_{2n}$ take an antidiagonal form, the upper triangular Borel and the torus
\[
 (c,t_1,\ldots,t_n)\longmapsto
 \diag(t_1,\ldots,t_n,ct_n^{-1},\ldots,ct_1^{-1}).
\]
Write $e_0\coloneqq \simil$ and $e_i(c,t_1,\ldots,t_n)\coloneqq t_i$ for $1\leq i\leq n$.
The character $(k_0;k_1,\ldots,k_n)\coloneqq c^{k_0}\prod_i t_i^{k_i}$ has scalar weight $2k_0+\sum_i k_i$.

Both groups have positive roots $e_i-e_j$ and $e_i+e_j-e_0$ for $i<j$. Type $C_n$ also has $2e_i-e_0$. Thus
\begin{equation}\label{eq:rho}
 \rho_{C_n}=\left(-\frac{n(n+1)}4;n,n-1,\ldots,1\right),
 \qquad
 \rho_{D_n}=\left(-\frac{n(n-1)}4;n-1,n-2,\ldots,0\right).
\end{equation}

\emph{Clifford algebras.}
Write $C\coloneqq C(V,q)=C^0\oplus C^1$ and $b_q(v,w)\coloneqq q(v+w)-q(v)-q(w)$. Thus $v^2=q(v)$ and $vw+wv=b_q(v,w)$.
Let $\alpha$ be the grading involution and $(v_1\cdots v_r)^*\coloneqq v_r\cdots v_1$.
Following \cite[\S3]{KS-GSO}, set
\[
\begin{aligned}
 \GPin(V,q)&\coloneqq \{x\in C^\times:x\text{ is homogeneous and }\alpha(x)Vx^{-1}=V\},\\
 \GSpin(V,q)&\coloneqq \GPin(V,q)\cap(C^0)^\times,\qquad
 \pr(x)v\coloneqq \alpha(x)vx^{-1},\qquad \cN(x)\coloneqq xx^*.
\end{aligned}
\]
On odd elements $\pr$ is the negative of the map $\operatorname{pr}^\circ$ of \cite[Lemma 3.1(i)]{KS-GSO}.
Then
\begin{align}
  1&\longrightarrow\Gm\longrightarrow\GSpin(V,q)\xrightarrow{\pr}\SO(V,q)\longrightarrow1,\label{eq:clifford-exact}\\
  1&\longrightarrow\Spin(V,q)\longrightarrow\GSpin(V,q)\xrightarrow{\cN}\Gm\longrightarrow1.\label{eq:Gm-GSpin-SO}
\end{align}
The first sequence is exact on $L$-points by Hilbert 90.
Write $\std$ for $\pr$ followed by the defining representation of $\OO(V,q)$.
On $\GSpin(V,q)$ it takes values in $\SO(V,q)$.

Suppose $C$ is a product of full matrix algebras over $L$. This holds over an algebraically closed field and for
\[
 q_m^{\mathrm{spt}}(x)\coloneqq
 \sum_{i=1}^{\lfloor m/2\rfloor} x_ix_{m+1-i}
 +\begin{cases}x_{(m+1)/2}^2,&m\text{ odd},\\0,&m\text{ even}.\end{cases}
\]
An irreducible $C$-module $S$ gives the spin representation of dimension $2^{\lfloor m/2\rfloor}$.
For odd $m$, $\alpha$ exchanges the two choices of $S$, whose restrictions to $C^0$ are irreducible and isomorphic.

For $m=2n$ the product $d$ of an orthogonal basis gives
\[
 Z(C^0)=L[d]/(d^2-(-1)^n\det(q)).
\]
The half-spin summands $S^\pm$ of dimension $2^{n-1}$ are defined over $L$ precisely when this center splits.
Its primitive idempotents project onto the summands, and odd Clifford units interchange them.
Otherwise the decomposition is defined over the discriminant field.

We use the full module $S$ for $\spin$.
For $V=W\oplus W^\vee$ take $S\coloneqq \bigwedge^\bullet W$, with $W$ acting by exterior multiplication and $W^\vee$ by contraction.
The inclusion $\GSpin_{2n}\hra\GSpin_{2n+1}$ above $\SO_{2n}\hra\SO_{2n+1}$ restricts odd spin to this full even spin.

\begin{samepage}
\emph{Dual groups.}
Under the identifications
\[
 \widehat{\GSp}_{2n}=\GSpin_{2n+1}(\C),\qquad
 \widehat{\GSO}_{2n}=\GSpin_{2n}(\C),
\]
the cocharacter dual to $\simil$ is the inclusion of scalars in $C^\times$. In particular,
\[
 \simil^\vee(z)=z\,1_C,\qquad
 \spin(\simil^\vee(z))=zI_S,\qquad
 \std(\simil^\vee(z))=1,\qquad \cN(\simil^\vee(z))=z^2.
\]
\end{samepage}

Fix compatible pinnings.
We write ${}^LH\coloneqq \widehat H\rtimes W_F$ once we have identified an endoscopic extension with this semidirect product.
On each even-dimensional dual space $V$ choose a unit vector $\eps_V$ whose reflection induces the pinned diagram involution $\vartheta$.
Then $\eps_V$ interchanges $S^+$ and $S^-$ and $\eps_V^2=\cN(\eps_V)=1$.
For discriminant character $\delta$ we extend $\spin$, $\std$ and the Clifford norm $\cN$ to the $L$-group via
\[
 (g,w)\longmapsto g\eps_V^{(1-\delta(w))/2}\in\GPin(V).
\]
Thus $\det\std(g,w)=\delta(w)$ and $\cN(g,w)=\cN(g)$.
Unless specified otherwise, representations, parameters, packets and Satake classes for $\GSO_{2n}^{D/F}$ and $\SO_{2n}^{D/F}$ ($n\geq2$) are understood up to $\vartheta$ at each place.
See \S\ref{s:intro} for the exceptions in Theorems~\ref{thm:BC-JL} and~\ref{thm:BC-base-change}.

\subsection{Real forms and multipliers}\label{ss:real-forms}
Over a totally real field $F$, write $\GSO_{2n}^{D/F}$ for the quasi-split form with discriminant character $\delta\coloneqq \delta_{D/F}$.
We put $D\coloneqq F$ in the split case. Fix a real place $y$ of $F$.

\begin{lemma}[Real ellipticity]\label{lem:real-discriminant}
The group $\SO_{2n}^{D/F}$ at $y$ admits an elliptic maximal torus for $n\geq2$, or is compact for $n=1$, if and only if
\begin{equation}\label{eq:real-discriminant}
  \delta_y(-1)=(-1)^n.
\end{equation}
At all real places this amounts to $D=F$ or $D/F$ totally real quadratic when $n$ is even, and to $D/F$ CM quadratic when $n$ is odd.
\end{lemma}
\begin{proof}
For signature $(p,q)$ with $p+q=2n$, the maximal compact subgroup has rank $\lfloor p/2\rfloor+\lfloor q/2\rfloor$.
This equals $n$ precisely when $q$ is even, and $\delta_y(-1)=(-1)^{n+q}$.
\end{proof}

Let $G'$ be the inner form of $\GSp_{2n}$ ($n\geq1$) or real-elliptic $\GSO_{2n}^{D/\R}$ ($n\geq2$) compact modulo center over $\R$.
Put $G'^0\coloneqq \ker(\simil:G'\to\Gm)$.

\begin{lemma}[Multipliers of compact real forms]\label{lem:compact-form-multiplier}
The group $G'^0(\R)$ is compact and
\[
 \simil(G'(\R))=\R_{>0},\qquad
 G'(\R)\simeq\R_{>0}\times G'^0(\R).
\]
\end{lemma}
\begin{proof}
Use a positive definite quaternionic Hermitian form $h$ in type $C_n$, with $q(v)\coloneqq h(v,v)$, and a positive definite quadratic form $q$ in type $D_n$.
The isometry groups are $\Sp(n)$ and $\SO(2n)$, respectively.
Since $\simil(g)=q(gv)/q(v)>0$ for $v\ne0$, the isomorphism is $g\mapsto(\sqrt{\simil(g)},\simil(g)^{-1/2}g)$.
\end{proof}

\subsection{Automorphic normalization, cohomology, and ramification}\label{ss:normalization}
For a classical factor $G$, the C- and L-normalizations are related by
\begin{equation}\label{eq:LC}
  \pi^{\Cnorm}=\pi^{\Lnorm}|\simil|^{-a_G},\qquad
  a_G\coloneqq \begin{cases}n(n+1)/4,&G=\GSp_{2n},\\ n(n-1)/4,&G=\GSO_{2n}^{D/F}.\end{cases}
\end{equation}
Thus $\omega^{\Lnorm}=\omega^{\Cnorm}|\cdot|^{2a_G}$ on scalars. In type $C_n$ we also write $a\coloneqq a_G$.

\emph{Cohomology.}
For $H/F$ connected reductive put $H_\R\coloneqq (\Res_{F/\Q}H)_\R$.
Let $K_{H_\R}$ be a maximal compact subgroup of $H_\R(\R)$ and $A_{H_\R}$ the maximal $\R$-split torus in $Z_{H_\R}$.
Set $K_{H_\R}^\dagger\coloneqq K_{H_\R}^0 A_{H_\R}(\R)^0$.

An essentially unitary discrete representation $\pi^{\Cnorm}$ is \emph{C-cohomological} for an irreducible algebraic coefficient $\xi$ if
\[
 H^\bullet(\Lie H_{\R,\C},K_{H_\R}^\dagger;\pi_\infty^{\Cnorm}\otimes\xi)\ne0,\qquad
 \omega_{\pi^{\Cnorm},\infty}=\omega_\xi^{-1}\quad\text{on }Z_{H_\R}(\R).
\]
Write $\Adisc(H)_\xi$ for these representations and $\Acusp(H)_\xi$ for the cuspidal ones.
A subscript $\omega$ imposes $\omega_{\pi^{\Cnorm}}=\omega$.
For the groups of \S\ref{ss:levi} and their inner forms, the superscript $\Lnorm$ denotes the corresponding \emph{L-cohomological} representations $\pi^{\Lnorm}\coloneqq \pi^{\Cnorm}|\simil|^{a_H}$.
We use these conventions also at individual real places.

\emph{Unitary normalization.}
Let $H$ be an inner form of $J$ as in \S\ref{ss:levi}, with $D'_j/F$ CM for every $j$.
Write $T_j^1\coloneqq\ker(N_{D'_j/F}:T_j\to\Gm)$.
Let $W_y$ be the weight of the diagonal scalars on $\xi_y$, so $\omega_{\xi_y}(\diag(t))=t^{W_y}$ for $t>0$.
If $\pi^{\Cnorm}\in\Adisc(H)_\xi$, then for every totally positive unit $\varepsilon$,
\[
 \sum_{y\mid\infty} W_y\log\varepsilon_y=0,
\]
since $|\omega_{\pi^{\Cnorm}}|$ is trivial on rational points and compact subgroups.
By Dirichlet's unit theorem all $W_y$ coincide. Denote their common value by $W$.

Compactness of the norm-one idele class group gives $|\omega_{\pi^{\Cnorm}}(\diag(t))|=|t|^{-W}$ for $t\in\A_F^\times$.
The modulus is trivial on each norm-one torus $T_j^1(\A_F)$ by compactness modulo rational points.
Since $z^2\diag(\simil_H(z))^{-1}\in\prod_j T_j^1(\A_F)$ for $z\in Z_H(\A_F)$, we obtain
\begin{equation}\label{eq:parallel-unitarization}
 W_y=W\in\Z,\qquad |\omega_{\pi^{\Cnorm}}|=|\simil_H|^{-W/2},\qquad
 \pi^u\coloneqq \pi^{\Cnorm}|\simil_H|^{W/2},\qquad |\omega_{\pi^u}|=1.
\end{equation}
The twist leaves the restriction to $\ker(\simil_H)$ unchanged.
For odd $W$, $\pi^u$ need not have an algebraic coefficient on $H$.

\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
 & Twist of $\pi^{\Cnorm}$ & Central character & Use \\
\midrule
$\pi^{\Cnorm}$ & $1$ & $\omega_\infty^{\Cnorm}=\omega_\xi^{-1}$ & Cohomology, trace formula \\
$\pi^{\Lnorm}$ & $|\simil_H|^{a_H}$ & $\omega^{\Cnorm}\cdot\left.|\simil_H|^{a_H}\right|_{Z_H}$ & Satake classes, spin polynomials \\
$\pi^u$ & $|\simil_H|^{W/2}$ & $|\omega_{\pi^u}|=1$ & Temperedness, Arthur parameters \\
\bottomrule
\end{tabular}
\end{center}

\emph{Satake classes.}
At an unramified finite place $v$ write $c_v$ for the full Satake class.
For a classical factor $G$ the scalar action in \S\ref{ss:global-gsp} gives
\begin{align}
  P_{\pi,v}(X)&\coloneqq \det\bigl(1-X\,\iota\spin(c_v(\pi^{\Lnorm}))\bigr),\label{eq:spin-poly}\\
  \spin(c_v(\pi^{\Lnorm}))&=q_v^{-a_G}\spin(c_v(\pi^{\Cnorm})).\label{eq:normalization}
\end{align}
The standard projection is unchanged and $\cN(c_v(\pi^{\Lnorm}))=q_v^{-2a_G}\cN(c_v(\pi^{\Cnorm}))$.
We evaluate rational powers of $q_v$ in $\C$ before applying $\iota$.

\emph{Regularity.}
Let $\lambda_y\coloneqq (\lambda_{1,y},\ldots,\lambda_{n,y})$ denote the classical coordinates of the highest weight of $\xi$ at $y$.
Suppressing $y$, we give the inequalities for regular dominance \textup{(reg)} and the infinitesimal coordinates in $\std$.
\[
\begin{array}{c@{\qquad}l@{\qquad}ll}
 &\textup{(reg)} & \std &\\[2pt]
 C_n & \lambda_1>\cdots>\lambda_n>0 & 0,\ \pm h_i & h_i\coloneqq \lambda_i+n+1-i\\
 D_n & \lambda_1>\cdots>\lambda_{n-1}>|\lambda_n| & \pm h_i & h_i\coloneqq \lambda_i+n-i .
\end{array}
\]
Regularity means \textup{(reg)} on every classical factor at every real place.
The coordinates in the third column are distinct ($\std$-regularity) for every dominant weight in type $C_n$.
In type $D_n$ with \textup{(reg)}, they are distinct precisely when $\lambda_n\ne0$.

The infinitesimal character of $\pi^{\Cnorm}$ cohomological for $\xi$ is represented by $\kappa+\rho$, with $\kappa$ the highest weight of $\xi^\vee$.
Dualizing preserves the multiset of standard coordinates.

\emph{Ramification.}
Let $\Sigma_{\bad,\Q}(\pi)$ consist of the primes ramified in $F$ and those below a place where the quasi-split group, a discriminant or norm field, $\pi$ or $\omega_\pi$ ramifies.
Put
\[
 S_\pi\coloneqq S_\infty\cup\Sigma_\ell\cup\Sigma_{\bad}(\pi),
\]
where the last two sets consist of all places above $\ell$ and above $\Sigma_{\bad,\Q}(\pi)$, respectively.
We use the same convention for a discrete datum $\sigma$.
A good place for $\pi$ is a finite place $v\notin S_\pi$.
Our initial level at such a place is hyperspecial.

\section{Common-multiplier groups, Clifford endoscopy, and dual centers}\label{s:prelim-endoscopy}
We construct the endoscopic embeddings on spin modules and compute the dual centers.
These calculations determine which block decompositions occur in ordinary endoscopy and how cohomological weights transfer.

\subsection{Common-multiplier groups and spin tensors}\label{ss:levi}
Fix $r,s\geq0$ with $r+s\geq1$.
For $1\leq i\leq r$, take $G_i$ to be $\GSp_{2n_i}$ ($n_i\geq1$) or quasi-split $\GSO_{2n_i}^{D_i/F}$ ($n_i\geq2$).
For $1\leq j\leq s$, take a quadratic norm torus $T_j\coloneqq \Res_{D'_j/F}\Gm\simeq\GSO_2^{D'_j/F}$ with multiplier $N_{D'_j/F}$.

In $\widetilde J\coloneqq \prod_i G_i\times\prod_j T_j$, define the \emph{common-multiplier group}
\[
  J\coloneqq \bigl\{((g_i),(t_j))\in\widetilde J:\text{all the multipliers }\simil(g_i),\,N_{D'_j/F}(t_j)\text{ agree}\bigr\},
\]
and write $\simil_J:J\to\Gm$ for the common value. In the dual product embed
\[
  C_{r+s}\coloneqq \Bigl\{(z_k)\in\Gm^{r+s}:\prod_k z_k=1\Bigr\}
\]
by $(z_k)\mapsto((\simil_i^\vee(z_i))_i,(z_{r+j},z_{r+j})_j)$, where $\simil_i^\vee(z_i)=z_i\,1$ as in \S\ref{ss:global-gsp}.
On $\widehat T_j\simeq\Gm^2$ the discriminant action interchanges the coordinates.

Write $q:\widehat{\widetilde J}\to\widehat J$ for the dual map.

\begin{lemma}[Dual group of a common-multiplier product]\label{lem:dual-common}
The following central sequence is exact and $W_F$-equivariant.
\[
  1\longrightarrow C_{r+s}\longrightarrow\prod_{i=1}^r\widehat G_i\times\prod_{j=1}^s\widehat T_j\xrightarrow{\ q\ }\widehat J\longrightarrow1.
\]
\end{lemma}
\begin{proof}
The multipliers give an exact sequence
\[
  1\longrightarrow J\longrightarrow\widetilde J\longrightarrow\Gm^{r+s}/\diag(\Gm)\longrightarrow1
\]
with $J_{\der}=\widetilde J_{\der}=\prod_i G_{i,\der}$.
Dualizing the based root data identifies the kernel of $q$ with $C_{r+s}$, since the dual of the diagonal inclusion is multiplication.
\end{proof}

\begin{definition}[The spin representation $r_J$]\label{def:BC-common-tensor}
Write $\spin_i$ for full spin on $\widehat G_i$.
On $\widehat T_j$ let $V_j$ have the two coordinate characters as weights, with the discriminant action interchanging the two lines.
This is full spin for $\GSO_2^{D'_j/F}$.

On each factor $\simil^\vee(z)$ acts by $z$, so $C_{r+s}$ acts trivially on
\[
  r_J\coloneqq \bigotimes_{i=1}^r\spin_i\otimes\bigotimes_{j=1}^s V_j
\]
and $r_J$ descends through $q$ to an algebraic representation of $\widehat J$ of dimension $2^{\sum_i n_i+s}$.
We extend it to ${}^LJ$ by tensoring the fixed Weil actions.
Formula~\eqref{eq:central-source-spin} describes the effect of changing the embedding.
Put $a_J\coloneqq \sum_i a_{G_i}$ as in~\eqref{eq:LC}, with no contribution from the tori.
For an inner form $H$ of $J$ put ${}^LH\coloneqq {}^LJ$, $r_H\coloneqq r_J$ and $a_H\coloneqq a_J$.
\end{definition}

Let $V_1,\ldots,V_r$ be nonzero nondegenerate quadratic spaces over an algebraically closed field of characteristic zero, at most one of odd dimension. Put
\[
 V\coloneqq V_1\perp\cdots\perp V_r,\qquad n_i\coloneqq \lfloor\dim V_i/2\rfloor.
\]
Consider Clifford multiplication
\[
 \eta:\prod_i\GSpin(V_i)\longrightarrow C(V)^\times,\qquad (g_i)\longmapsto\prod_i g_i.
\]

\begin{lemma}[Tensor product of spin modules]\label{lem:spin-tensor}
The map $\eta$ is a homomorphism into $\GSpin(V)$ lifting $\prod_i\SO(V_i)\hra\SO(V)$. It multiplies scalars and satisfies
\begin{equation}\label{eq:GSpin-GL-commutative-diagram}
  \spin_V\circ\eta\simeq\bigotimes_{i=1}^r\spin_{V_i},
\end{equation}
with both sides of dimension $2^{\sum_i n_i}$ and trivial on $C_r$.
\end{lemma}
\begin{proof}
In the graded tensor product $C(V)\simeq\widehat\bigotimes_i C(V_i)$, each $C^0(V_i)$ commutes with $C(V_k)$ for $k\ne i$.
This proves the assertions about $\eta$.

Choose maximal isotropic subspaces $W_i\subset V_i$.
Since at most one $V_i$ has odd dimension, $\bigoplus_i W_i$ is maximal isotropic in $V$, of dimension $\sum_i n_i$.
On the cover $\prod_i(\Gm\times T_{\Spin(V_i)})$ of the corresponding product of maximal tori, both sides of~\eqref{eq:GSpin-GL-commutative-diagram} have scalar character $(z_i)\mapsto\prod_i z_i$ and the same spin weights
\[
  \frac12\sum_{i=1}^r\sum_{k=1}^{n_i}\epsilon_{i,k}e_{i,k}\qquad(\epsilon_{i,k}\in\{1,-1\}),
\]
each with multiplicity one.
These characters descend to the product of maximal tori.
Equality of characters proves~\eqref{eq:GSpin-GL-commutative-diagram} since the group is connected reductive and the characteristic is zero.
\end{proof}

\subsection{Weil orbits, $z$-extensions, and dual central characters}\label{ss:weil-central}

Let $W$ be a topological group acting continuously on a pinned connected complex reductive group $\mathcal G$ through a finite group of pinned automorphisms.
Let $R$ be a continuous finite-dimensional representation of $\mathcal G\rtimes W$ with $R|_{\mathcal G}$ algebraic and multiplicity free.

For each highest weight $\lambda$ in $R|_{\mathcal G}$, put $W_\lambda\coloneqq \Stab_W(\lambda)$.
Extend the irreducible $\mathcal G$-module $U_\lambda$ of highest weight $\lambda$ to $\mathcal G\rtimes W_\lambda$ by requiring $W_\lambda$ to fix a highest-weight vector $v_\lambda$.
Choose one $\lambda$ in each $W$-orbit.

\begin{lemma}[Weil orbits of highest weights]\label{lem:weil-orbit-comparison}
There are continuous characters $\chi_\lambda:W_\lambda\to\C^\times$ such that
\[
  R\simeq\bigoplus_{\lambda}\Ind_{\mathcal G\rtimes W_\lambda}^{\mathcal G\rtimes W}(U_\lambda\otimes\chi_\lambda).
\]
\end{lemma}
\begin{proof}
The intertwiner $I_w$ fixing $v_\lambda$ is unique for $w\in W_\lambda$, so the $I_w$ define an action through the finite image of $W_\lambda$ in $\Aut(\mathcal G)$.
Multiplicity one and Schur's lemma give $R(1,w)|_{U_\lambda}=\chi_\lambda(w)I_w$ for a continuous character $\chi_\lambda$.
The translates of $U_\lambda$ indexed by $W/W_\lambda$ exhaust its orbit, proving the formula.
\end{proof}

For an untwisted endoscopic datum $\mathfrak e=(H,\cH,s,\eta)$ of a reductive group $G/F$, the central commutator cocycle $a_s\in Z^1(W_F,Z(\widehat G))$ defines a \emph{coefficient character} $\omega_{\mathfrak e}$ of $G(F)\backslash G(\A_F)$ by Lemma~\ref{lem:dual-central-character} below.
See \cite[\S2.1]{KottwitzShelstad} and \cite[\S2.1, Remark 2.8]{Xu-GSpGSO}.

The datum is \emph{ordinary} if $\omega_{\mathfrak e}=1$, equivalently $[a_s]|_{W_{F_v}}=1$ for all $v$.
It is \emph{elliptic} if $(Z(\widehat H)^{\Gamma_F})^\circ\subset Z(\widehat G)$, equivalently if $Z(\widehat H)^{\Gamma_F}/Z(\widehat G)^{\Gamma_F}$ is finite.

For $G$ as in \S\ref{ss:levi}, a \emph{block group} $H$ is a common-multiplier group obtained as follows.
In each classical standard space of $\widehat G$ take an orthogonal decomposition $V_a=V_{a,+}\perp V_{a,-}$ or a refinement.
Form $\widehat H\subset\widehat G$ by Lemma~\ref{lem:spin-tensor}, retaining the norm tori of $G$.
If $\dim V_a$ is even, taking determinants gives $\prod_i\delta_i=\delta_a$ for the discriminants of the blocks in $V_a$.
We may omit a line since adjoining $\GSpin_1=\Gm$ and identifying scalars changes neither the quotient nor its spin representation.

For an $L$-embedding $\eta:{}^LH\to{}^LG$, put $m_\eta(w)\coloneqq \eta(1,w)(1,w)^{-1}\in\widehat G$.
We say this \emph{Weil cochain} has finite image if it factors through a finite Galois quotient.
In an iterated ordinary lifting \cite[\S8, following (8.8)]{XuGlobal}, we can arrange this by trivializing the block $2$-cocycles with scalar cochains of finite image (Corollary~\ref{cor:finite-weil-characters}).

For part~(a) let $J/F$ be connected reductive with based root datum split over a finite Galois extension $L/F$.
For part~(b) fix a central extension $1\to T\to M_1\to M\to1$ of connected reductive $F$-groups with $T$ an induced torus.

\begin{lemma}[Unramified $z$-extensions and induced central extensions]\label{lem:unramified-z-extension}\leavevmode\par\nobreak
\BCpart{a} There is a $z$-extension $p:J_1\to J$ with induced kernel split over $L$.
If $J$ is quasi-split, so is $J_1$.
Both $J_1$ and $\ker p$ are unramified wherever $J$ and $L/F$ are unramified.

\BCpart{b} The map $M_1\to M$ is surjective on $F$-, $F_v$-, and $\A_F$-points.
It induces $K_{M_1,v}\surjects K_{M,v}$ on compatible hyperspecial subgroups at every finite place where the extension is unramified.

Every exact sequence of $F$-tori $1\to T_{21}\to T_2\to T\to1$ with $T_{21}$ induced splits over $F$.
Thus a $z$-extension $M_2\to M_1$ with kernel $T_{21}$ gives a $z$-extension $M_2\to M$ with induced kernel $T_2\simeq T_{21}\times T$.
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace As in \cite[Lemma 1.1]{KottwitzRational} and \cite[7.2.4--7.2.5]{KSZ}, put $C\coloneqq \ker(J_{\mathrm{sc}}\times Z(J)^\circ\to J)$.
The finite group $C$ is of multiplicative type and splits over $L$.
A $\Gal(L/F)$-equivariant surjection $\Z[\Gal(L/F)]^m\surjects X^*(C)$ embeds $C$ into an induced torus $T_0$ split over $L$.
The contracted product
\[
  J_1\coloneqq (J_{\mathrm{sc}}\times Z(J)^\circ\times T_0)/C
\]
has kernel $T_0$ over $J$ and derived group $J_{\mathrm{sc}}$.
It is quasi-split and splits over $L$ if $J$ is quasi-split.
The same argument locally gives the unramified assertion.

\noindent\textup{(b)}\enspace Shapiro's lemma and Hilbert 90 give $H^1(K,T)=1$ for every field extension $K/F$.
At an unramified place, take compatible reductive models over $\cO_{F_v}$.
Lang's theorem gives surjectivity on the residue field, and smoothness gives surjectivity on $\cO_{F_v}$-points by Hensel's lemma.
Together these imply surjectivity on adelic points.

To prove splitting, take a finite Galois quotient $\Omega$ splitting all three tori.
Both $X^*(T)$ and $X^*(T_{21})$ are permutation lattices.
For every summand $\Z[\Omega/\Omega']$ of $X^*(T_{21})$, Shapiro's lemma gives
\[
  \operatorname{Ext}^1_{\Z[\Omega]}(\Z[\Omega/\Omega'],X^*(T))
    \simeq H^1(\Omega',X^*(T))=0,
\]
since $X^*(T)|_{\Omega'}$ is again a permutation lattice and $H^1(\Delta',\Z)=0$ for each finite $\Delta'\subset\Omega'$.
Thus the character sequence splits over $\Z[\Omega]$.

Now let $T_2\coloneqq \ker(M_2\to M)$.
For $t\in T_2$ the homomorphism $m\mapsto[m,t]\in T_{21}$ vanishes on both $M_{2,\der}$ and $Z(M_2)^\circ$, hence on $M_2$.
Thus $T_2$ is central.
As an extension of $T$ by $T_{21}$ it is a torus, induced by the splitting above.
Since $M_{2,\der}$ is simply connected, $M_2\to M$ is a $z$-extension.
\end{proof}

Let $J/F$ be quasi-split connected reductive and $z\in Z^1(W_F,Z(\widehat J))$ continuous.
Write $\Omega_z$ for the automorphic character of $J(\A_F)$ corresponding to $[z]$.
For an $F$-torus $C\subset J$ we use the map
\[
 Z(\widehat J)\longrightarrow\widehat T_J\longrightarrow\widehat C
\]
induced by any maximal $F$-torus $T_J$ containing $C$.
The choices of $T_J$ are conjugate over $\overline F$ under $\Cent_J(C)$, and the Weyl group fixes $Z(\widehat J)$ pointwise. Thus the composite is canonical.

\begin{lemma}[Characters from the dual center]\label{lem:dual-central-character}
If $z$ and the action on $\widehat J$ factor through a finite Galois quotient, then $\Omega_z$ has finite order and is trivial on $J(F_\infty)^0$.

\BCpart{1} At each finite place $v$ where $J$ and $z$ are unramified, $\Omega_{z,v}$ is unramified and
\[
 c_v(\sigma_v\otimes\Omega_{z,v})=z(\Frob_v)c_v(\sigma_v)
\]
for every spherical $\sigma_v$.

\BCpart{2} The restriction $\Omega_z|_{C(\A_F)}$ corresponds to the image of $[z]$ in $H^1(W_F,\widehat C)$. The same holds locally for every $F_v$-torus in $J_{F_v}$.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:unramified-z-extension}(a) with $L$ the minimal splitting field of the based root datum. The resulting $p:J_1\to J$ is unramified wherever $J$ is.
Put $T\coloneqq \ker p$ and $D\coloneqq J_1/J_{1,\der}$.
Since $\widehat J_{1,\der}\subset\widehat J$, the inclusion $Z(\widehat J)\subset\widehat J_1$ factors through $\widehat D=Z(\widehat J_1)$ and has trivial projection to $\widehat T=\widehat J_1/\widehat J$.

By class field theory for tori \cite[Theorem~2]{LanglandsAbelian}, $[z]$ gives a character of $D(F)\backslash D(\A_F)$ trivial on the image of $T(\A_F)$.
Its pullback to $J_1(\A_F)$ descends to $\Omega_z$ by Lemma~\ref{lem:unramified-z-extension}(b).
In the finite case the order of the Galois quotient kills $[z]$ and hence $\Omega_z$.

The unramified correspondence for $D$ and surjectivity on hyperspecial subgroups give~(1).

For~(2), pull back along $p^{-1}(C)\to D$.
The two maps
\[
 Z(\widehat J)\longrightarrow\widehat D\longrightarrow\widehat{p^{-1}(C)},\qquad
 Z(\widehat J)\longrightarrow\widehat C\longrightarrow\widehat{p^{-1}(C)}
\]
agree, as one sees using $p^{-1}(T_J)$.
Now use $p^{-1}(C)(\A_F)\surjects C(\A_F)$. The local argument is identical.
\end{proof}

Let $G$ be as in \S\ref{ss:levi}, possibly a single classical group, and let $H$ be a block group of $G$, ordinary or with a finite coefficient character.
For $z\in Z^1(W_F,Z(\widehat H))$ put $t_z(h,w)\coloneqq (hz(w),w)$.

When $G$ is classical, write $V=V_1\perp\cdots\perp V_k$, with the odd block last if present.
For each even block let $P_i$ be the normalized Clifford volume acting by spin parity. Put
\[
 \eps_i\coloneqq \eps_{V_i},\qquad
 \widetilde\eps_i\coloneqq \Bigl(\prod_{j<i}P_j\Bigr)\eps_i
\]
with $\eps_{V_i}$ as in \S\ref{ss:global-gsp}. In odd dimension let $u_V\in C^1(V)$ be the central volume normalized to act by $1$ on the chosen spin module.

\begin{proposition}[Central comparison of Clifford extensions]\label{prop:clifford-central-comparison}\leavevmode\par\nobreak
\BCpart{a} The Clifford embedding of Lemma~\ref{lem:spin-tensor} extends to a \emph{canonical embedding} $\eta_0:{}^LH\to{}^LG$ with $r_G\circ\eta_0\simeq r_H$.
Every extension $\eta$ for which $m_\eta$ has finite image is of the form $\eta_0\circ t_z$ for a cocycle $z\in Z^1(W_F,Z(\widehat H))$ factoring through a finite Galois quotient.
Thus
\begin{equation}\label{eq:central-source-spin}
  r_G\circ\eta\simeq r_H\circ t_z.
\end{equation}
Where $H$, $\eta_0$, and $z$ are unramified, the Satake class of a spherical $\sigma$ satisfies $\eta(c_v(\sigma))=\eta_0(c_v(\sigma\otimes\Omega_z))$ by Lemma~\ref{lem:dual-central-character}.
See Example~\ref{ex:volume-automorphic-twist} for a nonscalar twist.

\BCpart{b} For classical $G$, the $\widetilde\eps_i$ implement the pinned outer involutions of the even blocks.
They commute with one another and with $\eta_0(1,W_F)$.
Their actions on ${}^LG$ are
\[
   \begin{cases}
   \Int(u_V\widetilde\eps_i)\in\Int(\widehat G) &\text{in type }C_n,\\
   \Int(\widetilde\eps_i)\in\langle\vartheta\rangle\ltimes\Int(\widehat G)&\text{in type }D_n.
   \end{cases}
\]
\end{proposition}
\begin{proof}
First take $G$ classical.
In the graded tensor product the factors $P_j$ cancel the signs from moving $\eps_i$ past the preceding factors.
Thus $\widetilde\eps_i$ acts by $\eps_i$ on the $i$th spin module alone.
For $i<j$, the signs from commuting $\eps_i$ past $\eps_j$ and past $P_i$ cancel.
Hence the $\widetilde\eps_i$ commute.

Let $\delta_i$ be the discriminant of the even block $V_i$. The homomorphism
\[
  A(w)\coloneqq \prod_{\dim V_i\ \mathrm{even}}\widetilde\eps_i^{(1-\delta_i(w))/2}
\]
implements the pinned action on the source.

In even dimension, with $\delta$ the discriminant of $V$, set
\[
  B(w)\coloneqq \eps_V^{(1-\delta(w))/2},\qquad m(w)\coloneqq A(w)B(w)^{-1}.
\]
Since $\delta=\prod_i\delta_i$, $A(w)$ and $B(w)$ have the same parity and $m(w)\in\GSpin(V)$.

In odd dimension set
\[
  B(w)\coloneqq 1,\qquad m(w)\coloneqq u_V^{\deg A(w)}A(w)\in\GSpin(V).
\]
Here $u_V^2=1$ and $\pr(u_V)=-I_V$ under the twisted adjoint action.
Thus the determinant on the odd block, even if it is a line, is the product of the discriminants of the even blocks.

In both cases $w\mapsto m(w)B(w)$ is a homomorphism acting on spin by the tensor product of the Weil actions.
Since $\Int(B(w))$ is the pinned target action, $m(ww')=m(w)w(m(w'))$.
Thus $\eta_0(1,w)\coloneqq m(w)\rtimes w$ extends the connected embedding.
The operators $\widetilde\eps_i$ commute with $m(w)B(w)$, proving~(b).

For general $G$ combine the maps on the classical factors over the same $W_F$, leaving the tori unchanged.
The maps respect the scalar quotients of Lemma~\ref{lem:dual-common}.
Lemma~\ref{lem:spin-tensor} gives $r_G\circ\eta_0\simeq r_H$.
The embedding $\eta_0$ is unramified wherever the source and target discriminants are unramified.

The ratio $\eta(1,w)\eta_0(1,w)^{-1}$ centralizes $\eta_0(\widehat H)$.
Since the latter contains a maximal torus of $\widehat G$, its centralizer is $\eta_0(Z(\widehat H))$.
Writing the ratio as $\eta_0(z(w))$ gives the unique cocycle in~\eqref{eq:central-source-spin}.
The cochains $m_\eta$ and $m_{\eta_0}$ factor through a common finite Galois quotient, and so does $z$.
Lemma~\ref{lem:dual-central-character} gives the Satake identity.

If $z$ factors through a finite group $\Delta$, then $[z]$ has finite order, though the values $z(w)$ need not.
For Proposition~\ref{prop:ordinary-local-source-alternative} we need a cohomologous cocycle with torsion values.

Indeed, choose $n$ killing $\pi_0 Z(\widehat H)$ and set $N\coloneqq n|\Delta|$.
Then $z^n$ takes values in the connected center, so $z^N=\partial t$ for some $t\in Z(\widehat H)^\circ$.
Choose $u$ in this torus with $u^N=t$.
Replacing $z$ by $z/(\partial u)$ conjugates the embedding by a central element of $\widehat H$, preserving $\Omega_z$ and the restriction to inertia wherever $H$ is unramified.
\end{proof}

\begin{example}[A nonscalar correction on split $\GSO_4$]\label{ex:volume-automorphic-twist}
Let $\alpha$ be a quadratic Hecke character of $F$.
Write $\GSO_4=(\GL_2\times\GL_2)/\{(zI_2,z^{-1}I_2)\}$, with $\simil([g_1,g_2])=\det(g_1)\det(g_2)$.
Since $\alpha(z^{-2})=1$,
\[
  \Omega_\alpha([g_1,g_2])\coloneqq \alpha(\det g_2)
\]
defines an automorphic character of $\GSO_4(\A_F)$.
In $\widehat{\GSO_4}=\{(A,B)\in\GL_2(\C)^2:\det A=\det B\}$ the corresponding central cocycle is $(I_2,\alpha I_2)$.
The twist by $\Omega_\alpha$ thus changes just one summand of full spin, taking $A\oplus B$ to $A\oplus\alpha B$.
\end{example}

Let $\eta_0$ and $\eta\coloneqq \eta_0\circ t_z$ identify ${}^LH$ with an endoscopic extension of $G$, where $z\in Z^1(W_F,Z(\widehat H))$ is continuous.
At any place $v$, fix compatible absolute transfer factors.

\begin{lemma}[Central twists of endoscopic transfer]\label{lem:central-transfer-character}
For each test function $f$ on $G(F_v)$ we may choose transfers satisfying
\[
  f_H^\eta(g)=\Omega_{z,v}(g)f_H^{\eta_0}(g),\qquad
  \Tr\sigma_v(f_H^\eta)=\Tr(\sigma_v\otimes\Omega_{z,v})(f_H^{\eta_0})
\]
with compatible central characters. The central character on the right is $\omega_{\sigma_v}\Omega_{z,v}|_{Z_H(F_v)}$.
\end{lemma}
\begin{proof}
Use the same matching tori, $a$-data and $\chi$-data in both constructions.
In the toral comparison of \cite[\S4.4]{KottwitzShelstad}, $t_z$ multiplies the Weil component of the source torus map by the image of $z$ and leaves the ambient map unchanged.
Thus the cocycle in $\Delta_{III_2,D}$ acquires the image of $z$ in $\widehat T_H$, using the same inverse $\chi$-data \cite[(5.1.2), \S5.3]{KottwitzShelstadSigns}.

By geometric reciprocity and Lemma~\ref{lem:dual-central-character}(2) over $F_v$, the extra factor on a matching element is $\Omega_{z,v}$.
All other factors agree.
The torus description makes $\Omega_{z,v}$ constant on stable regular classes, so multiplication by $\Omega_{z,v}$ gives the required representative.
Twisting $\sigma_v$ gives the trace identity.
\end{proof}

\subsection{Dual centers and ordinary endoscopy}\label{ss:endo-hyper-endo-data}
For a commutative complex algebraic group $Z$ equipped with a finite Galois action over $F$, write
\[
  \ker^1(W_F,Z)\coloneqq \ker\Bigl(H^1(W_F,Z)\longrightarrow\prod_v H^1(W_{F_v},Z)\Bigr).
\]

Let $J$ be as in \S\ref{ss:levi}.
Number its even orthogonal classical factors from $1$ to $b$ and denote their discriminant characters by $\delta_i$.
Let $u_i\in Z(\widehat G_i)$ be the normalized Clifford volumes, with $u_i^2=1$.
For $e\in(\Z/2\Z)^b$ put
\[
  u_e\coloneqq \prod_i u_i^{e_i},\qquad \delta^e\coloneqq \prod_i\delta_i^{e_i}.
\]
We also consider $Z\coloneqq \C^\times\times\{\pm1\}^b$ for arbitrary quadratic characters $\delta_i$ of $\Gamma_F$, with action
\[
  w(z,\epsilon)\coloneqq \Bigl(z\prod_i\delta_i(w)^{(1-\epsilon_i)/2},\epsilon\Bigr).
\]

If $s=1$ and $D'_1$ is a field, put $D\coloneqq D'_1$ and denote its quadratic character by $\delta_D$. Define
\[
  K_\delta\coloneqq \{e:\delta^e=1\},\qquad
  K_{\delta,D}\coloneqq \{e:\delta^e|_{W_D}=1\}\quad(s=1).
\]
For $e\in K_{\delta,D}$ define $k(e)\in\Z/2\Z$ by $\delta^e=\delta_D^{k(e)}$ and put $v_e\coloneqq u_e(1,-1)^{k(e)}$.
Then $v_e^2=1$ and $v_ev_{e'}=v_{e+e'}$.

\begin{lemma}[Dual centers and vanishing of $\ker^1$]\label{lem:center-hasse}\leavevmode\par\nobreak
\BCpart{a} For all $s$, $\ker^1(W_F,Z)=\ker^1(W_F,Z(\widehat J))=1$.
The latter vanishing persists under restriction of scalars along any finite extension.
If $s=0$, then $Z(\widehat J)^{W_F}=\C^\times\times\{u_e:e\in K_\delta\}$.

\BCpart{b}\label{lem:one-cm-center}\ignorespaces When $s=1$ with $D/F$ a quadratic field, $Z(\widehat J)^{W_F}=\C^\times\times\{v_e:e\in K_{\delta,D}\}$.

\BCpart{c}\label{lem:auxiliary-center-hasse}\ignorespaces For any central extension $J_1\to J$ by an induced torus $T$, we have $(Z(\widehat J_1)^{W_F})^\circ\surjects\widehat T^{W_F}$ and likewise over every $F_v$.
Moreover $\ker^1(W_F,Z(\widehat J_1))=1$.
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace Let $A\coloneqq \C^\times$ be the common scalar and $\delta'_j$ the character of $D'_j/F$.
By Lemma~\ref{lem:dual-common}, the exponents of the $u_i$ and the coordinate ratios of the dual tori give an exact sequence
\[
  1\longrightarrow A\longrightarrow Z(\widehat J)
  \longrightarrow B\coloneqq \{\pm1\}^b\times\prod_{j=1}^s B_j\longrightarrow1,
  \qquad B_j\coloneqq \C^\times,\quad w(t)\coloneqq t^{\delta'_j(w)}.
\]
Indeed the central quotient identifies the scalar tori by multiplication and preserves the root groups, so the center is the image of the product of centers.
The sign quotient has trivial action, with $w(u_i)=\delta_i(w)u_i$ on the lifts.
For $s=0$ this gives the asserted fixed points and identifies the action with that on $Z$.

First, $\ker^1(W_F,B)=1$.
For the signs and any split $B_j$ this follows from class field theory.
For a nonsplit $B_j$, a locally trivial class restricts to a locally trivial character on $W_{D'_j}$, hence to the trivial character.
The class inflates from $H^1(\Gal(D'_j/F),B_j)=1$ since squaring on $\C^\times$ is surjective.
Thus every locally trivial class for the center comes from a character $\alpha:W_F\to A$.

At each place $v$, $\alpha_v$ belongs to the image of the connecting map $B^{W_{F_v}}\to H^1(W_{F_v},A)$.
The lifts $u_i$ give $\delta_{i,v}$.
A split $B_j$ contributes nothing since each $t$ has the fixed lift $(t,1)$.
For a nonsplit $B_j$ the fixed points are $\{\pm1\}$ and the lift $(1,-1)$ gives $\delta'_{j,v}$.
The same calculation applies globally.

Thus $\alpha^2=1$ by class field theory, and $\alpha$ is trivial on Frobenius elements at primes splitting completely in the compositum of the discriminant and norm fields.
By Chebotarev it factors through this elementary abelian extension.
Hence $\alpha$ is a product of the $\delta_i,\delta'_j$ and belongs to the global connecting image.
This proves the vanishing, also for $Z$.
For restriction of scalars apply Shapiro's lemma globally and locally over the extension field.

\noindent\textup{(b)}\enspace With one nonsplit norm torus the fixed ratios are $(-1)^k$.
The connecting map shows that $u_e(1,-1)^k$ is fixed precisely when $\delta^e=\delta_D^k$, i.e.\ $e\in K_{\delta,D}$ and $k=k(e)$.
All other lifts differ by a scalar.

\noindent\textup{(c)}\enspace Since $\widehat J$ contains $\widehat J_{1,\der}$, we have an exact sequence
\[
   1\to Z(\widehat J)\to Z(\widehat J_1)\to\widehat T\to1.
\]
For $W=W_F$ or $W_{F_v}$, $\widehat T^W$ is connected since $X^*(\widehat T)$ is a permutation lattice.
Taking invariants of the Lie algebras is exact for the finite Galois action.
Hence $(Z(\widehat J_1)^W)^\circ\to\widehat T^W$ is surjective.

Shapiro's lemma and global class field theory give $\ker^1(W_F,\widehat T)=1$.
Thus each class in $\ker^1(W_F,Z(\widehat J_1))$ lifts to $H^1(W_F,Z(\widehat J))$.
Local surjectivity on fixed points makes the maps on $H^1$ injective at every $v$.
The lift is therefore locally trivial and vanishes by~(a).
\end{proof}

Consider an untwisted endoscopic datum $(H,\cH,s,\eta)$ of $J$.
In one classical factor suppose the $(-1)$-eigenspace $V_-$ of $\std(s)$ is even-dimensional.
Write $u_-$ for its normalized volume and $\delta_-$ for its discriminant.
For a Weil operator $r(w)$ preserving $V_-$, the action on its top exterior power gives
\begin{equation}\label{eq:block-coefficient-character}
  r(w)u_-r(w)^{-1}=\det(r(w)|_{V_-})\,u_-=\delta_-(w)u_-.
\end{equation}
Thus this factor contributes $\delta_-\circ\simil$ to the coefficient character.
In even ambient dimension, using the complementary volume multiplies $\delta_-$ by $\delta_D$, the coboundary of the ambient volume.

For $\GSp_{2n}$ the multiplier is surjective on adelic points, so ordinarity forces $\delta_-=1$.
Ellipticity excludes a split $\SO_2\simeq\Gm$.
Thus the proper elliptic ordinary block groups are
\[
  G(\Sp_{2a}\times\SO_{2b}),\qquad a+b=n,\quad a\geq0,\quad b\geq2.
\]
For quasi-split $\GSO_{2n}^{D/F}$ the multiplier image is $N_{D/F}(\A_D^\times)$.
By global class field theory ordinarity forces $\delta_-\in\{1,\delta_D\}$.
Up to interchanging blocks the proper elliptic ordinary block groups are
\[
  G(\SO_{2a}\times\SO_{2b}^{D/F}),\qquad a+b=n,\quad a\geq2,\quad b\geq1\quad(b\geq2\text{ if }D=F),
\]
where for $b=1$ and $D\ne F$ we have $\GSO_2^{D/F}\simeq\Res_{D/F}\Gm$.
For several factors the characters may cancel on the common multiplier.

For $J$ as in \S\ref{ss:levi} with labeled factors, denote the discriminant of the negative block $V_{i,-}$ by $\delta_{i,-}$.

\begin{proposition}[Ordinary endoscopic groups]\label{prop:ordinary-clifford-inventory}
Every elliptic ordinary endoscopic group $H$ of $J$ is a block group. Its coefficient cocycle satisfies
\begin{equation}\label{eq:ordinary-inventory-determinants}
  a_s(w)=\prod_i\delta_{i,-}(w)\quad\text{in }Z(\widehat J),\qquad [a_s]|_{W_{F_v}}=1\quad\text{for every place }v,
\end{equation}
up to central coboundaries from changing $s$.
The full extension admits the canonical embedding $\eta_0$ of Proposition~\ref{prop:clifford-central-comparison}.
Any other embedding with $m_\eta$ of finite image differs from $\eta_0$ by a central cocycle factoring through a finite Galois quotient.
The same holds for iterated ordinary embeddings.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:center-hasse}(a), the locally trivial cocycle $a_s$ is a global coboundary.
After multiplying $s$ by a central element we may thus assume that it commutes with $\eta(\cH)$.

Each Weil operator then preserves the eigenspaces of $\std_i(s)$.
A pair $\lambda,\lambda^{-1}$ with $\lambda\ne\pm1$ would give a $\GL$ factor in the centralizer.
Its central torus scales the two eigenspaces reciprocally and is fixed by $W_F$.
Its Lie algebra would contribute to $\Lie Z(\widehat H)^{\Gamma_F}/\Lie Z(\widehat J)^{\Gamma_F}$ by exactness of invariants under the finite Galois action, contradicting ellipticity.

Thus $V_i=V_{i,+}\perp V_{i,-}$ with $\dim V_{i,-}$ even.
By Lemma~\ref{lem:spin-tensor}, $C\coloneqq \Cent_{\widehat J}(s)^\circ$ is the dual of the resulting block group $H$.
Representing $s$ modulo the center by the product of the volumes of the $V_{i,-}$, we obtain~\eqref{eq:ordinary-inventory-determinants} from~\eqref{eq:block-coefficient-character}.

Proposition~\ref{prop:clifford-central-comparison} constructs $\eta_0$ realizing this pinned action with $m_{\eta_0}$ of finite image.
In each coset $\cH_w$ choose a representative inducing the same pinned action as $\eta_0(1,w)$.
Their ratio centralizes $C$, hence lies in $Z(C)$ since $C$ contains a maximal torus of $\widehat J$.
Thus $\cH=C\eta_0(1,W_F)\simeq{}^LH$ at each step.
Proposition~\ref{prop:clifford-central-comparison}(a) gives the comparison, also for composites.
\end{proof}

We write $\HE_{\el}(J)$ for the set of chains of elliptic ordinary data starting from $J$, and $\HE^<_{\el}(J)$ for the subset of chains with at least one proper step.

\begin{example}[CM norm factors in iterated ordinary endoscopy]\label{ex:iterated-CM-source}
Let $D/F$ be a CM quadratic extension. There is a three-step chain of proper elliptic ordinary endoscopic data
\[
  \GSp_8\ \longleftarrow\ \GSO_8\ \longleftarrow\ G(\SO_4\times\SO_4)\ \longleftarrow\ G\bigl((\SO_2^{D/F})^4\bigr).
\]
The first two steps correspond to $(a,b)=(0,4)$ and $(2,2)$ above.
At the third step each labeled $\SO_4$ splits into two $\SO_2^{D/F}$ blocks.
By~\eqref{eq:block-coefficient-character} the two contributions to the coefficient character multiply to $\delta_D^2\circ\simil=1$.
Indeed, when $\delta_D(w)=-1$ the two commutators give $(-1,-1)=1$ in the scalar quotient.

Thus the third step is ordinary.
It is elliptic since the connected component of the Weil invariants in the dual center is the common scalar torus.
All four real norm-one circles are compact.
In particular CM norm tori can occur even starting from split $\GSp_{2n}$.
\end{example}

Let $J$ be as in Proposition~\ref{prop:ordinary-clifford-inventory}.

\begin{lemma}[Decrease of derived dimension]\label{lem:complexity}
If $H$ is a proper block group, a proper elliptic ordinary endoscopic group or a proper Levi subgroup of $J$, then
\[
 \dim H_{\der}<\dim J_{\der}.
\]
\end{lemma}
\begin{proof}
In each case $\widehat H$ contains a maximal torus of $\widehat J$ and has strictly fewer roots. Its semisimple rank is at most that of $\widehat J$. The claim follows by duality.
\end{proof}

Consider a chain of elliptic ordinary data starting from a common-multiplier group of classical factors and CM norm tori.
At each step from $J$ to a block group put $b_{i,-}\coloneqq \tfrac12\dim V_{i,-}$ and retain the discriminants $\delta_{i,-}$ of Proposition~\ref{prop:ordinary-clifford-inventory}.

\begin{lemma}[Real ellipticity under ordinary endoscopy]\label{lem:archimedean-closure}
At every step we have
\begin{align}
  \prod_i\delta_{i,-}(\simil_J(j))&=1\qquad(j\in J(\A_F)),\label{eq:ordinary-common-product-condition}\\
  \prod_i\delta_{i,-}&\in\langle\delta_D:\ D/F\text{ a discriminant or norm field of }J\rangle.\label{eq:ordinary-discriminant-subgroup}
\end{align}
Suppose a stable-cuspidal archimedean function on the initial group or an inner form of it has nonzero iterated transfer to the block group, or the initial group is real elliptic and a unitary cohomological representation contributes on the block group as in Proposition~\ref{prop:unitary-block-ellipticity}.
Then every orthogonal factor of rank $b\geq1$ satisfies~\eqref{eq:real-discriminant} at each real place $y$.
In rank one it is a CM norm torus.
If $\simil_J(J(F_y))$ contains negative values, then $\sum_i b_{i,-}\equiv0\pmod2$.
\end{lemma}
\begin{proof}
Equation~\eqref{eq:ordinary-inventory-determinants} gives~\eqref{eq:ordinary-common-product-condition}.
The scalar cocycle there represents the trivial class in the dual center.
The connecting map in Lemma~\ref{lem:center-hasse}(a) therefore gives~\eqref{eq:ordinary-discriminant-subgroup}.

At each $y\mid\infty$, ordinary transfer preserves stable cuspidality \cite[9.1.2]{KSZ}.
It vanishes unless the block group has a maximal torus compact modulo the transferred central datum \cite[8.2.5]{KSZ}, \cite[Theorem 5.1]{ArthurLefschetz}.
This forces~\eqref{eq:real-discriminant} for $b\geq2$ by Lemma~\ref{lem:real-discriminant} and excludes $(\R^\times)^2/\R^\times$ for $b=1$.
For a unitary cohomological contribution use Proposition~\ref{prop:unitary-block-ellipticity}.
Evaluating~\eqref{eq:ordinary-common-product-condition} at a negative multiplier now gives the parity assertion.
\end{proof}

Let $H$ be a block group of $G$, ordinary or with a finite coefficient character.
Write $e_0$ for the multiplier and take $a_G,a_H$ as in Definition~\ref{def:BC-common-tensor}.
For a dominant integral weight $\kappa_G$ of $G$, put
\[
  \nu_H\coloneqq w(\kappa_G+\rho_G+a_G e_0),\qquad \kappa_H\coloneqq \nu_H-a_H e_0-\rho_H,
\]
where $w$ belongs to the ambient Weyl group enlarged by the pinned outer involutions in type $D$ and is chosen so that $\nu_H$ is $H$-dominant.

\begin{proposition}[The coefficient lattice under block transfer]\label{prop:block-coefficient-lattice}
The weight $\kappa_H$ is dominant integral on the maximal torus of $H$ and regular if $\kappa_G$ is regular.

Suppose a source $\sigma$ on $H$ in the trace formula has infinitesimal character mapping to $\kappa_G+\rho_G$ under an $L$-embedding $\eta$ with $m_\eta$ of finite image.
Then the compatible normalizations are
\[
   \sigma^{\Lnorm}=\sigma|\simil|^{a_G},\qquad
   \sigma^{\Cnorm}=\sigma|\simil|^{a_G-a_H}.
\]
For the corresponding $\nu_H$, the infinitesimal character of $\sigma^{\Cnorm}$ is $\kappa_H+\rho_H$.
\end{proposition}
\begin{proof}
The character lattice $X^*(T)$ has basis $e_0$ and the characters $e_j$ giving the first entry of each diagonal pair $(t_j,\simil/t_j)$.
By~\eqref{eq:rho} and \S\ref{ss:global-gsp}, both $\rho_G+a_G e_0$ and $\rho_H+a_H e_0$ are integral in this basis.
Toric blocks contribute zero.
Since $w$ preserves $X^*(T)$ and fixes $e_0$, we get $\kappa_H\in X^*(T)$.

Each simple coroot $\beta$ of $H$ is a coroot of $G$ by the inclusion of dual root systems.
Thus $\langle e_0,\beta\rangle=0$ and
\[
  \langle\nu_H,\beta\rangle=\langle\kappa_G+\rho_G+a_G e_0,w^{-1}\beta\rangle=\langle\kappa_G+\rho_G,w^{-1}\beta\rangle.
\]
This integer is nonnegative by dominance of $\nu_H$ and nonzero by regularity of $\kappa_G+\rho_G$.
Thus $w^{-1}\beta$ is positive and the pairing is at least $1$, or at least $2$ if $\kappa_G$ is regular.
Subtracting $\langle\rho_H,\beta\rangle=1$ proves the claim.

Since $m_\eta$ is trivial on the connected subgroup $\C^\times\subset W_\R$, the infinitesimal character of $\sigma$ is $w(\kappa_G+\rho_G)$.
Twisting by $|\simil|^t$ adds $te_0$, giving $\nu_H$ for $t=a_G$ and $\kappa_H+\rho_H$ for $t=a_G-a_H$.
\end{proof}

\section{Restriction, product extensions, and standard Galois representations}\label{s:standard-sources}
We first compare restriction to the isometry group with extension to the product of the similitude groups.
We then use rational conjugation to match the standard Galois representations at every good place.

\subsection{Restriction and product extensions}\label{ss:product-extension}
Let $\widetilde H\coloneqq \prod_a J_a$ be a finite product of quasi-split common-multiplier groups as in \S\ref{ss:levi}.
Equating some multipliers or setting them equal to $1$ defines a normal subgroup $H$ with $H_{\der}=\widetilde H_{\der}$.
At each finite place $v$ where both groups are unramified choose compatible hyperspecial subgroups and Borels
\[
  K_H\coloneqq K_{\widetilde H}\cap H(F_v),\qquad B_H\coloneqq B_{\widetilde H}\cap H.
\]

For the local assertion below let $\Sigma_v$ be an irreducible essentially unitary $K_{\widetilde H}$-spherical representation of $\widetilde H(F_v)$.
For the global assertion let $\Sigma$ be cuspidal on $\widetilde H(\A_F)$ and $T$ a finite set of finite places where $\widetilde H$, $H$, and $\Sigma$ are unramified.

\begin{lemma}[Spherical restriction and rational conjugation]\label{lem:spherical-derived-restriction}\leavevmode\par\nobreak
\BCpart{a} The restriction of $\Sigma_v$ to $H(F_v)$ is a finite direct sum of conjugates under $\widetilde H(F_v)$, with open stabilizers containing $Z_{\widetilde H}(F_v)H(F_v)$.

At least one constituent is $K_H$-spherical.
The Satake class of every such constituent is the image of $c_v(\Sigma_v)$ under $\widehat{\widetilde H}\to\widehat H$.

\BCpart{b}\label{lem:similitude-weak-approximation}\ignorespaces Each quasi-split $\GSp_{2n}$ ($n\geq1$) or $\GSO_{2n}^{D/F}$ ($n\geq2$) satisfies weak approximation at finite sets of finite places.

The restriction of $\Sigma$ to $H(\A_F)$ contains a cuspidal constituent $\sigma$ that is $K_H$-spherical throughout $T$.
Its Satake classes are as in~\textup{(a)} at $T$ and almost everywhere.
Such a $\sigma$ can be obtained by conjugating any cuspidal constituent by an element of $\widetilde H(F)$.
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace Unitarize $\Sigma_v$ by the absolute value of a unitarizing character, apply \cite[Proposition 4.1.3]{LabesseSchwermer} and untwist.
This twist is trivial on compact subgroups.
Each stabilizer contains $Z_{\widetilde H}(F_v)H(F_v)$, which is open since it contains the inverse image of the squares under the tuple of multipliers.
A nonzero projection of a $K_{\widetilde H}$-fixed vector gives a spherical constituent.

By Witt cancellation on anisotropic planes, the multiplier image of $J_a(F_v)$ is the intersection of the local norm groups of its discriminant and norm fields.
The Borel torus realizes this image by diagonal similitudes on hyperbolic planes and multiplication on norm planes.
Hence $\widetilde H(F_v)=B_{\widetilde H}(F_v)H(F_v)$.

The two Borels have the same unipotent radical.
Thus the normalized unramified principal series containing $\Sigma_v$ as a subquotient restricts to the principal series for the restricted torus character.
By Iwasawa decomposition and exactness of compact invariants, the latter has a unique spherical subquotient, with multiplicity one.
Its Satake class is the stated image.

\noindent\textup{(b)}\enspace For a single classical group $G$, the open Bruhat cell is $U^-T_G U\simeq U^-\times T_G\times U$, where
\[
  T_G\simeq
  \begin{cases}
     \Gm^{n+1} & \text{if }G\text{ is split},\\
     \Gm^{n-1}\times\Res_{D/F}\Gm & \text{otherwise}.
  \end{cases}
\]
In the second case $z\in D^\times$ acts by multiplication on the norm plane, with diagonal pairs $(a_i,N_{D/F}(z)/a_i)$ on the hyperbolic planes.
Weak approximation in $F$ and $D$ gives weak approximation on the cell, which is dense in each $G(F_v)$.

For general $\widetilde H$, unitarize $\Sigma$ by a positive automorphic character, apply \cite[Theorem 5.2.1]{LabesseSchwermer}, and untwist.
This gives a cuspidal constituent $\sigma'\subset\Sigma|_{H(\A_F)}$.

Let $K_a$ be the compositum of the nonsplit quadratic discriminant and norm fields of $J_a$, taking $K_a\coloneqq F$ for the empty compositum.
The reciprocity kernel for $K_a$ is the intersection of those for its quadratic subfields.
Thus by~(a) and local class field theory
\[
  \simil_a(J_a(F_v))=N_{K_a\otimes_F F_v/F_v}\bigl((K_a\otimes_F F_v)^\times\bigr).
\]
By weak approximation in $K_a$, global norms $N_{K_a/F}(z)$ approximate the prescribed local multipliers simultaneously at $T$.
To realize $N_{K_a/F}(z)$ in $J_a(F)$, use multiplication by $N_{K_a/D}(z)$ on each nonsplit $D$-norm plane and diagonal similitudes on the hyperbolic and symplectic coordinates.

By~(a), we need only match the multipliers of local conjugating elements modulo squares.
We thus obtain $g\in\widetilde H(F)$ for which $\sigma\coloneqq (\sigma')^g$ is spherical throughout $T$.
Rational conjugation preserves automorphy and cuspidality since it permutes the rational parabolics of $H$.
Part~(a) gives the Satake classes at $T$ and almost everywhere.
\end{proof}

For extension, take an inclusion $H\hra G$ of connected reductive groups over a number field $F$ inducing $H_{\der}\isomto G_{\der}$.
Let $\sigma$ be an irreducible discrete automorphic representation of $H(\A_F)$ with unitary central character $\omega_\sigma$.
Put
\[
   Z_1\coloneqq Z_G(\A_F)G(F)\cap H(\A_F).
\]

For restriction, let $J$ be a quasi-split group as in \S\ref{ss:levi} and $\pi$ a discrete automorphic representation of $J(\A_F)$ with unitary central character $\omega_\pi$.
The isometry group of $J$
\[
   J^0\coloneqq \ker(\simil_J)=\prod_i G_i^0\times\prod_j T_j^1
\]
is connected.

\begin{lemma}[Discrete extension and restriction across central inclusions]\label{lem:discrete-central-extension}\leavevmode\par\nobreak
\BCpart{a} There is a unitary character $\omega_1$ of $Z_1$ extending $\omega_\sigma$ on $H(F)Z_H(\A_F)$ with the following property.
For every admissible central character $\omega$ of $G(\A_F)$ extending $\omega_1$ as in \cite[\S5.1]{LabesseSchwermer}, $\sigma$ occurs in the restriction of a discrete automorphic representation of $G(\A_F)$ with central character $\omega$.
The same holds after compatible norm twists.

\BCpart{b}\label{lem:common-discrete-restriction}\ignorespaces There is an irreducible constituent $\sigma_0$ of
\[
   L^2_{\disc}(J^0(F)\backslash J^0(\A_F),\omega_\pi|_{Z_{J^0}(\A_F)})
\]
such that $\sigma_{0,v}$ occurs in $\pi_v|_{J^0(F_v)}$ for every $v$.
At each $v$ the constituents of this restriction form a single $J(F_v)$-orbit.
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace Set $H^+\coloneqq Z_G(\A_F)G(F)H(\A_F)$.
The quotient $H^+\backslash G(\A_F)$ is compact abelian by \cite[Proposition 3.3.3]{LabesseSchwermer}.
As in \cite[\S5.1]{LabesseSchwermer}, $Z_1$ normalizes $H(F)$ and projection to the central factor gives an injection
\[
  Z_1/H(F)\hra Z_G(\A_F)/Z_G(F).
\]
Its image is closed.
Indeed, the projection of $Z_1$ to $H_{\ad}(F)$ lifts locally to $H$ everywhere.
Thus the connecting map to $H^1(F,Z_H)$ takes values in the finite group $\ker^1(F,Z_H)$ and has kernel $H(F)Z_H(\A_F)$, of finite index in $Z_1$.
The image of $Z_H(\A_F)$ on the right is closed since $Z_G(F)$ has discrete closed image in $(Z_G/Z_H)(\A_F)$.

The unitary operators $\varphi(x)\mapsto\varphi(z_1x)$ on $L^2(H(F)\backslash H(\A_F),\omega_\sigma)$ commute with right translation.
On the finite multiplicity space of $\sigma$ they have a common eigenline.
This gives a copy $\cW_0$ of $\sigma$ with left character $\omega_1$ extending $\omega_\sigma$.
The finite index just proved gives continuity on the displayed subgroup.
Pontryagin duality extends $\omega_1$ to $Z_G(\A_F)/Z_G(F)$.

For any such extension $\omega$, restriction identifies
\[
  L^2(G(F)\backslash H^+,\omega)\simeq L^2(Z_1\backslash H(\A_F),\omega_1)
\]
up to normalization of measures \cite[\S5.1]{LabesseSchwermer}. The right side contains $\cW_0$.

On the closed $H^+$-span of $\cW_0$ each bounded intertwiner is determined by its restriction to the $\sigma$-isotypic subspace.
The commutant therefore embeds in the endomorphisms of the finite multiplicity space.
Decompose the identity into minimal projections in this finite-dimensional $*$-algebra.
Some irreducible summand $\sigma^+$ receives a nonzero projection of $\cW_0$, hence contains $\sigma$ on restriction.

By induction in stages, $\cV\coloneqq \Ind_{H^+}^{G(\A_F)}\sigma^+$ embeds in $L^2(G(F)\backslash G(\A_F),\omega)$.
Its smooth vectors have a single infinitesimal character.
Indeed $Z(\ig_\infty)$ is generated by the central Lie algebra, acting through $\omega$, and the enveloping center of the common derived Lie algebra.
The latter acts by scalars on $\cW_0$.
Conjugation by $G(F_\infty)$ is inner over $\C$, so the same scalars act on all translates and in every fiber of $\cV$.

A fixed infinitesimal character contributes only to the discrete spectrum.
In the continuous spectrum attached to any proper Levi $M$ \cite[Chapter VI]{MoeglinWaldspurgerSpectral}, the infinitesimal character is $[\chi_{\tau,\infty}+\lambda]$, where $\lambda$ ranges over the positive-dimensional space $i\mathfrak a_M^{G,*}$.
The Weyl group is finite, so each fiber is finite and has spectral measure zero.
Density of smooth vectors gives $\cV\subset L^2_{\disc}$.

Take any irreducible summand $\pi$ of $\cV$.
Its self-twists from $(H^+\backslash G(\A_F))^\wedge$ form a finite group \cite[Lemma 5.1.1]{LabesseSchwermer}.
Thus \cite[Proposition 2.3.3]{LabesseSchwermer} gives a nonzero bounded map $\pi|_{H^+}\to\sigma^+$.
By Schur's lemma its adjoint embeds $\sigma^+$ up to scalar, proving~(a).

\noindent\textup{(b)}\enspace For $r=0$ we restrict a character.
For $r\geq1$ put $J^+\coloneqq J(F)Z_J(\A_F)J^0(\A_F)$ as in \cite[Lemma 5.3]{Xu-GSpGSO}.
A classical factor forces central multipliers to be squares.
Hence
\[
  Z_J(\A_F)J^0(\A_F)=\diag(\A_F^\times)J^0(\A_F).
\]
Since $F^\times\cap(\A_F^\times)^2=(F^\times)^2$ and $Z_J\cap J^0=Z_{J^0}$, we have
\[
 J^0(F)Z_{J^0}(\A_F)\backslash J^0(\A_F)
 \simeq J(F)Z_J(\A_F)\backslash J^+ .
\]
Choose a nonzero smooth $K_{J,\infty}$-finite $\varphi\in\cV_\pi$ fixed by a compact open $U_f$.
The quotient $J^+\backslash J(\A_F)$ is compact abelian by \cite[Proposition 3.3.3]{LabesseSchwermer}.
Taking positive square roots of multipliers gives $J(F_\infty)^0\subset J^+$.
Thus $J^+U_f$ is open of finite index.

Since $J(F_\infty)=J(F_\infty)^0 K_{J,\infty}$, choose coset representatives $g_1=1,\ldots,g_m$ in $K_{J,\infty}\times J(\A_{F,f})$.
With compatible measures, unitarity of $\omega_\pi$ and right $U_f$-invariance give
\[
  \|\varphi\|_{L^2(J)}^2=\vol(J^+\backslash J^+U_f)\sum_{k=1}^m\int_{J^0(F)Z_{J^0}(\A_F)\backslash J^0(\A_F)}|\varphi(xg_k)|^2\,dx>0.
\]
Thus restriction takes the admissible vectors of $\pi$ into the stated $L^2$-space and is nonzero on some $R(g_k)\varphi$.
The restrictions have one infinitesimal character since $\Lie J_\infty=\Lie J^0_\infty\oplus\Lie\diag(\Gm)$.
The spectral argument in~(a) puts them in the discrete spectrum.

Project to an irreducible summand $\sigma_0$ with nonzero image.
With compatible maximal compacts this gives a nonzero morphism of $(\Lie J^0_\infty,K_{J^0,\infty})\times J^0(\A_{F,f})$-modules.
In a pure tensor with nonzero image, fix all factors except at $v$ and apply a suitable linear functional on the complementary target factors.
The resulting local morphism is nonzero.
The local restriction is a finite direct sum of conjugates by \cite[Proposition 4.1.3]{LabesseSchwermer}.
\end{proof}

In the next two propositions include the norm tori among the $G_i$ and put $\widetilde J\coloneqq \prod_{i=1}^r G_i$.
Let $J\subset\widetilde J$ be the common-multiplier group of \S\ref{ss:levi}.
Write $q$ for the quotient of Lemma~\ref{lem:dual-common} and put $r_{G_i}\coloneqq \spin_i$ on classical factors.

Let $\sigma$ be discrete automorphic on $J(\A_F)$ with central character unitary up to a real power of $|\simil_J|$.
This holds for $\sigma\in\Adisc(J)_\xi$ with CM norm tori by~\eqref{eq:parallel-unitarization}.
By a discrete extension of $\sigma$ we mean a discrete automorphic representation of $\widetilde J(\A_F)$ whose restriction to $J(\A_F)$ contains $\sigma$.

\begin{proposition}[Product extensions and Satake parameters]\label{prop:product-satake}
The representation $\sigma$ has a discrete extension $\widetilde\sigma$.
If $\sigma$ is cuspidal, we may take $\widetilde\sigma$ cuspidal.
Every discrete extension $\tensor_i\sigma_i$ satisfies, at almost every finite place $v$,
\begin{equation}\label{eq:product-satake}
  c_v(\sigma)=q_*\bigl((c_v(\sigma_i))_i\bigr),\qquad r_J(c_v(\sigma))\simeq\bigotimes_i r_{G_i}(c_v(\sigma_i)).
\end{equation}
Replacing $\sigma_i$ by $\sigma_i|\simil_i|^{t_i}$ scales the tensor product by $q_v^{-\sum_i t_i}$.
If $\sum_i t_i=0$, both~\eqref{eq:product-satake} and the restriction to $J$ are unchanged.
\end{proposition}
\begin{proof}
Unitarize $\omega_\sigma$ by a real power of $|\simil_J|$ (cf.~\eqref{eq:parallel-unitarization}), extending the twist to $\widetilde J$ via one factor.
Apply Lemma~\ref{lem:discrete-central-extension}(a), or \cite[Theorem 5.2.2]{LabesseSchwermer} in the cuspidal case, and untwist.

Where all groups and representations are unramified, Lemma~\ref{lem:spherical-derived-restriction}(a) and Definition~\ref{def:BC-common-tensor} give~\eqref{eq:product-satake}.
Under geometric reciprocity the twist multiplies $c_v(\sigma_i)$ by $\simil_i^\vee(q_v^{-t_i})$, which acts on $r_{G_i}$ by $q_v^{-t_i}$.
\end{proof}

At each real place the coefficient on $J$ determines the sum of the scalar weights and the parity of each classical factor.
These parities can vary with the place, so the $\sigma_i$ need not all be cohomological globally.
See Lemma~\ref{lem:factor-real-normalization} and Remark~\ref{rem:failure-factorwise-parity} in \S\ref{s:supplements}.
We therefore work directly on $J$ in the global arguments.

Use the standard integral models of $J$ and the $G_i$.
Locally let $v$ be a finite place where these models are unramified.
Globally let $T$ be a finite set of such places.

\begin{proposition}[Spherical product extensions at prescribed places]\label{prop:product-good-extension}\leavevmode\par\nobreak
\BCpart{a}\label{prop:product-local-unramified}\ignorespaces Suppose a spherical $\sigma_v$ occurs in $(\tensor_i\Sigma_{i,v})|_{J(F_v)}$.
There are finite-order characters $\chi_{i,v}$ of $F_v^\times$ with $\prod_i\chi_{i,v}=1$ such that each $\Sigma_{i,v}\otimes(\chi_{i,v}\circ\simil_i)$ is spherical.
The tensor product has unchanged restriction to $J(F_v)$.

\BCpart{b} Suppose a discrete automorphic $\sigma$ on $J(\A_F)$ is spherical throughout $T$ and occurs in the restriction of a discrete automorphic $\tensor_i\Sigma_i$ on $\widetilde J(\A_F)$.
There are finite-order totally real Hecke characters $\chi_i$ with $\prod_i\chi_i=1$ making
\[
    \tensor_i\bigl(\Sigma_i\otimes(\chi_i\circ\simil_i)\bigr)
\]
spherical throughout $T$.
This product still contains $\sigma$ on restriction, and the twists preserve L-cohomology.
We may prescribe triviality at any finite set disjoint from $T$.

Thus for any finite set $S$ containing the finite places where $\sigma$ or the models ramify, two extensions exist with disjoint sets of nonspherical places outside $S$.
If $S$ is a union of rational fibers, we can also make the residue characteristics disjoint.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace On the standard models, $\simil_i(G_i(\cO_{F_v}))=\cO_{F_v}^\times$ by diagonal similitudes and surjectivity of unramified norms on units.
Put $K'\coloneqq \prod_i G_i(\cO_{F_v})$ and $K_J\coloneqq J(F_v)\cap K'$.
The multipliers give
\[
  1\longrightarrow K_J\longrightarrow K'\longrightarrow(\cO_{F_v}^\times)^r/\diag(\cO_{F_v}^\times)\longrightarrow1.
\]
The $K'$-span of a nonzero $K_J$-fixed vector factors through a finite abelian quotient of $K'/K_J$ by smoothness and compactness.
Choose an eigenvector of character $\prod_i(\psi_i\circ\simil_i)$, where $\prod_i\psi_i=1$ on $\cO_{F_v}^\times$.
Extend each $\psi_i^{-1}$ to $\chi_{i,v}$ by $\chi_{i,v}(\varpi_v)\coloneqq 1$.
Their product is trivial, and twisting makes the vector $K'$-fixed.
Thus each factor is spherical.

\noindent\textup{(b)}\enspace Take the local characters from~(a) for $v\in T$.
For $i\geq2$, globalize them to finite-order Hecke characters $\chi_i$ trivial at every real place and on the prescribed set disjoint from $T$.
We use Grunwald--Wang \cite[Chapter X, Theorem 5]{ArtinTate}, allowing the exponent to double in the special case \cite[Theorem 2.2]{WangGrunwald}.
Then $\chi_1\coloneqq (\prod_{i=2}^r\chi_i)^{-1}$ has the required local components as well.

Given a first extension, take $T$ to consist of its nonspherical places outside $S$.
If $S$ is a union of rational fibers, enlarge $T$ to include all places above the same rational primes.
The new extension is spherical throughout $T$, giving the disjointness.
\end{proof}

\begin{remark}[Quadratic multiplier ambiguity]\label{rem:quadratic-central-ambiguity}
An extension from $G_{\der}$ to $G=\GSp_{2n}$ or $\GSO_{2n}^{D/F}$ as in \cite[Theorem 5.2.2]{LabesseSchwermer} can remain ambiguous at fixed central character.
For unramified $\pi_v$ put $\pi'_v\coloneqq \pi_v\otimes(\chi_v\circ\simil)$ with $\chi_v$ unramified quadratic.
The twist preserves the restriction to $G_{\der}(F_v)$ and, since $\simil(zI)=z^2$, the central character.
It also preserves the projections $\std$ and $\cN$ of the Satake class.

The full class acquires the scalar $\chi_v(\Frob_v)$, so
\[
  P_{\pi',v}(X)=P_{\pi,v}\bigl(\chi_v(\Frob_v)X\bigr).
\]
For instance the split Satake classes $1,-1$ give $(1-X)^{2^n}$ and $(1+X)^{2^n}$.
A ramified quadratic twist may destroy sphericity.
\end{remark}

\subsection{Standard Galois representations}\label{ss:standard-galois}
For $J=\GSp_{2n}$ with $n\ge2$, compare the independent construction in \cite[\S4.1]{QS}, which also gives a crystalline comparison at unramified places above $\ell$.
Here we treat all factors of $J$ simultaneously.

Let $G^0$ be $\Sp_{2n}$ ($n\geq1$) or quasi-split $\SO_{2n}^{D/F}$ ($n\geq2$) over a totally real field $F$.
For $\sigma\in\Adisc(G^0)_\xi$ with $\xi$ regular and $\std$-regular, write $\Pi\coloneqq \boxplus_{i=1}^r\Pi_i$ for its standard weak transfer \cite[Corollary 2.5.3]{ShinWeak}.

\begin{proposition}[Self-duality of cuspidal standard blocks]\label{prop:standard-self-duality}
The cuspidal summands $\Pi_i$ are unitary, self-dual and pairwise distinct.
\end{proposition}
\begin{proof}
By \cite[Theorem 1.5.2 and Corollary 3.4.3]{ArthurBook}, $\sigma$ belongs to the packet of $\psi\coloneqq \boxplus_{k=1}^s\mu_k\tensor S_{d_k}\in\Psi_2(G^0)$.
Each $\mu_k$ is unitary, self-dual and cuspidal on a general linear group, and the pairs $(\mu_k,d_k)$ are distinct.
Uniqueness of isobaric decompositions \cite[Theorem 4.4]{JS81} gives
\[
  \Pi\simeq\boxplus_{k=1}^s\ \boxplus_{j=0}^{d_k-1}\mu_k|\det|^{(d_k-1)/2-j}.
\]
At a real place $y$, the standard infinitesimal weights in \S\ref{ss:normalization} have gaps of at least $2$.
Indeed in type $C_n$ we have $h_i-h_{i+1}\geq2$ and $h_n\geq2$.
In type $D_n$ we have $h_i-h_{i+1}\geq2$ for $i\leq n-2$, $h_{n-1}-|h_n|\geq2$, and $2|h_n|\geq2$ since $h_n=\lambda_{n,y}\ne0$.

If $d_k\geq2$, the weights $a+(d_k-1)/2-j$ for $0\leq j<d_k$ would have consecutive difference $1$.
Thus all $d_k=1$.
\end{proof}

Let $J$ be a quasi-split real-elliptic common-multiplier group of classical factors and CM norm tori over a totally real field $F$.

\begin{corollary}[Cuspidality and genericity at regular points]\label{cor:regular-common-generic}
For regular $\xi$, $\Adisc(J)_\xi=\Acusp(J)_\xi$ and the archimedean components are essentially discrete series.
If $\xi$ is also $\std$-regular, every $\pi\in\Adisc(J)_\xi$ restricts to generic discrete global parameters on all classical isometry factors.
\end{corollary}
\begin{proof}
Take $\pi\in\Adisc(J)_\xi$.
By~\eqref{eq:parallel-unitarization}, $\pi_\infty|_{J_{\der}(F_\infty)^0}$ is unitary.
Relative cohomology restricts to the derived Lie algebra since the central Lie algebra lies in $\Lie K^\dagger$ and acts trivially after tensoring with the coefficient.
All constituents have nonzero cohomology by conjugacy under the full maximal compact.
Regularity makes them discrete series \cite[\S\S5--6]{VoganZuckerman}.
Since $Z_J(F_\infty)J_{\der}(F_\infty)^0$ has finite index, $\pi_\infty$ is essentially discrete series.

Cuspidality is automatic for a torus.
Otherwise take a smooth $K_\infty$-finite vector in $\pi^u$ and any finite adelic translate.
Its restriction to $J^0$ is square integrable modulo center by the integration formula in Lemma~\ref{lem:common-discrete-restriction}.
Removing the central norm-one factors gives a square integrable restriction to $J_{\der}$, whose center is finite as an algebraic group.

At fixed finite level this gives square integrable functions on arithmetic quotients of $J_{\der}(F_\infty)$.
Their real constituents are quotients of the restricted Harish--Chandra module, hence tempered.
By \cite[Theorem 4.3]{WallachCuspidal} applied to $\Res_{F/\Q}J_{\der}$ on each quotient, all real constant terms along proper rational parabolics vanish.

Strong approximation for the unipotent radicals, common to $J$ and $J_{\der}$, identifies these with the adelic constant terms.
Since $J(F_\infty)=Z_J(F_\infty)^0 J_{\der}(F_\infty)^0 K_{J,\infty}$, varying the vector and finite translate accounts for every argument.
Thus $\pi$ is cuspidal.

If $\xi$ is also $\std$-regular, apply Proposition~\ref{prop:standard-self-duality} to the classical constituents of Lemma~\ref{lem:common-discrete-restriction}.
The argument applies to every discrete automorphic constituent.
\end{proof}

Over a totally real field $F$, let $J$ be as in \S\ref{ss:levi}, with CM norm tori $T_j\coloneqq \Res_{D'_j/F}\Gm$.
Write $d_i$ for the standard dimension of the $i$th classical factor.
The possibilities are
\[
  (G_i,d_i)=(\GSp_{2m_i},2m_i+1)\quad (m_i\geq1)
     \quad\text{or}\quad
  (\GSO_{2m_i}^{D_i/F},2m_i)\quad (m_i\geq2).
\]
On ${}^LT_j$ take the $\OO_2$-representation
\[
   \std_j(t_1,t_2)\coloneqq \diag(t_1/t_2,t_2/t_1),
\]
with the generator $c_j$ of $\Gal(D'_j/F)$ interchanging the coordinates.
Fix $\sigma^{\Lnorm}\in\Acusp^{\Lnorm}(J)_\xi$ with $\xi$ regular and $\std$-regular.
Let $\sigma^u$ be its unitary twist as in~\eqref{eq:parallel-unitarization}.

For the norm tori put
\[
   h_j:T_j\longrightarrow T_j^1\hra Z_J^\circ,\quad z\longmapsto z/z^{c_j},\qquad
   \theta_j\coloneqq \omega_{\sigma^u}\circ h_j,
\]
with all other coordinates of $h_j$ equal to $1$.
At a real place $y$ let $k_{j,y}$ be the angular exponent of $\xi$ on $T_j^1(F_y)=\mathrm U(1)$.
Since $\sigma^u_\infty\otimes\xi$ is trivial there,
\[
  \theta_{j,y}(z)=(z/\bar z)^{-k_{j,y}}.
\]
Thus $\theta_j$ is algebraic. Write $\theta_{j,\ell}$ for its $\ell$-adic avatar and put
\[
   S_j\coloneqq \Ind_{\Gamma_{D'_j}}^{\Gamma_F}\theta_{j,\ell}:\Gamma_F\to\GL_2(\lql).
\]
For $\tau:F\hra\lql$ write $y$ for the real place corresponding to $\tau$ via $\iota$.

For part~\textup{(b)} let $G$ be a quasi-split classical group and $\eta:{}^LJ\to{}^LG$ a block embedding, ordinary or with a finite coefficient character.
Assume $m_\eta$ has finite image.
On a block of dimension one put $\std_i\coloneqq \mathbf 1$ and $R_i\coloneqq \mathbf 1$.

\begin{proposition}[Standard Galois representations at every good place]\label{prop:standard-good-places}\leavevmode\par\nobreak
\BCpart{a} There are representations $R_i:\Gamma_F\to\GL_{d_i}(\lql)$ such that all $R_i$ and $S_j$ are continuous, semisimple and preserve nondegenerate symmetric forms.
Each $\theta_{j,\ell}$ is continuous and trivial on $\A_F^\times$ under reciprocity, so $\theta_{j,\ell}^{c_j}=\theta_{j,\ell}^{-1}$.
We have
\[
   \det R_i=\begin{cases}
      1 &\text{in type }C_{m_i},\\
      \delta_{D_i/F} &\text{in type }D_{m_i},
   \end{cases}
   \qquad \det S_j=\delta_{D'_j/F}.
\]
At every finite place $v\nmid\ell$ where $J$ and $\sigma$ are unramified, $R_i$ and $S_j$ are unramified and satisfy
\begin{align*}
  \det\bigl(1-X\,R_i(\Frob_v)\bigr)&=\det\bigl(1-X\,\iota\std_i(c_v(\sigma^{\Lnorm}))\bigr),\\
  \det\bigl(1-X\,S_j(\Frob_v)\bigr)&=\det\bigl(1-X\,\iota\std_j(c_v(\sigma^{\Lnorm}))\bigr).
\end{align*}
All $R_i$, $S_j$ and $\theta_{j,\ell}$ are de Rham above $\ell$.
In the notation of \S\ref{ss:normalization}, the Hodge--Tate multisets of $R_i,S_j$ at $\tau$ are
\[
\begin{aligned}
  \mathrm{HT}_\tau(R_i)
   &=\begin{cases}
    \{0,\pm h_{1,i,y},\ldots,\pm h_{m_i,i,y}\}&\text{in type }C_{m_i},\\
    \{\pm h_{1,i,y},\ldots,\pm h_{m_i,i,y}\}&\text{in type }D_{m_i},
   \end{cases}\\
   \mathrm{HT}_\tau(S_j)&=\{k_{j,y},-k_{j,y}\}.
\end{aligned}
\]

\BCpart{b} There are quadratic characters $\alpha_i$ of $\Gamma_F$ and finite-order characters $\beta_j$ of $\Gamma_{D'_j}$ with $\beta_j|_{\A_F^\times}=1$ (hence $\beta_j^{c_j}=\beta_j^{-1}$) such that
\[
  \bigoplus_i(R_i\otimes\alpha_i)\oplus
  \bigoplus_j\Ind_{\Gamma_{D'_j}}^{\Gamma_F}(\theta_{j,\ell}\beta_j)
\]
realizes $\std_G\circ\eta$.

This sum preserves a nondegenerate symmetric form and is de Rham above $\ell$ with the labeled weights of~\textup{(a)}.
At every $v$ as in~\textup{(a)} where $\std_G\circ\eta$ is unramified, the sum is unramified with matching Frobenius polynomial.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace \emph{Classical factors.} By~\eqref{eq:parallel-unitarization}, $\sigma^u$ has the same restriction to $J^0$ and the same standard projections as $\sigma^{\Lnorm}$.
Choose a cuspidal constituent $\tensor_i\rho_i\tensor\tensor_j\chi_j^1$ of this restriction by \cite[Theorem 5.2.1]{LabesseSchwermer}.
The classical factors inherit regular, $\std$-regular coefficients since $J_{\der}$ has the same roots as $J$ and the split central twist disappears.
Write $\boxplus_k\Pi_{i,k}$ for the transfer of $\rho_i$ in Proposition~\ref{prop:standard-self-duality}.

Fix a summand $\Pi\coloneqq \Pi_{i,k}$ on $\GL_m$.
Its infinitesimal weights at every real place are distinct integers \cite[Corollary 2.5.3]{ShinWeak}.
Thus $\Pi^{\alg}\coloneqq \Pi|\det|^{(m-1)/2}$ is regular algebraic.
Since $\Pi$ is self-dual, the polarization is
\[
 \Pi^{\alg}\simeq(\Pi^{\alg})^\vee\otimes(\mu\circ\det),
 \qquad \mu\coloneqq|\cdot|^{m-1}.
\]
Following \cite[\S2.1, Theorem 2.1.1(1)--(3)]{BLGGT}, set
\[
 R(\Pi)\coloneqq r_{\ell,\iota^{-1}}(\Pi^{\alg}),\qquad R_i\coloneqq \bigoplus_k R(\Pi_{i,k}).
\]
These semisimple representations are de Rham.
The twist $|\det|^{(1-m)/2}$ in local compatibility cancels the algebraic shift.
The polarization multiplier is $\varepsilon_\ell^{1-m}r_{\ell,\iota^{-1}}(\mu)=1$.
Thus total oddness gives a symmetric invariant pairing by \cite[\S2.1]{BLGGT} (cf.\ \cite[Corollary 1.3]{BC11}).

By Chebotarev and Brauer--Nesbitt, $R_i$ agrees with the direct sum in \cite[Proposition 3.2.4 and \S3.3]{ShinWeak}.
This gives the asserted determinant and labeled weights, since the standard multiset is invariant under negation.

Fix $v\nmid\ell$ where $J$ and $\sigma$ are unramified.
By Lemma~\ref{lem:spherical-derived-restriction}(b), a rational conjugate of our constituent is spherical at $v$.
Part~(a) of that lemma gives the same standard transfer almost everywhere, so uniqueness of isobaric decompositions \cite[Theorem 4.4]{JS81} identifies its $i$th transfer with $\boxplus_k\Pi_{i,k}$.

Apply \cite[Corollary 2.5.3]{ShinWeak} to this conjugate with $v$ outside the excluded set.
Its transfer is spherical at $v$ with Satake class $\std_i(c_v(\sigma^{\Lnorm}))$.
Since the parameter is a direct sum, every $\Pi_{i,k,v}$ is spherical.
Local-global compatibility now gives unramifiedness and the Frobenius polynomial of $R_i$ at $v$.

\emph{Norm tori.} The character $\theta_j$ is trivial on $\A_F^\times$, so $\theta_j^{c_j}=\theta_j^{-1}$.
Its $\ell$-adic avatar is de Rham with weights $k_{j,y},-k_{j,y}$ at the two embeddings above $y$.
Induction gives the de Rham property and labeled weights of $S_j$.

The algebraic correction at $\ell$ is trivial on $\A_F^\times$ since the exponents sum to zero.
Thus $\theta_{j,\ell}$ kills the transfer from $\Gamma_F^{\mathrm{ab}}$ by class field theory.
For $s\in\Gamma_F\smallsetminus\Gamma_{D'_j}$ and $h\in\Gamma_{D'_j}$, transfer sends $s$ to $s^2$ and $h$ to $hshs^{-1}$ modulo commutators.
Consequently $S_j$ preserves the hyperbolic symmetric form on $\theta_{j,\ell}\oplus\theta_{j,\ell}^{c_j}$ and has determinant $\delta_{D'_j/F}$.

At $v\nmid\ell$ where $J$ and $\sigma$ are unramified, the character $\theta_j$ is unramified at all places above $v$ since
\[
  h_j(\cO_{D'_j,v}^\times)\subset T_j^1(\cO_{F_v})\subset K_{J,v}\cap Z_J(F_v).
\]
The $W_F$-equivariant dual map $\widehat{h_j}:\widehat J\to\widehat T_j$ sends $(t_1,t_2)$ to $(t_1/t_2,t_2/t_1)$ on the $j$th factor and kills the common scalar and all other factors.
Its composition with $V_j$ of Definition~\ref{def:BC-common-tensor} is $\std_j$.
Unramified functoriality for $h_j$ therefore gives unramifiedness and the asserted Frobenius polynomial for $S_j$.

\noindent\textup{(b)}\enspace \emph{Classical blocks.} The $\std_i$ are self-dual irreducible $\widehat J$-modules, pairwise nonisomorphic since different factors act on them.
Each is preserved by $W_F$.
Comparing the two extensions by Lemma~\ref{lem:weil-orbit-comparison}, we obtain $\bigoplus_i(\std_i\otimes\alpha_i)$ on these blocks for continuous characters $\alpha_i$ of $W_F$.

The blocks are orthogonal under $\std_G\circ\eta$.
On each block the ambient and canonical actions preserve symmetric forms, which are proportional by Schur's lemma.
Thus $\alpha_i^2=1$.
Each $\alpha_i$ gives a quadratic character of $\Gamma_F$, unramified wherever the standard projection of $\eta$ and the canonical actions are unramified.

\emph{Toric blocks.} The two reciprocal weights of a toric block form one Weil orbit.
Lemma~\ref{lem:weil-orbit-comparison} identifies the action with
\[
 \Ind_{\widehat J\rtimes W_{D'_j}}^{\widehat J\rtimes W_F}
  (\lambda_j\otimes\beta_j),\qquad \lambda_j(t_1,t_2)\coloneqq t_1/t_2.
\]
By the hypothesis on $m_\eta$, the character $\beta_j$ has finite image and is unramified at the indicated places.
Each $s\in W_F\smallsetminus W_{D'_j}$ acts by an antidiagonal orthogonal matrix in the hyperbolic basis, hence squares to $1$.
Thus $\beta_j(s^2)=1$ and for $h\in W_{D'_j}$,
\[
  \beta_j(hshs^{-1})=\beta_j((hs)^2s^{-2})=1.
\]
By the transfer formula in~(a), $\beta_j|_{\A_F^\times}=1$.
Replacing $\theta_{j,\ell}$ by $\theta_{j,\ell}\beta_j$ in~(a) gives the asserted realization.
All twists have finite order, preserving the de Rham property and labeled weights.
\end{proof}

Let $\pi^{\Lnorm}\in\Acusp^{\Lnorm}(\GSp_{2n})_\xi$ and put $\pi^u\coloneqq \pi^{\Cnorm}|\simil|^{W/2}$ as in~\eqref{eq:parallel-unitarization}.
Suppose a constituent $\pi^\flat$ of $\pi^{\Cnorm}|_{\Sp_{2n}(\A_F)}$ has generic Arthur parameter
\[
  \phi\coloneqq \boxplus_{i=1}^r\Pi_i,\qquad
  \Pi_i\text{ cuspidal on }\GL_{m_i}(\A_F),\qquad \sum_i m_i=2n+1.
\]

\begin{lemma}[Standard Galois representations for generic symplectic parameters]\label{lem:generic-standard-galois}
There are continuous semisimple representations $R_i$ realizing $\Pi_i$ such that $\bigoplus_i R_i$ is unramified with Frobenius polynomial $\det(1-X\,\iota\std(c_v(\pi^{\Lnorm})))$ at every good place $v\nmid\ell$.
Every real component of $\pi^u$ is tempered.
\end{lemma}
\begin{proof}
The twist preserves cuspidality, the restriction to $\Sp_{2n}(\A_F)$ and the standard Satake parameters.
At each real place $y$, adding $\rho_{C_n}$ to the highest weight of $\xi_y^\vee$ on $\Sp_{2n}$ gives distinct integral standard coordinates $0,\pm h_1,\ldots,\pm h_n$, with $h_1>\cdots>h_n>0$.

By genericity, each unitary self-dual orthogonal summand $\Pi_i$ has infinitesimal weights among these integers. Thus
\[
  \Pi_i^{\alg}\coloneqq \Pi_i|\det|^{(m_i-1)/2}
\]
is regular algebraic and polarized by $|\cdot|^{m_i-1}$.
We may therefore construct $R_i\coloneqq R(\Pi_i)$ as in Proposition~\ref{prop:standard-good-places}(a).

The cuspidal constituent supplied by \cite[Theorem 5.2.1]{LabesseSchwermer} has the same isobaric transfer as $\pi^\flat$ by Lemma~\ref{lem:spherical-derived-restriction}(a) and \cite[Theorem 4.4]{JS81}.
Conjugating it to be spherical at a given good $v\nmid\ell$ and applying \cite[Corollary 2.5.3]{ShinWeak} gives the claimed compatibility.

Clozel's purity lemma \cite[Lemme 4.9]{ClozelPurity} makes each unitary $\Pi_{i,y}$ tempered.
Hence $\phi_y$ and its real classical packet are tempered.
All constituents on restriction to $\Sp_{2n}(F_y)$ are conjugate, and the center acts unitarily on $\pi^u_y$.
This proves temperedness.
\end{proof}

\paragraph{Reading a block from the standard transfer.}
We give the argument used in Proposition~\ref{prop:finite-place-source-repair} and Lemmas~\ref{lem:stable-generic-component} and~\ref{lem:proper-chain-sign-obstruction}.
Suppose the first proper step of a tower of block embeddings splits the ambient standard space as $V_+\perp V_-$.
Subsequent steps preserve both spaces.
Assume the standard transfer agrees almost everywhere, over the ground field or after cyclic base change, with a sum $\boxplus_i\Pi_i$ of distinct unitary cuspidal representations.

Let the source of this transfer be a unitary discrete representation of the final quasi-split block group.
Restrict to the isometry factors by Lemma~\ref{lem:common-discrete-restriction}.
On each classical factor use \cite[Theorem 1.5.2]{ArthurBook} to replace $\mu\otimes S_d$ by
\[
   \mu|\det|^{(d-1)/2-j}\qquad (0\leq j<d).
\]
On a line start with the trivial character. Include the quadratic twists from the block embedding.

For a rank-one orthogonal block attached to a quadratic field $D'$, let $\omega$ be the central character on the norm-one torus.
Induce $z\mapsto\omega(z/z^c)$ automorphically after multiplying by the finite-order character of $D'$ supplied by the embedding.
Both characters are trivial on $\A_F^\times$, so the induction has determinant $\delta_{D'}$ even when it splits.

These lists give the standard projections almost everywhere by Proposition~\ref{prop:product-satake} and the calculation in Proposition~\ref{prop:standard-good-places}(b).
Real multiplier twists disappear under standard projection.

For a cyclic extension, base change each cuspidal entry by \cite[Chapter 3]{ArthurClozel} and decompose it into unitary cuspidal constituents before restoring its real exponent.
By uniqueness \cite[Theorem 4.4]{JS81}, the two lists together give the $\Pi_i$ with multiplicities.
Thus $d>1$ is impossible since it would give a nonzero real exponent.

It follows that $V_-$ contributes a subsum $\boxplus_{i\in I}\Pi_i$.
Its central character is the determinant on $V_-$, including all Weil actions.
This argument uses only matching almost everywhere.

Conversely, over $F$ an orthogonal subsum of dimension two and nontrivial determinant $\delta_{D'}$ gives a parameter of the norm-one torus.
For two quadratic lines $\chi,\chi\delta_{D'}$, induce $\chi\circ N_{D'/F}$.
For a self-dual cuspidal $\Pi$ of dimension two, $\Pi^\vee=\Pi\otimes\delta_{D'}$ gives a quadratic self-twist.
Cyclic descent \cite[Chapter 3]{ArthurClozel} expresses $\Pi$ as automorphic induction of a character of $D'$.

In either case the determinant formula makes the inducing character trivial on $\A_F^\times$.
Hilbert 90 therefore gives the torus character, unique up to inversion.

\section{Real cohomology and localized stabilization}\label{s:trace-stabilization}
We relate real cohomology to infinitesimal characters and localize the stabilized discrete trace formula at a prescribed hyperspecial level.
We then give a criterion at infinity that rules out unitary induction from proper Levi subgroups.

\subsection{Real cohomology and Euler--Poincar\'e functions}\label{ss:Lefschetz-functions}
Let $H/\R$ be connected reductive, with maximal $\R$-split central torus $A_H$.
Suppose $H(\R)$ admits an elliptic maximal torus modulo $A_H$.
Choose a maximal compact subgroup $K_H\subset H(\R)$ and put $K_H^\dagger\coloneqq K_H^0 A_H(\R)^0$, $\ih\coloneqq \Lie H_\C$, and
\[
  q(H)\coloneqq \frac12\dim_\R\bigl(H(\R)/K_H^\dagger\bigr).
\]
For a finite-length admissible $H(\R)$-representation $\tau$ and an irreducible algebraic coefficient $\xi$, set
\[
  \EP_\xi(\tau)\coloneqq \sum_j(-1)^j\dim H^j(\ih,K_H^\dagger;\tau\otimes\xi).
\]
For $\tau$ of central character $\omega_\xi^{-1}$, $Z_H(\R)$ acts trivially on $\tau\otimes\xi$, so
\[
  H^\bullet(\ih,K_H^\dagger;\tau\otimes\xi)=H^\bullet(\ih,K_H^0 Z_H(\R);\tau\otimes\xi).
\]
Fix a Haar measure and choose an Euler--Poincar\'e function $f_\xi^H$ with $\Tr\tau(f_\xi^H)=\EP_\xi(\tau)$ for every such $\tau$.
We use the normalization of \cite[Appendix A]{KS-GSp} for endoscopy and inner forms.
Write $b(\tau,\xi)\coloneqq \dim H^{q(H)}(\ih,K_H^\dagger;\tau\otimes\xi)$.

In part~\textup{(b)} below let $T$ be a maximal torus of $H$ elliptic modulo center with $T(\R)$ connected.
For dominant integral $\kappa\in X^*(T)$ write $V_\kappa$ for the module of highest weight $\kappa$.

In part~\textup{(c)} let $H$ be a real-elliptic quasi-split block group of $G$ as in Proposition~\ref{prop:block-coefficient-lattice}.
Fix a dominant integral weight $\kappa_G$ and an $L$-embedding $\eta$ with $m_\eta$ of finite image.
For a representation $\sigma$ of $H(\R)$ whose infinitesimal character maps to $\kappa_G+\rho_G$ under $\eta$, put
\[
  \xi_H\coloneqq V_{\kappa_H}^\vee,\qquad
  \sigma^{\Cnorm}\coloneqq \sigma|\simil|^{a_G-a_H}
\]
with $\kappa_H$ as in that proposition.

\begin{proposition}[Real cohomology and infinitesimal character]\label{prop:real-infinitesimal-cohomology}\leavevmode\par\nobreak
\BCpart{a}\label{prop:cohomological-regular}\ignorespaces Suppose $\xi$ is regular, $\tau$ is essentially unitary of central character $\omega_\xi^{-1}$, and $H^\bullet(\ih,K_H^\dagger;\tau\otimes\xi)\ne0$.
Then
\[
  H^j(\ih,K_H^\dagger;\tau\otimes\xi)=0\quad(j\ne q(H)),\qquad
  (-1)^{q(H)}\EP_\xi(\tau)=b(\tau,\xi)>0.
\]
Each cohomological constituent of $\tau|_{H_{\der}(\R)^0}$ is discrete series.
If $\tau$ is irreducible, this holds for all constituents.

\BCpart{b} Suppose $\tau$ is irreducible of infinitesimal character $\kappa+\rho_H$ and unitary after a positive character twist.
Then $Z_H(\R)\subset T(\R)$ and $\omega_\tau=\omega_{V_\kappa}$ on $Z_H(\R)$.
Moreover, $\tau$ is $V_\kappa^\vee$-cohomological for $K_H^\dagger$.
If $\kappa$ is regular dominant, $\tau$ is essentially discrete series with cohomology concentrated in degree $q(H)$.

\BCpart{c}\label{prop:block-real-cohomology}\ignorespaces Suppose $\sigma$ as above is nonzero, of finite length and essentially unitary.
Then $\sigma^{\Cnorm}$ is $\xi_H$-cohomological with $\omega_{\sigma^{\Cnorm}}=\omega_{\xi_H}^{-1}$ on $Z_H(\R)$.
If $\kappa_G$ is regular dominant, all its constituents are essentially discrete series with cohomology concentrated in degree $q(H)$.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace On $H_{\der}(\R)^0$, $\tau$ is unitary and the central actions cancel.
By \cite[\S\S5--6]{VoganZuckerman} and \cite{BorelWallach}, regularity makes every cohomological constituent of $\tau|_{H_{\der}(\R)^0}$ discrete series with cohomology concentrated in degree $q(H)$.

If $\tau$ is irreducible, $H(\R)=K_H H(\R)^0$ implies that $K_H$ permutes the constituents of $\tau|_{H(\R)^0}$ transitively.
Since $K_H$ normalizes $K_H^\dagger$ and preserves $\xi$, all have cohomology of the same positive dimension and are discrete series on $H_{\der}(\R)^0$.

\noindent\textup{(b)}\enspace Connectedness gives $Z_H(\R)\subset T(\R)\subset H(\R)^0=H_{\der}(\R)^0 Z_H(\R)^0$.
On the connected derived group, $\nu\coloneqq \kappa+\rho_H$ is strongly regular since $\nu-\rho_H$ is dominant.
By \cite[Theorem 1.8]{SalamancaRiba} each unitary constituent is cohomologically induced from a character $\lambda_{\der}$ of a $\theta$-stable Levi.
Conjugate the inducing parabolic so that its Levi contains the derived part of the $\theta$-stable elliptic Cartan.
In the adapted positive system the inducing weight is dominant, hence a Weyl translate of $\kappa$ on the derived group.

Cohomological induction preserves central characters.
Thus $\lambda_{\der}$ and $\omega_\tau|_{Z_H(\R)^0}$ agree on $H_{\der}(\R)^0\cap Z_H(\R)^0$ and define a character $\lambda$ of the enlarged Levi containing $T(\R)$.
Since $\nu$ fixes the differential on the center, $\lambda|_{T(\R)}$ has differential $w\kappa$.
Connectedness gives $\lambda|_{T(\R)}=w\kappa$, hence $\omega_\tau=\omega_{V_\kappa}$ on the entire center.
Now \cite[\S5]{VoganZuckerman} gives nonzero cohomology against $V_\kappa^\vee$.
At regular weight apply~(a).

\noindent\textup{(c)}\enspace Take a compact unitary Cartan in each symplectic isometry group and independent rotations in definite two-planes in each orthogonal factor (Lemma~\ref{lem:real-discriminant}).
Each norm-one torus contributes one circle.
Adjoin common scalars to obtain an elliptic maximal torus $T$.
Its real points have positive multiplier.
Dividing by its positive square root gives
\[
  T(\R)\simeq\R_{>0}\times\prod_i\mathrm U(1)^{n_i},
\]
where $n_i=1$ for a norm torus.
Proposition~\ref{prop:block-coefficient-lattice} gives the required integral infinitesimal character after twisting.
Apply~(b) to each constituent.
\end{proof}

Let $H_1,H_2$ be real-elliptic inner forms over $\R$ of a common-multiplier group of real-elliptic classical similitude factors and norm tori $\Res_{\C/\R}\Gm$.
Identify the centers and put $Z\coloneqq Z_{H_1}\simeq Z_{H_2}$.
Fix an irreducible algebraic coefficient $\xi$ of central character $\omega_\xi$ on $Z(\R)$ and compatible Euler--Poincar\'e Haar measures.

\begin{lemma}[Matching Euler--Poincar\'e functions across real inner forms]\label{lem:common-ep-matching}
There are stable-cuspidal functions $f_\xi^{H_i}\in\cH(H_i(\R),\omega_\xi)$ ($i=1,2$), compactly supported modulo $Z(\R)$, with $\Tr\tau(f_\xi^{H_i})=\EP_\xi(\tau)$ for all finite-length admissible $\tau$ of central character $\omega_\xi^{-1}$.
Their stable orbital integrals match up to a real scalar $\gamma_\infty\ne0$.
Their ordinary endoscopic transfers are stable cuspidal or zero.
\end{lemma}
\begin{proof}
Put $L_i\coloneqq H_i(\R)^0$ and $d_i\coloneqq [H_i(\R):L_i]$.
An elliptic maximal torus on the quasi-split form transfers to both inner forms.
Its real points are connected by Proposition~\ref{prop:real-infinitesimal-cohomology}(c), so $Z(\R)\subset L_i$.
Extend the Euler--Poincar\'e function for $K_{H_i}^0Z(\R)$ on $L_i$ by zero.
With compatible quotient measures its trace is the Euler characteristic on $L_i$, hence $\EP_\xi$ since $Z(\R)$ acts trivially on $\tau\otimes\xi$.

The component group acts freely on the discrete series of $L_i$.
After conjugation in $L_i$, a stabilizing element normalizes the elliptic Cartan and fixes a regular Harish--Chandra parameter up to the connected compact Weyl group.
Correcting by this Weyl group leaves an element of the Cartan, hence of $L_i$.

Thus each packet member for $H_i(\R)$ in \cite[(A.6), Lemmas A.10--A.11]{KS-GSp} restricts to $d_i$ distinct discrete series of $L_i$.
Sum their pseudo-coefficients over the packet with sign $(-1)^{q(H_i)}$ and extend by zero.
On tempered characters this gives $d_i$ times the signed sum for $H_i(\R)$.
Both sides vanish on proper tempered induction, even after restriction by the finite-index Mackey formula.

The invariant Paley--Wiener theorem extends the comparison to regular orbital integrals.
Averaging as in \cite[Lemma A.11]{KS-GSp} gives the matching, with signs, indices and packet sizes absorbed into $\gamma_\infty$.
For cuspidality of ordinary transfers see \cite[9.1.2]{KSZ} and \cite[Proposition III.11 and \S IV.3]{LabesseReal}.
\end{proof}

\begin{remark}[Cyclic supertrace at split real places]\label{rem:cyclic-supertrace}
Let $C^\bullet$ be a bounded complex of finite-dimensional vector spaces.
For $d\geq1$ let $\theta$ act on $(C^\bullet)^{\otimes d}$ by cyclic permutation with Koszul signs.
By K\"unneth, only the constant tensors $u^{\otimes d}$ in a homogeneous tensor basis of $H^\bullet(C^\bullet)^{\otimes d}$ contribute.
For $\deg u=j$ their signed contribution is $(-1)^{(d-1)j^2+dj}=(-1)^j$, so
\[
  \sum_k(-1)^k\Tr\bigl(\theta\mid H^k((C^\bullet)^{\otimes d})\bigr)=\sum_j(-1)^j\dim H^j(C^\bullet).
\]
At a real place of $F$ split in a totally real cyclic extension $E/F$ of degree $d$, the $\theta$-twisted Euler--Poincar\'e trace of $\tau^{\otimes d}$ on $J(E\otimes_F\R)=J(\R)^d$ against $\xi^{\otimes d}$ thus equals $\EP_\xi(\tau)$.
To obtain strict positivity even at nonregular weights, \S\ref{ss:cyclic-positivity} uses positive $d$-fold real convolutions $\varphi^{\otimes d}$.
\end{remark}

\subsection{Localized stabilization and spherical selection}\label{ss:setup}
Over a totally real field $F$, let $H$ be a common-multiplier group of classical similitude factors and CM norm tori, or an inner form thereof.
Fix central character data, Haar measures, transfer factors, and a finite set $S\supset S_\infty$ of places of $F$ outside which the groups and levels are unramified.

On each quasi-split common-multiplier group $H^*$ fix a global $F$-pinning $\cE_{H^*}$.
At $v\notin S$ take the hyperspecial level $K_v\coloneqq \mathcal J_v(\cO_{F_v})$ attached to $\cE_{H^*,F_v}$.
For $J(G,D)$ we use the smooth reductive model
\[
  \mathcal J_v\coloneqq \mathcal G_v\times_{\Gm}\Res_{\cO_{D,v}/\cO_{F_v}}\Gm.
\]
The hyperspecial subgroups of $H^*(F_v)$ form one $H^*_{\ad}(F_v)$-orbit \cite[\S2.6, Remarque]{LMW}, but in general several $H^*(F_v)$-classes, for instance two for $J(\GSp_{2n},D)$ at places inert in $D$.
At the finitely many $v\notin S$ where a given representation is spherical only for another class, we replace $K_v$ and the pinning by their conjugates under some $x_v\in H^*_{\ad}(F_v)$, and $\widetilde K_v$ below by $\Int(x_v)\widetilde K_v$.
This multiplies the transfer factor attached to $\widetilde K_v$ by a constant, which is moved to a place of $S$ as in Step~1 of Proposition~\ref{prop:invariant-stabilization}.

Put $c\coloneqq (\zeta,(c_v)_{v\notin S})$, with $\zeta$ the archimedean infinitesimal character and $c_v$ full similitude Satake classes.
At fixed level and $\zeta$, only finitely many discrete representations contribute for $K_\infty$-finite real test functions \cite[Chapter X, \S\S5.3.1--5.3.2]{MoeglinWaldspurgerX}.
Hence the discrete $\xi$-cohomological spectrum at fixed level is finite.

At a finite place $v$ of $F$, let $\cH_{K_v}$ be the spherical Hecke algebra of $(G(F_v),K_v)$. We consider two cases.

\BChead{Ordinary transfer} Take $G/F_v$ unramified, $\widetilde G\coloneqq G$, $\theta\coloneqq 1$ and $\widetilde K_v\coloneqq K_v$ hyperspecial.
Take an unramified character $\omega_{\mathfrak e}$ trivial on $Z(G)(F_v)$ and $K_v$.

\BChead{Cyclic base change} Suppose $E/F$ is cyclic and both $E/F$ and $G_0/F_v$ are unramified at $v$.
Write $R\coloneqq \Res_{E_v/F_v}G_{0,E_v}$, with $\theta$ induced by a generator of $\Gal(E/F)$.
Take $G\coloneqq R$, $\widetilde G\coloneqq R\theta$ and $\omega_{\mathfrak e}\coloneqq 1$.
Use $\widetilde K_v\coloneqq K_v\theta$ attached to $\cE\coloneqq \Res_{E_v/F_v}\cE_0$ for an $F_v$-pinning $\cE_0$ of $G_0$ \cite[\S2.6, Remarque]{LMW}.

Let $\mathfrak e$ be any endoscopic datum of $(G,\widetilde G,\omega_{\mathfrak e})$, possibly nonelliptic.
If $\mathfrak e$ is unramified ($\cH\supset\{1\}\times I_{F_v}$), choose an unramified $z$-pair $(G'_1,\zeta_1)$ with induced torus kernel $T_1\coloneqq \ker(G'_1\to G')$, unramified character $\lambda_1$ on $T_1(F_v)$ and hyperspecial subgroup $K'_{1,v}\subset G'_1(F_v)$.
Write $b_1$ for the dual spherical map and $e_{\lambda_1,K'_{1,v}}$ for the $\lambda_1^{-1}$-equivariant projection supported on $T_1(F_v)K'_{1,v}$.
In the unramified case we use $\widetilde K_v$-normalized transfer factors \cite[\S2.6]{LMW} and take $\vol(K_v)=\vol(K'_{1,v})=1$.

\begin{lemma}[Spherical transfer at an unramified place]\label{lem:spherical-transfer-unramified-place}\leavevmode\par\nobreak
\BCpart{i} $\widetilde K_v$ is a hyperspecial subspace of $\widetilde G(F_v)$ satisfying all hypotheses of \cite[\S\S2.1, 2.6]{LMW}.

\BCpart{ii} If $\mathfrak e$ is unramified, then for all $h\in\cH_{K_v}$ a transfer of $h*1_{\widetilde K_v}$ is $b_1(h)*e_{\lambda_1,K'_{1,v}}$, or simply $b(h)*1_{K'_v}$ when $G'_1=G'$.

\BCpart{iii} If $\mathfrak e$ is not unramified, then $0$ is a transfer of $h*1_{\widetilde K_v}$ for all $h\in\cH_{K_v}$.
\end{lemma}
\begin{proof}
\noindent\textup{(i)}\enspace In the untwisted case use the hypotheses on $\omega_{\mathfrak e}$.
In the cyclic case $\theta$ preserves the induced pinning and normalizes $K_v$.
It has finite order on $Z(R)$ and belongs to $\widetilde K_v\cap Z(\widetilde G,\cE;F_v)$, as required in \cite[\S\S2.1, 2.6]{LMW}.

\noindent\textup{(ii)}\enspace First take $G'_1=G'$ and identify $\cH\simeq{}^LG'$ as in \cite[\S2.6]{LMW}.
By \cite[\S1.8, \S2.8, Th\'eor\`eme 2 and \S\S2.9--2.10]{LMW}, spherical transfer, even for nonelliptic data, reduces to the unit fundamental lemma for unramified elliptic toric data.
This is \cite[\S2.2, Th\'eor\`eme]{LW} in characteristic zero, without restriction on the residue characteristic.

For an unramified $z$-pair, $\zeta_1$ and $\cH\simeq{}^LG'\hra{}^LG'_1$ differ by an unramified cocycle in $Z(\widehat G'_1)$.
Let $\lambda$ be the resulting unramified character of $G'_1(F_v)$, trivial on $K'_{1,v}$ and equal to $\lambda_1^{-1}$ on $T_1(F_v)$.
By \cite[\S I.6.3]{MoeglinWaldspurgerI} the product of $\lambda$ and the pullback of $b(h)*1_{K'_v}$ is a transfer of $h*1_{\widetilde K_v}$.
It equals $b_1(h)*e_{\lambda_1,K'_{1,v}}$ since $K'_{1,v}\surjects K'_v$ (Lemma~\ref{lem:unramified-z-extension}(b)).

\noindent\textup{(iii)}\enspace As in \cite[\S2.1, Proposition (ii)]{WaldspurgerVII}, let $(B,T)$ be the pinned Borel pair and $A\subset T$ its maximal split torus.
Put $G^\sharp\coloneqq G/Z(G)^\theta$ and $T^\sharp\coloneqq T/Z(G)^\theta$.
Since $\omega_{\mathfrak e}$ is invariant under $G^\sharp(F_v)$, the transfer factor transforms by a character $\omega^\sharp$,
\[
  \Delta(\delta,\Int_{x^{-1}}\gamma)=\omega^\sharp(x)\Delta(\delta,\gamma).
\]
See \cite[\S I.2.7, Lemme]{MoeglinWaldspurgerI}.
The datum $\mathfrak e$ contains $\{1\}\times I_{F_v}$ exactly when $\omega^\sharp|_{T^\sharp(\cO_{F_v})}=1$ \cite[\S2.1, (3)]{WaldspurgerVII}.
The bounds on the residue characteristic assumed in \cite[\S2.1]{WaldspurgerVII} are not used in the proofs of~(3) and~(ii) there for $\widetilde M=\widetilde G$.
Since $\mathfrak e$ is ramified, choose $x\in T^\sharp(\cO_{F_v})$ with $\omega^\sharp(x)\ne1$.

The image of $x$ in $T_{\ad}(\cO_{F_v})$ acts on the reductive integral model of $\cE$, preserving $K_v$ and centralizing $A(F_v)$.
For any lift $y\in T(\overline F_v)$ of $x$, the morphism of unramified $F_v$-tori $T^\sharp\to T$ given by $x\mapsto y\theta(y)^{-1}$ sends $T^\sharp(\cO_{F_v})$ into $T(\cO_{F_v})\subset K_v$.
Hence $\Int_x(\widetilde K_v)=K_v y\theta(y)^{-1}\theta=\widetilde K_v$.

For $h\in\cH_{K_v}$ put $\varphi\coloneqq h*1_{\widetilde K_v}$.
The Cartan decomposition $G(F_v)=K_v A(F_v)K_v$ gives $\varphi\circ\Int_x=\varphi$.
The map $\gamma\mapsto\Int_{x^{-1}}\gamma$ permutes the matching $G(F_v)$-classes and preserves Haar and centralizer measures, $d_\gamma$, and discriminants.
Thus the endoscopic orbital integral \cite[\S2.7]{LMW}
\[
  I^{\widetilde G,\mathfrak e}(\delta,\varphi)\coloneqq d_\theta^{1/2}\sum_\gamma d_\gamma^{-1}\Delta(\delta,\gamma)I_{\omega_{\mathfrak e}}(\gamma,\varphi)
\]
satisfies $I^{\widetilde G,\mathfrak e}(\delta,\varphi)=\omega^\sharp(x)I^{\widetilde G,\mathfrak e}(\delta,\varphi)$, hence vanishes for every strongly $\widetilde G$-regular $\delta$.
\end{proof}

Let $\eta\coloneqq \eta_0\circ t_z$ be as in Lemma~\ref{lem:central-transfer-character}, with $H$ and $\eta_0$ unramified at $v$.

\begin{corollary}[Spherical selection after a central twist]\label{cor:automorphic-central-good-places}
For $\eta$ one may take $\Omega_{z,v}\cdot(b(h)*1_{K_{H,v}})$ as transfer of $h*1_{K_v}$.
If an irreducible $\sigma_v$ contributes at the unit, then $\sigma_v\otimes\Omega_{z,v}$ is spherical and the ambient Satake parameter is $\eta_0(c_v(\sigma_v\otimes\Omega_{z,v}))$.
\end{corollary}
\begin{proof}
Lemmas~\ref{lem:central-transfer-character} and~\ref{lem:spherical-transfer-unramified-place}(ii) give the transfer.
Its trace on $\sigma_v$ equals that of $b(h)*1_{K_{H,v}}$ on $\sigma_v\otimes\Omega_{z,v}$.
Take $h=1_{K_v}$ for sphericity and vary $h$ for the Satake parameter.
\end{proof}

Return to the global setting at the start of \S\ref{ss:setup}.
Write $R^H_{\disc,c}$, $I^H_{\disc,c}$, and $S^H_{\disc,c}$ for the discrete-spectrum representation, invariant discrete distribution, and stable discrete distribution localized at $c$.
For the twisted identity let $G$ be quasi-split as there with at most one CM norm torus.
For a totally real cyclic extension $E/F$ of prime degree choose a generator $\theta\in\Gal(E/F)$ and put $R\coloneqq \Res_{E/F}G_E$.

Take $S\supset S_\infty$ finite and containing all places where the groups, twisting or test functions ramify, and take $K_\infty$-finite real test functions.
Work modulo the split archimedean center and project to compatible central characters, using \cite[7.1.9, Proposition~7.4.11, and~9.1.2]{KSZ} in~\textup{(a)} and Lemma~\ref{lem:twisted-central-projection} in~\textup{(b)}.

\begin{proposition}[Localized invariant stabilization without $V_{\mathrm{ram}}$]\label{prop:invariant-stabilization}
The following identities hold without adjoining $V_{\mathrm{ram}}$ of \cite[Chapter VI, \S\S1.1 and 1.10]{MoeglinWaldspurgerX} to $S$.
The sums run over elliptic endoscopic data (twisted in~\textup{(b)}) unramified outside $S$, with auxiliary $z$-pairs unramified outside $S$ when needed.

\BCpart{a} For every spectral datum $c$ for $H$,
\begin{equation}\label{eq:stabilization}
  I^H_{\disc,c}(f)=\sum_{\mathfrak e\in\cE_{\el}(H)}\iota(H,\mathfrak e)S^{H^{\mathfrak e}}_{\disc,c}(f^{\mathfrak e}).
\end{equation}

\BCpart{b} For every spectral datum $C$ for $R\theta$,
\begin{equation}\label{eq:twisted-invariant-proved}
  I^{R\theta}_{\disc,C}(\widetilde f)=\sum_{\widetilde{\mathfrak e}\in\cE_{\el}(R\theta)}\iota(R\theta,\widetilde{\mathfrak e})S^{H_{\widetilde{\mathfrak e}}}_{\disc,C}(\widetilde f^{\widetilde{\mathfrak e}}).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Step 1. Transfer factors.} Put $V\coloneqq S\cup V_{\mathrm{ram}}$.
Apply \cite[Chapter X, Theorem 8.1]{MoeglinWaldspurgerX} with trivial coefficient character and either trivial twisting on $H$ or the finite-order automorphism $\theta$ of $R$.

For a quasi-split group use the global pinning of \S\ref{ss:setup} and an associated Whittaker datum.
The Whittaker factors $\Delta_{D,v}$ satisfy the product formula \cite[(5.5.1)]{KottwitzShelstadSigns}, \cite[Corollary 7.3.B]{KottwitzShelstad}.
For unramified data outside $S$ the pinning gives our hyperspecial subgroup, so $\Delta_{D,v}=\eps_L(V_v,\psi_v)\Delta_{\widetilde K_v}$ in the normalization of \cite[\S2.6]{LMW}.
If the virtual module $V_v$ vanishes, as for the full-dimensional cyclic data of Proposition~\ref{prop:common-quadratic-auxiliary}, no rescaling at $S$ is needed.

For an inner form take global factors equal to the hyperspecial ones almost everywhere \cite[7.4.4]{KSZ}, \cite[\S6.4]{LanglandsShelstad}, \cite[Chapter VI, \S\S3.6--3.9]{MoeglinWaldspurgerX}, \cite[\S I.6.3]{MoeglinWaldspurgerI}.
In both cases, for fixed data the ratios to the hyperspecial factors at unramified places outside $S$ are constants, almost all $1$.
Use hyperspecial factors there and compensate at one place of $S$ to preserve the product formula.

\emph{Step 2. Localization outside $V$.} Fix the infinitesimal character and work in unitary normalization.
For quasi-automorphic $c^V$ apply \cite[Chapter X, Theorem 8.1(2)]{MoeglinWaldspurgerX}.
For all other $c^V$ both sides vanish.

By \cite[Chapter X, \S4.1.2]{MoeglinWaldspurgerX} every character in the invariant discrete expansion is quasi-automorphic.
So is the transfer of a quasi-automorphic character from a relevant elliptic datum unramified outside $V$.
For stable terms expand recursively into invariant distributions \cite[Chapter X, \S5.6]{MoeglinWaldspurgerX}.
Lemma~\ref{lem:complexity} ensures termination.
This also treats base-change characters without assuming automorphic base change.

\emph{Step 3. The places in $V\smallsetminus S$.} Evaluate the identity for $c^V$ on
\[
  f_S\otimes\bigotimes_{v\in V\smallsetminus S}(h_v*1_{\widetilde K_v}),\qquad h_v\in\cH_{K_v}.
\]
Data ramified at any of these places contribute zero by Lemma~\ref{lem:spherical-transfer-unramified-place}(iii).

For the remaining data choose embeddings or auxiliary pairs unramified outside $S$.
Use Proposition~\ref{prop:ordinary-clifford-inventory} in the ordinary case.
In the cyclic case use Propositions~\ref{prop:common-quadratic-auxiliary}(c), \ref{prop:cyclic-clifford-extension}(i)--(ii) and Corollary~\ref{cor:cyclic-auxiliary-descent}(b) (cf.\ Remark~\ref{rem:wfl}).
These constructions are algebraic and use neither the present proposition nor a quartic lift.
Lemma~\ref{lem:spherical-transfer-unramified-place}(ii) gives the local transfers $b_1(h_v)*e_{\lambda_1,K'_{1,v}}$.

By \cite[Chapter X, \S\S5.3.1--5.3.2, 5.6]{MoeglinWaldspurgerX}, both sides are finite linear combinations of characters of $\bigotimes_{v\in V\smallsetminus S}\cH_{K_v}$, even after expanding the stable terms.
On each spherical inducing space the Hecke operator acts by its Satake character before the intertwiner acts (Lemma~\ref{lem:levi-spectral-support} below).
Linear independence gives equality of the coefficients of $c_{V\smallsetminus S}$, proving both identities localized outside $S$.

Finally, central-character averaging commutes with spherical convolution and transfer by \cite[7.1.9, Proposition 7.4.11, 9.1.2]{KSZ} in~\eqref{eq:stabilization} and Lemma~\ref{lem:twisted-central-projection} in~\eqref{eq:twisted-invariant-proved}.
\end{proof}

Let $\cP$ be a set of finite places outside $S$ and put $\cA_{\cP}\coloneqq \bigotimes'_{v\in\cP}\cH_{K_v}$.
Fix the test functions at $S$, the archimedean spectral localization and the hyperspecial units outside $S$.
Suppose the translated distribution admits two finite expansions
\[
  L(h)=\sum_i b_i\lambda_i(h)=\sum_{j,k}a_{j,k}\mu_{j,k}(h)\qquad(h\in\cA_{\cP})
\]
in characters of $\cA_{\cP}$, with the intertwiners absorbed into the $a_{j,k}$.

\begin{lemma}[Simultaneous spherical selection]\label{lem:nonzero-spherical-selection}
For any character $\lambda$ with $\sum_{i:\lambda_i=\lambda}b_i\ne0$, there is an $e\in\cA_{\cP}$ such that $\lambda(e)=1$ and $\mu(e)=0$ for every other character $\mu$ in either expansion.
It involves only finitely many places and preserves hyperspecial level outside $S$.
In particular $\mu_{j,k}=\lambda$ on all of $\cA_{\cP}$ for some $(j,k)$ with $a_{j,k}\ne0$.
\end{lemma}
\begin{proof}
The Chinese remainder theorem applied to the distinct character kernels gives $e$.
By the restricted tensor product construction, $e$ has the hyperspecial unit as a factor outside a finite subset of $\cP$.
Now
\[
  0\ne\sum_{i:\lambda_i=\lambda}b_i=L(e)=\sum_{(j,k):\mu_{j,k}=\lambda}a_{j,k}.
\]
\end{proof}

With hyperspecial level fixed outside $S$, only data unramified outside $S$ contribute.
We use the transfers of Lemma~\ref{lem:spherical-transfer-unramified-place} and, for central twists, the representation of Corollary~\ref{cor:automorphic-central-good-places}.

\subsection{Induction from proper Levi subgroups and spectral stability}\label{ss:levi-exclusion}

Locally let $J$ be unramified over a nonarchimedean local field $k$, $P=MN$ a $k$-parabolic and $K\subset J(k)$ a hyperspecial subgroup in good position.
Set $K_M\coloneqq K\cap M(k)$.

Globally let $c$ be an infinitesimal and spherical datum for $J$, or $C$ such a datum for $R\theta$ with $R\coloneqq \Res_{E/F}G_E$ and $E/F$ cyclic.

\begin{lemma}[Spherical vectors in induced representations]\label{lem:levi-spectral-support}\leavevmode\par\nobreak
\BCpart{a} For smooth admissible $\sigma$ on $M(k)$, evaluation at $1$ gives
\[
  (\Ind_{P(k)}^{J(k)}\sigma)^K\simeq\sigma^{K_M}.
\]
This intertwines the action of $\cH_K$ with the normalized constant term, dual to ${}^LM\to{}^LJ$.

In the ordinary or cyclic twisted invariant discrete expansion \cite[Chapter X, \S5.1]{MoeglinWaldspurgerX}, a term induced from $\sigma$ on a proper Levi subgroup contributes against $1_{K_v}$ ($v\notin S$) only if $\sigma_v^{K_{M,v}}\ne0$.
Its spherical character is induced via ${}^LM\to{}^LJ$.

\BCpart{b} In the cyclic case assume $Z(G)^\circ$ has the same split rank over $F$ and $E$.
This holds if $Z(G)^\circ=\Gm$, or if $E/F$ is totally real and all toric factors of $G$ are CM norm tori.

Suppose no discrete datum on a proper Levi subgroup both maps to $c$ (resp.\ $C$) and contributes at infinity.
Then $I^J_{\disc,c}=\Tr R^J_{\disc,c}$ in the ordinary case.
In the twisted case,
\begin{equation}\label{eq:bc-twisted-input}
  I^{R\theta}_{\disc,C}(\widetilde f)=\Tr\bigl(R^R_{\disc,C}(\widetilde f)\circ\theta\bigr).
\end{equation}
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace By $J(k)=P(k)K$, evaluation at $1$ identifies the invariant vectors, since $P(k)\cap K$ projects onto $K_M$ and the modulus is trivial there.
Integration over $N(k)$ gives the normalized constant term.
Exactness of $K$-invariants handles subquotients.

In an intertwining trace the hyperspecial projector acts first.
The inducing representation must therefore be spherical, and $h\in\cH_K$ acts on the invariant line by the induced Satake character.

\noindent\textup{(b)}\enspace The invariant discrete expansion \cite[Chapter X, \S5.1]{MoeglinWaldspurgerX} sums over rational Levi subgroups and normalizing Weyl elements, combined with $\theta$ in the cyclic case.
The Levi subgroups of $R$ are restrictions of scalars from $E$.
Only diagonal blocks contribute to the intertwining trace.
Thus the surviving spherical characters are $\theta$-invariant.
Averaging shows that the invariant algebra determines them.

By hypothesis only the discrete trace remains, multiplied in the cyclic case by
\[
  \bigl|\det(1-\theta\mid\mathfrak a_R/\mathfrak a_{R\theta})\bigr|^{-1}.
\]

By equality of split ranks a maximal $F$-split torus of $Z(G)^\circ$ remains maximal split over $E$.
Thus $\theta$ fixes $\mathfrak a_R$ pointwise, and the factor is $1$.

For our groups $Z(G)^\circ/\diag(\Gm)$ is anisotropic at every real place, hence over any totally real extension.
With a classical factor, $(z,(t_j))\mapsto(t_j/z)_j$ identifies the quotient with the product of the CM norm-one tori.
Otherwise $(t_j)\mapsto(t_j/\bar t_j)_j$ gives an isogeny to the same product.
\end{proof}

Consider unitary representations with real infinitesimal coordinates, denoted $x_1,\ldots,x_a$ for $\GL_a(\R)$ and $h_1,\ldots,h_m$ for quasi-split $\SO_{2m}^\delta(\R)$ of discriminant sign $\delta\in\{\pm1\}$ ($m\geq1$).

\begin{lemma}[Real infinitesimal characters of unitary factors]\label{lem:unitary-real-infinitesimal}\leavevmode\par\nobreak
\BCpart{a} The multiset $\{x_i\}$ is invariant under $x\mapsto-x$.

\BCpart{b} If the $|h_i|$ are pairwise distinct and $\delta\ne(-1)^m$, then $h_i=0$ for some $i$.

Both assertions apply to restrictions from the corresponding similitude groups.
\end{lemma}
\begin{proof}
A unitary Harish--Chandra module is isomorphic to its Hermitian dual.
The conjugate-linear adjoint on the enveloping algebra sends $X\in\ig_\R$ to $-X$ \cite[\S8, (8.1)--(8.2)]{AdamsVoganContragredient}.
On the center $Z(\ig_\C)$ this sends the shifted infinitesimal character $\lambda$ to the Weyl orbit of $-\tau_\R(\bar\lambda)$ under the Harish--Chandra isomorphism.
Here $\tau_\R$ is the real structure on the Cartan character lattice.

For $\GL_a(\R)$ the split diagonal Cartan gives $\tau_\R=\Id$.
Thus real coordinates satisfy $\{x_i\}=\{-x_i\}$ \cite[Lemma 8.3]{AdamsVoganContragredient}.

For quasi-split $\SO_{2m}^\delta$ on its pinned Cartan, $\tau_\R$ is trivial if $\delta=1$ and negates $h_m$ if $\delta=-1$.
Thus $-\tau_\R$ changes an odd number of signs precisely when $\delta\ne(-1)^m$.
But $W(D_m)$ allows only even sign changes and permutations (and is trivial for $m=1$).
If the $|h_i|$ are distinct and nonzero, $-\tau_\R$ is the unique signed permutation carrying $\lambda$ to $-\tau_\R(\lambda)$.
For $\delta\ne(-1)^m$ this contradicts membership in $W(D_m)$.
\end{proof}

Over a totally real field $F$ let $H\coloneqq \GSO_{2n}^{D/F}$ ($n\geq2$) be quasi-split.
Write $h_{j,y}\coloneqq \kappa_{j,y}+n-j$ for the derived coordinates of $\kappa_y+\rho_H$ at $y\mid\infty$.
In rank one $\GSO_2^{D/F}\simeq\Res_{D/F}\Gm$ for $D\ne F$, and $\GSO_2\simeq\Gm^2$ for $D=F$.

In part~\textup{(b)} take a common-multiplier group $J$ of classical similitude factors and CM norm tori, all quasi-split and elliptic modulo multiplier at a real place $y$.
Write $h_i$ for the derived infinitesimal coordinates in each classical factor at $y$.
For cyclic $E/F$ take $R\coloneqq \Res_{E/F}J_E$ with $\theta$ a generator of $\Gal(E/F)$.

\begin{proposition}[Unitary induction at a cohomological infinitesimal character]\label{prop:cohomological-no-unitary-levi}\leavevmode\par\nobreak
\BCpart{a} Suppose a discrete datum $\sigma_M$ on a proper $F$-Levi $M\subsetneq H$ is unitary after a real multiplier twist and has infinitesimal character $\kappa_y+\rho_H$ with $\kappa_y$ dominant integral at all $y\mid\infty$.

Then $M$ is conjugate to $\GL_1\times\GSO_{2n-2}^{D/F}$.
Under $(a,h)\mapsto\diag(a,h,\simil(h)a^{-1})$ we have $\sigma_M\simeq\chi\tensor\sigma_0$ with $\chi$ of finite order and $\sigma_0$ discrete.
Moreover,
\[
  h_{n,y}=\kappa_{n,y}=0,\qquad \delta_{D/F,y}(-1)=(-1)^{n-1}\quad(y\mid\infty).
\]

\BCpart{b} In each classical factor at $y$ assume $h_i\in\R$, with $|h_i|\ne |h_j|$ for $i\ne j$ and $h_i\ne0$ in type $C$.
This holds for $\kappa_y+\rho_J$ with $\kappa_y$ dominant integral.

At this localization no unitary term induced from a proper Levi subgroup contributes to $I^J_{\disc}$.
For a totally real cyclic extension $E/F$ the same holds for $I^{R\theta}_{\disc}$ with the repeated infinitesimal character over $y$.
Thus the distributions equal $\Tr R^J_{\disc}$ and $\Tr(R^R_{\disc}\circ\theta)$, respectively, by Lemma~\ref{lem:levi-spectral-support}(b).
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace At each real place $y$ the derived coordinates $h_{j,y}$ have strictly decreasing absolute values.
Only $h_{n,y}=\kappa_{n,y}$ can vanish.
After unitarization by a real power of $|\simil|$, each $\GL_a$-block of $M$ is unitary on the multiplier-one subgroup.
Its coordinates form a signed subset of $\{h_{j,y}\}$, invariant under negation by Lemma~\ref{lem:unitary-real-infinitesimal}(a).
Distinctness of the $|h_{j,y}|$ forces a single $\GL_1$-block with $h_{n,y}=\kappa_{n,y}=0$.

By Witt's theorem, adjusting the determinant by a reflection in the nondegenerate complement, $M$ is conjugate to the isotropic-line Levi $\GL_1\times\GSO_{2n-2}^{D/F}$ with $\sigma_M\simeq\chi\tensor\sigma_0$.
The differential of $\chi_y$ vanishes on $\R_{>0}$ for every $y\mid\infty$.
Thus $\chi$ factors through a finite narrow ray class group.

Removing a hyperbolic plane preserves the signed discriminant.
The remaining orthogonal factor of rank $n-1$ has nonzero coordinates of distinct absolute values, so Lemma~\ref{lem:unitary-real-infinitesimal}(b) gives $\delta_{D/F,y}(-1)=(-1)^{n-1}$.

\noindent\textup{(b)}\enspace At $y$, Lemma~\ref{lem:unitary-real-infinitesimal}(a) excludes $\GL$-blocks whenever all coordinates are nonzero.
In type $D_n$ the only possibility is the single $\GL_1$-block of~(a).
Its residual orthogonal factor of rank $n-1$ would have discriminant sign $(-1)^{n-1}$, contradicting real ellipticity $\delta_y(-1)=(-1)^n$ (Lemma~\ref{lem:real-discriminant}).
Tori have no proper parabolics.

For a totally real extension $E/F$ every completion of $E$ above $y$ is $\R$ with the same infinitesimal character.
Thus the localized unitary inducing space on $\Res_{E/F}M_E$ vanishes before applying the Weyl intertwiner and $\theta$.
Lemma~\ref{lem:levi-spectral-support}(b) gives~\eqref{eq:bc-twisted-input}.
\end{proof}

Suppose all classical factors of $G$ admit elliptic maximal tori modulo multiplier at every real place and all toric factors of $G$ are CM norm tori.
Fix a dominant integral cohomological infinitesimal character.
Let $H$ be a quasi-split block group of $G$ under an $L$-embedding $\eta$ with $m_\eta$ of finite image.

\begin{proposition}[Real ellipticity of unitary block sources]\label{prop:unitary-block-ellipticity}
Suppose a term in the invariant discrete expansion for $H$ has the transferred infinitesimal character and is unitary after a common real multiplier twist.
Then every real factor of $H$ is elliptic modulo the common multiplier, including rank-one orthogonal blocks.
\end{proposition}
\begin{proof}
Fix a real place and a classical factor of the ambient group.
After the twist, take a unitary irreducible constituent of the normalized parabolic induction to $H(\R)$.
The twist leaves the coordinates on $\ker(\simil)$ unchanged, and the Weil cochain has finite image, so it contributes no infinitesimal shift.

Symplectic blocks are real elliptic.
In each even orthogonal block of rank $m\geq1$ the coordinates form a signed subset of the ambient coordinates and have distinct absolute values.
If none vanishes, Lemma~\ref{lem:unitary-real-infinitesimal}(b) gives discriminant sign $(-1)^m$, hence real ellipticity by Lemma~\ref{lem:real-discriminant}, even for $m=1$.
This settles type $C$, where no coordinate vanishes.

In type $D_n$ let $n_1,\ldots,n_r$ be the ranks of the even blocks, with $\sum_i n_i=n$, and let $\delta_i$ be their real discriminant signs.
Taking determinants of the full standard Weil operator on their orthogonal sum gives
\begin{equation}\label{eq:block-real-discriminant-product}
  \prod_{i=1}^r\delta_i=\delta_G=(-1)^n,\qquad \prod_{i=1}^r\bigl(\delta_i(-1)^{n_i}\bigr)=1.
\end{equation}
At most one block contains a zero coordinate.
All other factors in the second product of~\eqref{eq:block-real-discriminant-product} are $1$, forcing the same for this block.
\end{proof}

Let $\pi^{\Cnorm}$ on $G(\A_F)$ have dominant integral cohomological coefficient $\xi$, where all toric factors of $G$ are CM norm tori.
Let $H$ be a quasi-split ordinary block group of $G$ under an $L$-embedding $\eta$ with $m_\eta$ of finite image.
Write $\xi_H$ for the transferred coefficient (Proposition~\ref{prop:block-coefficient-lattice}).
For a source $\sigma$ on $H$ put $\sigma^{\Cnorm}\coloneqq \sigma|\simil|^{a_G-a_H}$.

\begin{corollary}[Cohomology and cuspidality of ordinary block sources]\label{cor:nonregular-ordinary-sources}\leavevmode\par\nobreak
\BCpart{a} Suppose $G$ or $H$ is real elliptic, or all classical coordinates of $\pi_\infty^{\Cnorm}$ are nonzero at every real place.
If a source on $H$ contributes at the transferred infinitesimal and central characters, then $H$ is real elliptic.

No induction from a proper Levi subgroup contributes.
Hence $I^H_{\disc}=\Tr R^H_{\disc}$, and every contributing discrete source $\sigma$ satisfies $\sigma^{\Cnorm}\in\Adisc(H)_{\xi_H}$.

\BCpart{b} Suppose $\xi$ is regular.
Assume that $G$ is real elliptic, that all classical coordinates of $\pi_\infty^{\Cnorm}$ are nonzero at every real place, or that stable-cuspidal real test functions for $\xi$ have nonzero transfer to an iterated ordinary source $H$.

Then every contributing discrete source $\sigma$ on $H$ satisfies $\sigma^{\Cnorm}\in\Acusp(H)_{\xi_H}$.
The coefficient $\xi_H$ is regular, and $\std$-regular whenever $\pi_\infty^{\Cnorm}$ is.
\end{corollary}
\begin{proof}
Proposition~\ref{prop:unitary-block-ellipticity} gives real ellipticity.
For nonzero coordinates the argument for individual blocks suffices.
In the transfer case use Lemma~\ref{lem:archimedean-closure}.
Proposition~\ref{prop:cohomological-no-unitary-levi}(b) rules out induction from proper Levi subgroups independently of the test function.
Propositions~\ref{prop:block-coefficient-lattice} and~\ref{prop:real-infinitesimal-cohomology}(c) give the normalization and cohomology.

At regular weight the unitarized real derived components are discrete series, hence tempered.
Cuspidality follows from \cite[Theorem 4.3]{WallachCuspidal} as in Corollary~\ref{cor:regular-common-generic}.
Standard regularity passes to signed subsets of the ambient coordinates.
\end{proof}

Let $G$ be a quasi-split common-multiplier group of classical similitude factors and CM norm tori.
For an inner form $H$ we define stability using $G=H^*$.
A \emph{full near-equivalence datum} $c$ consists of semisimple L-normalized Satake classes $(c_v)_{v\notin S}$ in ${}^LG$ outside a finite set $S$, a compatible central character and an archimedean infinitesimal character.

For $H'\in\HE^<_{\el}(G)$ write $\eta=\eta_0\circ t_z$ with $z\in Z^1(W_F,Z(\widehat H'))$ continuous (Propositions~\ref{prop:ordinary-clifford-inventory}, \ref{prop:clifford-central-comparison}).
Equivalently, use $\eta_0$ and twist the representation by $\Omega_z$, restricted to $M(\A_F)$ for a Levi datum (Lemma~\ref{lem:central-transfer-character}).
Apply this adjustment also at infinity before checking compatibility.
For $\pi\in\Adisc(H)_\xi$ we test \textup{(ST)} at $c_{\pi^{\Lnorm}}$ and localize the cohomological trace at $c_\pi$.
The common twist $|\simil|^{-a_G}$ carries the first datum to the second and preserves matching.
We use the target exponent $a_G$ on every source, including proper ones.

If the original source is unitary after the common real twist and the central characters match, the adjustment is unitary.
Indeed, the modulus of $\Omega_z$ factors through the Harish--Chandra map of $H'$.
By ellipticity the common split central line generates its image.
Compatibility there forces the modulus to be one, also on restriction to any Levi subgroup.

\begin{definition}[Spectral stability]\label{def:spectral-stability}
The following data are the \emph{proper spectral sources} for $c$.
Each must be unitary after the common real multiplier twist and match the central and infinitesimal characters of $c$ under transfer.

\BCpart{1} A discrete automorphic representation $\sigma$ of $H'\in\HE^<_{\el}(G)$ ($M=H'$) under $\eta=\eta_0\circ t_z$ has transferred parameter
\[
  \eta(c_v(\sigma^{\Lnorm}))=\eta_0(c_v((\sigma\otimes\Omega_z)^{\Lnorm})).
\]

\BCpart{2} An inducing datum $(M,\tau,\lambda)$ in the invariant discrete expansion of $H'$ has $\tau$ discrete on $M\subsetneq H'$ and $\lambda\in i\mathfrak a_M^*$.
Under $\eta=\eta_0\circ t_z$ its transferred parameter is
\[
  \eta\circ\iota_M\bigl(c_v(\tau^{\Lnorm}\otimes e^{\langle\lambda,H_M(\cdot)\rangle})\bigr),\qquad \iota_M:{}^LM\longrightarrow{}^LH'.
\]

\BCpart{3} We also include inducing data $(M,\tau,\lambda)$ in the invariant discrete expansion of $G$ with $\tau$ discrete on $M\subsetneq G$, $\lambda\in i\mathfrak a_M^*$, and $\eta=\Id$.

Condition \textup{(ST$(c)$)} (or \textup{(ST)}) means that no proper spectral source has transferred parameter $c_v$ at almost every finite place $v$.
For even orthogonal factors take $\vartheta$-orbits at each place (\S\ref{ss:global-gsp}).
The condition is independent of $S$ and the test functions.
\end{definition}

\begin{example}[Spectral stability for $\GSp_4$ and $\GL_2$]\label{ex:st-gsp4}\leavevmode\par\nobreak
\BChead{Trivial weight} Take $G\coloneqq \GSp_4$.
Proposition~\ref{prop:cohomological-no-unitary-levi}(b) rules out induction from proper Levi subgroups.
The only proper ordinary elliptic group is
\[
  H\coloneqq \GSO_4=(\GL_2\times\GL_2)/\{(zI_2,z^{-1}I_2)\}.
\]
After absorbing the central twist we have a unitary pair.
The unitary bounds on $\GL_2$ give $|\alpha\beta|\leq q_v$ for each tensor-product eigenvalue $\alpha\beta$.
Thus the trivial representation in C-normalization, with eigenvalues $\{q_v^{\pm2},q_v^{\pm1},1\}$, satisfies \textup{(ST)}.

Now let $\tau_1$ be unitary cuspidal on $\GL_2(\A_F)$ of parallel weight $4$ and trivial central character.
A cohomological Saito--Kurokawa lift with the full unramified data of $\tau_1\tensor\mathbf 1$ on $H$ fails \textup{(ST)}.
Its standard transfer is $(\tau_1\tensor S_2)\boxplus\mathbf 1$.
Before the common L-normalizing twist, its spin parameter is the direct sum of those of $\tau_1$ and $\mathbf 1$ on $\GL_2$.

Here $a_G-a_H=1$, giving source coefficient $\kappa_H=(0;1,1)$ up to the diagram involution.
For $[F:\Q]$ even, this illustrates Proposition~\ref{prop:ordinary-local-source-alternative}(ii).

\BChead{Regular weight} Condition \textup{(ST)} is strictly weaker than $\cS_\phi=1$.
For $\GSp_2=\GL_2$ over $\Q$ take $K\coloneqq \Q(i)$ and $\chi((a))\coloneqq a^4$.
The weight-$5$ dihedral theta series $\pi\coloneqq \theta(\chi)$ has classical parameter
\[
  \phi=\operatorname{AI}_{K/\Q}(\chi/\chi^c)\boxplus\delta_K,\qquad \det\operatorname{AI}_{K/\Q}(\chi/\chi^c)=\delta_K\ne1.
\]
Thus $\cS_\phi\simeq\Z/2\Z\ne1$, whereas $\cS_{\widetilde\phi}=1$ in~\eqref{eq:generic-similitude-component} and \textup{(ST)} holds.
\end{example}

For a connected reductive group $J$ over a totally real field $F$, let $(X,\chi)$ be a central character datum on $\Res_{F/\Q}J$ as in \cite[7.1.2, 7.1.9, and~7.1.11]{KSZ}.
In part~\textup{(b)} let $H$ be an inner form of a quasi-split $G$ as in \S\ref{ss:setup} and take $c$ as in Definition~\ref{def:spectral-stability}.

\begin{proposition}[Localized stable and discrete traces]\label{prop:actual-stable-localization}\leavevmode\par\nobreak
\BCpart{a}\label{prop:actual-untwisted}\ignorespaces Suppose $J/Z_J$ is anisotropic over $F$.
Alternatively, suppose $f_\infty$ is stable cuspidal and the central datum is as in \cite[7.1.11]{KSZ}, with $X=X^\infty X_\infty$ and a maximal torus of $J_\R$ compact modulo $X_\infty$ on real points.
Then
\[
  I^J_{\mathrm{spec},\chi}(f)=I^J_{\disc,\chi}(f)=\Tr R^J_{\disc,\chi}(f).
\]
This remains true after spherical localization and along an ordinary endoscopic chain starting from an Euler--Poincar\'e function.

\BCpart{b}\label{prop:st-localized-vanishing}\ignorespaces Assume \textup{(ST$(c)$)}.
For $K_\infty$-finite real test functions the proper sources of Definition~\ref{def:spectral-stability} and all stable terms on proper iterated ordinary data vanish at $c$.
Spherical operators away from any prescribed finite set suffice for this localization.
In particular,
\[
 I^H_{\disc,c}(f)=S^{H^*}_{\disc,c}(f^{H^*}).
\]
The left side equals $\Tr R^H_{\disc,c}(f)$ if $H$ is quasi-split or if \textup{(a)} applies to $(H,f)$.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace Anisotropy excludes proper $F$-parabolics, so apply \cite[7.1.9, Proposition 7.1.10]{KSZ}.
The stable-cuspidal case is \cite[Proposition 7.1.12]{KSZ}.
Spherical operators leave the real factor unchanged.
Successive ordinary transfers of an Euler--Poincar\'e function are stable cuspidal and vanish unless the real torus condition holds \cite[8.2.5, 9.1.2]{KSZ}, Lemma~\ref{lem:archimedean-closure}.

\noindent\textup{(b)}\enspace At fixed level, infinitesimal character and real $K_\infty$-types the invariant expansions are finite (\S\ref{ss:setup}).
By \textup{(ST$(c)$)} each proper source differs from $c_v$ at infinitely many places.
Interpolation as in Lemma~\ref{lem:nonzero-spherical-selection}, away from any given finite set, therefore kills all proper invariant terms while fixing $c$.

Now induct on $\dim J_{\der}$ (Lemma~\ref{lem:complexity}). The identity
\[
  S^J_{\disc,c}(f^J)=I^J_{\disc,c}(f^J)-\sum_{\mathfrak e\text{ proper}}\iota(J,\mathfrak e)S^{J^{\mathfrak e}}_{\disc,c}((f^J)^{\mathfrak e})
\]
of Proposition~\ref{prop:invariant-stabilization} forces every proper iterated stable term to vanish.
Only the principal datum remains.
For the discrete trace on $G$ use Lemma~\ref{lem:levi-spectral-support}(b) and Definition~\ref{def:spectral-stability}(3).
On an inner form apply~(a) under its hypotheses.
\end{proof}

\section{Stable Jacquet--Langlands transfer and global packets}\label{s:jl-packets}
A common sign for the archimedean Euler characteristics isolates a given finite part in the stable trace comparison at arbitrary weight.
Global packets then give a proper ordinary source at prescribed good places.

\subsection{Local cuspidal transfer and Euler signs in packets}\label{ss:cuspidal-transfer}
Let $k$ be a nonarchimedean local field of characteristic zero, $J^*/k$ a quasi-split connected reductive group, and $J/k$ an inner form of $J^*$.
Fix compatible central character data $(X_k,\omega_k)$ with $X_k\subset Z_{J^*}(k)\simeq Z_J(k)$ closed.

Write $I_{\cusp}(J)$ for the space of cuspidal invariant orbital integrals on $J(k)$ and $SI_{\cusp}(J^{\mathfrak e})$ for the space of cuspidal stable orbital integrals on an endoscopic group $J^{\mathfrak e}(k)$ \cite[\S3]{ArthurRelations}.

Let $\rho$ be supercuspidal on $J^*(k)$ with $\omega_\rho|_{X_k}=\omega_k$.
Write $\omega\coloneqq \omega_\rho$ on $Z_{J^*}(k)$.

\begin{proposition}[Local cuspidal transfer to an inner form]\label{prop:cuspidal-local}
There are $f^*\in\cH_{\cusp}(J^*(k),\omega_k^{-1})$ and $f\in\cH_{\cusp}(J(k),\omega_k^{-1})$ with matching stable cuspidal orbital integrals up to a nonzero scalar, satisfying
\[
  \Tr\rho(f^*)=1,\qquad \Tr\rho'(f^*)=0
\]
for every irreducible $\rho'\not\simeq\rho$ of $J^*(k)$ with central character $\omega$ that becomes unitary under the same twist as $\rho$.

Before averaging over $X_k$ we may take representatives $f_0^*\in C_c^\infty(J^*(k))$ and $f_0\in C_c^\infty(J(k))$ with images in $SI_{\cusp}(J^*)$ and $I_{\cusp}(J)$, respectively.
\end{proposition}
\begin{proof}
Unitarize $\omega$ by a common unramified real twist on $J^*$ and $J$.
Let $d(\rho)$ be the formal degree for the quotient measure on $J^*(k)/Z_{J^*}(k)$.
For a smooth unit vector $v\in\rho$ with dual $\widetilde v$, put
\[
  \widetilde f^*(g)\coloneqq d(\rho)\langle\rho(g^{-1})v,\widetilde v\rangle.
\]
By supercuspidality of $\rho$, $\widetilde f^*$ is smooth and compactly supported modulo $Z_{J^*}(k)$, with vanishing unipotent constant terms.
Schur orthogonality makes $\rho(\widetilde f^*)$ the projection onto $\C v$.

If $\rho'(\widetilde f^*)u\ne0$ for some irreducible $\rho'$ with central character $\omega$, replace $v$ in the coefficient by a variable $w\in\rho$.
Applying $\rho'$ at $u$ gives a nonzero intertwiner $\rho\to\rho'$ by left translation, so $\rho'\simeq\rho$.

Let $H_{J^*}:J^*(k)\to\mathfrak a_{J^*}$ be the discrete Harish--Chandra homomorphism.
Let $c$ be the characteristic function of representatives for the finite quotient $\operatorname{im}H_{J^*}/H_{J^*}(Z_{J^*}(k))$.
Then
\[
  \sum_{\lambda\in H_{J^*}(Z_{J^*}(k))}c(\mu+\lambda)=1\qquad(\mu\in\operatorname{im}H_{J^*}).
\]
By compactness of $Z_{J^*}(k)\cap\ker H_{J^*}$, the function
\[
  f_0^*\coloneqq \vol(Z_{J^*}(k)\cap\ker H_{J^*})^{-1}(c\circ H_{J^*})\widetilde f^*
\]
is compactly supported.
It remains cuspidal since every parabolic unipotent radical lies in $\ker H_{J^*}$.
Thus $[f_0^*]\in SI_{\cusp}(J^*)$.
Averaging over $Z_{J^*}(k)$ against $\omega$ recovers $\widetilde f^*$.
Thus $\Tr\rho(f_0^*)=\Tr\rho(f^*)=1$ after averaging over $X_k$.

By \cite[Lemma 3.4]{ArthurRelations}, now unconditional by \cite{NgoFL,WaldspurgerUnweighted,WaldspurgerTransfer} (cf.\ \cite[after Proposition 3.3.2]{LabesseBC}), the local transfer map
\[
  I_{\cusp}(J)\longrightarrow I_{\cusp}^{\cE}(J)\coloneqq \bigoplus_{\mathfrak e\in\cE_{\el}(J)}SI_{\cusp}(J^{\mathfrak e},J)
\]
is surjective.
Here $SI_{\cusp}(J^{\mathfrak e},J)$ is defined using functions on $J^{\mathfrak e}$ that transform under $\Out_J(J^{\mathfrak e})$ by a character, trivial if $J$ is quasi-split \cite[(3.1)]{ArthurNote}, with the auxiliary central character for a $z$-pair (see the discussion preceding \cite[Lemma 3.4]{ArthurRelations}).

For $\mathfrak e=J^*$, $\Out_J(J^*)=\{1\}$, so the principal summand is $SI_{\cusp}(J^*)$.
Lift $([f_0^*],0,\ldots,0)\in I_{\cusp}^{\cE}(J)$ to a cuspidal $f_0\in C_c^\infty(J(k))$ matching $f_0^*$ on $J^*$.
Average $f_0^*$ and $f_0$ over $X_k$ against $\omega_k$, which commutes with principal transfer between inner forms.
Undoing the unitarizing twist gives $f^*$ and $f$.
\end{proof}

Proposition~\ref{prop:cuspidal-local} requires neither a toral packet for $\rho$ nor a lower bound on the residue characteristic of $k$.
For specified toral packets compare \cite[Theorems 6.3.2 and 6.3.4]{KalethaRegular}.

Let $H_1$ and $H_2$ be real-elliptic inner forms of a quasi-split group $H^*$ as in \S\ref{ss:setup}.
Identify them as inner twists at finite places outside a finite set $T$.
Fix an algebraic coefficient $\xi$ and matching Euler--Poincar\'e functions $f_\xi^{H_i}$ at infinity (Lemma~\ref{lem:common-ep-matching}).

Let $\tau_1\in\Adisc(H_1)_\xi$ satisfy \textup{(ST)} and write $c$ for its infinitesimal and spherical datum.
For $v\in T$ choose $\omega_{\tau_1,v}^{-1}$-equivariant functions $f_{1,v},f_{2,v}$ matching on the principal datum up to nonzero scalars.
Use the full local character or its restriction to a compact open central subgroup as in \cite[7.1.2]{KSZ}.

\begin{proposition}[Stable Jacquet--Langlands transfer]\label{prop:stable-JL-positive}\leavevmode\par\nobreak
\BCpart{a}\label{prop:JL-from-nqs-to-qs}\ignorespaces Suppose $\tau_{1,f}^T$ has nonzero coefficient in $\Tr R^{H_1}_{\disc,c}$ outside $T\cup S_\infty$.
Then $\tau_1$ admits a Jacquet--Langlands transfer $\tau_2\in\Adisc(H_2)_{\xi,\omega_{\tau_1}}$ outside $T$.

\BCpart{b} Suppose $\xi$ is regular and
\[
 \prod_{v\in T}\Tr\sigma_v(f_{1,v})\geq0
 \quad\text{for all }\sigma\in\Adisc(H_1)_{\xi,\omega_{\tau_1}}
 \text{ with }\sigma_f^T\simeq\tau_{1,f}^T,
\]
with strict inequality for $\sigma=\tau_1$.
This positivity is automatic if $T=\varnothing$.
Then the coefficient in~\textup{(a)} is nonzero, so $\tau_2$ exists.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace If there are no classical factors the inner forms are the same torus.
Otherwise the common center is
\[
 Z\simeq\Gm\times\mu_2^{r-1}\times\prod_{j=1}^s\Res^1_{D'_j/F}\Gm.
\]
Fix $\omega_{\tau_1}$ on $Z(F_\infty)$ and on a compact open subgroup of $Z(\A_{F,f})$ containing $\mu_2^{r-1}(\A_{F,f})$.
For functions at $T$ equivariant under the full center, use the Harish--Chandra cutoff of Proposition~\ref{prop:cuspidal-local} on both forms and average over the chosen compact central subgroup.
This preserves traces at the given character and matching, since the Harish--Chandra maps agree on matching elements.

The selected data force the full character $\omega_{\tau_1}$ on the ambient center.
Indeed, the ratio is trivial almost everywhere by the spherical data, and at infinity and on the finite component group by construction.
The connected center $Z^\circ$ is a product of rational tori since the norm-one tori are quadratic.
Weak approximation and triviality on rational points now give equality everywhere.
For transferred terms include the central transfer character.

Choose $S\supset T\cup S_\infty$ so that all data are unramified outside $S$.
Put $U\coloneqq S\smallsetminus(T\cup S_\infty)$.
For any test function $h$ at $U$, set $f_i\coloneqq f_\xi^{H_i} f_{i,T} h\,1_{K^S}$.

The principal transfers match up to a fixed nonzero scalar.
At infinity use Lemma~\ref{lem:common-ep-matching} and at $T$ use the hypothesis.
At $U$ the transfer factors differ only by constants \cite[7.4.4]{KSZ}, \cite[\S3.7]{LanglandsShelstad}.
Proposition~\ref{prop:actual-stable-localization} gives
\[
 \Tr R^{H_1}_{\disc,c}(f_1)=\gamma\,\Tr R^{H_2}_{\disc,c}(f_2),\qquad \gamma\in\C^\times .
\]
Choose a compact open level at $U$ fixing a nonzero vector of $\tau_{1,U}$.
Both sides are finite sums of traces on the corresponding Hecke algebra (\S\ref{ss:setup}).
Distinct irreducible representations with invariants give inequivalent simple modules.
Linear independence of their characters therefore gives a nonzero coefficient of $\tau_{1,U}$ on the right.

Outside $S$ we localize at the character of the full spherical algebra.
Condition \textup{(ST)} excludes proper sources even up to outer conjugacy.
Satake outside $S$ and the full Hecke algebras at $U$ thus give isomorphic finite components away from $T$, even in type $D$.
A contributing $\tau_2$ has nonzero Euler characteristic, hence the required cohomology.

\noindent\textup{(b)}\enspace As in \cite[Proposition 6.3]{KS-GSp}, apply Proposition~\ref{prop:real-infinitesimal-cohomology}(a) for regular $\xi$.
The coefficient of $\tau_{1,f}^T$ in $\Tr R^{H_1}_{\disc,c}$ is
\[
  (-1)^{q(H_{1,\infty})}\sum_{\substack{\sigma\in\Adisc(H_1)_{\xi,\omega_{\tau_1}}\\ \sigma_f^T\simeq\tau_{1,f}^T}}m(\sigma)b(\sigma_\infty,\xi)\prod_{v\in T}\Tr\sigma_v(f_{1,v}).
\]
After removal of the common sign every summand is nonnegative, and the one for $\tau_1$ is positive.
Thus \textup{(a)} applies.
\end{proof}

Let $H$ be a quasi-split real symplectic or even special orthogonal group with an elliptic Cartan subgroup.
Let $\xi$ be an irreducible algebraic coefficient of $H$ and $\psi$ an Adams--Johnson parameter with the infinitesimal character of $\xi^\vee$.
For the corresponding similitude group $G$ we use the same letter $\xi$ for an algebraic coefficient restricting to $\xi$ on $H$.
Put $s_\psi\coloneqq \psi(1,-1)$ and let $L^*_\psi$ be the quasi-split inner form of the $\theta$-stable Levi subgroups $L_\tau$ for $\tau\in\Pi_\psi$.

\begin{lemma}[The real Adams--Johnson packet sign]\label{lem:AJ-local-euler-sign}
For Whittaker-normalized pairings, every $\tau\in\Pi_\psi$ with $H^\bullet(\ih,K_H^0;\tau\otimes\xi)\ne0$ satisfies $\EP_\xi(\tau)\ne0$ and
\begin{equation}\label{eq:AJ-euler-sign}
  \sgn\EP_\xi(\tau)=(-1)^{q(H)+q(L^*_\psi)}\langle s_\psi,\tau\rangle.
\end{equation}

If an irreducible $\pi$ on $G(\R)$ is $\xi$-cohomological for $(\Lie,K^\dagger)$ with compatible central character and $\pi|_{H(\R)}$ contains $\tau\in\Pi_\psi$, then $\EP_\xi(\pi)\ne0$ with sign~\eqref{eq:AJ-euler-sign}.
\end{lemma}
\begin{proof}
Let $\tau\in\Pi_\psi$ be cohomologically induced from the $\theta$-stable parabolic subalgebra $\qq_\tau=\Lie L_\tau\oplus\mathfrak u_\tau$, and put
\[
  R_\tau\coloneqq \dim(\mathfrak u_\tau\cap\mathfrak p)=q(H)-q(L_\tau).
\]
By \cite[\S\S5--6]{VoganZuckerman} the cohomology is a sum of one or two copies of that of the compact dual for $L_\tau$, shifted by $R_\tau$ (two copies can occur since $H(\R)$ may be disconnected).
A compact Cartan in $L_\tau$ ensures that the dual has only even cohomology.
Hence the Euler sign is $(-1)^{R_\tau}$.
By \cite[\S3.2.2 and the proof of Proposition 3.2.5]{TaibiInner} we have
\begin{equation}\label{eq:AJ-levi-pairing}
  \langle s_\psi,\tau\rangle=e(L_\tau)=(-1)^{q(L_\tau)-q(L^*_\psi)},
\end{equation}
which gives~\eqref{eq:AJ-euler-sign}.

For the similitude group $G$ use $K_G^\dagger=K_H^0\R_{>0}$ and cancel the scalar character against $\xi$.
Since $G(\R)=K_G G(\R)^0$, Clifford theory implies that the constituents of $\pi|_{H(\R)^0}$ are conjugate under $K_G$.
Conjugation preserves $K_H^0$, $\mathfrak p$ and the coefficient module.
Thus all constituents have the cohomological parity of those in $\tau$, with the same Whittaker datum.
\end{proof}

Let $k$ be a nonarchimedean local field of characteristic zero.
Let $J$ be quasi-split $\GSp_{2n}$ or $\GSO_{2n}^{D/k}$, with isometry group $J^0\coloneqq \ker(\simil)$ on the standard space $V$.
Consider an Arthur parameter of $J^0$ of the form
\begin{equation}\label{eq:extended-local-parameter}
  \psi=\psi^b\oplus\bigoplus_{j=1}^r\bigl(\psi_j|\cdot|^{s_j}\oplus\psi_j^\vee|\cdot|^{-s_j}\bigr),\qquad 0<s_j<\tfrac12,
\end{equation}
where each $\psi_j$ is an irreducible bounded representation of $W_k\times\SL_2\times\SL_2$ of dimension $m_j$.
Put $m\coloneqq \sum_j m_j$ and take a nondegenerate subspace $V_-\subset V$ of codimension $2m$ with split complement $V_-^\perp=X\oplus X^*$ and $\dim X=m$.
Here $\psi^b$ is a bounded Arthur parameter of the isometry group $J^0_-$ of $V_-$.

Let $P\subset J^0$ be the stabilizer of $X$, with Levi decomposition $P=MN$ and $M\simeq\GL_m\times J^0_-$.
Write $\pi_j$ for the irreducible unitary representation of $\GL_{m_j}(k)$ with parameter $\psi_j$.
Using normalized induction, put
\[
  \begin{aligned}
    \pi_\Delta&\coloneqq \pi_1|\det|^{s_1}\times\cdots\times\pi_r|\det|^{s_r},\\
    I(\tau_0)&\coloneqq \Ind_P^{J^0}(\pi_\Delta\otimes\tau_0)\quad(\tau_0\in\Pi_{\psi^b}).
  \end{aligned}
\]
Put $\Pi_\psi\coloneqq \{I(\tau_0)\}_{\tau_0\in\Pi_{\psi^b}}$.
Local components of global packets with this localization occur as irreducible subquotients of its members.
We have $\cS_\psi=\cS_{\psi^b}$, with $s_\psi$ corresponding to $s_{\psi^b}$, and $I(\tau_0)$ has the packet character of $\tau_0$ \cite[\S1.5, (1.5.1)]{ArthurBook}, \cite[\S6]{XuArthurLocal}.

For $\tau_0\in\Pi_{\psi^b}$ and any irreducible subquotient $\tau$ of $I(\tau_0)$ consider the rule
\[
  \langle s_\psi,\tau\rangle\coloneqq \langle s_{\psi^b},\tau_0\rangle.
\]

\begin{proposition}[The finite Arthur packet sign on a similitude restriction]\label{prop:finite-Arthur-sign}\leavevmode\par\nobreak
\BCpart{1} If $\tau$ also occurs as a subquotient of $I(\tau'_0)$ with $\tau'_0\in\Pi_{\psi^b}$, then $\tau'_0\simeq\tau_0$ up to outer conjugation in even orthogonal type.
Such conjugation preserves $\langle s_{\psi^b},\cdot\rangle$, so the rule is well defined.

\BCpart{2} For any irreducible representation of $J(k)$, the sign $\langle s_\psi,\tau\rangle$ is constant on the constituents of its restriction to $J^0(k)$ for which it is defined.

\BCpart{3} In even orthogonal type this value depends only on the outer orbits of $\psi$ and $\tau$.
\end{proposition}
\begin{proof}
\emph{Bounded parameters.} Suppose $r=0$, so $\psi=\psi^b$.
By M\oe glin's theorem \cite[Lemme 4.1.3, \S4.2, and Th\'eor\`eme 5.0.1]{MoeglinMultiplicity}, \cite[\S6]{XuArthurLocal}, the packet $\Pi_{\psi^b}$ is multiplicity free up to outer conjugation in even orthogonal type.
This proves~(1) and makes $\langle s_{\psi^b},\tau_0\rangle$ well defined.

For~(2), the constituents on restriction from $J(k)$ to $J^0(k)$ form a single $J(k)$-orbit.
By \cite[Lemma 6.1, (6.6)]{XuArthurLocal} conjugation by $g\in J(k)$ multiplies the packet pairing at $x\in\cS_\psi$ by $\alpha(x)(g)$, where $\alpha(x)$ is defined by the commutator in $\widehat J$.
In particular $\alpha(s_\psi)=1$, as observed just before \cite[(6.6)]{XuArthurLocal}.

Indeed, the Arthur $\SL_2$ lifts uniquely through $\widehat J\to\widehat{J^0}$ by simple connectedness and the absence of characters.
By uniqueness, a lift of any Weil element of the parameter centralizes this lift, hence commutes with the lifted $s_\psi$.

For~(3), the pinned diagram involution $\vartheta$ preserves the pinned Whittaker datum.
Equivariance of the normalized pairing gives $\langle s_{\vartheta\psi},\vartheta\tau\rangle=\langle s_\psi,\tau\rangle$.

\emph{Supercuspidal support.} Assume $r>0$.
If $\dim V_-=0$ in type $C$ or $\dim V_-\leq2$ in type $D$, then $\widehat{J^0_-}$ is trivial or a torus.
Thus $|\Pi_{\psi^b}|=1$ and $s_\psi=s_{\psi^b}=1$, giving all three assertions.
Henceforth assume $\dim V_-\geq2$ in type $C$ and $\dim V_->2$ in type $D$.

Write standard Levi subgroups as $\prod_i\GL(Z_i)\times J^0(V_0)$.
Count a final split $\SO_2$ as a $\GL_1$ by choosing an isotropic line.
Weyl conjugations in $J^0(k)$ or $\OO(V)(k)$ permute the isotropic blocks and may replace $\GL$-factors by their contragredients.
For a supercuspidal $\GL$-representation $\rho|\det|^x$ with $\rho$ unitary and $x\in\R$, such conjugations preserve the condition $x\in\frac12\Z$.

Write $\psi_j=\rho\otimes S_a\otimes S_b$ with $\rho$ irreducible bounded.
The supercuspidal support of $\pi_j$ consists of shifts $\rho|\det|^h$ with $h\in\frac12\Z$.
Since $0<s_j<\frac12$, all exponents in the support of $\pi_\Delta$ lie outside $\frac12\Z$.

Now let $\tau_0\in\Pi_{\psi^b}$ have supercuspidal support
\[
  \rho_1|\det|^{x_1}\otimes\cdots\otimes\rho_t|\det|^{x_t}\otimes\sigma_c
\]
on a Levi subgroup of $J^0_-$.
Every member of $\Pi_{\psi^b}$ has the infinitesimal character $\lambda_{\psi^b}$ of $\psi^b$ \cite[\S6]{XuArthurLocal}.
This character is compatible with supercuspidal support by \cite[Proposition 5.1 and Corollary 5.5]{XuArthurLocal} (cf.\ \cite[Th\'eor\`eme 4.9]{Moussaoui}).

Indeed, extend the central character and induce to the similitude group from the finite-index product of the center and the isometry group.
Take an irreducible lift containing $\tau_0$ on restriction.
Normalized Jacquet modules commute with restriction since the unipotent radicals and modulus characters agree.
Thus a constituent realizing the support of $\tau_0$ occurs in the restriction of a Jacquet constituent of the lift.

Projection to the dual of the isometry group preserves the general linear coordinates of the infinitesimal character.
The parameter of each $\rho_i|\det|^{x_i}$ therefore occurs in $\std(\lambda_{\psi^b})$.
Since $\psi^b|_{W_k}$ is bounded, the constituents of $\std(\lambda_{\psi^b})$ have the form $\rho'|\cdot|^h$ with $\rho'$ bounded and $h\in\frac12\Z$.
Comparing determinant norms gives $x_i\in\frac12\Z$.

Thus the $\GL$-blocks in the support of $I(\tau_0)$ with exponents outside $\frac12\Z$ come precisely from $\pi_\Delta$ and have total degree $m$.

\emph{Recovering $\tau_0$.} Let $\Delta'\otimes\tau'$ be a constituent of the normalized Jacquet module $r_P(I(\tau_0))$ with all supercuspidal exponents of $\Delta'$ outside $\frac12\Z$.
We claim $\tau'\simeq\tau_0$ up to outer conjugacy in type $D$.

The geometric lemma \cite[2.12]{BernsteinZelevinsky} realizes it in a term obtained by taking a Jacquet module on $M\cap w^{-1}Mw$, transporting by $w$ and inducing from $M\cap wMw^{-1}$ to $M$.
Take $w$ permuting hyperbolic coordinate lines up to duality.

A line of $X$ coming from $V_-$ would contribute to the support of $\Delta'$ a general linear block from a Jacquet module of $\tau_0$.
Its exponents lie in $\frac12\Z$, even after duality.
Hence all $m$ target coordinates come from the $m$ hyperbolic pairs in $X\oplus X^*$.

Thus $w$ preserves $X\oplus X^*$ and $V_-$.
Both intersections contain $J^0_-$ as a full factor.
On this factor the term is just $\tau_0$ conjugated by $w|_{V_-}$, an isometry that may be outer in type $D$.

\emph{The Jacquet module of $\tau$.} Every irreducible subquotient $\tau$ of $I(\tau_0)$ embeds in normalized induction from a conjugate of its supercuspidal support \cite[2.5, 2.9]{BernsteinZelevinsky}.
Adjacent blocks with one exponent in $\frac12\Z$ and the other outside it commute under general linear induction by \cite[Theorem 4.2]{Zelevinsky80}, since their exponents cannot differ by $1$.

By induction in stages move the blocks with exponents outside $\frac12\Z$ to the front.
Their isotropic space has dimension $m$ and is conjugate to $X$ by Witt's theorem.
In type $D$ correct the determinant by a reflection on $V_-\ne0$.
Thus $\tau$ embeds in induction from $P$ with all these blocks on $\GL_m$.
Frobenius reciprocity gives a nonzero map from $r_P(\tau)$ to the inducing module.
Its image has a constituent $\Delta'\otimes\tau'$ as above.

If $\tau$ occurs in both $I(\tau_0)$ and $I(\tau'_0)$, exactness of $r_P$ makes this $\Delta'\otimes\tau'$ a common subquotient of $r_P(I(\tau_0))$ and $r_P(I(\tau'_0))$.
The preceding argument identifies $\tau_0$, $\tau'$ and $\tau'_0$ up to outer conjugacy, proving~(1).

For~(3) in type $D$, extend a reflection on $V_-$ by the identity on $X\oplus X^*$.
This realizes the diagram involution, preserves $P$ and acts by the outer involution on the residual factor alone.
Apply the bounded case.

For~(2), multiply $g\in J(k)$ on the left by an element of $J^0(k)$ so that $g$ normalizes $P$ and $M$.
In type $D$ use a reflection on $V_-\ne0$ to match the determinant $\simil(g)^n$.
Then $g$ acts on $\GL(X)$ by an inner automorphism and on $J^0_-$ via the restricted similitude $g_-$ of $V_-$.
Thus $\tau^g$ is a subquotient of $I(\tau_0)^g\simeq I(\tau_0^{g_-})$.
The bounded case \cite[Lemma 6.1]{XuArthurLocal} for the similitude group of $V_-$ gives
\[
  \langle s_{\psi^b},\tau_0^{g_-}\rangle=\langle s_{\psi^b},\tau_0\rangle.\qedhere
\]
\end{proof}

\subsection{Compact transfer and the ordinary spectral alternative}\label{ss:compact-transfer}
Let $F$ be totally real and $r,s\geq0$ with $r+s>0$.
For $1\leq i\leq r$, take $G_i$ quasi-split, either $\GSp_{2n}$ ($n\geq1$) or $\GSO_{2n}^{D/F}$ ($n\geq2$) satisfying~\eqref{eq:real-discriminant} at every real place.
For $1\leq j\leq s$ and $D'_j/F$ CM quadratic, put $T_j\coloneqq \Res_{D'_j/F}\Gm$.
Write $J\subset\prod_i G_i\times\prod_j T_j$ for their common-multiplier group.
Fix an irreducible algebraic representation $\xi$ of $(\Res_{F/\Q}J)_\R$ and a compatible central character.
We do not assume $\xi$ regular.

\begin{proposition}[Compact transfer and Euler signs for common-multiplier groups]\label{prop:low-rank-compact-transfer}\leavevmode\par\nobreak
\BCpart{a} If $[F:\Q]$ is even, $J$ admits an inner form $J^c\subset\prod_i G_i^c\times\prod_j T_j$ compact modulo center at every real place and identified with $J$ at every finite place compatibly with $\simil$.

\BCpart{b} For every finite part $\pi_f$ of a discrete representation of $J(\A_F)$ with central character compatible with $\xi$, there exists $\epsilon(\pi_f,\xi)\in\{\pm1\}$ such that
\[
 \epsilon(\pi_f,\xi)\EP_\xi(\sigma_\infty)\geq0
 \qquad(\sigma\text{ discrete on }J(\A_F),\ \sigma_f\simeq\pi_f).
\]
The inequality is strict for $\sigma\in\Adisc(J)_\xi$.
If such a $\sigma$ exists, then
\begin{equation}\label{eq:nonregular-euler-nonzero}
  \sum_{\sigma_f\simeq\pi_f}m(\sigma)\EP_\xi(\sigma_\infty)\ne0.
\end{equation}

\BCpart{c} Assume $[F:\Q]$ is even.
Every $\pi\in\Adisc(J)_\xi$ (resp.\ $\pi^c\in\Adisc(J^c)_\xi$) satisfying \textup{(ST)} admits a Jacquet--Langlands transfer in $\Adisc(J^c)_{\xi,\omega_\pi}$ (resp.\ $\Adisc(J)_{\xi,\omega_{\pi^c}}$).
\end{proposition}
\begin{proof}
If $r=0$, then $J=J^c$ is a torus, connected and compact modulo scalars on real points at every real place.
Thus $\EP_\xi(\sigma_\infty)=\dim(\sigma_\infty\otimes\xi)^{J(F\otimes_\Q\R)}$, and all assertions hold with $\epsilon(\pi_f,\xi)=1$.
Assume $r\geq1$.

\noindent\textup{(a)}\enspace For each classical factor $G_i$, Kottwitz's localization theorem \cite[\S7, (7.1)]{KS-GSp}, \cite[(8.6)]{KS-GSO} characterizes the image of $H^1(F,G_{i,\ad})$ as the local families whose invariants sum to zero in the character group of $Z(\widehat{G_{i,\ad}})^{\Gamma_F}$.

The group $Z(\widehat{G_{i,\ad}})^{\Gamma_F}$ is $2$-torsion.
Indeed $Z(\widehat{G_{i,\ad}})=\mu_2$ for $G_i=\GSp_{2n}$.
For $G_i=\GSO_{2n}^{D/F}$ we have $\widehat{G_{i,\ad}}=\Spin_{2n}$, with center $\mu_2^2$ for even $n$ (including $\Spin_4=\SL_2\times\SL_2$) and $\mu_4$ for odd $n$.
In the latter case $D/F$ is CM quadratic, so $\Gamma_F$ acts by inversion and $\mu_4^{\Gamma_F}=\mu_2$.

Prescribe the class compact modulo center at infinity and the trivial class at all finite places.
Since $[F:\Q]$ is even, the invariant sum is $[F:\Q]\cdot\mathrm{inv}_\R=0$.
This gives $G_i^c$ and the common-multiplier product $J^c\subset\prod_i G_i^c\times\prod_j T_j$.
At each real place $v$, Lemma~\ref{lem:compact-form-multiplier} and positivity of $N_{\C/\R}$ give
\begin{equation}\label{eq:compact-common-real-points}
  J^c(F_v)=\R_{>0}\times\prod_{i=1}^r G_i^{c,0}(F_v)\times\prod_{j=1}^s T_j^1(F_v),
\end{equation}
which is connected and compact modulo center.

\noindent\textup{(b)}\enspace If no $\xi$-cohomological $\sigma$ occurs with the prescribed finite part, take the sign to be $1$.
Otherwise fix $\sigma\in\Adisc(J)_\xi$ with $\sigma_f\simeq\pi_f$.
We compute its Euler sign from $\pi_f$ and $\xi$.

Recall that $J^0=\ker(\simil)=\prod_i G_i^0\times\prod_j T_j^1$.
Fix pinned global Whittaker data on $G_i^0$ as in \cite[\S\S3.2.2, 3.3]{TaibiInner}, preserved on even orthogonal factors by the pinned diagram involution $\vartheta$.
Use the unitarization $\sigma|\simil|^{W/2}$ of~\eqref{eq:parallel-unitarization}.
By Lemma~\ref{lem:common-discrete-restriction} the restriction has an irreducible discrete automorphic constituent
\[
  \sigma_0=\bigotimes_i\sigma_{0,i}\otimes\bigotimes_j\chi_j
  \quad\text{in}\quad L^2_{\disc}(J^0(F)\backslash J^0(\A_F)).
\]

\emph{The global parameters.} We use Arthur's multiplicity formula only on the quasi-split isometry factors $G_i^0$.
By \cite[Theorem 1.5.2]{ArthurBook}, $\sigma_{0,i}$ belongs to the global packet of
\[
  \psi_i=\boxplus_k\mu_{i,k}\tensor S_{d_{i,k}},\qquad d_{i,k}\geq1.
\]
The finite part $\pi_f$ determines this parameter.
Lemma~\ref{lem:spherical-derived-restriction}(a) fixes the standard Satake classes of the spherical constituents on the isometry groups almost everywhere.
Uniqueness of general linear isobaric support \cite[Theorem 4.4]{JS81} recovers the multiset of cuspidal twists.
On each unitary cuspidal line the largest real exponent determines the longest $\SL_2$-string.
Removing these strings successively recovers $\psi_i$.

\emph{Real places.} At each real place $v$, let $\kappa_{i,v}$ be the highest weight of $\xi_v^\vee$ on $G_i^0$.
The restricted infinitesimal character $\kappa_{i,v}+\rho_{G_i^0}$ has integral coordinates and pairs positively with every simple coroot, even if $\kappa_{i,v}$ lies on a wall.
In type $D_n$ the coordinates satisfy $h_1>\cdots>h_{n-1}>|h_n|$, so $h_j\pm h_k\ne0$ for $j\ne k$ even when $h_n=0$.

Each unitary self-dual cuspidal $\mu_{i,k}$ has generic unitary real component $\mu_{i,k,v}$ induced from one- and two-dimensional discrete-series twists $\delta|\det|^{s+it}$.
Here $\delta\in\{\sgn^\epsilon,D_a\}$ has coordinates in $\frac12\Z$, $t\in\R$, and $|s|<\frac12$ by the unitary bounds on $\GL_m(\R)$.
The shifts $(d_{i,k}-1)/2-j$ in $\mu_{i,k,v}\otimes S_{d_{i,k}}$ must give coordinates in $\Z$.
Taking imaginary and real parts gives
\[
  t=0,\qquad s\in\frac12\Z\cap(-\frac12,\frac12)=\{0\}.
\]
Thus every $\mu_{i,k,v}$ is tempered.

By \cite[Theorem 1.1]{AMR} and \cite[Theorem 4.0.1, Propositions 3.2.5--3.2.6]{TaibiInner}, $\psi_{i,v}$ is an Adams--Johnson parameter and its Arthur and Adams--Johnson packets agree, including their Whittaker pairings.
These results apply to all real-elliptic quasi-split $\Sp_{2n}$ and $\SO(p,q)$ with $p,q$ even.
Proposition~\ref{prop:real-infinitesimal-cohomology}(b) gives cohomology against the corresponding factor of $\xi_v$ for $\sigma_{0,i,v}$ and its $G_i(F_v)$-orbit in $\sigma_v$.

\emph{Finite places.} At each finite place $v$ the unitary generic component $\mu_{i,k,v}$ is an irreducible product of essentially square-integrable representations $\delta|\det|^s$ with $\delta$ unitary and $|s|<\frac12$.
Self-duality pairs the exponents $\pm s$ \cite[Theorem D]{Tadic86}, \cite[Theorem 9.7(b)]{Zelevinsky80}.
A Speh factor $u(\delta,m)$ with $m\geq2$ would give linked segments, contradicting Whittaker genericity.
Thus $\psi_{i,v}$ has the form~\eqref{eq:extended-local-parameter} with packet members $I(\tau_0)$ for $\tau_0\in\Pi_{\psi_{i,v}^b}$.

By Proposition~\ref{prop:finite-Arthur-sign}(1)--(3) the sign
\[
  a_{i,v}\coloneqq \langle s_{\psi_{i,v}},\sigma_{0,i,v}\rangle=\langle s_{\psi_{i,v}},I(\tau_0)\rangle
\]
depends, for fixed $\psi_i$, only on $\pi_v$ up to outer conjugacy in type $D$.
Indeed, any other constituent $\sigma'_{0,i,v}$ is $J(F_v)$-conjugate to $\sigma_{0,i,v}$.
The action on $G_i^0(F_v)$ factors through $G_i(F_v)$, so the proof of Proposition~\ref{prop:finite-Arthur-sign}(2) applies.

At almost every finite place $v$, $\sigma_{0,i,v}$ is $K_v$-spherical.
If $I(\tau_0)\in\Pi_{\psi_{i,v}}$ contains $\sigma_{0,i,v}$ as a subquotient, exactness of $K_v$-invariants and Lemma~\ref{lem:levi-spectral-support}(a) imply that $\tau_0\in\Pi_{\psi_{i,v}^b}$ is spherical.
Hence $a_{i,v}=\langle s_{\psi_{i,v}^b},\tau_0\rangle=1$.

\emph{The global sign.} The involution $\vartheta$ preserves the pinned global Whittaker datum, the $\vartheta$-orbit of $s_{\psi_i}$, and $q(L^*_{\psi_{i,v}})$.
Arthur's multiplicity formula \cite[Theorem 1.5.2]{ArthurBook} on $G_i^0$, applied to $\vartheta$-orbits in type $D$, gives
\begin{equation}\label{eq:common-factor-sign-product}
  \prod_{v\mid\infty}\langle s_{\psi_{i,v}},\sigma_{0,i,v}\rangle=\eps_{\psi_i}(s_{\psi_i})\prod_{v\nmid\infty}a_{i,v}^{-1}.
\end{equation}

At each real place $v$ the group $K_{J,v}^\dagger=\R_{>0}\times\prod_i K_{i,v}^0\times\prod_j T_j^1(F_v)$ is connected, and
\[
  \Lie J_v/\Lie K_{J,v}^\dagger=\bigoplus_i(\Lie G_{i,v}^0/\Lie K_{i,v}^0).
\]
The torus $T_j^1(F_v)$ contributes invariants in degree $0$.
All constituents of $\sigma_v|_{J^0(F_v)^0}$ are conjugate under $K_{J,v}$, hence have the same cohomological parity as in Lemma~\ref{lem:AJ-local-euler-sign}.

Cancel the common central character against $\xi_v$ and apply K\"unneth to the cochain complex over $v\mid\infty$ and the classical factors.
By Lemma~\ref{lem:AJ-local-euler-sign} the cohomology $H^\bullet(\Lie J_\C,K_J^\dagger;\sigma_\infty\otimes\xi)$ is concentrated in degrees of parity $\sum_{v\mid\infty}\sum_i (q(G_{i,v}^0)-q(L_{\sigma_{0,i,v}}))$.
Thus $\EP_\xi(\sigma_\infty)\ne0$.
By~\eqref{eq:common-factor-sign-product} its sign is
\[
  \epsilon(\pi_f,\xi)\coloneqq \prod_{i=1}^r\left((-1)^{\sum_{v\mid\infty}(q(G_{i,v}^0)+q(L^*_{\psi_{i,v}}))}\eps_{\psi_i}(s_{\psi_i})\prod_{v\nmid\infty}a_{i,v}^{-1}\right),
\]
which depends only on $\pi_f$ and $\xi$. This proves~\eqref{eq:nonregular-euler-nonzero}.

\noindent\textup{(c)}\enspace Apply Proposition~\ref{prop:stable-JL-positive}(a) with $T=\varnothing$ to $(H_1,H_2)=(J,J^c)$ and $(J^c,J)$.
On $J$ the required nonvanishing follows from~\eqref{eq:nonregular-euler-nonzero}.
On $J^c$, equation~\eqref{eq:compact-common-real-points} gives $K_{J^c}^\dagger=J^c(F\otimes_\Q\R)$, so
\[
  \EP_\xi(\tau_\infty)=\dim(\tau_\infty\otimes\xi)^{J^c(F\otimes_\Q\R)}\in\{0,1\}.
\]
Thus the coefficient of $\pi_f^c$ is strictly positive.
\end{proof}

Let $J$ be as in Proposition~\ref{prop:low-rank-compact-transfer} and $H$ a real-elliptic inner form, identified with $J$ as an inner twist at finite places outside a finite set $T$.

\begin{corollary}[Standard Galois representations on inner forms]\label{cor:inner-standard-good-places}
Assume $\xi$ is regular and $\std$-regular.
Every $\tau\in\Adisc(H)_\xi$ satisfying \textup{(ST)} admits the standard Galois representations of Proposition~\ref{prop:standard-good-places} for each factor.
They are unramified with matching Frobenius polynomials at every finite place $v\notin T\cup\Sigma_\ell$ where $J$ and $\tau$ are unramified, in particular outside $T\cup S_\tau$.
The same representations serve every $\tau'\in\Adisc(H)_{\xi,\omega_\tau}$ nearly equivalent to $\tau$.
They are unramified wherever $J$ and $\tau'$ are unramified outside $T\cup\Sigma_\ell$.
\end{corollary}
\begin{proof}
At each $v\in T$ choose a compact open level idempotent fixing a nonzero vector of $\tau_v$.
Average it against $\omega_{\tau,v}$ on a compact open central subgroup.
Unitary traces are then nonnegative and the trace on $\tau_v$ is positive.
Transfer from $H(F_v)$ to the principal datum $J(F_v)$ is unconditional.

Proposition~\ref{prop:stable-JL-positive}(b) gives a Jacquet--Langlands transfer $\tau^*\in\Adisc(J)_{\xi,\omega_\tau}$ outside $T$.
It lies in $\Acusp(J)_\xi$ by Corollary~\ref{cor:regular-common-generic}, so Proposition~\ref{prop:standard-good-places} gives the standard Galois representations of $\tau^*$.
Every $\tau'\in\Adisc(H)_{\xi,\omega_\tau}$ nearly equivalent to $\tau$ also satisfies \textup{(ST)}.
Applying the same argument to $\tau'$ gives the same representations by Chebotarev and Brauer--Nesbitt.
\end{proof}

For the next proposition assume $[F:\Q]$ even and allow arbitrary $\xi$.
Fix a finite set $S\supset S_\infty$ containing the ramification of $J$ and take hyperspecial level outside $S$.

\begin{proposition}[Ordinary transfer or a proper endoscopic source]\label{prop:ordinary-local-source-alternative}
For any $\pi\in\Adisc(J)_\xi$ (resp.\ $\Adisc(J^c)_\xi$) spherical outside $S$, at least one of the following holds.

\BCpart{i} There exists $\pi'\in\Adisc(J^c)_{\xi,\omega_\pi}$ (resp.\ $\Adisc(J)_{\xi,\omega_\pi}$) spherical outside $S$ with $c_v(\pi'^{\Lnorm})=c_v(\pi^{\Lnorm})$ for all $v\notin S$.

\BCpart{ii} There is a proper iterated ordinary block group $H$, real elliptic by Corollary~\ref{cor:nonregular-ordinary-sources}(a), with canonical embedding $\eta_0$ unramified outside $S$ (Propositions~\ref{prop:ordinary-clifford-inventory}, \ref{prop:block-coefficient-lattice}).

One can choose $z\in Z^1(W_F,Z(\widehat H))$ of finite order and $\sigma_0\in\Adisc(H)_{\xi_H}$ spherical outside $S$ such that $m_{\eta_0\circ t_z}$ has finite image, $\sigma_0\otimes\Omega_z^{-1}\in\Adisc(H)_{\xi_H}$ and
\[
  \eta_0(c_v(\sigma_0^{\Lnorm}))=c_v(\pi^{\Lnorm})\qquad(v\notin S).
\]
At $v\notin S$ where $z$ is unramified this value equals $(\eta_0\circ t_z)(c_v(\sigma_0^{\Lnorm}\otimes\Omega_z^{-1}))$.
\end{proposition}
\begin{proof}
\emph{Comparison of traces.} Identify the groups at every finite place.
Fix the central and infinitesimal characters of $\pi$ and a compact open level $K_{S_f}$ at $S_f\coloneqq S\smallsetminus S_\infty$ with $\pi_{S_f}^{K_{S_f}}\ne0$.
Use matching Euler--Poincar\'e functions at infinity (Lemma~\ref{lem:common-ep-matching}) and the same finite test functions on both groups.

Scale one identity in Proposition~\ref{prop:invariant-stabilization} by $\gamma_\infty\ne0$ to cancel the principal stable terms.
Expand the remaining stable terms recursively by Lemma~\ref{lem:complexity}, using canonical $L$-embeddings at every step (Proposition~\ref{prop:ordinary-clifford-inventory}).
Proposition~\ref{prop:actual-stable-localization}(a) gives
\begin{equation}\label{eq:ordinary-source-trace-identity}
  \Tr R^{J^c}_{\disc}(f^c)-\gamma_\infty\Tr R^J_{\disc}(f)=\sum_\alpha a_\alpha D_\alpha
\end{equation}
where $D_\alpha$ are transferred invariant distributions on proper iterated data.
With these choices all Weil cochains have finite image.

\emph{Isolating $\pi_f$.} At level $K_{S_f}\times K^S$ only finitely many $\xi$-cohomological representations occur on the two groups.
Among those with the prescribed spherical character outside $S$, separate $\pi_{S_f}$ by a bi-$K_{S_f}$-invariant function of trace $1$ on $\pi_{S_f}$ and zero on the other distinct characters.
This uses independence of characters of simple Hecke modules.

On the side containing $\pi$ the resulting spherical coefficient is nonzero by Proposition~\ref{prop:low-rank-compact-transfer}(b) for $J$ and by degree-zero cohomology for $J^c$.
Lemma~\ref{lem:nonzero-spherical-selection} outside $S$ gives either a nonzero term on the other inner form, proving~(i), or a proper term with the prescribed full spherical character.

\emph{The proper term.} Each step is unramified outside $S$ by Lemma~\ref{lem:spherical-transfer-unramified-place}(iii).
The Weil cochain $m_\eta$ of the composite $\eta$ has finite image.
Write $\eta=\eta_0\circ t_z$ by Proposition~\ref{prop:clifford-central-comparison}(a).
By the conjugation at the end of that proof we may take $z$ of finite order.

Corollary~\ref{cor:nonregular-ordinary-sources}(a) gives real ellipticity and excludes induction from proper Levi subgroups.
The shift $|\simil|^{a_J-a_H}$ of Proposition~\ref{prop:block-coefficient-lattice} puts the contributing representation in $\Adisc(H)_{\xi_H}$.
Denote this C-normalized representation by $\sigma$.
Corollary~\ref{cor:automorphic-central-good-places} gives the spherical assertion and Satake identities for $\sigma_0\coloneqq \sigma\otimes\Omega_z$.

Since $\Omega_z$ has finite order it is trivial on $H(F_\infty)^0$, which contains $K_{H_\R}^\dagger$ and $Z_H(F_\infty)$ by Proposition~\ref{prop:real-infinitesimal-cohomology}(b)--(c).
Thus $\sigma_0$ has the same cohomology and real central character.
For a general continuous reparametrization $\eta_0\circ t_{z'}$ we assert this coefficient only for the canonical source $\sigma_0$.
The unadjusted representation has real component $\sigma_{0,\infty}\otimes\Omega_{z',\infty}^{-1}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:BC-JL}]
Part~(i) follows from Proposition~\ref{prop:low-rank-compact-transfer}(a) and~(c).
For~(ii) apply Proposition~\ref{prop:stable-JL-positive}(b).
If $H_2$ is quasi-split, use level idempotents at $T$ averaged against the central character as in Corollary~\ref{cor:inner-standard-good-places}.
If $H_1$ is quasi-split and $\tau_{1,T}$ is supercuspidal, use Proposition~\ref{prop:cuspidal-local}.
\end{proof}

\subsection{Packet source selection at prescribed good places}\label{ss:packet-selection}
Let $G_0$ be a quasi-split symplectic or even special orthogonal group, or a product of such groups as in \cite[(2.2)]{XuGlobal}.
Write $\widetilde G_0$ for its connected similitude group, namely $\GSp_{2n}$, $\GSO_{2n}^{D/F}$, or their common-multiplier product.
Let $\Sigma_0$ be generated by the pinned outer involutions $\vartheta$ on the even orthogonal factors.

Although the titles of \cite{Xu-GSpGSO,XuArthurLocal,XuGlobal} refer to $\GO(2n)$, the connected group in \cite[(2.1)--(2.2)]{XuGlobal} is $\GSO_{2n}^{D/F}$, with dual $\GSpin_{2n}(\C)$.
The group $\GO_{2n}^{D/F}=\GSO_{2n}^{D/F}\rtimes\langle\vartheta\rangle$ acts on representations of $\GSO_{2n}^{D/F}$ through $\Sigma_0$.

\emph{Rank-one factors.}
On a factor $\GSO_2^{D/F}=\Res_{D/F}\Gm$ the involution $\vartheta$ is Galois conjugation, which fixes $\diag(\Gm)$ but not all of $Z_{\widetilde G_0}$.
We therefore read the trivial action on the center in \cite[\S2, (2.2)]{XuGlobal} as trivial action on $\diag(\Gm)$, and take central characters of $\Sigma_0$-orbit packets on $\diag(\A_F^\times)$.
If some factor is not of this form, dividing by its scalar coordinate gives $Z_{\widetilde G_0}(\A_F)=\diag(\A_F^\times)Z_{G_0}(\A_F)$, so \cite[\S3]{XuGlobal} applies with $\widetilde Z=\diag(\Gm)$.
If all factors have rank one, $\widetilde G_0$ is a torus and a global packet is the place-by-place $\Sigma_0$-orbit of an automorphic character.

The local packets $\overline\Pi_{\widetilde\phi_v}$ consist of $\Sigma_0$-orbits of representations of $\widetilde G_0(F_v)$, written $[\pi_v]\coloneqq \{\pi_v,\pi_v^\vartheta\}$ for a single orthogonal involution.

A \emph{global similitude packet} lifting $\phi$ is a restricted tensor product $\overline\Pi_{\widetilde\phi}\coloneqq \bigotimes'_v\overline\Pi_{\widetilde\phi_v}$ \cite[\S1, \S2.1, Theorem 4.1]{XuGlobal}.
An element $[\pi]\coloneqq ([\pi_v])_v$ occurs discretely if some $\bigotimes'_v\pi'_v$ with $\pi'_v\in[\pi_v]$ occurs discretely on $\widetilde G_0(\A_F)$.

Following Arthur for even orthogonal groups, take $\Sigma_0$-orbits separately at each place.
Rational conjugation by $\vartheta\in\GO_{2n}^{D/F}(F)$ acts diagonally at all places.
The $\Gal(E/F)$-invariance in Theorem~\ref{thm:BC-base-change} comes from the $\theta$-twisted discrete trace on $J(\A_E)$ in Proposition~\ref{prop:cyclic-nonregular-base-change}(iv).

As in \cite[\S\S2--4]{XuGlobal}, let $\overline\Phi(G_0)$ denote the set of $\Sigma_0$-orbits of generic global parameters.
A simple orthogonal summand of $\phi\in\overline\Phi(G_0)$ is \emph{of GL-type} if it has even dimension and factors locally everywhere through general linear Levi $L$-subgroups \cite[Definition 4.4]{XuGlobal}.

For $\phi\in\overline\Phi(G_0)$ write $\phi=\phi_o\boxplus\phi_b$, where $\phi_b$ is the sum of these summands.
Let $G_b$ be the classical group for $\phi_b$.
Fix a semisimple $s\in(S_{\phi_o}\times Z(\widehat G_b))/Z(\widehat G_0)^{\Gamma_F}$ and an endoscopic factorization $(G'_0,\phi')\to(\phi,s)$ with Arthur's standard classical $L$-embedding $\eta_{\mathrm{cl}}:{}^LG'_0\to{}^LG_0$.

Take $\widetilde G'_0\in\cE(\widetilde G_0,\omega_{\mathfrak e})$ and a lift $\widetilde\eta:{}^L\widetilde G'_0\to{}^L\widetilde G_0$ as in \cite[(2.10)]{XuGlobal}.
We take $\theta=1$ and allow $\omega_{\mathfrak e}\ne1$.
Write $\operatorname{Tran}_{\widetilde\eta}$ for endoscopic character transfer on restricted tensor products, normalized as in \cite[\S2.1, \S4]{XuGlobal}.

\begin{theorem}[Global packet transfer {\cite[Theorem 4.5]{XuGlobal}}]\label{thm:xu-global-packet-transfer}
One can simultaneously lift $\phi'$ and $\phi$ to global similitude packets $\overline\Pi_{\widetilde\phi'}$ and $\overline\Pi_{\widetilde\phi}$ satisfying
\begin{equation}\label{eq:xu-global-packet-transfer}
  \operatorname{Tran}_{\widetilde\eta}\overline\Pi_{\widetilde\phi'}=\overline\Pi_{\widetilde\phi}
\end{equation}
with $\Sigma_0$-orbits taken place by place on even orthogonal factors.
\end{theorem}

At fixed central character the available multiplier twists belong to
\[
  \Hom(\widetilde G_0(\A_F)/\widetilde G_0(F)Z_{\widetilde G_0}(\A_F)G_0(\A_F),\C^\times)
\]
by \cite[Theorem 4.1]{XuGlobal}.

\begin{lemma}[Excluding GL-type blocks]\label{lem:regular-no-gl-type}
If the standard representation of $\phi_y$ is a multiplicity-free sum of self-dual irreducibles at some real place $y$, then $\phi_b=0$.
The hypothesis holds for a discrete-series parameter $\phi_y$ with $\std$-regular algebraic infinitesimal character.
In type $C_n$ it holds for any algebraic cohomological infinitesimal character of a generic discrete global parameter.
\end{lemma}
\begin{proof}
At $y$ a summand of GL-type has the form $\bigoplus_a(U_a\oplus U_a^\vee)$.
Each irreducible constituent of $U_a$ is self-dual, so it also occurs in $U_a^\vee$, contradicting multiplicity one.

For a $\std$-regular discrete-series parameter $\phi_y$, the two-dimensional constituents $\Ind_{W_\C}^{W_\R}(z/|z|)^k$ have distinct $k>0$.
Each character in $\{1,\sgn\}$ occurs at most once.
These constituents are pairwise distinct and self-dual.

In type $C_n$, temperedness at $y$ follows from the argument with exponents in Proposition~\ref{prop:low-rank-compact-transfer}(b).
The standard weights $0,\pm h_1,\ldots,\pm h_n$ are distinct.
The nonzero pairs give distinct self-dual two-dimensional representations, and the remaining line is trivial or the sign character.
\end{proof}

Let $G$ be quasi-split $\GSp_{2n}$ ($n\geq1$) or $\GSO_{2n}^{D/F}$ ($n\geq2$) over a totally real field $F$.
Let $\phi\in\overline\Phi(G^0)$ be a generic discrete global parameter with $\phi_b=0$.
By Lemma~\ref{lem:regular-no-gl-type} this holds if $\phi_y$ is a multiplicity-free sum of self-dual irreducibles at some real place $y$.

Fix an elliptic endoscopic factorization $(H^0,\phi_H^{\mathrm{cl}})\to(\phi,s)$ on $G^0$ with Arthur's standard classical embedding $\eta_{\mathrm{cl}}:{}^LH^0\to{}^LG^0$.
Thus $\eta_{\mathrm{cl}}\circ\phi_H^{\mathrm{cl}}=\phi$ and $\phi_H^{\mathrm{cl}}$ is discrete.
Assume the even orthogonal factors of rank $b\geq1$ in the common-multiplier lift $H\in\cE(G,\omega_{\mathfrak e})$ satisfy~\eqref{eq:real-discriminant} at all $y\mid\infty$.

Write $V=V_1\perp V_2$ and $\phi=\phi_1\boxplus\phi_2$ for the corresponding decompositions, placing the odd block $V_2$ last in type $C_n$.
The canonical embedding $\eta_0:{}^LH\to{}^LG$ of Proposition~\ref{prop:clifford-central-comparison} lifts $\eta_{0,\mathrm{cl}}:{}^LH^0\to{}^LG^0$.

For each even block $V_i$ of discriminant $\delta_i$ put $e_i(w)\coloneqq (1-\delta_i(w))/2$.
Put $(\delta_*,e_*)\coloneqq (\delta_2,e_2)$ in type $D_n$ and $(\delta_*,e_*)\coloneqq (\delta_1,e_1)$ in type $C_n$.
Define
\[
  \bar z_{\mathrm{cl}}(w)\coloneqq (\delta_*(w)I_{V_1},I_{V_2})\in Z(\widehat{H^0}),\qquad
  \phi_H\coloneqq t_{\bar z_{\mathrm{cl}}}(\phi_H^{\mathrm{cl}}).
\]
Since $\dim V_1$ is even and $\delta_*$ is a discriminant character, $\bar z_{\mathrm{cl}}$ is a central cocycle of order dividing $2$, unramified wherever $H$ is.

Choose a unitary lift $\eta_X:{}^LH\to{}^LG$ of $\eta_{\mathrm{cl}}$ as in Xu's construction.
By Theorem~\ref{thm:xu-global-packet-transfer} choose global similitude packets $\cP_H^X,\cP_G$ lifting $\phi_H^{\mathrm{cl}},\phi$ with $\operatorname{Tran}_{\eta_X}\cP_H^X=\cP_G$.

\begin{lemma}[Changing the classical $L$-embedding by a central sign cocycle]\label{lem:classical-embedding-sign-shift}\leavevmode\par\nobreak
\BCpart{a} We have
\[
  \eta_{\mathrm{cl}}=\eta_{0,\mathrm{cl}}\circ t_{\bar z_{\mathrm{cl}}},\qquad
  \phi_H\in\overline\Phi(H^0),\qquad
  \eta_{0,\mathrm{cl}}\circ\phi_H=\phi.
\]

\BCpart{b} There exist an $F$-automorphism $\alpha$ of $H$ trivial on $H^0$ and a continuous cocycle $z_0\in Z^1(W_F,Z(\widehat H))$ lifting $\bar z_{\mathrm{cl}}$ such that $[z_0]$ is $\Sigma_{0,H}$-invariant and
\[
  \eta_X=(\eta_0\circ\widehat\alpha)\circ t_{z_0}.
\]
Then $(\cP_H^X\otimes\Omega_{z_0})\circ\alpha$ is a global similitude packet lifting $\phi_H$ with the original $\Sigma_{0,H}$-orbits, and
\[
 \operatorname{Tran}_{\eta_0}\bigl((\cP_H^X\otimes\Omega_{z_0})\circ\alpha\bigr)=\cP_G.
\]
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace Use $P_i\in\GSpin(V_i)$, $\eps_i\in C^1(V_i)$, $\widetilde\eps_i$ and $u_V\in C^1(V)$ as in Proposition~\ref{prop:clifford-central-comparison}.
Put $r_i\coloneqq \pr(\eps_i)\in\OO(V_i)\smallsetminus\SO(V_i)$ for each even block.
Then $\pr(P_i)=-I_{V_i}$.

In type $D_n$ we have $\delta_1\delta_2=\delta_{D/F}$.
Under $\pr$, the elements $\widetilde\eps_1=\eps_1$ and $\widetilde\eps_2=P_1\eps_2$ project to $(r_1,I_{V_2})$ and $(-I_{V_1},r_2)$.
In type $C_n$, $V_1$ is even of discriminant $\delta_1$ and $V_2$ is odd.
The even element $u_V\eps_1\in\GSpin(V)$ acts on $V_1\perp V_2$ by $(-r_1,-I_{V_2})$.

The two actions on $V$ are as follows.
\[
\begin{array}{c|cc}
 &\eta_{0,\mathrm{cl}}(1,w)&\eta_{\mathrm{cl}}(1,w)\\ \hline
 D_n & (\delta_2(w)r_1^{e_1(w)},r_2^{e_2(w)}) & (r_1^{e_1(w)},r_2^{e_2(w)})\\
 C_n & (\delta_1(w)r_1^{e_1(w)},\delta_1(w)I_{V_2}) & (r_1^{e_1(w)},\delta_1(w)I_{V_2})
\end{array}
\]
Their ratio is $\bar z_{\mathrm{cl}}(w)$, giving the asserted relation between the embeddings.

In type $C_n$, $\det\phi_1=\delta_1$ and $\det\phi=1$ imply $\det\phi_2=\delta_1$, so $\phi_H^{\mathrm{cl}}=\phi_1\times(\phi_2\otimes\delta_1)$.
In type $D_n$ we have $\phi_H^{\mathrm{cl}}=\phi_1\times\phi_2$.
Twisting the first block by $\delta_*$ preserves its determinant because $\dim V_1$ is even, and preserves cuspidality, distinctness and orthogonality of its simple summands.
Hence $\phi_H\in\overline\Phi(H^0)$, and $\bar z_{\mathrm{cl}}^2=1$ gives $\eta_{0,\mathrm{cl}}\circ\phi_H=\phi$.

\noindent\textup{(b)}\enspace \emph{Factorization.} For $Y=H,G$ let $q_Y:\widehat Y\to\widehat{Y^0}$ be the projection and $i_Y\coloneqq \simil_Y^\vee:\C^\times\to\ker q_Y$ the scalar inclusion.
The restrictions of $\eta_X,\eta_0$ identify $\widehat H$ with the same inverse image $q_G^{-1}(\eta_{\mathrm{cl}}(\widehat{H^0}))$ and agree after projection.
Thus $\widehat\alpha\coloneqq (\eta_0|_{\widehat H})^{-1}\eta_X|_{\widehat H}$ fixes the pinning and satisfies $q_H\widehat\alpha=q_H$.
By~(a),
\[
 r(w)\coloneqq \eta_X(1,w)\eta_0(1,w)^{-1}
 \in\eta_0\bigl(i_H(\C^\times)[P_1^{e_*(w)},1]\bigr)\subset Z(\eta_0(\widehat H)).
\]
The two Weil actions on the common image therefore agree.
Hence $\widehat\alpha$ is $W_F$-equivariant and dual to an $F$-automorphism $\alpha$ trivial on $H^0$.
The ratio defines a central cocycle
\[
  z_0(w)\coloneqq (\eta_X|_{\widehat H})^{-1}r(w)=i_H(c(w))[P_1^{e_*(w)},1]
\]
for a continuous scalar cochain $c$. In particular,
\[
  \eta_X=(\eta_0\circ\widehat\alpha)\circ t_{z_0},\qquad f^{\eta_X}=\Omega_{z_0,v}\cdot f^{\eta_0\circ\widehat\alpha}
\]
for compatible transfer representatives at each place $v$ by Lemma~\ref{lem:central-transfer-character}.

\emph{Transport.} The second diagram involution, when present, fixes $z_0$. Since $\vartheta_1(P_1)=-P_1$ we have
\[
 \vartheta_1(z_0(w))z_0(w)^{-1}=i_H(\delta_*(w))=w(P_*)P_*^{-1},
\]
where $P_*\coloneqq [P_1,1]$ in type $C$ and $P_*\coloneqq [1,P_2]$ in type $D$ (or $1$ if $V_2=0$).
Thus $[z_0]$ and $\Omega_{z_0}$ are $\Sigma_{0,H}$-invariant.

Transporting norm correspondences and transfer factors along $\alpha$ gives $f^{\eta_0\circ\widehat\alpha}=f^{\eta_0}\circ\alpha^{-1}$.
Hence
\[
  \operatorname{Tran}_{\eta_X}(\cP)=\operatorname{Tran}_{\eta_0}\bigl((\cP\otimes\Omega_{z_0})\circ\alpha\bigr).
\]
Since $H$ is generated by $H^0$ and $Z_H$ and $\alpha|_{H^0}=\Id$, we have $\alpha(g)=g\,\mu(\simil_H(g))$ for an $F$-morphism $\mu:\Gm\to Z_H$.
By~\eqref{eq:real-discriminant} the norm-one torus of each rank-one orthogonal factor is anisotropic.
Thus the image lies in the maximal $F$-split central torus $\diag(\Gm)\subset Z_H^{\Sigma_{0,H}}$.

All members of $\cP_H^X$ have the same central character $\zeta$ on $\diag(\Gm)$ \cite[Theorem 4.1]{XuGlobal}.
Composing $\cP_H^X\otimes\Omega_{z_0}$ with $\alpha$ therefore acts by the $\Sigma_{0,H}$-invariant multiplier twist
\[
  \chi_\alpha\coloneqq (\zeta\cdot\Omega_{z_0}|_{\diag(\Gm)})\circ\mu\circ\simil_H.
\]

\emph{Twisting the packets.} Since $|c|$ is a character, dividing the scalar cochain by $|c|$ allows unitary lifts in~\eqref{eq:xu-global-packet-transfer}.
For bounded parameters at finite places, \cite[Theorem 8.12(1) and the product construction following it]{XuGlobal} identifies the twist of a refined packet by a dual central cocycle with the packet for the twisted parameter.
Our cocycle projects to $\bar z_{\mathrm{cl}}$ on the isometry dual group, since $\chi_\alpha$ projects trivially.

For products, represent $z_0$ by $c(w)P_1^{e_*(w)}$ on the first block and $1$ on the second.
The first block satisfies the cocycle equation since its scalars inject into the common quotient.
For rank-one toric blocks use the correspondence for tori.

At real places use the archimedean correspondence \cite[Remark 4.7(3)]{Xu-GSpGSO}, \cite[\S8.4]{XuGlobal}.
For the remaining unitary parameters apply \cite[Remark 4.7(4)]{Xu-GSpGSO}, \cite[\S2.2, (2.16)]{XuGlobal} and use that normalized induction commutes with twisting.

Thus the translated local packets lift $\phi_{H,v}$ with the same convention for outer orbits.
Their restricted product still contains an automorphic representative because $\Omega_{z_0}$ is automorphic and $\alpha$ is defined over $F$.
This gives the global packet by \cite[Theorem 4.1(1)]{XuGlobal}.
The transfer identity above proves~(b).
\end{proof}

In the setting of Lemma~\ref{lem:classical-embedding-sign-shift}, let $\pi$ be an essentially unitary discrete automorphic representation of $G(\A_F)$ whose restriction to $G^0$ belongs to $\phi$.
For any finite-order $z\in Z^1(W_F,Z(\widehat H))$ put $\eta\coloneqq \eta_0\circ t_z$.
For a representation $\sigma_0$ of $H(\A_F)$ write $\sigma\coloneqq \sigma_0\otimes\Omega_z^{-1}$.

\begin{proposition}[Exact source selection in a quasi-split packet]\label{prop:regular-packet-source-selection}\leavevmode\par\nobreak
\BCpart{a} There is a discrete automorphic representation $\sigma_0$ of $H(\A_F)$ whose local $\Sigma_{0,H}$-orbit packets transfer under $\eta_0$ to the $\Sigma_{0,G}$-orbit packets of $\pi$.
Wherever $G$, $H$, $\eta_0$ and $\pi_v$ are unramified, $\sigma_0$ is spherical and $\eta_0(c_v(\sigma_0))=c_v(\pi)$.

For a block datum $(H,\eta_0)$, if $G$ and $\pi$ are unramified at a finite place $v$, so are $H$ and $\eta_0$.
Thus $\sigma_0$ is spherical there.

\BCpart{b} For every finite-order $z$ as above, $\sigma$ is discrete on $H(\A_F)$.
It is spherical and satisfies $\eta(c_v(\sigma))=c_v(\pi)$ wherever $G$, $H$, $\eta_0$, $z$ and $\pi_v$ are unramified.
For a block datum it suffices that $G$, $\pi$ and $z$ be unramified.
When $[z]$ is not $\Sigma_{0,H}$-invariant, $\eta$-transfer intertwines the action
\[
  \vartheta\mapsto\Omega_{\vartheta(z)z^{-1}}\otimes(\cdot)^\vartheta.
\]

\BCpart{c} When $\pi\in\Adisc(G)_\xi$, we have $\sigma_0^{\Cnorm},\sigma^{\Cnorm}\in\Adisc(H)_{\xi_H}$ (Proposition~\ref{prop:block-coefficient-lattice}). At the unramified places of~\textup{(b)},
\begin{equation}\label{eq:regular-packet-source-selection}
  \eta(c_v(\sigma^{\Lnorm}))=\eta_0(c_v(\sigma_0^{\Lnorm}))=c_v(\pi^{\Lnorm}).
\end{equation}
\end{proposition}
\begin{proof}
\emph{Choosing the global packets.} Undo the common real power of $|\simil|$ to work in unitary normalization.
Since $\phi_b=0$, Theorem~\ref{thm:xu-global-packet-transfer} and Lemma~\ref{lem:classical-embedding-sign-shift} give global similitude packets $\cP_H$ and $\cP_G$ lifting $\phi_H$ and $\phi$ with $\operatorname{Tran}_{\eta_0}\cP_H=\cP_G$.
For common-multiplier lifts of products see \cite[(2.2), (2.10)]{XuGlobal}.

By \cite[Theorem 4.1]{XuGlobal} the translate containing $[\pi]$ has the form $\cP_G\otimes(\chi\circ\simil_G)$ for a Hecke character $\chi$ of $\A_F^\times/F^\times$.
Indeed, apply uniqueness up to characters trivial on $G(F)G^0(\A_F)$, then the multiplicity formula at fixed central character.
Such characters factor through the multiplier image.

For a nonsplit even orthogonal factor the Hasse norm theorem embeds the idelic norm group modulo rational norms in the idele class group.
The image is closed of finite index, so its characters extend.

In the quotient of Lemma~\ref{lem:dual-common}, a scalar $z$ in any one factor represents $\simil_H^\vee(z)$.
Its image in the Clifford algebra is $z\,1_C$, so $\eta_0\circ\simil_H^\vee=\simil_G^\vee$.
Matching elements of $H(F_v)$ and $G(F_v)$ have equal multipliers, so $(\chi_v\circ\simil_H)f^H$ is an $\eta_0$-transfer of $(\chi_v\circ\simil_G)f$.
Hence
\[
  \operatorname{Tran}_{\eta_0}\bigl(\cP_H\otimes(\chi\circ\simil_H)\bigr)=\cP_G\otimes(\chi\circ\simil_G).
\]
\emph{Local choices.} Use this translate on both sides.
Normalize the packet pairings by the Whittaker datum attached to the fixed global pinnings and a nontrivial character $\psi_F$ of $\A_F/F$ with even conductor exponent at every finite place.
Such a $\psi_F$ exists since the ideal class of the different of $F$ is a square \cite[Theorem 176]{Hecke}.
At a finite place $v$ where $H$ is unramified, the local datum is conjugate under $2\rho_H^\vee(F_v^\times)$ to one that is unramified for $K_{H,v}$, as required for \cite[Proposition 4.4(3)]{Xu-GSpGSO} below. The same holds for $G$.
Each resulting packet $\widetilde\Pi_{H,v}$ contains a $\Sigma_{0,H}$-orbit with trivial pairing on $\cS_{\widetilde\phi_{H,v}}$.

For a bounded parameter take the generic classical member for the fixed Whittaker datum.
Its pairing is trivial.
The refined packet is a section over the similitude orbits of the classical packet, with pairing given by restriction \cite[Proposition 4.4 and Theorem 4.6]{Xu-GSpGSO}, \cite[\S2.1, (2.7)--(2.9)]{XuGlobal}.
For $\phi_{H,v}\in\overline\Phi^+_{\mathrm{unit}}$ use the bijection by normalized induction and the identification of component groups in \cite[\S2.2, (2.16)]{XuGlobal}.

\emph{Spherical members.} Let $v$ be a finite place where $G$, $H$, $\eta_0$ and $\pi_v$ are unramified.
For tori the claim follows by functoriality.
By~\eqref{eq:block-coefficient-character}, $\omega_{\mathfrak e,v}$ is an unramified quadratic character composed with $\simil_G$, hence trivial on $Z_G(F_v)$ and $K_v\subset G(F_v)$.
At $v$ Xu's local twisted endoscopic character relation \cite[Theorem 4.6(3), Remark 4.7(4)]{Xu-GSpGSO}, \cite[\S2.1 (following (2.10)) and \S2.2 (following (2.16))]{XuGlobal} gives
\[
  f^{\eta_0}(\widetilde\phi_{H,v})=\sum_{[\pi'_v]\in\widetilde\Pi_{G,v}}\Tr\bigl(\pi'_v(f)\circ A_{\pi'_v}(s_v,\omega_{\mathfrak e,v})\bigr),
\]
where $f^{\eta_0}(\widetilde\phi_{H,v})$ is the stable character of $\widetilde\Pi_{H,v}$.
Xu's normalized intertwiner $A_{\pi'_v}(s_v,\omega_{\mathfrak e,v}):\pi'_v\isomto\pi'_v\otimes\omega_{\mathfrak e,v}$ incorporates the $(G,\omega_{\mathfrak e,v})$-endoscopic pairing at $s_v$.

Test this identity on $f\in\cH_{K_v}^{\Sigma_{0,G}}$.
A spherical orbit in a refined packet is unique and has trivial pairing.
Indeed, \cite[Proposition 4.4(3)]{Xu-GSpGSO} gives triviality and injectivity modulo twists.
The section property of \cite[Theorem 4.6 and Remark 4.7(4)]{Xu-GSpGSO} removes the twists.

Thus only $[\pi_v]$ contributes on the right.
Since $\omega_{\mathfrak e,v}|_{K_v}=1$, the invertible intertwiner acts on $\pi_v^{K_v}$ by a scalar $d_v\ne0$, giving $d_v\widehat f(c_v(\pi_v))$.

On the left use $b_{\eta_0}(f)*1_{K_{H,v}}$ up to a fixed nonzero scalar by Lemma~\ref{lem:spherical-transfer-unramified-place}(ii).
Testing at the unit gives a spherical orbit $[\sigma_{0,v}]$ in $\widetilde\Pi_{H,v}$.
As above it is unique with trivial pairing.
Divide by the identity at the unit and vary $f$ to obtain
\[
 \widehat f(\eta_0(c_v(\sigma_{0,v})))=\widehat f(c_v(\pi_v)).
\]
The invariant spherical algebra separates finite $\Sigma_{0,G}$-orbits by interpolation and averaging.
The pinned involutions preserve $K_{H,v}$ and act through $\Sigma_{0,G}\ltimes\Int(\widehat G)$ under $\eta_0$ by Proposition~\ref{prop:clifford-central-comparison}(b).
Thus every representative is spherical and gives the required target orbit, a single Satake class in type $C_n$.

Choosing spherical members at good places and members with trivial pairing elsewhere gives trivial global pairing.
By \cite[Theorem 4.1(2)]{XuGlobal} the restricted product of local orbits has a discrete automorphic representative $\sigma_0$.

If $G$ and $\pi_v$ are unramified, so is $\phi_v$.
Restrict $\eta_{\mathrm{cl}}\phi_{H,v}^{\mathrm{cl}}=\phi_v$ to inertia.
The determinant on each even block is trivial there, so all block discriminants and hence $H,\eta_0$ are unramified.
Restoring the common real multiplier twist proves~(a).

For~(b), twists by $\Omega_z^{-1}$ preserve discreteness, and Lemma~\ref{lem:dual-central-character}(1) gives the Satake identity.
Conjugating the usual $\vartheta$-action by this twist gives $\Omega_{\vartheta(z)z^{-1}}\otimes(\cdot)^\vartheta$.

For~(c) the local character identity at infinity matches infinitesimal characters under $\eta_0$ up to the indicated outer orbits.
Proposition~\ref{prop:block-coefficient-lattice} gives the shift $|\simil|^{a_G-a_H}$ and Proposition~\ref{prop:real-infinitesimal-cohomology}(c) gives the cohomology of $\sigma_0^{\Cnorm}$.
The finite-order character $\Omega_z$ is trivial on $H(F_\infty)^0$, which contains $K_{H_\R}^\dagger$ and $Z_H(F_\infty)$.
Thus $\sigma^{\Cnorm}$ has the same cohomology.
Multiplying by the common L-normalizing scalar gives~\eqref{eq:regular-packet-source-selection}.
\end{proof}

Let $J$ and $\pi\in\Acusp(J)_\xi$ be as in Corollary~\ref{cor:regular-common-generic}, with $\xi$ regular and $\std$-regular.

\begin{proposition}[Spherical source selection at prescribed good places]\label{prop:finite-place-source-repair}
If $\pi$ fails ordinary \textup{(ST)}, there is a proper real-elliptic ordinary block group $H$ with canonical embedding $\eta_0$, both unramified outside $S_\pi$, with the following property.

For each finite $T$ disjoint from $S_\pi$ there is a $\sigma_T\in\Acusp(H)_{\xi_H}$ spherical at $T$ with
\[
  \eta_0(c_v(\sigma_T^{\Lnorm}))=c_v(\pi^{\Lnorm})\qquad(v\in T\text{ and at almost every finite }v).
\]
If $T$ is a union of rational fibers, then $T\cap S_{\sigma_T}=\varnothing$.
\end{proposition}
\begin{proof}
\emph{The first proper datum.} Write $\widetilde J\coloneqq \prod_i G_i\times\prod_j\Res_{D'_j/F}\Gm$ for the ambient product and $\phi_i$ for the discrete generic parameters of the classical factors as in Corollary~\ref{cor:regular-common-generic}.
Choose a proper spectral source witnessing failure of \textup{(ST)}.

Absorb the central cocycle into the representation, including the archimedean twist, as in Definition~\ref{def:spectral-stability}.
Proposition~\ref{prop:cohomological-no-unitary-levi}(b) and Corollary~\ref{cor:nonregular-ordinary-sources} exclude induction from a proper Levi subgroup and give a cuspidal source on the terminal block group, cohomological in C-normalization for a regular coefficient.

The first proper group $H$ gives at most two blocks in each $G_i$.
Group the terminal summands accordingly.
By the standard comparison at the end of \S\ref{ss:standard-galois} each block is a sum of distinct self-dual orthogonal cuspidal summands, with determinant prescribed by its Weil action.
Undoing the signs in the classical embedding gives the discrete endoscopic factorization for this step.
Quadratic scalar twists preserve the determinants of even blocks.

At a real place the standard parameter is multiplicity free, with one line in type $C$ and none in type $D$.
An even block of rank $m$ thus consists of $m$ two-dimensional orthogonal summands of determinant $\sgn$.
Lemma~\ref{lem:real-discriminant} gives real ellipticity.

At every place $v\notin S_\pi$, $\phi_{i,v}$ is unramified by Proposition~\ref{prop:product-good-extension}(a).
The same determinant argument on inertia gives unramified $H$ and $\eta_0$.
In particular, $H$ is independent of $T$.

\emph{Choice of packets at $T$.} Let $H_i$ be the common-multiplier group of the blocks of $H$ inside $G_i$, with $H_i=G_i$ for an unchanged factor.
Put $\widetilde H\coloneqq \prod_i H_i\times\prod_j\Res_{D'_j/F}\Gm$.
The canonical embeddings $\eta_{i,0}:{}^LH_i\to{}^LG_i$ and dual central quotients $q_J:{}^L\widetilde J\to{}^LJ$, $q_H:{}^L\widetilde H\to{}^LH$ satisfy
\[
  \eta_0\circ q_H=q_J\circ\Bigl(\prod_i\eta_{i,0}\times\Id\Bigr).
\]
By Proposition~\ref{prop:product-good-extension}(b) we may extend $\pi^u\coloneqq \pi|\simil|^{W/2}$ to a cuspidal $\widetilde\pi=\tensor_i\pi_i\tensor\tensor_j\chi_j$ spherical throughout $T$.
Put $\Sigma_i\coloneqq \pi_i$ for each unchanged factor.

For each factor splitting into two blocks, Lemma~\ref{lem:regular-no-gl-type} gives $\phi_{i,b}=0$.
Thus Proposition~\ref{prop:regular-packet-source-selection}(a) applies to $(\pi_i,\eta_{i,0})$.
The individual coefficient characters may be nontrivial, but their product on $J$ is trivial.
We obtain discrete $\Sigma_i$ on $H_i$, spherical throughout $T$, with $\eta_{i,0}(c_v(\Sigma_i))=c_v(\pi_i)$ there and almost everywhere.

The discrete real parameters on the blocks give tempered real derived components.
Thus the representations are cuspidal by \cite[Theorem 4.3]{WallachCuspidal}.
The argument uses unitary packets and requires no global algebraic coefficient for the individual $\pi_i$ (cf.\ Remark~\ref{rem:failure-factorwise-parity}).
Set $\Sigma\coloneqq \tensor_i\Sigma_i\tensor\tensor_j\chi_j$.

\emph{Restriction to the common multiplier.} Lemma~\ref{lem:spherical-derived-restriction}(b) gives a cuspidal constituent $\sigma_T^u$ on $H$ spherical throughout $T$.
For every $v\in T$ and almost everywhere, Lemma~\ref{lem:spherical-derived-restriction}(a) and Proposition~\ref{prop:product-satake} give
\[
  \eta_0(c_v(\sigma_T^u))=\eta_0 q_H(c_v(\Sigma))=q_J\bigl((\eta_{i,0}(c_v(\Sigma_i)))_i,(c_v(\chi_j))_j\bigr)=c_v(\pi^u).
\]
At infinity the same quotient identifies the transferred infinitesimal characters.
Passing to the common multiplier restricts the central differentials and retains the derived characters.
Set $\sigma_T\coloneqq \sigma_T^u|\simil|^{-W/2+a_J-a_H}$.
Propositions~\ref{prop:block-coefficient-lattice} and~\ref{prop:real-infinitesimal-cohomology}(c) give $\xi_H$-cohomology for the transferred weight.

Both L-normalizations now use the exponent $-W/2+a_J$.
If $T$ is a union of rational fibers, the defining conditions hold throughout each fiber, so $T\cap S_{\sigma_T}=\varnothing$.
\end{proof}

\section{Cyclic base change: twisted data, positive transfer, and auxiliary descent}\label{s:cyclic-bc}
Let $E/F$ be cyclic of prime degree $d$, with $F$ and $E$ totally real.
Choose a generator $\theta$ of $\Gal(E/F)$.
Let $J$ be a quasi-split common-multiplier group with classical factors $\GSp_{2n_i}$, $n_i\geq1$, and $\GSO_{2n_i}^{D_i/F}$, $n_i\geq2$, and with $s_{\mathrm{CM}}\in\{0,1\}$ CM norm tori $\Res_{D/F}\Gm$.
Put $R\coloneqq \Res_{E/F}J_E$.

For $w\in W_F$ write $w|_E=\theta^{\epsilon(w)}$ with $0\leq\epsilon(w)<d$.
Let $\rho_w$ denote the pinned action on $\widehat J$.
On $\widehat R=\widehat J^d$ we use
\[
  \theta(g)_i\coloneqq g_{i-1},\qquad w(g)_i\coloneqq \rho_w(g_{i-\epsilon(w)})\qquad(i\in\Z/d\Z).
\]
For a spectral datum $c$ of $J$, let $\BC(c)$ denote its restriction to $W_{E_w}$ at unramified places and its $d$-fold tensor power at infinity.
For a discrete representation $\pi$ of $J(\A_F)$ write $C\coloneqq \BC(c_\pi)$.

We use the twisted endoscopic data of \cite[\S2.1]{KottwitzShelstad} and their equivalence, for the triple $(R,\theta,1)$ with trivial coefficient class in $H^1(W_F,Z(\widehat R))$.
We also use the calculation of $\ker^1$ and, in degree two, a quartic character for the splitting below.

\subsection{Full-dimensional twisted data and the common auxiliary group}\label{ss:full-twisted-data}

\begin{lemma}[Twisted centralizers]\label{lem:twisted-centralizer}
For every $\zeta\in\widehat J$,
\[
  \Cent_{\widehat J^d}\bigl((\zeta,1,\ldots,1)\theta\bigr)
  =\diag(\Cent_{\widehat J}(\zeta)).
\]
\end{lemma}
\begin{proof}
Commutation means $g_0=\cdots=g_{d-1}$ and $g_0\zeta=\zeta g_0$.
\end{proof}

For $s_{\mathrm{CM}}=1$ use $K_{\delta,D}$ and $v_e$ from Lemma~\ref{lem:center-hasse}(b).
For $s_{\mathrm{CM}}=0$ put $K_{\delta,D}\coloneqq K_\delta$ and $v_e\coloneqq u_e$ as in Lemma~\ref{lem:center-hasse}(a).
In both cases
\[
  \ker^1(W_F,Z(\widehat R))=1,\qquad
  Z(\widehat J)^{W_F}=\C^\times\times\{v_e:e\in K_{\delta,D}\}.
\]
Call a twisted endoscopic datum $\widetilde{\mathfrak e}$ of $(R,\theta,1)$ \emph{full-dimensional} if $\dim(H_{\widetilde{\mathfrak e}})_{\der}=\dim J_{\der}$, and \emph{proper} otherwise.
In degree two put $\cA\coloneqq K_{\delta,D}$ and define, for $e\in\cA$,
\[
  q_e\coloneqq (1,v_e),\qquad \widetilde s_e\coloneqq q_e\theta,\qquad
  \cH_e\coloneqq \coprod_{w\in W_F}\diag(\widehat J)q_e^{\epsilon(w)}\rtimes w.
\]
In odd degree put $\cA\coloneqq \{0\}$ and $\cH_0\coloneqq \diag(\widehat J)\rtimes W_F$.
In either case $e=0$ gives the canonical datum.
Each projection $\cH_e\to W_F$ admits a continuous group section. A section inducing the pinned action on $\widehat J$ may require an extra hypothesis (Remark~\ref{rem:auxiliary-character-obstruction}).

Let $B_e$ denote Satake transfer for $\cH_e$.
At an unramified inert $v$ in degree two, choose Frobenius elements with $\Frob_w=\Frob_v^2$ for $w\mid v$.

\begin{proposition}[Full-dimensional cyclic data and the common auxiliary group]\label{prop:common-quadratic-auxiliary}\leavevmode\par\nobreak
\BCpart{a} Suppose $d$ is odd or $K_{\delta,D}=0$.
The latter holds, for example, for $\GSp_{2n}$ and nonsplit $\GSO_{2n}^{D_1/F}$.
Every full-dimensional datum for $(R,\theta,1)$ is equivalent to the principal datum with extension $\diag(\widehat J)\rtimes W_F$.
For a canonical transfer $f$ of $\widetilde f$ we have $\iota(R\theta,J)>0$ and
\begin{equation}\label{eq:bc-principal-input}
  \sum_{\widetilde{\mathfrak e}\text{ full-dimensional}}\iota(R\theta,\widetilde{\mathfrak e})S^{H_{\widetilde{\mathfrak e}}}_{\disc,C}(\widetilde f^{\widetilde{\mathfrak e}})
  =\iota(R\theta,J)\sum_{c:\BC(c)=C}S^J_{\disc,c}(f).
\end{equation}

\BCpart{b} If $d=2$, the data $(J,\cH_e,\widetilde s_e,\mathrm{incl})$, $e\in\cA$, represent each global equivalence class of full-dimensional elliptic twisted endoscopic data for $(R,\theta,1)$ exactly once \cite[\S2.1]{KottwitzShelstad}.

\BCpart{c} If $d=2$, a single $z$-extension $1\to T\to J_1\xrightarrow{p}J\to1$, unramified wherever $J$ is, admits $L$-embeddings $\eta_e:\cH_e\to{}^LJ_1$ for all $e\in\cA$.
The kernel characters $\lambda_e$ on $T(\A_F)/T(F)$ have order dividing $2$ and are trivial at infinity.
We have $\lambda_0=1$.

At each unramified inert $v$, for every $t\in\widehat J$,
\begin{equation}\label{eq:quadratic-two-norms}
  B_e\bigl(\eta_e(\diag(t)q_e\rtimes\Frob_v)\bigr)
    =v_e\,(t\rtimes\Frob_v)^2
    =v_e\,t\,\rho_{\Frob_v}(t)\rtimes\Frob_w.
\end{equation}
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace Let $(s\theta,\cH)$ be a full-dimensional datum.
By Lemma~\ref{lem:center-hasse}, its locally trivial coefficient cocycle is a global coboundary in $Z(\widehat J^d)$.
Multiplying $s$ by a central element, we may assume that $s\theta$ commutes with $\cH$.
Conjugation in $\widehat J^d$ then gives
\[
  s=(\zeta,1,\ldots,1),\qquad (s\theta)^d=\diag(\zeta).
\]
By full derived dimension and Lemma~\ref{lem:twisted-centralizer}, $\Cent_{\widehat J}(\zeta)^\circ=\widehat J$.
Thus $\zeta$ is central, and commutation of $(s\theta)^d$ with $\cH$ gives $\zeta\in Z(\widehat J)^{W_F}$.

Under either hypothesis in~(a), $z\mapsto z^d$ is surjective on this fixed center.
Choose $z$ with $z^d=\zeta$, divide $s$ by $\diag(z)$, and conjugate again to obtain $\theta$.
Its centralizer in $\widehat R$ is $\diag(\widehat J)$ and its centralizer over each $w$ is $\diag(\widehat J)\rtimes w$.
Hence $\cH=\diag(\widehat J)\rtimes W_F$.
Summing over $\BC(c)=C$ gives~\eqref{eq:bc-principal-input}.

\noindent\textup{(b)}\enspace In degree two the same normalization brings the twisted element of $(H,\cH,s\theta,\eta)$ to $(1,av_e)\theta$ for some $a\in\C^\times$ and $e\in K_{\delta,D}$.
Multiply by $\diag(a^{-1/2})$ and conjugate by $(1,a^{-1/2})$ to obtain $q_e\theta$.

By Lemma~\ref{lem:twisted-centralizer}, $\Cent_{\widehat J^2}(q_e\theta)=\diag(\widehat J)$ is connected.
Since $y_w\coloneqq q_e^{\epsilon(w)}\rtimes w$ commutes with $q_e\theta$, the centralizer in ${}^LR$ is $\cH_e$.
Thus $\eta(\cH)=\cH_e$ and $H\simeq J$.
Ellipticity follows from
\[
  (Z(\diag(\widehat J))^{\Gamma_F})^\circ=\diag(\C^\times)\subset Z(\widehat R)^\theta.
\]

To verify the section axiom, observe that $y_w$ acts on $\diag(\widehat J)$ by $\rho_w$ and that
\[
  y_w y_{w'}=\diag\bigl(v_e^{\epsilon(w)\epsilon(w')}\bigr)y_{ww'}.
\]
The multiplier, viewed as a $2$-cocycle in the pinned maximal torus $\widehat T_J$, and the action on $\widehat T_J$ factor through a common finite Galois quotient.
By \cite[Lemma~4]{Lan79} the inflated cocycle is the coboundary of a continuous cochain $t:W_F\to\widehat T_J$.
Thus $w\mapsto\diag(t(w)^{-1})y_w$ gives the section required by \cite[\S2.1]{KottwitzShelstad}, even in the nonsplit case.
The cochain $t$ need not be central.

If $(x_1,x_2)$ conjugates $\cH_e$ to $\cH_{e'}$, it normalizes $\diag(\widehat J)$, so $y\coloneqq x_1x_2^{-1}\in Z(\widehat J)$.
Comparing the fibers over any $w$ with $\epsilon(w)=1$ gives
\[
  v_{e'-e}=y^{-1}\rho_w(y)^{-1}\in Z(\widehat J)^\circ,
\]
since $W_F$ acts trivially on the elementary abelian $2$-group of components. Hence $e=e'$.

\noindent\textup{(c)}\enspace Choose an $\mathbb F_2$-basis $a_1,\ldots,a_k$ of $K_{\delta,D}$ and form the Weil-equivariant quotient
\[
  \widehat J_0\coloneqq \bigl(\widehat J\times(\C^\times)^k\bigr)\big/\bigl\langle(v_{a_j},-1_j):1\leq j\leq k\bigr\rangle,
\]
where $W_F$ acts trivially on $(\C^\times)^k$.
The central elements $c_j\coloneqq [1,i_j]$ satisfy $c_j^2=[v_{a_j},1]$.
For $e=\sum_j e_j a_j$ put $c_e\coloneqq \prod_j c_j^{e_j}$.
We obtain an embedding $\cH_e\hra{}^LJ_0$ by
\[
  \diag(h)q_e^{\epsilon(w)}\rtimes w\longmapsto [h,1]c_e^{\epsilon(w)}\rtimes w.
\]
Indeed when $\epsilon(w)=\epsilon(w')=1$ both products contribute the same factor $[v_e,1]=c_e^2$.
The parameter on $Z_0\coloneqq \ker(J_0\to J)\simeq\Gm^k$ is $(\chi_{E/F}^{e_j})_{j=1}^k$.

Choose a $z$-extension $J_1\to J_0$ split over the compositum of the discriminant and norm fields of $J$, with induced kernel $T_{\mathrm{sc}}$ (Lemma~\ref{lem:unramified-z-extension}(a)).
Since $Z_0$ is split, Lemma~\ref{lem:unramified-z-extension}(b) gives a $z$-extension $J_1\to J$ unramified wherever $J$ is, with induced kernel $T\simeq Z_0\times T_{\mathrm{sc}}$.
The $\lambda_e$ are pulled back from $(\chi_{E/F}^{e_j})_j$ and are trivial at infinity since $E$ is totally real.

At an unramified inert $v$, $\epsilon(\Frob_v)=1$ and $v_e$ is Weil invariant. Thus
\[
  (\diag(t)q_e\rtimes\Frob_v)^2=\diag(v_e\,t\,\rho_{\Frob_v}(t))\rtimes\Frob_v^2,
\]
which gives~\eqref{eq:quadratic-two-norms}.
If $v_e\ne1$, full spin distinguishes $B_e$ from $B_0$ since $\Tr r_J(v_e)=0$ and $\Tr r_J(1)=\dim r_J$.
No central substitution $t\mapsto zt$ removes $v_e$, since $z\,\rho_{\Frob_v}(z)\in Z(\widehat J)^\circ$ for every $z\in Z(\widehat J)$.
\end{proof}

\subsection{Simultaneous local positive transfer and cyclic spectral alternatives}\label{ss:cyclic-positivity}
For the data in Proposition~\ref{prop:common-quadratic-auxiliary} put
\[
  (J_{1,e},p_e,T_e)\coloneqq
  \begin{cases}
    (J,\Id,\{1\}) & e=0,\\
    (J_1,p,T) & e\ne0.
  \end{cases}
\]
Thus $T_e=\ker p_e$, and the second case occurs only for $d=2$. We take $\lambda_0\coloneqq 1$ on the trivial kernel. Write
\[
  A_\infty\coloneqq A_{\Res_{F/\Q}J}(\R)^0=A_{\Res_{F/\Q}R}(\R)^0\simeq\R_{>0}.
\]
The norm $N\coloneqq N_{Z_J,E/F}$ sends $a\in A_\infty$ to $a^d$.
Fix a unitary character $\omega$ of $Z_J(F)\backslash Z_J(\A_F)$ trivial on $A_\infty$.
Put $\omega_R\coloneqq \omega\circ N$ on $Z_R(\A_F)=Z_J(\A_E)$ and write $(z\cdot\varphi)(x)\coloneqq \varphi(z^{-1}x)$.

We shall use the groups
\[
  \mathcal Z_e\coloneqq Z_R\times_{Z_J}Z_{J_{1,e}}
    =\{(\mathbf z,z_1):N(\mathbf z)=p_e(z_1)\},\qquad
  Q_R\coloneqq Z_R(F)A_\infty\backslash Z_R(\A_F).
\]
By Dirichlet's unit theorem $Q_R$ is compact abelian.

Let $(\widetilde f_0,f_{e,0})$ be global $\cH_e$-matching functions.
Assume $\widetilde f_0$ is compactly supported and $f_{e,0}$ is compactly supported modulo $T_e(\A_F)$ with character $\lambda_e^{-1}$.
Integrate them over $A_\infty$ and its one-parameter lift $A_{1,\infty}\subset A_{\Res_{F/\Q}J_{1,e}}(\R)^0$, respectively, to obtain $(\widetilde f_1,f_{e,1})$.
On $A_{1,\infty}$ use the pushforward of $da$ under $a\mapsto\mathrm{lift}(a^d)$, with quotient measure $dg_1/da_1$.

Choose $c_R\in C_c^\infty(Z_R(\A_F)/A_\infty)$ with $\sum_{\gamma\in Z_R(F)}c_R(\gamma\mathbf z)=1$.
For each $\mathbf z$ choose $z_1$ with $(\mathbf z,z_1)\in\mathcal Z_e(\A_F)$.
With the character $\mu_e$ of Lemma~\ref{lem:twisted-central-projection}(a), define
\begin{align*}
  \overline{\widetilde f}(g\theta)&\coloneqq \int_{Z_R(\A_F)/A_\infty}c_R(\mathbf z)\omega_R(\mathbf z)^{-1}\,\widetilde f_1(\mathbf z^{-1}g\theta)\,d\mathbf z,\\
  \overline f_e(g_1)&\coloneqq \int_{Z_R(\A_F)/A_\infty}c_R(\mathbf z)\omega_R(\mathbf z)^{-1}\mu_e(\mathbf z,z_1)^{-1}\,f_{e,1}(z_1^{-1}g_1)\,d\mathbf z.
\end{align*}
These functions are compactly supported modulo $A_\infty$ and $A_{1,\infty}T_e(\A_F)$, respectively.
Replacing $z_1$ by $tz_1$ for $t\in T_e(\A_F)$ multiplies $\mu_e^{-1}$ and the translated $f_{e,1}$ by inverse factors $\lambda_e(t)^{-1}$ and $\lambda_e(t)$.
Thus $\overline f_e$ is independent of the lift.

\begin{lemma}[Twisted central translation and character projection]\label{lem:twisted-central-projection}\leavevmode\par\nobreak
\BCpart{a} The projection $\mathcal Z_e\to Z_R$ has induced kernel $\{1\}\times T_e$ and is surjective on $F$-, $F_v$-, and $\A_F$-points.
There is a unitary character $\mu_e$ of $\mathcal Z_e(F)\backslash\mathcal Z_e(\A_F)$ with
\[
  \mu_0=1,\qquad \mu_{e,\infty}=1,\qquad \mu_e(1,t)=\lambda_e(t)\qquad(t\in T_e(\A_F))
\]
such that $\mu_e(\mathbf z,z_1)^{-1}(z_1\cdot f_{e,1})$ is a global $\cH_e$-transfer of $\mathbf z\cdot\widetilde f_1$ for every $(\mathbf z,z_1)\in\mathcal Z_e(\A_F)$.
Hence $\overline f_e$ is a global $\cH_e$-transfer of $\overline{\widetilde f}$.

\BCpart{b} For any $Z_R(F)$-invariant spectral distribution $D$ on $(R\theta)(\A_F)/A_\infty$,
\[
  D(\overline{\widetilde f})=\int_{Q_R}\omega_R(\mathbf z)^{-1}D(\mathbf z\cdot\widetilde f_1)\,d\mathbf z.
\]
This imposes the character $\omega_R$ of $Z_J(\A_E)$ in $R^R_{\disc}$ compatibly with $\cH_{K_v}$ for $v\notin S$ and with~\eqref{eq:twisted-invariant-proved}.

Suppose $\Tr\tau_1(f_{e,0})\geq0$ for all $e$ and all unitary discrete $\tau_1$ of $J_{1,e}(\A_F)$ with $T_e(\A_F)$-character $\lambda_e$ and trivial restriction to $A_{1,\infty}$.
If $\Tr\pi(f_{0,0})>0$ for a discrete $\pi$ of $J(\A_F)$ with central character $\omega$, then
\[
  \Tr\tau_1(\overline f_e)\geq0\quad\text{for all }(e,\tau_1),\qquad
  \Tr\pi(\overline f_0)=\vol(Q_R)\Tr\pi(f_{0,0})>0.
\]
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace Surjectivity follows from $H^1(\cdot,T_e)=1$.
At every place $v$, multiplying matching elements $(\gamma'_1,\delta'\theta)$ by $(z_1,\mathbf z)$ with $(\mathbf z,z_1)\in\mathcal Z_e(F_v)$ multiplies $\Delta_{e,v}$ by $\mu_{e,v}(\mathbf z,z_1)^{-1}$ \cite[pp.~53--54, after Lemma 5.1.C]{KottwitzShelstad}, \cite[\S5.3]{KottwitzShelstadSigns}.
For the canonical datum this character is trivial.

By the product formula for $\Delta_e$, $\mu_e\coloneqq \prod_v\mu_{e,v}$ is trivial on $\mathcal Z_e(F)$.
Its restriction to $\{1\}\times T_e(\A_F)$ is $\lambda_e$.
At every real place $E/F$ splits, so $\cH_{e,\infty}=\cH_{0,\infty}$ and $\lambda_{e,\infty}=1$.
Thus $\mu_{e,\infty}=1$ and integration over the real split centers preserves matching.
Also $|\mu_e|$ factors through the compact group $Q_R$, proving unitarity.

The local translation formulas now give
\[
  I^{R\theta,\cH_e}(\gamma_1,\mathbf z\cdot\widetilde f_1)
   =\mu_e(\mathbf z,z_1)^{-1}SO_{\gamma_1}(z_1\cdot f_{e,1}).
\]
Integrating against $c_R(\mathbf z)\omega_R(\mathbf z)^{-1}$ proves the transfer assertion.

\noindent\textup{(b)}\enspace Unfolding over $Z_R(F)$ and using $\sum_\gamma c_R(\gamma\mathbf z)=1$ gives the integral over $Q_R$.
Automorphic discrete and stable trace distributions are invariant under rational translations by $Z_R(F)$ and $\mathcal Z_e(F)$, respectively.
At $v\notin S$,
\[
  \mathbf z_v\cdot 1_{\widetilde K_v}=1_{\mathbf z_v K_v}*1_{\widetilde K_v}
\]
preserves hyperspecial level and acts through $\cH_{K_v}$.

On a $\theta$-invariant discrete $\Pi$ of $R(\A_F)/A_\infty$, translation multiplies $\Pi(\widetilde f_1)$ by $\omega_\Pi(\mathbf z)$.
Orthogonality on $Q_R$ therefore gives the factor $\vol(Q_R)$ if $\omega_\Pi=\omega_R$ and $0$ otherwise.

Likewise, let $\tau_1$ have $T_e(\A_F)$-character $\lambda_e$ and be trivial on $A_{1,\infty}$.
Then $\tau_1(f_{e,1})=\tau_1(f_{e,0})$, and the character to integrate is
\[
  \mathbf z\longmapsto\omega_R(\mathbf z)^{-1}\mu_e(\mathbf z,z_1)^{-1}\omega_{\tau_1}(z_1).
\]
It descends to $Q_R$ by rational invariance and the equality $\mu_e(1,t)=\omega_{\tau_1}(t)$ on the kernel.
Hence $\Tr\tau_1(\overline f_e)$ is either $0$ or $\vol(Q_R)\Tr\tau_1(f_{e,0})\geq0$.
For $e=0$ and $\tau_1=\pi$ the character is trivial since $z_1=N(\mathbf z)$ and $\omega_R=\omega\circ N$.
This proves strict positivity.

For proper twisted data the same translation rule uses $Z_R\to(Z_R)_\theta\simeq Z_J\hra Z_H$ and the corresponding auxiliary center \cite[\S\S5.1, 5.5]{KottwitzShelstad}.
\end{proof}

At a finite place $v$ put $k\coloneqq F_v$ and let $p_v$ be its residue characteristic.
Fix Haar measures $dg$ on $R(k)$ and $dh$ on $J(k)$.
Let $U\subset J(k)$ be a compact open subgroup. In degree two suppose $p$ admits an analytic group section $\varsigma:U\to J_1(k)$.
Put $\varsigma_0\coloneqq \Id_U$ and $\varsigma_e\coloneqq \varsigma$ for $e\ne0$.
Define
\begin{equation}\label{eq:positive-central-lift}
  f_{e,U}(t\varsigma_e(x))\coloneqq \lambda_{e,v}(t)^{-1}\vol(U)^{-1}
  \quad(t\in T_e(k),\ x\in U)
\end{equation}
and set $f_{e,U}\coloneqq 0$ off $T_e(k)\varsigma_e(U)$.
On smooth unitary $J_{1,e}(k)$-modules of $T_e(k)$-character $\lambda_{e,v}$ this is the orthogonal projection onto $\varsigma_e(U)$-invariants.
In particular $f_{0,U}=\vol(U)^{-1}1_U$.

Fix faithful $k$-representations of $J$ and, for $d=2$, of $J_1$.
Use restriction of scalars for $R$.
Put
\[
  \mathfrak q\coloneqq (1-\theta)\Lie R(k),\qquad
  D_v\coloneqq \{\lambda\in\bar k^\times:|\lambda-1|_v<|p_v|_v^{1/(p_v-1)}\}.
\]
Then $\Lie R(k)=\Lie J(k)\oplus\mathfrak q$.
Write $\mathrm{pow}_m(x)\coloneqq x^m$ for $m\geq1$.
For a sufficiently small compact open $\cO_k$-lattice $L_{\mathfrak q}\subset\mathfrak q$ set $S_0\coloneqq \exp(L_{\mathfrak q})$.
Write $d\bar s$ for the pullback of $dg/dh$ wherever $S_0\to R(k)/J(k)$ is a chart.
For $U_0\subset J(k)$ a compact open subgroup define
\[
  \mu:S_0\times U_0\longrightarrow(R\theta)(k),\qquad
  (s,r)\longmapsto s(r\theta)s^{-1}=sr\theta(s)^{-1}\theta.
\]

When $d=2$, choose a $k$-linear section of $dp:\Lie J_1\to\Lie J$ on the center and use $(dp|_{\Lie J_{1,\der}})^{-1}$ on the derived algebra.
This gives an $\Ad$-equivariant Lie algebra section $s_{\Lie}$.
Near $1$ put $\varsigma\coloneqq \exp\circ s_{\Lie}\circ\log$.

\begin{lemma}[Analytic section and rational descent slice]\label{lem:rational-descent-slice}
There are arbitrarily small $U_0$ and $L_{\mathfrak q}$ with the following properties.

\BCpart{a} The map $\mathrm{pow}_d$ is an analytic diffeomorphism from $U_0$ onto $\mathrm{pow}_d(U_0)\subset U_0$.
Every element of $U_0$ has eigenvalues in $D_v$.

\noindent\textup{($\ast$)}\enspace Two semisimple elements of $R(\bar k)$ with eigenvalues in $D_v$ and equal $d$th powers coincide.
The same holds for values of algebraic characters on such elements.

When $d=2$, $\varsigma$ is an analytic group section of $p$ on $U_0$.
For any finite extension $K'/k$ and lift $\widetilde g\in J_1(K')$ of $g\in J(K')$,
\[
  \widetilde g\varsigma(x)\widetilde g^{-1}=\varsigma(gxg^{-1})\qquad(x,gxg^{-1}\in U_0).
\]
For every open subgroup $U\subset U_0$, $f_{e,U}$ acts as an orthogonal projection.

\BCpart{b} Multiplication identifies $S_0\times J(k)$ analytically with an open right-$J(k)$-invariant neighborhood $S_0J(k)$ of $J(k)$ in $R(k)$.
The projection maps $S_0$ diffeomorphically onto a compact open neighborhood of the identity coset in $R(k)/J(k)$.
We have $dg=d\bar s\,dh$ and $0<\vol_{d\bar s}(S_0)<\infty$.
The map $\mu$ is a $k$-analytic diffeomorphism onto a compact open neighborhood of $\theta$.

\BCpart{c} If $r_0,r'\in U_0$ are semisimple and $m\in R(k)$ satisfies $m(r_0\theta)m^{-1}=r'\theta$, then $m\in R(k)^\theta=J(k)$.
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace Choose a Lie $\cO_k$-lattice $L\subset\Lie J(k)$ with $[L,L]\subset L$ and a uniformizer $\varpi_k$.
Put $L_0\coloneqq \varpi_k^M L$ and $U_0\coloneqq \exp(L_0)$.
For $M$ sufficiently large, $\exp$ and $\log$ are inverse analytic maps between $L_0$ and $U_0$.
The Baker--Campbell--Hausdorff series converges on $L_0$ with values in $L_0$, so $U_0$ is a compact open subgroup.

Increasing $M$, we may assume all eigenvalues on $U_0$ lie in $D_v$.
For $d=2$ we also impose the same convergence conditions on $s_{\Lie}(L_0)$ and require $|\alpha|_v<|p_v|_v^{1/(p_v-1)}$ for every eigenvalue $\alpha$ of its elements.
Since $dL_0\subset L_0$, the map $\mathrm{pow}_d=\exp\circ(d\cdot)\circ\log$ identifies $U_0$ analytically with $\exp(dL_0)$.

The multiplicative group $D_v$ contains no nontrivial $d$th root of unity, since each such root $\zeta$ satisfies $|\zeta-1|_v\geq|p_v|_v^{1/(p_v-1)}$.
Hence $d$th powers are injective on $D_v$.
A semisimple matrix with eigenvalues in $D_v$ has the same eigenspaces as its $d$th power, which determines each eigenvalue uniquely.
This proves~\textup{($\ast$)}, also for character values since the weights of a faithful representation generate the character lattice of a maximal torus.

When $d=2$, the Baker--Campbell--Hausdorff formula makes $\varsigma$ a homomorphism.
Equivariance follows by conjugating the convergent series for $\log$ and $\exp$ and using $s_{\Lie}\circ\Ad(g)=\Ad(\widetilde g)\circ s_{\Lie}$.
On $p_e^{-1}(U)$ the expression $t\varsigma_e(x)$ is unique.
Thus~\eqref{eq:positive-central-lift} acts by normalized averaging over $\varsigma_e(U)$.

\noindent\textup{(b)}\enspace As in rational descent at $\theta$ \cite[Propositions 3.1.7(ii) and 3.3.2]{LabesseBC}, $\mathfrak q$ identifies with the tangent space of $R(k)/J(k)$ at the identity coset.
The inverse function theorem therefore applies to $X\mapsto\exp(X)J(k)$ at $0$.
On a sufficiently small lattice $L_{\mathfrak q}$ this gives the asserted chart with section $S_0$.
Quotient integration gives $dg=d\bar s\,dh$.

The differential of $(s,r)\mapsto sr\theta(s)^{-1}$ at $(1,1)$ is $(X,Y)\mapsto(1-\theta)X+Y$.
It is invertible since $\det(1-\theta\mid\mathfrak q)=d^{\dim J}\ne0$.
Shrinking both lattices gives the assertion about $\mu$.

\noindent\textup{(c)}\enspace Taking $d$th powers in $m(r_0\theta)m^{-1}=r'\theta$ gives $(mr_0m^{-1})^d=r'^d$.
By~\textup{($\ast$)}, $mr_0m^{-1}=r'$, hence $m=\theta(m)$.
\end{proof}

Fix $U_0$ and $S_0$ as in Lemma~\ref{lem:rational-descent-slice} and use the sections $\varsigma_e$ on $U_0$ in~\eqref{eq:positive-central-lift}.
For a maximal $k$-torus $T_0\subset J$ put $T_R\coloneqq \Res_{E\otimes_F k/k}T_0$.

\begin{lemma}[Triviality of transfer factors on the rational slice]\label{lem:slice-transfer-factors}\leavevmode\par\nobreak
\BCpart{a} For $x\in U_0\cap T_0(k)$, $x\theta$ is strongly $\theta$-regular with $\Cent_R(x\theta)=T_0$ if and only if $x$ and $x^d$ are strongly regular in $J$.
In this case $x^d\in T_0(k)$ is a norm of $x\theta$ for every $e\in\cA$.

For such $x$ and every $e$, the matching centralizer measure of Kottwitz--Shelstad and the factors in the Whittaker normalization of $\Delta_{D,e}$ satisfy
\[
  dt^\theta_{\mathrm{KS}}=dt_0,\qquad
  \eps_L(V,\psi_v)=\Delta_I^{\mathrm{new}}=\Delta_{II}=\Delta_{IV}=1.
\]

\BCpart{b} For every strongly regular $x\in\mathrm{pow}_4(U_0)$ we have
\begin{equation}\label{eq:quadratic-factor-equality}
  \Delta_{D,e}\bigl(\varsigma_e(x^d),x\theta\bigr)=1\qquad(e\in\cA).
\end{equation}
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace By~\textup{($\ast$)}, $w(x^d)=x^d$ if and only if $w(x)=x$, and $\alpha(x^d)=1$ if and only if $\alpha(x)=1$.
This gives the regularity assertions.
Under the norm isomorphism $N:(T_R)_\theta\simeq T_0$, the norm of $x\theta$ is $x^d$ for all $e$ \cite[Theorem 3.3.A, Lemma 3.3.B]{KottwitzShelstad}.

Use common $a$-data and $\chi$-data on $R_{\mathrm{res}}(R,T_R)=R(J,T_0)$.
Let $T_R^*$ and $T_J^*$ be the maximal tori of the fixed splittings of $R$ and $J$.
In $\Delta_{D,e}$ \cite[(5.5.1)]{KottwitzShelstadSigns} we have
\[
  V=\bigl(X^*(T_R^*)\otimes\C\bigr)^\theta-X^*(T_J^*)\otimes\C=0,
\]
so $\eps_L(V,\psi_v)=1$ in every residue characteristic.
For every $e$ the endoscopic element has $s_{\ad}=1$ in $\widehat R_{\ad}=\widehat J_{\ad}^d$, hence $s_{T_0,\theta}=1$ and $\Delta_I^{\mathrm{new}}=1$ \cite[\S\S3.2, 4.2]{KottwitzShelstad}, \cite[\S3.4]{KottwitzShelstadSigns}.
All restricted roots come from $J$ and have type $R_1$, giving $\Delta_{II}=1$.

In \cite[\S4.5, pp.~46--47]{KottwitzShelstad} the twisted discriminant is
\[
  D_{R\theta}(x\theta)=|\det(\Ad(x\theta)-1\mid\Lie R/\Lie T_R)|_v^{1/2},
  \qquad T_R=\Cent_R(\Cent_R(x\theta)^\circ).
\]
For each $\alpha\in R(J,T_0)$ the $d$-dimensional $\alpha$-root space contributes
\[
  |\det(\Ad(x\theta)-1)|_v^{1/2}=|1-\alpha(x)^d|_v^{1/2}=|\alpha(x^d)-1|_v^{1/2}.
\]
Thus $\Delta_{IV}(\varsigma_e(x^d),x\theta)=1$ even at $v\mid d$ \cite[Lemmas 4.3.A, 4.5.A]{KottwitzShelstad}.

For the measures, \cite[\S5.5, p.~71]{KottwitzShelstad} identifies the determinant lines at the ends of the exact sequence
\[
  0\longrightarrow \Lie T_0\longrightarrow\Lie T_R
  \xrightarrow{1-\theta}\Lie T_R\xrightarrow{dN}\Lie T_0\longrightarrow0,
\]
where the first map is diagonal.
On the diagonal, $dN$ has determinant $d^{\dim T_0}$.
On $(1-\theta)\Lie T_R$, the determinant of $1-\theta$ is also $d^{\dim T_0}$, by the characteristic polynomial of a cyclic permutation.
The two determinants cancel, so the induced top forms agree up to sign and $dt^\theta_{\mathrm{KS}}=dt_0$.
On $p_e^{-1}(T_0)(k)$ we use the compatible quotient measure modulo $(\ker p_e)(k)$.

For comparison, the normalized orbital integrals of \cite[\S2.7]{LMW} use the map $t\mapsto t^d$ on centralizers after quotienting by the auxiliary kernel.
The twisted centralizer measure is $d_\theta dt_0$ with $d_\theta\coloneqq |d|_v^{\dim T_0}$, and the component index is $1$.

Computing the discriminant modulo $\Lie T_0$ contributes an extra $d_\theta^{1/2}$ to its square root.
Together with the prefactor $d_\theta^{1/2}$ in the transfer sum, this cancels the factor $d_\theta^{-1}$ in the quotient measure.
Thus the unnormalized orbital-integral identity below is equivalent to normalized transfer, including at $v\mid d$.

\noindent\textup{(b)}\enspace To compute the torus character in $\Delta_{III,e}$, put $T'_0\coloneqq p_e^{-1}(T_0)$ and $T_1\coloneqq T_R\times_{T_0}T'_0$ using $N$ and $p_e$.
Take the same $\chi$-data for $J$ and $(\widehat R^\theta)^\circ=\diag(\widehat J)$.
If the toral embedding into ${}^LJ$ sends $1\rtimes w$ to $m(w)\rtimes w$, the corresponding embeddings into ${}^LR$ and ${}^LJ_{1,e}$ have Weil coordinates $\diag(m(w))$ and $m(w)$, using $\widehat J\subset\widehat J_{1,e}$.

For $e\ne0$ take $\diag(m(w))q_e^{\epsilon(w)}\rtimes w\in\cH_e$ in the comparison of \cite[\S4.4, p.~45, before (4.4.2)]{KottwitzShelstad}.
Its images differ from these coordinates by $q_e^{\epsilon(w)}$ and $c_e^{\epsilon(w)}$, respectively.
In the order $T_R,T'_0$ the comparison cocycle is
\[
  a_{T_0,e}(w)\coloneqq \bigl[q_e^{\epsilon(w)},c_e^{-\epsilon(w)}\bigr]\in
  \widehat T_1=(\widehat T_R\times\widehat{T'_0})/
  \{(\diag(t),t^{-1}):t\in\widehat T_0\}.
\]
When both exponents are $1$, multiplication contributes $(\diag(v_e),v_e^{-1})$ since $\rho_w(v_e)=v_e$ and $c_e^2=v_e$.
This pair is trivial in $\widehat T_1$.
For the canonical datum the comparison cocycle is trivial for any $d$.
Thus $a_{T_0,e}^4=1$ in all cases.

Choose $T_0\coloneqq \Cent_J(x)$ and write $x=y^4$ with $y\in U_0$.
Then $y\in T_0(k)$.
In the absolute factor of \cite[\S5.3, pp.~62--63]{KottwitzShelstad} the conjugating element can be taken to be $1$.
The two hypercohomology classes are represented by
\[
  \bigl(1,(x,\varsigma_e(x^d))\bigr)
   =\bigl(1,(y,\varsigma_e(y^d))\bigr)^4,\qquad
  (a_{T_0,e}^{-1},s_{\ad})=(a_{T_0,e}^{-1},1).
\]
Here $\varsigma_e$ is a homomorphism on $U_0$.
By bilinearity their pairing is $1$, also with the sign convention of \cite[(5.5.1)]{KottwitzShelstadSigns}.
Part~(a) now gives~\eqref{eq:quadratic-factor-equality}.
\end{proof}

At each real place $v$, fix an irreducible unitary representation $\tau$ of $J(F_v)$ and a $K_v$-finite $h_0\in C_c^\infty(J(F_v))$ with $\tau(h_0)\ne0$.
Put $\varphi_0\coloneqq h_0^**h_0$ and $\widetilde f_{v,0}\coloneqq \varphi_0^{\otimes d}$.

\begin{proposition}[Simultaneous local positive transfer]\label{prop:quadratic-simultaneous-transfer}\leavevmode\par\nobreak
\BCpart{a} At each finite place $v$ there are arbitrarily small compact open subgroups $U\subset J(F_v)$ for which a single function $\widetilde f_U\in C_c^\infty((R\theta)(F_v))$ has Whittaker-normalized transfers $f_{e,U}$ for all $e\in\cA$.
In degree two $U$ admits an analytic group section $\varsigma:U\to J_1(F_v)$.
For odd $d$ the transfer is $\vol(U)^{-1}1_U$.

\BCpart{b} At each real place $v$, the function $\widetilde f_{v,0}$ has canonical transfer $\varphi_0^{*d}$.
For $d=2$ and $e\in\cA\smallsetminus\{0\}$ its transfer to $J_1$ is $p^*(\varphi_0^{*2})$.
For any finite-length admissible unitary $\omega'$,
\[
  \Tr\omega'(\varphi_0^{*d})=\Tr\bigl((\omega'(h_0)^*\omega'(h_0))^d\bigr)\geq0,
\]
with strict inequality for $\omega'=\tau$.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace Choose $U_0,S_0,\mu$ as in Lemma~\ref{lem:rational-descent-slice}.
The set $\mathrm{pow}_{4d}(U_0)=\exp(4dL_0)$ is open even in residue characteristic dividing $4d$.
Choose an arbitrarily small compact open subgroup $U\subset\mathrm{pow}_{4d}(U_0)$.
By injectivity of $\mathrm{pow}_d$ on $U_0$,
\[
  V_U\coloneqq (\mathrm{pow}_d|_{U_0})^{-1}(U)\subset\mathrm{pow}_4(U_0).
\]
Define $\widetilde f_U\in C_c^\infty((R\theta)(k))$ by
\[
  \widetilde f_U\coloneqq \vol_{d\bar s}(S_0)^{-1}\vol(U)^{-1}\mathbf 1_{\mu(S_0\times V_U)}.
\]
Every strongly $\theta$-regular class meeting this support has a representative $r_0\theta$ with $r_0\in V_U$ and norm $r_0^d\in U$.
By Lemma~\ref{lem:rational-descent-slice}(c), $g(r_0\theta)g^{-1}$ belongs to the support exactly when $g=sh$ with $s\in S_0$, $h\in J(k)$, and $hr_0h^{-1}\in V_U$.
The last condition is equivalent to $hr_0^dh^{-1}\in U$ by~\textup{($\ast$)}.

Thus $[r_0\theta]\mapsto[r_0^d]$ gives a bijection between the strongly regular rational twisted classes meeting the support and the strongly regular $J(k)$-classes meeting $U$.
Put $T_0\coloneqq \Cent_J(r_0^d)$.
Integrating over $R(k)/T_0(k)$ with $dg=d\bar s\,dh$ and $dt^\theta_{\mathrm{KS}}=dt_0$ gives
\[
  \begin{aligned}
  O_{r_0\theta}(\widetilde f_U)
    &=\int_{J(k)/T_0(k)}\vol(U)^{-1}\mathbf 1_{V_U}(hr_0h^{-1})\,\frac{dh}{dt_0}\\
    &=O_{r_0^d}\bigl(\vol(U)^{-1}\mathbf 1_U\bigr).
  \end{aligned}
\]

Fix $e\in\cA$ and let $\gamma_1\in J_{1,e}(k)$ be strongly $(R\theta,J_{1,e})$-regular.
If no $r_0\in V_U$ has $r_0^d$ stably conjugate to $p_e(\gamma_1)$, both $I^{R\theta,\cH_e}(\gamma_1,\widetilde f_U)$ and $SO_{\gamma_1}(f_{e,U})$ vanish.
Otherwise choose such an $r_0$ and put $T_0\coloneqq \Cent_J(r_0^d)$.

Conjugate $p_e(\gamma_1)$ to $r_0^d$ over $\bar k$ and lift the conjugator to $J_{1,e}(\bar k)$.
The resulting conjugate of $\gamma_1$ is $t\varsigma_e(r_0^d)$ for a unique $t\in T_e(\bar k)$.
Since $p_e^{-1}(T_0)$ is a torus, the conjugate is independent of the choice of conjugator.
Galois invariance gives $t\in T_e(k)$.

Let $r\in V_U$ with $r^d$ stably conjugate to $r_0^d$.
A geometric conjugator between the powers lifts over a finite extension of $k$.
By Lemma~\ref{lem:rational-descent-slice}(a) the lift carries $\varsigma_e(r_0^d)$ to $\varsigma_e(r^d)$, so the same $t$ works for every such $r$.
Since $r\in\mathrm{pow}_4(U_0)$, equation~\eqref{eq:quadratic-factor-equality}, stable invariance in the first argument and central translation \cite[Lemmas 5.1.B, 5.1.C and 5.3.A]{KottwitzShelstad} give
\[
  \Delta_{D,e}(\gamma_1,r\theta)=\lambda_{e,v}(t)^{-1}\Delta_{D,e}\bigl(\varsigma_e(r^d),r\theta\bigr)=\lambda_{e,v}(t)^{-1}.
\]

Write $\gamma_r\coloneqq t\varsigma_e(r^d)$.
This represents the unique rational class in the stable class of $\gamma_1$ above $[r^d]$, since $J_{1,e}(k)\to J(k)$ is surjective and $p_e^{-1}(\Cent_J(r^d))$ centralizes $\gamma_r$.
Put $m\coloneqq p_e(m_1)$ and $y\coloneqq m^{-1}r^dm$. Then $m_1^{-1}\gamma_r m_1\in T_e(k)\varsigma_e(U)$ if and only if $y\in U$.
In that case the conjugate is $t\varsigma_e(y)$, where $f_{e,U}$ takes the value $\lambda_{e,v}(t)^{-1}\vol(U)^{-1}$.

The quotient measures on $J_{1,e}(k)/I_{\gamma_r}(k)\isomto J(k)/I_{r^d}(k)$ are compatible. Hence
\[
  O_{\gamma_r}(f_{e,U})
  =\lambda_{e,v}(t)^{-1}O_{r^d}(\vol(U)^{-1}\mathbf 1_U)
  =\lambda_{e,v}(t)^{-1}O_{r\theta}(\widetilde f_U).
\]
Summing over the corresponding rational classes meeting the support gives
\[
  I^{R\theta,\cH_e}(\gamma_1,\widetilde f_U)=\sum_{[r\theta]}\Delta_{D,e}(\gamma_1,r\theta)O_{r\theta}(\widetilde f_U)=SO_{\gamma_1}(f_{e,U}).
\]

\noindent\textup{(b)}\enspace Write $L\coloneqq J(F_v)$.
Since $E$ is totally real, $R(F_v)=L^d$, with product measure.
The cyclic product identifies rational twisted conjugacy classes with conjugacy classes in $L$, and likewise for stable classes.
A representative $(x,1,\ldots,1)\theta$ has centralizer $\diag(\Cent_L(x))$.

For strongly regular $x$ the matching measures agree by the determinant-line calculation of Lemma~\ref{lem:slice-transfer-factors}(a), valid also over $\R$.
The same root calculation gives $\Delta_{IV}=1$, with the cyclic product $x$ in place of the power.
Since $\epsilon|_{W_\R}=0$, the toral embeddings have identical Weil coordinates.
The adjoint image of the endoscopic element is trivial, so with conjugator $1$ the comparison pairing is trivial.
The virtual module is zero.
Hence all remaining factors are $1$.

In the integral over $L^d/\diag(\Cent_L(x))$ use the last $d-1$ entries of a conjugate as variables, together with the coset of the first conjugating element in $L/\Cent_L(x)$.
Unimodularity gives product measure, and the cyclic product of the entries in the order $1,d,\ldots,2$ is the conjugate of $x$ by that first element.
Integrating over the $d-1$ free variables gives
\[
  O_{(x,1,\ldots,1)\theta}(\varphi_0^{\otimes d})=O_x(\varphi_0^{*d}).
\]
Summing over rational classes gives the stable identity.
For $e\ne0$ the auxiliary character is trivial at $v$ and $H^1(\R,T)=1$, so the transfer is the pullback with quotient measure.
Finally $\omega'(\varphi_0)=\omega'(h_0)^*\omega'(h_0)$ is positive and of finite rank by $K_v$-finiteness.
Its $d$th power has nonnegative trace, strictly positive for $\omega'=\tau$.
\end{proof}

Let $\pi$ be an essentially unitary discrete automorphic representation of $J(\A_F)$ with central character $\omega_\pi$.
Choose $t_0\in\C$ so that
\[
  \pi^u\coloneqq \pi|\simil_F|^{t_0}\quad\text{is unitary},\qquad
  \omega_{\pi^u}|_{A_\infty}=1.
\]
When $\pi=\pi^{\Cnorm}\in\Adisc(J)_\xi$, we have $t_0=W/2\in\frac12\Z$ by~\eqref{eq:parallel-unitarization}.
Put $C\coloneqq \BC(c_{\pi^u})$.
Fix a finite set $S\supset S_\infty$ containing the ramification of $J$, $E/F$, $\pi$ and, in degree two, $J_1\to J$.
Put $\cP\coloneqq \{v\notin S:v\text{ splits in }E/F\}$.

Form $\widetilde f_0\coloneqq \bigotimes_v\widetilde f_{v,0}$ using Proposition~\ref{prop:quadratic-simultaneous-transfer}.
At infinity use~(b) with $\pi^u_v(h_{0,v})\ne0$.
At finite $v\in S$ use~(a) with $U_v$ fixing a nonzero vector of $\pi^u_v$.
Take hyperspecial units outside $S$.
Apply the central projections of Lemma~\ref{lem:twisted-central-projection} with $\omega\coloneqq \omega_{\pi^u}$ to obtain $\overline{\widetilde f}$ and $\overline f_e$.

Write $\iota_e\coloneqq \iota(R\theta,\cH_e)>0$ for the twisted stabilization coefficient. For $e\in\cA$ put
\[
  D_{e,C}(\overline{\widetilde f})\coloneqq \sum_{c':\,B_e(c')=C}S^{J_{1,e}}_{\disc,c'}(\overline f_e).
\]
This localizes the stable discrete distribution on $(J_{1,e},\lambda_e)$ at $C$ outside $S$ via the unramified transfer map $B_e$ of $\cH_e$.
In particular $B_0=\BC$ and $J_{1,0}=J$.
For arbitrary discrete $\pi$ we use Definition~\ref{def:cyclic-base-change}, requiring the base-change infinitesimal character at infinity and $c_w(\Pi)=c_v(\pi)^{f(w/v)}$ outside $S$.

\begin{proposition}[Global cyclic positivity and source alternatives]\label{prop:quadratic-local-source-alternative}\leavevmode\par\nobreak
\BCpart{a} On each full-dimensional endoscopic group, suppose that at $C$ all contributions from proper endoscopic groups and proper Levi subgroups vanish for the transfer of $\overline{\widetilde f}$.
Then
\begin{equation}\label{eq:quadratic-positive-sum}
  \sum_{e\in\cA}\iota_e D_{e,C}(\overline{\widetilde f})>0.
\end{equation}

\BCpart{b}\label{prop:cyclic-nonregular-base-change}\ignorespaces Localize outside $S$ at the full spherical character $C$ and untwist by $|\simil_E|^{-t_0}$.
Then at least one of the following holds.
In~\textup{(i)}--\textup{(iii)} all data and sources are unramified outside $S$, with hyperspecial levels as in \S\ref{ss:setup}.

\BCpart{i} On a full-dimensional endoscopic group, a source from iterated proper endoscopy or induction from a proper Levi subgroup maps to $\BC(c_\pi)$.

\BCpart{ii} A proper twisted endoscopic source maps to $\BC(c_\pi)$.

\BCpart{iii} A source induced from a proper Levi subgroup of $J_E$ maps to $\BC(c_\pi)$.
This is excluded when $J$ is real elliptic and $\pi\in\Adisc(J)_\xi$.

\BCpart{iv} The representation $\pi$ admits a cyclic base change $\Pi$ to $E$ outside $S$.
If $J$ is real elliptic and $\pi\in\Adisc(J)_\xi$, then $\Pi\in\Adisc(J_E)_{\xi_E}$.

\BCpart{c}\label{prop:odd-prime-source-alternative}\ignorespaces Localize only at the base-change infinitesimal character, the central character $\omega_\pi\circ N_{Z_J,E/F}$, and the spherical algebras at the split places in $\cP$.

Then either a proper source in~\textup{(i)}--\textup{(iii)} matches $\BC(c_\pi)$ throughout $\cP$, or there exists a $\theta$-invariant discrete $\Pi$ on $J(\A_E)$, spherical outside $S_E$, with
\[
  \omega_\Pi=\omega_\pi\circ N_{Z_J,E/F},\qquad
  c_w(\Pi)=c_v(\pi)\qquad(v\in\cP,\ w\mid v).
\]
In both cases the conclusions of~\textup{(b)} on cohomology and level outside $S$ hold.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace By Step~1 of Proposition~\ref{prop:invariant-stabilization}, $V_v=0$ for all $v$ and $e$.
Thus the Whittaker-normalized factors $\Delta_{D,e,v}$ coincide outside $S$ with the hyperspecial factors $\Delta_{\widetilde K_v}$ of the fixed global pinning.
They satisfy $\prod_v\Delta_{D,e,v}=1$ without scalar adjustment at $S$.
The same holds for the conjugate levels $\Int(x_v)\widetilde K_v$ of \S\ref{ss:setup}, since the character by which $J_{\ad}(F_v)$ acts on $\Delta_{D,e,v}$ \cite[\S I.2.7]{MoeglinWaldspurgerI} is trivial.
Indeed $J_{\ad}(F_v)$ is generated by the image of $J(F_v)$ and $T_{0,\ad}(F_v)$ for the pinned torus $T_0$, and $\Int(t)(x\theta)=x\theta$ for $t\in T_{0,\ad}(F_v)$ and $x\in T_0(F_v)$.

Under the vanishing hypothesis, equation~\eqref{eq:stabilization} replaces each stable distribution in $D_{e,C}$ by its invariant distribution.
Lemma~\ref{lem:levi-spectral-support} then gives the discrete trace, with nonnegative multiplicities.
By semi-finiteness of discrete spectral distributions \cite[Chapter X, \S\S5.3.1--5.3.3]{MoeglinWaldspurgerX}, only finitely many representations contribute across all $e$.

Compose their spherical characters with transfer via $B_e$ and apply Lemma~\ref{lem:nonzero-spherical-selection} outside $S$.
By Lemma~\ref{lem:twisted-central-projection}(b) central projection preserves $\Tr\tau_1(\overline f_e)\geq0$ for every $e$ and retains $\Tr\pi^u(\overline f_0)>0$ in $D_{0,C}(\overline{\widetilde f})$.
Since $\iota_e>0$ for every $e$, this proves~\eqref{eq:quadratic-positive-sum}.

\noindent\textup{(b)}\enspace Keeping $1_{\widetilde K_v}$ fixed outside $S$ gives the level convention of \S\ref{ss:setup} for the proper data in~(i)--(iii).
If none of these sources occurs for $\pi^u$, part~(a), Proposition~\ref{prop:invariant-stabilization}, and Lemma~\ref{lem:levi-spectral-support}(b) give
\[
  \Tr(R^R_{\disc,C}(\overline{\widetilde f})\circ\theta)>0.
\]
The trace vanishes on every orbit of irreducible discrete summands of length greater than one.
Hence a $\theta$-invariant discrete representation $\Pi^u$ of $J(\A_E)$ contributes.

It has hyperspecial invariants outside $S_E$, full spherical datum $C=\BC(c_{\pi^u})$ outside $S$, and the base-change infinitesimal character of $\pi^u$.
Its central character is $\omega_{\pi^u}\circ N_{Z_J,E/F}$ by Lemma~\ref{lem:twisted-central-projection}(b).
Thus $\Pi\coloneqq \Pi^u|\simil_E|^{-t_0}$ has the base-change infinitesimal character of $\pi$ and satisfies
\[
  \omega_\Pi=\omega_\pi\circ N_{Z_J,E/F},\qquad
  c_w(\Pi)=c_v(\pi)^{f(w/v)}\qquad(v\notin S,\ w\mid v)
\]
at both split and inert places.

If $J$ is real elliptic and $\pi$ is C-cohomological, then $t_0=W/2\in\frac12\Z$.
Proposition~\ref{prop:cohomological-no-unitary-levi}(b) excludes~(iii) and Proposition~\ref{prop:real-infinitesimal-cohomology}(b) gives $\xi_E$-cohomology for $\Pi$.

\noindent\textup{(c)}\enspace First localize only at the base-change infinitesimal character and the central character $\omega_{\pi^u}\circ N_{Z_J,E/F}$, keeping the hyperspecial units outside $S$.
Expand~\eqref{eq:twisted-invariant-proved} recursively by Lemma~\ref{lem:complexity} and move all proper terms $D_\alpha$ of types~(i)--(iii) to the right.
Then
\[
  L\coloneqq \sum_{e\in\cA}\iota_e\Tr R^{J_{1,e}}_{\disc}(\overline f_e)=\Tr\bigl(R^{J_E}_{\disc}(\overline{\widetilde f})\circ\theta\bigr)+\sum_\alpha a_\alpha D_\alpha.
\]
The block discriminant fields are unramified outside $S$, so Hermite--Minkowski gives only finitely many proper data (Propositions~\ref{prop:ordinary-clifford-inventory} and~\ref{prop:cyclic-clifford-extension}).
Only finitely many spectral characters occur by semi-finiteness of discrete and Levi spectral distributions \cite[Chapter X, \S\S5.3.1--5.3.3]{MoeglinWaldspurgerX}.

For each $v\in\cP$, $J(E\otimes_F F_v)=J(F_v)^d$.
Pulling $c_v(\pi^u)$ back by $d$-fold convolution gives $c_v(\pi^u)^{\otimes d}$ on $\cH_{K_v}^{\otimes d}$.
The resulting character on $\cA_{\cP}$ has positive coefficient in $L$, since all summands are nonnegative and $\pi^u$ contributes positively for $e=0$ by Lemma~\ref{lem:twisted-central-projection}(b).

Apply Lemma~\ref{lem:nonzero-spherical-selection} to $\cA_{\cP}$ and untwist by $|\simil_E|^{-t_0}$.
We obtain either a $\theta$-invariant discrete $\Pi$ spherical outside $S_E$ or a proper source in~(i)--(iii) unramified outside $S$.
Both match $c_v(\pi)$ at all $d$ places $w\mid v$ for every $v\in\cP$.
\end{proof}

Proposition~\ref{prop:quadratic-local-source-alternative}(a) requires vanishing for the positive-definite real test functions chosen above.
Vanishing against an Euler--Poincar\'e function alone implies neither this hypothesis nor \textup{(ST)}, since traces can cancel across non-regular packets.
Proposition~\ref{prop:cohomological-no-unitary-levi}(b) excludes terms induced from unitary representations of proper Levi subgroups independently of the real test function.
The conclusions about $\Pi$ in~(b) and~(c) leave the components at ramified places in $S_E$ unspecified.

\subsection{Proper twisted Clifford extensions and auxiliary descent}\label{ss:proper-cyclic-descent}
In degree two, given $\nu^2=\chi_{E/F}$, write $\nu(w)=i^{a(w)}$ with $0\leq a(w)<4$.
The table records the auxiliary groups, the descent cocycles and the standard factors twisted by $\nu|_{W_E}$.
\begin{center}
{\small\renewcommand{\arraystretch}{1.18}\setlength{\tabcolsep}{5pt}%
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.215\textwidth}>{\raggedright\arraybackslash}p{0.18\textwidth}>{\raggedright\arraybackslash}p{0.19\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}@{}}
\toprule
Twisted datum & Auxiliary group & Cocycle & Factors twisted on $W_E$ \\
\midrule
Canonical ($e=0$) & $J_{1,0}=J$ & $1$ & None \\
Full-dimensional, $e\ne0$ & $z$-extension $J_1\to J$ & $z_e(w)=c_e^{a(w)}$ & $\std_{G_i}$ if $u_i$ occurs in $u_e$, and $\std_{T_D}$ if $k(e)=1$ \\
Proper & $z$-pair $(H_1,\zeta_1)$ & $z_\nu(w)=c^{a(w)}$ & $\std_{V_-}$, and $\std_{T_D}$ if $s_{\mathrm{CM}}=1$ and $\prod_i\delta_{i,-}=\delta_D$ \\
\bottomrule
\end{tabular}}
\end{center}
For the second row see Propositions~\ref{prop:common-quadratic-auxiliary}(c), \ref{prop:common-quartic-source-descent} and~\ref{prop:auxiliary-section-correction}, and Corollary~\ref{cor:auxiliary-source-inventory}.
For the last row see Proposition~\ref{prop:cyclic-clifford-extension} and Corollary~\ref{cor:cyclic-auxiliary-descent}.

Let $1\to T\to J_1\xrightarrow{p}J\to1$ be a central extension with induced torus kernel.
Let $\sigma_1$ be a discrete automorphic representation of $J_1(\A_F)$ with $T(\A_F)$-character $\lambda$.

\begin{lemma}[Descent through a central torus]\label{lem:auxiliary-character-descent}
If $\lambda$ extends to an automorphic character $\widetilde\lambda$ of $J_1(\A_F)$, then $\sigma_1\otimes\widetilde\lambda^{-1}$ descends to a discrete automorphic representation of $J(\A_F)$, cuspidal if $\sigma_1$ is.
\end{lemma}
\begin{proof}
The twist kills the action of $T(\A_F)$.
By Lemma~\ref{lem:unramified-z-extension}(b), $p$ is surjective on rational and adelic points, so the forms descend to $J(F)\backslash J(\A_F)$.
Since $p^{-1}(Z_J)=Z_{J_1}$ and the centers map surjectively on the same points, square-integrability modulo center after unitarization agrees on both groups.
The projection identifies the unipotent radicals and hence the constant terms.
\end{proof}

\begin{remark}[Spinor obstruction without a quartic lift]\label{rem:auxiliary-character-obstruction}
The intersection $T\cap J_{1,\der}$ is a finite group scheme.
Its local points can obstruct extending the kernel character in Lemma~\ref{lem:auxiliary-character-descent}.
This issue occurs even in proper twisted endoscopy for $\GSp_{2n}$, where the only full-dimensional index is $0$.

\BChead{Split $\GSO_{2n}$} Let $G\coloneqq \GSO_{2n}$ with $n\geq2$ and take $G_0\to G$ from Proposition~\ref{prop:common-quadratic-auxiliary}(c).
The quotient by $\langle(u_{\mathrm{vol}},-1)\rangle$ makes $Z(\widehat G_0)$ connected, so $G_{0,\der}=\Spin_{2n}$.
Thus $T\coloneqq \ker(G_0\to G)\simeq\Gm$ meets $G_{0,\der}$ in $\ker(\Spin_{2n}\to\SO_{2n})=\mu_2$.

For $E\coloneqq \Q(\sqrt3)$ we have $\chi_{E/\Q,3}(-1)=-1$, since the norm of a unit in this ramified quadratic extension reduces to a square modulo $3$.
Every character of $G_0(\Q_3)$ is trivial on $\Spin_{2n}(\Q_3)$.
Indeed the root subgroups generate the latter and lie in the commutator subgroup by conjugation by a split torus.
Thus the kernel character cannot extend.

\BChead{A proper datum for $\GSp_{2n}$} For $J\coloneqq \GSp_{2n}$ take the split block $H\coloneqq G(\Sp_{2a}\times\SO_{2b})$, with $a+b=n$ and $b\geq2$.
In~\eqref{eq:cyclic-clifford-fibers} the multiplier is $u_-^{\epsilon(w)\epsilon(w')}$, where $u_-$ generates $\pi_0 Z(\widehat H)$.
A square root of $u_-$ in a split maximal dual torus gives a continuous group section.

To induce the pinned action one needs a cochain in $Z(\widehat H)$ trivializing the multiplier.
Writing its component as $u_-^{m(w)}$ gives
\[
  m(ww')=m(w)+m(w')+\epsilon(w)\epsilon(w')\pmod2.
\]
Equivalently $w\mapsto i^{\epsilon(w)+2m(w)}$ is a character with square $\chi_{E/F}$.
Conversely such a character gives the central cochain.
This criterion imposes no sign condition at infinity.

For the auxiliary group $\widehat H_0\coloneqq (\widehat H\times\C^\times)/\langle(u_-,-1)\rangle$ below, connectedness of the center again gives $H_{0,\der}=\Sp_{2a}\times\Spin_{2b}$, omitting $\Sp_{2a}$ if $a=0$.
In the preceding quadratic example, a source on $H_0$ with the prescribed kernel character acts nontrivially on $\mu_2(\Q_3)$ in the spin factor.
Its restriction cannot descend to the isometry group $\SO_{2b}$ to which \cite{ArthurBook,ShinWeak} apply.
\end{remark}

Return to prime degree $d$.
In degree two we assume $\nu^2=\chi_{E/F}$ and $\nu_\infty=1$ for part~\textup{(iii)} below and for the subsequent descent unless otherwise stated.
Neither the description of the fibers nor the construction of the auxiliary groups requires a quartic lift.

For $u\in\widehat J$ put
\[
  q\coloneqq (u,1,\ldots,1),\qquad k_0\coloneqq 1,\qquad k_t\coloneqq \prod_{j=0}^{t-1}\theta^j(q)\qquad(1\leq t\leq d).
\]
In particular $k_d=\diag(u)$.
For $d=2$ and $u=v_e$, conjugation by $(v_e,1)$ carries $q\theta$ to $q_e\theta=(1,v_e)\theta$.

For a block group $H$ of $J$ put $C\coloneqq \widehat H\subset\widehat J$ and $r_0\coloneqq m_{\eta_0}$ for the canonical embedding $\eta_0:{}^LH\to{}^LJ$.
For $u\in Z(C)$ with $u^2=1$ write $V_{i,-}$ for the $(-1)$-eigenspace of $\std_i(u)$, $u_{i,-}$ for its volume element and $\delta_{i,-}$ for its discriminant character.
Set
\[
  z\coloneqq u\prod_i u_{i,-}^{-1},\qquad
  b(w)\coloneqq
   \begin{cases}
    u^{(a(w)-\epsilon(w))/2} & d=2\text{ with a lift }\nu,\\
    u^{\epsilon(w)}&d\text{ odd}.
   \end{cases}
\]

\begin{proposition}[Full cyclic Clifford extensions]\label{prop:cyclic-clifford-extension}
Every elliptic twisted endoscopic datum for $(R,\theta,1)$ has an equivalent representative with the following properties.

\BCpart{i} The connected dual group is $\diag(C)$ for a block group $H$ of $J$.
If the datum is proper then $\dim H_{\der}<\dim J_{\der}$.
There exists a Weil-invariant $u\in Z(C)$ with $u^2=1$ such that
\begin{equation}\label{eq:cyclic-clifford-fibers}
  \cH_w=\diag(C)k_{\epsilon(w)}\diag(r_0(w))\rtimes w.
\end{equation}

\BCpart{ii} We have $z\in Z(\widehat J)^\circ$, and Weil invariance of $u$ is equivalent to
\begin{equation}\label{eq:cyclic-sign-commutation}
  \prod_i\delta_{i,-}(w)=z\,({}^wz)^{-1}\quad\text{in }Z(\widehat J)^\circ\qquad(w\in W_F).
\end{equation}
On $W_E$ this gives~\eqref{eq:ordinary-inventory-determinants}.
If $s_{\mathrm{CM}}=0$, it gives $\prod_i\delta_{i,-}=1$ over $F$.
In particular $\delta_-=1$ for $J=\GSp_{2n}$ or $\GSO_{2n}^{D_0/F}$.

\BCpart{iii} There is an $L$-isomorphism $j:{}^LH\to\cH$ with finite $m_j(W_F)$ such that
\begin{equation}\label{eq:cyclic-clifford-splitting}
  j(h,w)=\diag(hb(w))k_{\epsilon(w)}\diag(r_0(w))\rtimes w.
\end{equation}
Over $W_E$ every factor projection equals $\eta_0\circ t_{b|_{W_E}}$, which is $\eta_0$ for odd $d$.
\end{proposition}
\begin{proof}
\noindent\textup{(i)--(ii)}\enspace By Lemma~\ref{lem:center-hasse}, $\ker^1(W_F,Z(\widehat R))=1$.
As in Proposition~\ref{prop:common-quadratic-auxiliary}(a), we may take the twisted element to be $(\zeta,1,\ldots,1)\theta$ commuting with $\cH$.
Its connected centralizer is $\diag(C)$ for $C\coloneqq \Cent_{\widehat J}(\zeta)^\circ$ by Lemma~\ref{lem:twisted-centralizer}.

For $(h_1,\ldots,h_d)\rtimes w\in\cH$, commutation gives $h_i=h_{i-1}$ except at $i=1,\epsilon(w)+1$.
Going around the cycle gives
\[
  h_1\rho_w(\zeta)h_1^{-1}=\zeta.
\]
Thus $r_w\coloneqq \Int(h_1)\circ\rho_w$ fixes $\zeta$, induces the action on the diagonal kernel and preserves every eigenspace of $\std_i(\zeta)$.
As in Proposition~\ref{prop:ordinary-clifford-inventory}, a pair $\{\lambda,\lambda^{-1}\}$ with $\lambda\ne\pm1$ would give a $\GL$-block with a $W_F$-fixed central torus outside $Z(\widehat J)$, contradicting ellipticity.

Only the orthogonal $\pm1$-eigenspaces remain, with $\dim V_{i,-}$ even.
Their Clifford lifts in Lemma~\ref{lem:spin-tensor} identify $C$ with the dual of a block group $H$ of $J$.
For a proper datum $\dim H_{\der}<\dim J_{\der}$ by Lemma~\ref{lem:complexity}.

Since $\std_i(\zeta)^2=1$ for each classical factor, $\zeta^2\in Z(\widehat J)^\circ$.
As $r_w$ fixes $\zeta$ and inner automorphisms fix the center pointwise,
\[
  \zeta^2\in(Z(\widehat J)^\circ)^{W_F}=\C^\times.
\]
Choose $c\in\C^\times$ with $c^{2d}=\zeta^{-2}$.
Multiply the twisted element by $\diag(c)$, then conjugate by scalars to put the cyclic product $u\coloneqq c^d\zeta$ in the first slot.
Now $u\in Z(C)$, $u^2=1$, and the based Weil action fixes $u$.

The elements $u$ and $\prod_i u_{i,-}$ have the same standard images, so $z\in Z(\widehat J)^\circ$.
By~\eqref{eq:block-coefficient-character},
\[
  r_w(u)={}^wz\Bigl(\prod_i\delta_{i,-}(w)\Bigr)\prod_i u_{i,-}.
\]
Thus $r_w(u)=u$ is equivalent to~\eqref{eq:cyclic-sign-commutation}.
When $s_{\mathrm{CM}}=0$ the action on $Z(\widehat J)^\circ=\C^\times$ is trivial, giving the asserted product condition over $F$.

It remains to identify the fibers.
Construct $\eta_0$ from the block discriminants as in Proposition~\ref{prop:clifford-central-comparison}.
It induces the same action on $Z(C)$, so $r_0(w)\rho_w(u)r_0(w)^{-1}=u$.
Set $t\coloneqq \epsilon(w)$ and $y_w\coloneqq k_t\diag(r_0(w))\rtimes w$.
In the products $y_w q\theta$ and $q\theta y_w$ the components over $w\theta$ agree, since
\[
  k_t\theta^t(q)\diag(r_0(w))=q\theta(k_t)\diag(r_0(w))=k_{t+1}\diag(r_0(w)).
\]
The discriminants determine the action on every labeled block, including rank-one orthogonal tori, up to inner automorphism.
Choose $x\in\cH_w$ inducing the same action on $C$ as $\eta_0(1,w)$.
Each coordinate of $xy_w^{-1}$ centralizes $C$ and hence lies in $Z(C)$.
Since $xy_w^{-1}$ also centralizes $q\theta$, Lemma~\ref{lem:twisted-centralizer} gives $xy_w^{-1}\in\diag(C)$.
This proves~\eqref{eq:cyclic-clifford-fibers}.

\noindent\textup{(iii)}\enspace For $0\leq t,t'<d$,
\[
  k_t\theta^t(k_{t'})=\diag(u)^{\lfloor(t+t')/d\rfloor}k_{(t+t')\bmod d}.
\]
Since $\eta_0$ fixes $u$, conjugation by $\diag(r_0(w))$ takes $\rho_w(k_{\epsilon(w')})$ to $k_{\epsilon(w')}$.
Thus the condition for $j$ to be a homomorphism is
\[
  b(w)b(w')u^{\lfloor(\epsilon(w)+\epsilon(w'))/d\rfloor}=b(ww').
\]
For $d=2$ this follows from $\lfloor(\epsilon(w)+\epsilon(w'))/2\rfloor=\epsilon(w)\epsilon(w')$ and additivity of $a$ modulo $4$.
For odd $d$ it follows from $u^{d+1}=1$.
Hence $j$ is an $L$-isomorphism, and~\eqref{eq:cyclic-clifford-splitting} gives finiteness of $m_j(W_F)$.
On $W_E$ we have $k_{\epsilon(w)}=1$, so each projection is $\eta_0\circ t_{b|_{W_E}}$.
In degree two $b(w)=u^{(1-\nu(w))/2}$ on $W_E$.

For the CM sign in the table, write $z=(z_1,z_2)$.
Interchanging the coordinates gives $(z_1/z_2,z_2/z_1)$ on the right of~\eqref{eq:cyclic-sign-commutation}.
Thus $z_1/z_2=-1$ exactly when $\prod_i\delta_{i,-}=\delta_D$.
\end{proof}

For $d=2$ take $c_e$ from the proof of Proposition~\ref{prop:common-quadratic-auxiliary}(c).
Here any Hecke character $\nu$ with $\nu^2=\chi_{E/F}$ suffices.
For $e\in\cA$ set $z_e(w)\coloneqq c_e^{a(w)}\in Z(\widehat J_1)$.

For part~\textup{(b)} let $1\to M\to M_1\to Q\to1$ be an exact sequence of connected complex reductive groups with $Q$ a torus.
Take a semisimple element $s\in M_1$ or, for a Levi subgroup, a torus $s\subset M_1$.
Put $C_1\coloneqq \Cent_{M_1}(s)^\circ$ and $C\coloneqq C_1\cap M$.

\begin{proposition}[Quartic descent on ordinary auxiliary centralizers]\label{prop:common-quartic-source-descent}\leavevmode\par\nobreak
\BCpart{a} The map $z_e$ is a cocycle.
Its character $\Omega_{z_e}$ has finite order and extends $\lambda_e$ on $T(\A_F)$.
It is unramified wherever $J_1$ and $z_e$ are unramified, and trivial at real places where $\nu$ is trivial.

\BCpart{b} We have $C=\Cent_M(s)^\circ$, and the sequence
\[
  1\to C\to C_1\to Q\to1
\]
is exact.
Any automorphism $\Int(g)\circ\beta$ of $M_1$ preserving $M$ and $C_1$ preserves this sequence and induces $\beta$ on $Q$.

In particular, each step of an iterated ordinary endoscopic or Levi chain $H_{1,\mathrm{term}}\to\cdots\to H_1^{(1)}\to J_1$ gives a central extension
\[
  1\to T\to H_1^{(k)}\to H^{(k)}\to1
\]
over $F$ with the same induced kernel $T$.
Viewed in $Z(C_1^{(k)})$, $z_e$ extends $\lambda_e$ to $H_1^{(k)}(\A_F)$ and gives descent of discrete and cuspidal $\lambda_e$-sources to $H^{(k)}(\A_F)$.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace Each $c_j$ is central and Weil invariant, with $c_j^2=[v_{a_j},1]$.
Thus $c_e^4=1$ and additivity of $a$ modulo $4$ makes $z_e$ a continuous central cocycle.
Its projection to $\widehat Z_0$ has coordinates $\nu(w)^{2e_j}=\chi_{E/F}(w)^{e_j}$ and its projection to $\widehat T_{\mathrm{sc}}$ is trivial.
Lemma~\ref{lem:dual-central-character} gives $\Omega_{z_e}$ with the asserted restrictions and local properties.

\noindent\textup{(b)}\enspace Choose a maximal torus $A_1\subset M_1$ containing $s$, so $A_1\subset C_1$.
Since $Q$ is a torus, $D\coloneqq M_{1,\der}\subset M$.
The projection $A_1\surjects M_1/D$ has connected kernel $A_1\cap D$.
Thus the preimage $A_0\coloneqq A_1\cap M$ of $M/D$ is a connected maximal torus of $M$, with $A_1/A_0\simeq Q$.

Since $C_{1,\der}\subset D\subset M$ and $C_1=A_1 C_{1,\der}$,
\[
  C=C_1\cap M=A_0 C_{1,\der}=\Cent_M(s)^\circ.
\]
This gives the exact sequence. The automorphism preserves $C_1\cap M$ and induces $\beta$ on the commutative quotient $Q$.

Apply this argument inductively, starting with $1\to\widehat J\to\widehat J_1\to\widehat T\to1$, and dualize at each step.
The resulting extensions have kernel $T$ over $F$.
Since $z_e(w)\in Z(\widehat J_1)\subset Z(C_1^{(k)})$ has the same projection to $\widehat T$ throughout, Lemmas~\ref{lem:dual-central-character} and~\ref{lem:auxiliary-character-descent} give the character extension and descent at every step.
\end{proof}

Let $1\to T\to M_1\to M\to1$ be a central extension of quasi-split reductive $F$-groups with induced torus kernel.
For ordinary endoscopic data of $M$ and $M_1$ denote the connected dual groups by $C$ and $C_1$, respectively.

\begin{corollary}[Ordinary endoscopy for the auxiliary group]\label{cor:auxiliary-source-inventory}\leavevmode\par\nobreak
\BCpart{a} There is a canonical bijection $\cE_{\el}(M)\isomto\cE_{\el}(M_1)$ preserving based actions and ellipticity.
For corresponding data the sequence $1\to C\to C_1\to\widehat T\to1$ is exact.

\BCpart{b} For $J_1\to J$ as in Proposition~\ref{prop:common-quadratic-auxiliary}(c), every iterated elliptic ordinary endoscopic chain $H_{1,\mathrm{term}}\to\cdots\to H_1^{(1)}\to J_1$ is induced step by step from a chain $H_{\mathrm{term}}\to\cdots\to H^{(1)}\to J$ of the same kind.
Its groups $H^{(k)}$ are block groups satisfying~\eqref{eq:ordinary-inventory-determinants}, with canonical embeddings $\eta_0$ as in Proposition~\ref{prop:ordinary-clifford-inventory}.

If $J$ is real elliptic and $\pi$ is C-cohomological, every contributing source along the chain descends to a real-elliptic group and is cohomological in C-normalization.
No terms induced from proper Levi subgroups occur.
\end{corollary}
\begin{proof}
\noindent\textup{(a)}\enspace Compare \cite[Lemma 7.2.11]{KSZ}. We give a direct argument.
Regard ordinary data as pairs $(s,\cH)$ with $\cH$ a subgroup of the $L$-group, and put $Z\coloneqq Z(\widehat M_1)^\circ$.
Since $\widehat M\supset\widehat M_{1,\der}$, we have
\[
  \widehat M_1=\widehat M Z,\qquad Z\surjects\widehat T,\qquad \widehat M\cap Z(\widehat M_1)=Z(\widehat M).
\]
To $(s,\cH)$ for $M$ attach $(s,\cH Z)$ for $M_1$.
By Proposition~\ref{prop:common-quartic-source-descent}(b) its connected centralizer is $C_1=CZ$ and the sequence in~(a) is exact.

Conversely let $(s_1,\cH_1)$ be an ordinary datum for $M_1$.
Multiply $s_1$ by an element of $Z$ to get $s\in\widehat M$, and put $\cH\coloneqq \cH_1\cap{}^LM$.
As $Z\subset C_1\subset\cH_1$ surjects onto $\widehat T$, the group $\cH$ surjects onto $W_F$, $\cH_1=\cH Z$ and $\cH\cap\widehat M=C_1\cap\widehat M=\Cent_{\widehat M}(s)^\circ$.
The commutator cocycle of $s$ on $\cH$ takes values in $\widehat M\cap Z(\widehat M_1)=Z(\widehat M)$ and is locally trivial in $Z(\widehat M_1)$.
Since $T$ is induced, $\widehat T^{W_{F_v}}$ is connected, and taking Lie algebra invariants for the finite action shows that $Z^{W_{F_v}}$ surjects onto it.
Thus $H^1(W_{F_v},Z(\widehat M))\to H^1(W_{F_v},Z(\widehat M_1))$ is injective, and the cocycle is locally trivial in $Z(\widehat M)$.

We show that $\cH$ splits over $W_F$.
Let $w\mapsto g(w)\rtimes w$ be a section of $\cH_1$ and let $K/F$ be a finite Galois extension over which $M_1$ splits.
On $W_K$ the commutator cocycle is a character that is trivial at every place, hence trivial.
Thus $g|_{W_K}$ is a homomorphism into $\Cent_{\widehat M_1}(s)$, and after enlarging $K$ its values lie in $C_1\subset\cH_1$.
Hence $1\rtimes W_K\subset\cH_1\cap{}^LM=\cH$.
The stabilizer in $\cH$ of a Borel pair of $\Cent_{\widehat M}(s)^\circ$ surjects onto $W_F$ with kernel the torus of the pair.
It is pulled back from an extension of $\Gal(K/F)$ by this torus, so it splits over $W_F$ by \cite[Lemma 4]{Lan79} (cf.\ \cite[\S2.2, p.~22]{KottwitzShelstad}).

Since $Z\cap\widehat M\subset Z(\widehat M)\subset C$, we have $\cH Z\cap{}^LM=\cH$.
If $g\in\widehat M$ and $z\in Z$ are such that $gz$ carries $(s,\cH Z)$ to $(s',\cH'Z)$, then $g$ does so too and carries $(s,\cH)$ to $(s',\cH')$.
Thus the two constructions are inverse to each other on equivalence classes.
They preserve based actions, and unramified data where the extension is unramified.
Passing from $M$ to $M_1$ adds $\dim\widehat T^{W_F}$ to the dimension of the Weil invariants of both $Z(C)$ and $Z(\widehat M)$, so ellipticity is preserved.

\noindent\textup{(b)}\enspace Apply~(a) inductively along the chain from $J_1$.
Proposition~\ref{prop:ordinary-clifford-inventory} identifies the block groups and their canonical embeddings.
Corollary~\ref{cor:nonregular-ordinary-sources}(a) gives the archimedean assertions.
\end{proof}

Keep $\nu$ and $z_e$ from Proposition~\ref{prop:common-quartic-source-descent}.
Write $H_1$ and $H$ for the terminal groups of the corresponding chains in Corollary~\ref{cor:auxiliary-source-inventory}, with duals $C_1$ and $C$.
Since $C_1=C\,Z(\widehat J_1)^\circ$ already admits a pinned $L$-splitting, we first absorb any intermediate auxiliary $z$-extension by Lemma~\ref{lem:dual-central-character}.

Let $\eta_1:{}^LH_1\to{}^LJ_1$ be the composite $L$-embedding, with $m_{\eta_1}$ of finite image.
Its Weil section $\eta_1(1,w)$ projects to a cocycle $b_1(w)$ in $\widehat T$.
Let $\sigma_1$ be a discrete source on $H_1(\A_F)$ mapping to kernel parameter $\lambda_e$ on $J_1$.
Its kernel parameter on $H_1$ is then $\lambda_e b_1^{-1}$.

Extend the Weil section of the composite canonical embedding $\eta_0:{}^LH\to{}^LJ$ to $\kappa_0:{}^LH_1\to{}^LJ_1$ via $C_1=C\,Z(\widehat J_1)^\circ$.
Put $z_1(w)\coloneqq \eta_1(1,w)\kappa_0(1,w)^{-1}$.

\begin{proposition}[Correcting an ordinary auxiliary section along a chain]\label{prop:auxiliary-section-correction}\leavevmode\par\nobreak
\BCpart{a} We have $\eta_1=\kappa_0\circ t_{z_1}$, where $z_1\in Z^1(W_F,Z(C_1))$ factors through a finite Galois quotient and projects to $b_1$.
The twist $\sigma_1\otimes\Omega_{z_1}\otimes\Omega_{z_e}^{-1}$ is trivial on $T(\A_F)$ and descends to a discrete representation $\bar\sigma$ of $H(\A_F)$, cuspidal if $\sigma_1$ is.

For $w\mid v$ at a finite place $v$ where $H_1$, $\eta_1$, $\nu$ and $\sigma_1$ are unramified, we have
\begin{equation}\label{eq:auxiliary-restricted-parameter}
  \eta_1\circ\phi_{\sigma_1,v}|_{W_{E_w}}=\eta_0\circ t_{z_e|_{W_{E_w}}}\circ\phi_{\bar\sigma,v}|_{W_{E_w}}\qquad\text{inside }{}^LJ\subset{}^LJ_1.
\end{equation}

\BCpart{b} Suppose the models, $T$, $\eta_0$, $E/F$, and $\nu$ are unramified at a finite place $v$.
If full spherical transfer selects $\sigma_1$ on $H_1$, then $\bar\sigma$ is spherical at $v$ via $K_{H_1,v}\surjects K_{H,v}$, and for $w\mid v$
\[
  \kappa_0\circ\phi_{\sigma_1\otimes\Omega_{z_1},v}|_{W_{E_w}}
    =\eta_0\circ t_{z_e|_{W_{E_w}}}\circ\phi_{\bar\sigma,v}|_{W_{E_w}}.
\]
This agrees with~\eqref{eq:auxiliary-restricted-parameter} wherever $z_1$ is also unramified.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace At each step $\ker(C_1\to\widehat T)=C$ by Proposition~\ref{prop:common-quartic-source-descent}(b).
Since $Z(\widehat J_1)^\circ\surjects\widehat T$, we have $C_1=C\,Z(\widehat J_1)^\circ$.
Inner automorphisms act trivially on this central factor.
Thus the Weil section of $\eta_0$ implements the induced action on $C_1$ and defines $\kappa_0$ with trivial projection to $\widehat T$.

For $w\in W_F$, $z_1(w)$ centralizes $C_1$.
As $C_1$ contains a maximal torus of $\widehat J_1$, this element belongs to $Z(C_1)$.
It defines a cocycle projecting to $b_1$, with $\eta_1=\kappa_0\circ t_{z_1}$.
The two Weil cochains factor through a common finite Galois quotient, so $z_1$ does too and $[z_1]$ has finite order.

By Lemma~\ref{lem:dual-central-character} the kernel character of the twist is $(\lambda_e b_1^{-1})b_1\lambda_e^{-1}=1$.
Lemma~\ref{lem:auxiliary-character-descent} therefore gives $\bar\sigma$.
At the unramified places in~(a), Lemma~\ref{lem:dual-central-character}(1) gives $\phi_{\bar\sigma,v}=z_e^{-1}z_1\phi_{\sigma_1,v}$ in ${}^LH_1$.
Hence
\[
  \eta_1\phi_{\sigma_1,v}=\kappa_0(z_1\phi_{\sigma_1,v})=\kappa_0(z_e\phi_{\bar\sigma,v}).
\]
On $W_{E_w}$ the projection of $z_e$ to $\widehat T$ is $(\chi_{E/F}^{e_j}|_{W_{E_w}})_j=1$.
Thus $z_e$ takes values there in $Z(C)$, where $\kappa_0$ restricts to $\eta_0$.
This proves~\eqref{eq:auxiliary-restricted-parameter}.

The equality holds up to $\widehat J$-conjugacy.
Indeed a conjugator in $\widehat J_1$ projects to $\widehat T^{W_{E_w}}$, a connected torus since $T$ is induced.
Taking Lie algebra invariants for the finite action shows that $(Z(\widehat J_1)^{W_{E_w}})^\circ$ surjects onto this torus.
Removing an invariant central factor leaves a conjugator in $\widehat J$.
Thus we may apply each $\std_i$ to~\eqref{eq:auxiliary-restricted-parameter}.

\noindent\textup{(b)}\enspace Under the stated hypotheses, Corollary~\ref{cor:automorphic-central-good-places} applied to $\eta_1=\kappa_0\circ t_{z_1}$ makes $\sigma_1\otimes\Omega_{z_1}$ $K_{H_1,v}$-spherical.
Here we apply the corollary at each step of the chain. By Lemma~\ref{lem:dual-central-character}(2) multiplying a test function by the character of a cocycle in the dual center multiplies its next transfer by the character of the same cocycle, so the corrections of the successive steps multiply to $\Omega_{z_1,v}$.
Since $\Omega_{z_e,v}$ is unramified and $K_{H_1,v}\surjects K_{H,v}$ by Lemma~\ref{lem:unramified-z-extension}(b), $\bar\sigma$ is $K_{H,v}$-spherical.
Applying the parameter calculation of~(a) to $\sigma_1\otimes\Omega_{z_1}$ and $\kappa_0$ gives the asserted identity.
\end{proof}

Return to Proposition~\ref{prop:cyclic-clifford-extension} for arbitrary prime degree $d$. Let $(H_1,\zeta_1)$ be a $z$-pair for $\cH$, with $p:H_1\to H$ and canonical $\iota_1:{}^LH\to{}^LH_1$.
Write
\[
 \dot w\coloneqq k_{\epsilon(w)}\diag(r_0(w))\rtimes w\in\cH_w,\qquad
 \zeta_1(\dot w)=m_{\zeta_1}(w)\rtimes w.
\]
Let $\sigma_1$ be a discrete spectral source on $H_1(\A_F)$ with the prescribed kernel character.
For a C-normalized target write
\[
  \sigma_1^{\Lnorm}\coloneqq \sigma_1|\simil|^{a_J},\qquad
  \sigma^{\Cnorm}\coloneqq \sigma|\simil|^{a_J-a_H},\qquad
  \sigma^{\Lnorm}\coloneqq \sigma|\simil|^{a_J}.
\]

\begin{corollary}[Auxiliary characters and descent of cyclic sources]\label{cor:cyclic-auxiliary-descent}\leavevmode\par\nobreak
\BCpart{a} There exist a continuous cocycle $z\in Z^1(W_F,Z(\widehat H_1))$ and a discrete representation $\sigma$ of $H(\A_F)$ with
\[
  \zeta_1 j=t_z\iota_1,\qquad p^*\sigma=\sigma_1\otimes\Omega_z^{-1}.
\]
If $m_{\zeta_1}$ has finite image, then $z$ factors through a finite Galois quotient.

Let $v$ be a finite place where $E/F$, $H_1$, $\zeta_1$ and $\sigma_1$ are unramified.
If $d=2$, assume also that $\nu$ is unramified at $v$.
Then for $w\mid v$ and $1\leq k\leq d$ we have
\[
  \pr_k\zeta_1^{-1}\phi_{\sigma_1^{\Lnorm},v}|_{W_{E_w}}
   =\eta_0 t_{b|_{W_{E_w}}}\phi_{\sigma^{\Lnorm},v}|_{W_{E_w}}
   \quad\text{in }{}^LJ
\]
up to $\widehat J$-conjugacy. We may apply any classical standard projection $\std_i$ to this identity. Applying $r_J$ gives
\begin{equation}\label{eq:cyclic-restricted-source}
  \begin{aligned}
  r_J\pr_k\zeta_1^{-1}\phi_{\sigma_1^{\Lnorm},v}|_{W_{E_w}}
  &=r_J\eta_0 t_{b|_{W_{E_w}}}\phi_{\sigma^{\Lnorm},v}|_{W_{E_w}}\\
  &=r_H t_{b|_{W_{E_w}}}\phi_{\sigma^{\Lnorm},v}|_{W_{E_w}}.
  \end{aligned}
\end{equation}

\BCpart{b} If the twisted datum and $E/F$ are unramified outside $S$, one can choose a $z$-pair $(H_1,\zeta_1)$ unramified outside $S$ with $m_{\zeta_1}$ of finite image, even without a quartic lift.

With the lift in degree two, the resulting $z$ has order dividing $4$ and is unramified wherever $H$, $E/F$ and $\nu$ are unramified.
At any such finite $v$, a source $\sigma_1$ selected by spherical transfer on $H_1$ descends via $K_{H_1,v}\surjects K_{H,v}$ to a spherical $\sigma$ satisfying~\eqref{eq:cyclic-restricted-source}.

\BCpart{c} Suppose $J$ is real elliptic and the target $\pi$ is C-cohomological.
Each contributing source descends to a discrete representation of a real-elliptic group, cohomological in C-normalization.
No terms induced from proper Levi subgroups occur.

The same holds after descent from the last group in any chain of ordinary elliptic data starting at $H_1$.
The element $u$ remains central and invariant throughout the chain.
\end{corollary}
\begin{proof}
\noindent\textup{(a)}\enspace The maps $\zeta_1 j$ and $\iota_1$ agree on $C\supset\widehat H_{1,\der}$.
Their ratio on each Weil coset centralizes $C$ in $\widehat H_1$, hence defines a continuous cocycle $z$ in $Z(\widehat H_1)$.
It projects to the prescribed kernel parameter of the $z$-pair \cite[\S2.2]{KottwitzShelstad}.
Since $j(1,w)=\diag(b(w))\dot w$, we have $z(w)=b(w)m_{\zeta_1}(w)$, giving the finiteness assertion.

Lemmas~\ref{lem:dual-central-character} and~\ref{lem:auxiliary-character-descent} give $\sigma$ on $H(\A_F)$.
For compatible representatives at the unramified places,
\[
  \phi_{\sigma_1,v}=t_z\iota_1\phi_{\sigma,v},\qquad
  \zeta_1^{-1}\phi_{\sigma_1,v}=j\phi_{\sigma,v}.
\]
As in Proposition~\ref{prop:auxiliary-section-correction}(a), the induced kernel of $p$ lets us remove an invariant central factor from any conjugator in $\widehat H_1$.
Thus the second equality holds up to $\widehat H$-conjugacy.

The common multiplier twist commutes with the embeddings.
Projecting to the $k$th factor over $W_{E_w}$ gives the first identity by Proposition~\ref{prop:cyclic-clifford-extension}(iii).
Applying $r_J$ and using $r_J\circ\eta_0\simeq r_H$ gives~\eqref{eq:cyclic-restricted-source}.

\noindent\textup{(b)}\enspace For odd $d$ take $\zeta_1\coloneqq \iota_1 j^{-1}$ with the $z$-extension unramified outside $S$.
Then $m_{\zeta_1}(w)=b(w)^{-1}$.
In degree two we first construct the $z$-pair independently of $\nu$.
Form the Weil-equivariant quotient
\[
  \widehat H_0\coloneqq (C\times\C^\times)/\langle(u,-1)\rangle,\qquad c\coloneqq [1,i],\quad c^2=[u,1].
\]
Embed $\cH$ into ${}^LH_0$ by
\[
  \diag(h)\dot w\longmapsto[h,1]c^{\epsilon(w)}\rtimes w.
\]
The kernel parameter is $\chi_{E/F}$.
Choose a $z$-extension $H_1\to H_0$ split over the compositum of the discriminant and norm fields of $H$ by Lemma~\ref{lem:unramified-z-extension}(a).
By Lemma~\ref{lem:unramified-z-extension}(b) the composite $H_1\to H$ is a $z$-extension with induced kernel unramified outside $S$.

Given $\nu$, put $z_\nu(w)\coloneqq c^{a(w)}$. Then $z=z_\nu$ has order dividing $4$.
At any finite place where $H$, $E/F$, and $\nu$ are unramified, $\Omega_{z_\nu,v}$ is unramified and Lemma~\ref{lem:spherical-transfer-unramified-place}(ii) makes $\sigma_1$ $K_{H_1,v}$-spherical.
Since $K_{H_1,v}\surjects K_{H,v}$ by Lemma~\ref{lem:unramified-z-extension}(b), $\sigma$ is $K_{H,v}$-spherical.

\noindent\textup{(c)}\enspace At each real place $E/F$ splits and $\nu_\infty=1$ when $d=2$.
Thus every coordinate of $j|_{W_\R}$ agrees with $\eta_0|_{W_\R}$.
For the auxiliary choices in~(b) the correcting character is trivial there.
For a general $z$-pair it is the adjusted representation $\sigma_1\otimes\Omega_z^{-1}$ whose infinitesimal character descends under the canonical embedding.

In degree two, for the choices in~(b), $\Omega_{z_\nu}$ extends to each ordinary step by Proposition~\ref{prop:common-quartic-source-descent}(b), since $c$ is central and invariant.
In odd degree the correction is trivial.
Comparing sections as in Proposition~\ref{prop:auxiliary-section-correction} identifies the terminal sources with sources on the corresponding block groups of $H$ (Corollary~\ref{cor:auxiliary-source-inventory}(a)).

The correction also descends any inducing datum on a Levi, since a central projection identifies the unipotent radicals and their modulus characters.
Applying the archimedean argument of Corollary~\ref{cor:nonregular-ordinary-sources}(a) to the block embeddings gives real ellipticity and cohomology in C-normalization and excludes terms induced from proper Levi subgroups.

Finally $u\in Z(C)$ remains central in each successive connected centralizer.
Each Weil action differs from the preceding one by inner automorphisms of the preceding group, so it still fixes $u$.
\end{proof}

\section{Cyclic base change in solvable towers}\label{s:solvable-towers}
We first construct towers with given local behavior and choose packet members with Iwahori invariants.
We then prove Theorem~\ref{thm:BC-base-change} by excluding the proper sources in Proposition~\ref{prop:cyclic-nonregular-base-change}.

\subsection{Prescribing completions by Grunwald--Wang}\label{ss:gw-towers}

Let $F$ be totally real. We use the steps $(E/F,\nu)$ of Definition~\ref{def:cyclic-base-change}.

\begin{proposition}[Prescribed completions and quartic lifts]\label{prop:local-tower-supply}

\BCpart{a}\label{prop:quartic-quadratic-supply}\ignorespaces Let $M/F$ be finite and $T$ a finite set of finite places of $F$.
There are infinitely many quadratic steps $(E/F,\nu)$ with $E$ linearly disjoint from $M$, split at $T$, and $\nu_v=1$ for $v\in T$.

\BCpart{b}\label{prop:quartic-local-towers}\ignorespaces Let $N/F$ be finite Galois and $P,T$ disjoint finite sets of finite places.
Fix finite Galois extensions $L_v/F_v$ for $v\in P$.
There is a tower of such steps
\[
 F=F_0\subset\cdots\subset F_r=K,\qquad
 2\mid[K:F],\qquad K\cap N=F,
\]
with solvable normal closure, split completely at $T$, and $K_w\supset L_v$ for every $w\mid v\in P$.
If we omit the quartic lifts we can require $K_w=L_v$.
\end{proposition}
\begin{proof}
We use Grunwald--Wang \cite[Chapter X, Theorem 5]{ArtinTate}, \cite[Theorem 2.2]{WangGrunwald} only for $m$ prime or $m=4$.
The exceptional case requires $8\mid m$.

At each step over a totally real field $K$, prescribe trivial characters at infinity and at the places required to split.
To ensure disjointness from a finite Galois extension $B/K$, choose by Chebotarev an additional place $q$ split in $B$.
Prescribe an unramified character of order $m$ there.
The resulting global character $\lambda$ has order $m$.
The field cut out by $\lambda$ for $m$ prime, or by $\lambda^2$ for $m=4$, has prime degree and is inert at $q$, hence disjoint from $B$.

\noindent\textup{(a)}\enspace Apply this construction with $m=4$, $K=F$, $B$ the Galois closure of $M$, and splitting set $T$.
Take $\nu=\lambda$ and repeat after adjoining the preceding quadratic fields to $B$.

\noindent\textup{(b)}\enspace For $k/\Q_p$ finite, a quadratic character $\chi$ of $k^\times$ has a square root if and only if $\chi(-1)=1$.
Necessity is immediate.
For sufficiency extend the character $x^2\mapsto\chi(x)$ of $(k^\times)^2/(k^\times)^4$ to $k^\times/(k^\times)^4$.

For $k=F_v$ take the unramified quadratic extension $k_1/k$ and put $k_2\coloneqq k_1(\sqrt{-1})$.
The first step has an unramified quartic lift.
If $k_2\ne k_1$, its character is trivial on $-1$ since the invariant of $(-1,-1)_k$ becomes zero over $k_1$.
Thereafter $-1$ is a square.

Finite local Galois groups are solvable.
Refine $L_vk_2/k_2$ into cyclic steps of prime degree.
For exact completions without quartic lifts, refine $L_v/F_v$ directly.

Realize one local step of degree $p$ at a time over the current global field $K$.
Prescribe it at every place above $v$, using the chosen identifications of the completions.
Use its character with $m=p$, except when a quartic lift is required, in which case use the lift with $m=4$.
Keep all places above $(P\smallsetminus\{v\})\cup T$ split.
Taking $B\coloneqq NK$ preserves disjointness at each step.

The normal closure remains solvable since each step adjoins a compositum of cyclic extensions to the preceding normal closure.
If the final degree is odd, apply~(a) over the top field with splitting above $P\cup T$ and disjointness from the compositum with $N$.
\end{proof}

\subsection{Iwahori invariants in a packet}\label{ss:derived-iwahori-base-change}
Let $k$ be a nonarchimedean local field of characteristic zero.

Let $G$ be $\GSp_{2n}$ or split $\GSO_{2n}$, $n\geq1$, and put $G^0\coloneqq \ker(\simil)$.
Let $\tau$ be an irreducible smooth representation of $G(k)$ with unramified central character.

\begin{lemma}[Twisting by a quadratic character]\label{lem:derived-iwahori-twist}
If $\tau|_{G^0(k)}$ has Iwahori invariants, then so does $\tau\otimes(\varkappa\circ\simil)$ on $G(k)$ for some $\varkappa:k^\times\to\{\pm1\}$, with unchanged central character.
\end{lemma}
\begin{proof}
For split $\GSO_2$ take $\varkappa=1$.
Otherwise choose a standard Iwahori $I$ and put $I^0\coloneqq I\cap G^0(k)$.
By conjugacy $\tau^{I^0}\ne0$.
The section $u\mapsto\diag(uI_n,I_n)$ splits
\[
  1\longrightarrow I^0\longrightarrow I\xrightarrow{\simil}\cO_k^\times\longrightarrow1.
\]
Choose an $I/I^0$-eigenvector in the finite-dimensional $I$-span of a nonzero vector in $\tau^{I^0}$.
Its character $\eta$ satisfies $\eta(a^2)=1$ for $a\in\cO_k^\times$ since $aI_{2n}$ acts trivially.
Extend $\eta^{-1}$ to $\varkappa$ by assigning a uniformizer value $1$.
The vector is now $I$-fixed and the twist is trivial on scalars.
\end{proof}

Let $G^0$ be symplectic or quasi-split even special orthogonal over $k$, and let $\phi\in\overline\Phi^+_{\mathrm{unit}}(G^0)$ as in \cite[\S3.2]{Xu-GSpGSO}, \cite[\S2.2]{XuGlobal}.
This includes localizations of generic global parameters \cite[Proposition 3.10, Theorem 3.12]{Xu-GSpGSO}.

\begin{lemma}[Iwahori invariants after restriction of a parameter]\label{lem:classical-packet-iwahori}
If $L/k$ is finite, $G^0_L$ is split and $\phi|_{I_L}=1$, the packet of $\phi|_{W_L\times\SU(2)}$ contains a representation with Iwahori invariants.
Such $L$ exist and can be taken Galois over $k$.
\end{lemma}
\begin{proof}
Choose an open normal subgroup of $\Gamma_k$ fixing the discriminant field and meeting $I_k$ inside the open kernel of $\phi|_{I_k}$.
Its fixed field gives the last assertion.

For bounded $\phi$ apply \cite[Lemmas 5.1.1 and 5.2.1]{TaibiEigenvarieties} (Lemmas 6.1.1 and 6.2.1 in the preprint).
For $\SL_2$ use the unramified principal series or Steinberg, and for a split torus use local class field theory.

In general decompose the parameter over $L$.
Each pair $\rho|\cdot|_k^{\pm a}$ in the definition of $\overline\Phi^+_{\mathrm{unit}}$ restricts to pairs $\rho'|\cdot|_L^{\pm a}$, where $\rho'$ runs through the constituents of $\rho|_{W_L\times\SU(2)}$ and $0<a<1/2$.
Thus \cite[\S\S3.2, 4.2, Proposition 3.11]{Xu-GSpGSO} gives the packet by irreducible normalized induction.

The bounded inducing parameter is trivial on $I_L$.
On the classical factor use the bounded case.
On the general linear factors use normalized inductions of unramified twists of Steinberg representations \cite[Proposition 2.6]{Casselman80}.
Induction preserves Iwahori invariants by extending a fixed vector to a section supported on $PI$, with $P$ the inducing parabolic and $I$ the standard Iwahori.
\end{proof}

Let $K$ be totally real and let $G$ be $\GSp_{2n}$ or quasi-split $\GSO_{2n}^{D/K}$.
Suppose $\tau$ occurs discretely on $G(\A_K)$ with unitary central character $\omega$ and generic classical parameter $\phi\in\overline\Phi(G^0)$.
Fix the translate $\bigotimes'_v\widetilde\Pi_v$ of Xu's global packet containing $\tau$.
Recall \cite[(2.18) and \S4]{XuGlobal} that
\[
  \cS_{\widetilde\phi}=\ker\Bigl(\alpha:\cS_\phi\longrightarrow\Hom\bigl(G(\A_K)/G(K)Z_G(\A_K)G^0(\A_K),\C^\times\bigr)\Bigr).
\]

For a finite set $T$ of places and choices $\tau'_v\in\widetilde\Pi_v$ at $v\in T$, put
\[
 \tau'\coloneqq \bigotimes_{v\in T}\tau'_v\otimes\bigotimes_{v\notin T}'\tau_v.
\]
We prescribe components up to outer conjugation at each place for $\GSO_{2n}^{D/K}$ and literally for $\GSp_{2n}$.

\begin{proposition}[Changing local components in a packet]\leavevmode\par\nobreak
\BCpart{a}\label{prop:generic-packet-replacement}\ignorespaces Suppose
\begin{equation}\label{eq:packet-replacement-condition}
  \prod_{v\in T}\frac{\langle x_v,\tau'_v\rangle}{\langle x_v,\tau_v\rangle}=1\qquad(x\in\cS_{\widetilde\phi}).
\end{equation}
Then $\tau'$ occurs discretely with central character $\omega$.
If $\tau'_\infty$ is tempered, $\tau'$ is cuspidal.

Every choice is allowed when $\cS_{\widetilde\phi}=1$, in particular when $\phi$ is simple.

\BCpart{b}\label{prop:global-derived-iwahori}\ignorespaces Suppose $\cS_{\widetilde\phi}=1$ and $T$ consists of finite places with $G$ split and $\phi_v|_{I_v}=1$.
We may choose the local members so that $\tau'_v|_{G^0(K_v)}$ has Iwahori invariants for every $v\in T$.
This preserves the full spin polynomials outside $T$.
If $\tau_\infty$ is tempered, $\tau'$ is cuspidal.
\end{proposition}
\begin{proof}
\noindent\textup{(a)}\enspace By \cite[Theorem 4.1(2)]{XuGlobal}, occurrence in the fixed translate amounts to triviality of the global pairing on $\cS_{\widetilde\phi}$.
This holds for $\tau$, hence for the new choices by~\eqref{eq:packet-replacement-condition}.
Apply \cite[Theorem 4.3]{WallachCuspidal} for cuspidality.
For simple $\phi$, $\Cent_{\SO}(\phi)\subset\{\pm1\}$ maps trivially to $\cS_\phi$ \cite[Lemma 2.2(1)]{XuGlobal}.

\noindent\textup{(b)}\enspace At $v\in T$ apply Lemma~\ref{lem:classical-packet-iwahori} with $L=K_v$.
We explain why the resulting classical member $\sigma_v$ occurs on restriction from the \emph{fixed} translate $\widetilde\Pi_v$.

For bounded parameters the central character on $Z_G(K_v)\cap G^0(K_v)$ is common to the classical packet and agrees with $\omega_v$ there.
Extend $\sigma_v$ by $\omega_v$ to $Z_G(K_v)G^0(K_v)$ and take a constituent of induction from this finite-index subgroup containing $\sigma_v$ on restriction.
By \cite[(2.8)--(2.9)]{XuGlobal} this constituent belongs to a multiplier twist of the fixed packet.
Undoing that twist does not change the restriction.

For unbounded parameters write $P=MN$ and $\widetilde P=\widetilde MN$ for the corresponding parabolics, with
\[
 M=M_{\GL}\times G^0_0,\qquad \widetilde M=M_{\GL}\times G_0.
\]
Keep the general linear factors and lift the classical factor by the bounded case, using restriction of characters for tori.
By \cite[Remark 4.7(4)]{Xu-GSpGSO}, \cite[\S2.2]{XuGlobal} inducing these lifts with the same real exponents gives the desired packet up to a multiplier twist.

Since $G$ is split, $\simil(\widetilde P(K_v))=K_v^\times$.
Thus $G(K_v)=\widetilde P(K_v)G^0(K_v)$, and the modulus characters agree on $P$.
Hence
\[
 I_{\widetilde P}(\widetilde\sigma)|_{G^0(K_v)}
   \simeq I_P\bigl(\widetilde\sigma|_{M(K_v)}\bigr).
\]
This includes the Siegel case with $G_0=\Gm$.
Again remove the multiplier twist.
Conjugation and the diagram involution preserve Iwahori invariants up to conjugacy of the subgroup.
Part~(a) now applies at all $v\in T$.
\end{proof}

\subsection{Stable cyclic base change in towers}\label{ss:stable-base-change-towers}

Let $K/F$ be a tower of cyclic extensions of prime degree over a number field $F$.
For a continuous semisimple $\rho:\Gamma_F\to\GL_m(\lql)$ unramified outside finitely many places, put
\[
 \cH_\rho\coloneqq \overline{\rho(\Gamma_F)}^{\,\mathrm{Zar}},\qquad
 F_\rho\coloneqq \overline F^{\,\rho^{-1}(\cH_\rho^\circ)}.
\]
We say $\rho$ realizes $\Pi$ on $\GL_m(\A_F)$ if their Frobenius polynomials agree almost everywhere.

For part~\textup{(b)}, given $\Pi_1,\ldots,\Pi_r$ realized by $R_1,\ldots,R_r$, put
\[
 \phi\coloneqq \boxplus_i\Pi_i,\qquad
 \phi_K\coloneqq \boxplus_i\BC_{K/F}(\Pi_i),\qquad
 R\coloneqq \bigoplus_i R_i.
\]
Let $\omega_i$ denote the central character of $\Pi_i$.
Fix any finite set of finite-order Hecke characters of $F$ and let $N$ be the compositum of $F_R$ and their fields.

\begin{lemma}[Cuspidality in towers]\label{lem:stable-generic-field}\leavevmode\par\nobreak
\BCpart{a}\label{lem:standard-cuspidality-field}\ignorespaces If $\rho$ realizes a cuspidal $\Pi$ and $K\cap F_\rho=F$, then $\BC_{K/F}(\Pi)$ is cuspidal.

\BCpart{b} Suppose $K$ and $F$ are totally real and $K\cap N=F$.
Assume the $\Pi_i$ are distinct self-dual cuspidal representations with quadratic central characters, and their real parameters are multiplicity-free sums of irreducible self-dual orthogonal representations.

Then the $\BC_{K/F}(\Pi_i)$ are cuspidal, pairwise distinct and orthogonal.
Restriction preserves and reflects all relations among the $\omega_i$ and the prescribed characters.
In particular, for $\phi$ as in Lemma~\ref{lem:generic-standard-galois}, we have $\cS_{\widetilde\phi_K}\simeq\cS_{\widetilde\phi}$.
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace For each intermediate field $F_i$ the closure of $\rho(\Gamma_{F_i})$ contains $\cH_\rho^\circ$ by finite index and meets every component by disjointness from $F_\rho$.
Thus it equals $\cH_\rho$, and the restriction remains semisimple.

Suppose the first loss of cuspidality occurs at $F_{i+1}/F_i$.
By \cite[Chapter 3, Theorem 4.2]{ArthurClozel} the cuspidal representation over $F_i$ has a self-twist by a nontrivial character $\eta$ of $\Gal(F_{i+1}/F_i)$.
By cyclic base change, $\rho|_{\Gamma_{F_i}}$ realizes $\BC_{F_i/F}(\Pi)$. Chebotarev and Brauer--Nesbitt therefore give an intertwiner
\[
 A\rho(g)A^{-1}=\eta_\ell(g)\rho(g)\qquad(g\in\Gamma_{F_i}).
\]
But $A$ centralizes $\rho(\Gamma_{F_{i+1}})$, hence its closure $\cH_\rho$, forcing $\eta=1$. This contradiction proves~(a).

\noindent\textup{(b)}\enspace Projection gives $F_{R_i}\subset F_R$ for each $i$, so~(a) gives cuspidality.
By density of $R(\Gamma_K)$ in the Zariski closure of $R(\Gamma_F)$,
\[
 \Hom_{\Gamma_K}(R_i,R_j)=\Hom_{\Gamma_F}(R_i,R_j).
\]
If two base changes coincided, Chebotarev and Brauer--Nesbitt would give $R_i|_{\Gamma_K}\simeq R_j|_{\Gamma_K}$, hence $R_i\simeq R_j$ by the displayed identity. Strong multiplicity one would then give $\Pi_i\simeq\Pi_j$.

Self-duality persists.
The real parameters are unchanged and admit no nondegenerate invariant alternating form, excluding symplectic type.

Each $\det R_i=\omega_{i,\ell}$ is trivial on the connected monodromy group.
All the characters therefore factor through $\Gal(N/F)$, onto which $\Gamma_K$ surjects.
This proves the assertion on relations, and the component groups agree by \cite[Lemma 6.6]{Xu-GSpGSO} and~\eqref{eq:generic-similitude-component} below.
\end{proof}

For $\phi=\boxplus_{i=1}^r\Pi_i$, let $m_i$ and $\omega_i$ be the degree and central character of $\Pi_i$.
For $I\subset\{1,\ldots,r\}$ put
\[
 m_I\coloneqq \sum_{i\in I}m_i,\qquad \omega_I\coloneqq \prod_{i\in I}\omega_i.
\]

\begin{lemma}[A determinant criterion for stability]\label{lem:stable-generic-component}\leavevmode\par\nobreak
\BCpart{a} For $\pi^{\Lnorm}\in\Acusp^{\Lnorm}(\GSp_{2n})_\xi$ and $\phi$ as in Lemma~\ref{lem:generic-standard-galois}, we have
\begin{equation}\label{eq:generic-similitude-component}
\begin{split}
  \cS_\phi&=\Bigl\{(\epsilon_i)\in\{\pm1\}^r:\prod_{i=1}^r\epsilon_i^{m_i}=1\Bigr\},\\
  \cS_{\widetilde\phi}&=\ker\Bigl(\alpha:\cS_\phi\to\Hom(\A_F^\times/F^\times,\{\pm1\}),\ (\epsilon_i)\mapsto\prod_{\epsilon_i=-1}\omega_i\Bigr).
\end{split}
\end{equation}

\BCpart{b} For $J$ as in Theorem~\ref{thm:BC-base-change}, suppose $\sigma\in\Adisc(J)_\xi$ has discrete generic classical parameter $\phi$ with multiplicity-free self-dual real constituents, as in Lemma~\ref{lem:generic-standard-galois} or Corollary~\ref{cor:regular-common-generic}.

Then $\sigma$ fails \textup{(ST)} precisely when some $\varnothing\ne I\subsetneq\{1,\ldots,r\}$ with $m_I$ even satisfies
\begin{equation}\label{eq:stable-source-sign-condition}
  \omega_I\in\begin{cases}\{1\},&J=G,\\ \{1,\delta_D\},&J=J(G,D).\end{cases}
\end{equation}
For $J=\GSp_{2n}$, condition \textup{(ST)} is therefore equivalent to $\cS_{\widetilde\phi}=1$.
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace The centralizer in $\SO_{2n+1}$ acts by signs.
The determinant on the negative eigenspace is $\prod_{\epsilon_i=-1}\omega_i$, giving $\alpha$ by~\eqref{eq:block-coefficient-character} and \cite[Lemma 6.6]{Xu-GSpGSO}.

\noindent\textup{(b)}\enspace Write $V=V_+\perp V_-$ for the first proper decomposition, with $0<\dim V_-<\dim V$ and $\dim V_-$ even.
Let $\Delta$ be the determinant character on $V_-$.
In type $D_n$ interchanging the summands replaces $\Delta$ by $\delta_{D_0}\Delta$.
For $J=G$, ordinariness amounts to $\Delta=1$ after a possible interchange, by~\eqref{eq:block-coefficient-character} and Proposition~\ref{prop:ordinary-clifford-inventory}.

For $J=J(G,D)$ the central torus allows a further coboundary.
Write $\delta_D(w)=(-1)^{\epsilon_D(w)}$ and take a representative $(a,b)$ in the dual CM torus.
After the possible interchange, the commutator in the common central quotient is
\begin{equation}\label{eq:stable-source-cm-commutator}
  \bigl(\Delta(w),\Delta(w)\bigr)\bigl(b/a,a/b\bigr)^{\epsilon_D(w)}.
\end{equation}
By Lemma~\ref{lem:center-hasse} we may test triviality globally.
Restricting to $W_D$ first, then evaluating on $W_F\smallsetminus W_D$, gives exactly two possibilities
\[
        (\Delta,b/a)=(1,1)\quad\text{or}\quad(\delta_D,-1).
\]

\emph{Necessity.} If \textup{(ST)} fails, absorb $z$ into the source by twisting by $\Omega_z$, restricted to the Levi if needed (Definition~\ref{def:spectral-stability}).
The transferred central and infinitesimal characters apply to this adjusted source.
Proposition~\ref{prop:cohomological-no-unitary-levi}(b) and Corollary~\ref{cor:nonregular-ordinary-sources}(a) exclude terms induced from proper Levi subgroups.

The comparison at the end of \S\ref{ss:standard-galois} identifies $\Delta=\omega_I$ with $m_I=\dim V_-$.
This gives~\eqref{eq:stable-source-sign-condition}, replacing $I$ by $I^c$ in type $D_n$ if necessary.

\emph{Sufficiency.} Suppose $I$ satisfies~\eqref{eq:stable-source-sign-condition}.
At a real place each irreducible two-dimensional orthogonal constituent of $W_\R$ has determinant $\sgn$.
The only possible lines are $\mathbf1$ and $\sgn$, each at most once.
An even-dimensional summand contains both lines or neither.
Its determinant in dimension $2a$ is therefore $\sgn^a$.

Thus every even block is real elliptic, including the complement if even.
A two-dimensional block gives a CM torus.
Choosing $b/a$ as above when the torus is present gives a proper ordinary elliptic datum.
In type $C_n$ the classical embedding twists the odd complement by the discriminant character to give its underlying parameter determinant one.

Lemma~\ref{lem:regular-no-gl-type} gives $\phi_b=0$.
Apply Theorem~\ref{thm:xu-global-packet-transfer} and Proposition~\ref{prop:regular-packet-source-selection} to the two blocks.

For $J(G,D)$ first extend the unitary twist to the product by Proposition~\ref{prop:product-satake}.
Apply the packet argument on the classical factor and keep the torus character.
If $\omega_I=\delta_D$ the coefficient character is trivial on the common multipliers, which are norms.

Restrict back as in Proposition~\ref{prop:finite-place-source-repair}.
The real parameters are tempered by the hypothesis on their constituents.
Hence the representations are cuspidal by \cite[Theorem 4.3]{WallachCuspidal}, and Lemma~\ref{lem:spherical-derived-restriction}(b) applies with $T=\varnothing$.
The dual quotient gives matching Satake classes almost everywhere.
Proposition~\ref{prop:block-coefficient-lattice} restores the normalization, giving a proper source in Definition~\ref{def:spectral-stability}.
\end{proof}

Let $K$ be totally real and $J_K$ as in Lemma~\ref{lem:stable-generic-component}(b).
Let $\sigma_K\in\Adisc(J_K)_{\xi_K}$ have discrete generic classical parameter $\phi_K=\boxplus_{i=1}^r\Pi_{i,K}$.
Take a step $(E/K,\nu)$ as in Definition~\ref{def:cyclic-base-change} and $S\supset S_{\infty,K}$ containing the ramification of $J_K,\sigma_K,E/K$.
Put $\Pi_{i,E}\coloneqq \BC_{E/K}(\Pi_{i,K})$ and denote its central character by $\omega_{i,E}$.

\begin{lemma}[Determinants of proper sources over $E$]\label{lem:proper-chain-sign-obstruction}
Suppose the $\Pi_{i,E}$ remain distinct unitary self-dual cuspidal representations of orthogonal type.
If a proper endoscopic chain contributes to \textup{(i)} or \textup{(ii)} of Proposition~\ref{prop:cyclic-nonregular-base-change} outside $S$, the $\omega_{i,E}$ satisfy~\eqref{eq:stable-source-sign-condition} over $E$ for some $\varnothing\ne I\subsetneq\{1,\ldots,r\}$ with $m_I$ even.
\end{lemma}
\begin{proof}
The real infinitesimal character excludes all terms induced from proper Levi subgroups by Proposition~\ref{prop:cohomological-no-unitary-levi}(b) and Corollaries~\ref{cor:nonregular-ordinary-sources}(a), \ref{cor:auxiliary-source-inventory} and~\ref{cor:cyclic-auxiliary-descent}.
Thus the chain ends in a discrete source.

The auxiliary groups used for localization are unramified outside $S$ independently of $\nu$ (Lemma~\ref{lem:unramified-z-extension}).
Only for the comparison below do we also omit the primes ramified in $\nu$.

Let $V_-$ be the negative eigenspace at the first proper step, and $\Delta_E$ its determinant over $E$ before correction.
We have $0<\dim V_-<\dim V$ and $2\mid\dim V_-$.
We check the criterion of Lemma~\ref{lem:stable-generic-component} in three cases.

\emph{Principal datum.} For $e=0$ the first proper step is ordinary over $K$.
Restrict its determinant to $E$.
There is no correction.

\emph{Auxiliary datum.} If $e\ne0$ then $[E:K]=2$.
Corollary~\ref{cor:auxiliary-source-inventory} again gives an ordinary decomposition over $K$.
In~\eqref{eq:auxiliary-restricted-parameter}, for $w\in W_E$ we have
\[
 z_e(w)=v_e^{(1-\nu(w))/2},\qquad
 \std(z_e(w))=
 \begin{cases}
 I,&\std(v_e)=I,\\
 \nu(w)I,&\std(v_e)=-I.
 \end{cases}
\]

\emph{Proper twisted datum.} Restrict~\eqref{eq:cyclic-sign-commutation} to $W_E$ and use~\eqref{eq:stable-source-cm-commutator} if the torus is present.
This gives the criterion over $E$.
In~\eqref{eq:cyclic-restricted-source} we have $b|_{W_E}=1$ in odd degree.
In degree two $b(w)=u^{(1-\nu(w))/2}$ acts by $\nu(w)$ on $V_-$ for $w\in W_E$.

In both quadratic cases the correction has determinant one on $V_-$ since $(\nu|_{W_E})^2=1$ and $\dim V_-$ is even.
All later connected dual groups act on $V_-$ through $\SO(V_-)$.
Thus the determinant stays $\Delta_E$.

Apply the comparison at the end of \S\ref{ss:standard-galois} to the descended source after~\eqref{eq:parallel-unitarization}.
It gives $\Delta_E=\prod_{i\in I}\omega_{i,E}$ with $m_I=\dim V_-$.
Interchange the summands in type $D_n$ if necessary.
\end{proof}

Let $K/F$ be a totally real tower of cyclic extensions of prime degree and $(E/K,\nu)$ a step of Definition~\ref{def:cyclic-base-change}.
For a classical parameter $\phi=\boxplus_i\Pi_i$ over $F$ put
\[
 \Pi_{i,L}\coloneqq \BC_{L/F}(\Pi_i),\qquad \phi_L\coloneqq \boxplus_i\Pi_{i,L}
 \quad(L=K,E).
\]

\begin{proposition}[Stable cyclic base change]\label{prop:stable-generic-cyclic-base-change}
Let $J,\sigma$ be as in \textup{(a)} or \textup{(b)} below, with classical parameter $\phi$.

There is a finite Galois extension $N/F$ depending only on $\sigma$ such that the following holds for every such tower and step with $E\cap N=F$.
Let $\sigma_K$ have weight $\xi_K$ and parameter $\phi_K$, as specified below.
For any finite
\[
 S\supset S_{\infty,K}\cup\operatorname{Ram}(J_K,\sigma_K,E/K),
\]
even if $\nu$ ramifies outside $S$, there is a cuspidal cyclic base change $\sigma_E$ of $\sigma_K$ outside $S$ with parameter $\phi_E$.
This iterates along every tower of Definition~\ref{def:cyclic-base-change} disjoint from $N$.

\BCpart{a} For $J=\GSp_{2n}$ suppose $\sigma^{\Lnorm}\in\Acusp^{\Lnorm}(J)_\xi$ is as in Lemma~\ref{lem:generic-standard-galois}, with $\cS_{\widetilde\phi}=1$.
For $\sigma_K^{\Lnorm}\in\Acusp^{\Lnorm}(J_K)_{\xi_K}$ we obtain $\sigma_E^{\Lnorm}\in\Acusp^{\Lnorm}(J_E)_{\xi_E}$ with $\cS_{\widetilde\phi_E}=1$.

\BCpart{b} Take $J$ as in Theorem~\ref{thm:BC-base-change}(i).
Suppose $\sigma\in\Adisc(J)_\xi$ satisfies \textup{(ST)} and $\xi$ is regular and $\std$-regular.
Its parameter is discrete generic by Corollary~\ref{cor:regular-common-generic}.
For $\sigma_K\in\Adisc(J_K)_{\xi_K}$ we obtain a strong cyclic base change $\sigma_E\in\Acusp(J_E)_{\xi_E}$ satisfying \textup{(ST)}.

In~\textup{(b)} the completions above $\ell$ at the top of the tower in Proposition~\ref{prop:quartic-local-towers} may be chosen to split $J$ and make inertia act trivially on the standard Weil--Deligne, toric and central parameters.
\end{proposition}
\begin{proof}
\emph{Choice of $N$.} Work in C-normalization.
For the Galois representations attached to the $\Pi_i$ use Lemma~\ref{lem:generic-standard-galois} in~(a), and Corollary~\ref{cor:regular-common-generic} and the proof of Proposition~\ref{prop:standard-good-places}(a) in~(b).

At infinity temperedness and distinct integral standard coordinates leave at most one line of weight zero.
Each pair $\pm h$, $h>0$, gives the orthogonal irreducible $\Ind_{W_\C}^{W_\R}(z/\bar z)^h$.
Thus the real parameters are multiplicity-free sums of orthogonal self-dual irreducibles.

By the corresponding part of Lemma~\ref{lem:stable-generic-component}, no proper subset satisfies~\eqref{eq:stable-source-sign-condition}.
Choose $N$ by Lemma~\ref{lem:stable-generic-field}(b), including $D_0,D$ when present.
Over $K$ and $E$ the blocks remain distinct orthogonal unitary cuspidal representations and no new determinant relation arises.

\emph{Extracting the lift.} Apply Proposition~\ref{prop:cyclic-nonregular-base-change} over $K$.
Proposition~\ref{prop:cohomological-no-unitary-levi}(b) and Corollary~\ref{cor:auxiliary-source-inventory}(b) exclude~(iii) and the terms in~(i) induced from proper Levi subgroups of the full-dimensional groups.
Lemma~\ref{lem:proper-chain-sign-obstruction} excludes the other sources in~(i) and~(ii).
Thus~(iv) gives a Galois-invariant $\sigma_E\in\Adisc(J_E)_{\xi_E}$ with the required norm central character and spherical classes outside $S_E$.

Restrict its unitary twist by Lemma~\ref{lem:common-discrete-restriction}.
The standard comparison at the end of \S\ref{ss:standard-galois}, now on the whole standard space, forces its classical parameter to be $\boxplus_i\Pi_{i,E}$.

In~(a) the real components after unitarization are tempered by Lemma~\ref{lem:generic-standard-galois} over $F$ and total reality.
Hence \cite[Theorem 4.3]{WallachCuspidal} gives cuspidality, and~\eqref{eq:generic-similitude-component} gives $\cS_{\widetilde\phi_E}=1$.
In~(b) cuspidality follows from Corollary~\ref{cor:regular-common-generic} and \textup{(ST)} from Lemma~\ref{lem:stable-generic-component}(b).

\emph{Local compatibility.} In both cases the generic classical packets have standard parameters given locally by the direct sum of those of the $\Pi_i$ \cite[Theorem 1.5.2]{ArthurBook}, \cite[Propositions 3.10--3.11 and Theorem 3.12]{Xu-GSpGSO}.

To retain monodromy at $w\mid v$ in $E/K$, choose an auxiliary prime $\ell'$ different from the residue characteristic of $v$.
Over $K$ and $E$ apply \cite[Theorem 2.1.1(2)]{BLGGT} to the regular algebraic polarized cuspidal twists $\Pi_{i,*}|\det|^{(m_i-1)/2}$, with $*=K,E$.
The weight and polarization checks are unchanged because the real places split.
The resulting semisimple Galois representations satisfy
\[
 R_{\ell'}(\Pi_{i,E})\simeq R_{\ell'}(\Pi_{i,K})|_{\Gamma_E}
\]
by cyclic base change at almost every place \cite[Chapter 3]{ArthurClozel}, Chebotarev and Brauer--Nesbitt.
Restriction to a finite-index subgroup preserves semisimplicity.
The algebraic twist cancels the normalization in the cited local-global compatibility theorem.
Taking Frobenius-semisimplified Weil--Deligne representations, which commute with restriction and retain the monodromy operator, gives the required equality at $w$.

For $J(G,D)$ the norm central character restricts on the norm-one torus to the pullback by its norm map.
Local class field theory for tori gives the asserted restriction of its parameter.
This proves strong compatibility in~(b).
The conclusions persist at each step by the choice of $N$.

The inertia images in the Weil parts of these parameters and in the central character are finite.
Proposition~\ref{prop:quartic-local-towers} allows us to prescribe completions splitting $J$ and killing those images, without requiring the monodromy operators to vanish.
\end{proof}

Let $\pi^{\Lnorm}\in\Acusp^{\Lnorm}(\GSp_{2n})_\xi$ and $\phi$ be as in Lemma~\ref{lem:generic-standard-galois}, with $\cS_{\widetilde\phi}=1$.

\begin{proposition}[Iwahori refinement in solvable towers]\label{prop:stable-generic-solvable-refinement}
There are finite Galois extensions $N/F$ and $L_v/F_v$ for $v\mid\ell$ with the following property.

Let $K/F$ be any tower as in Proposition~\ref{prop:quartic-local-towers} with $K\cap N=F$ and $K_w\supset L_v$ for all $w\mid v\mid\ell$.
We may also impose disjointness from any further finite extension and splitting at a prescribed finite set away from $\ell$.

Then $\pi^{\Lnorm}$ admits a cuspidal base change $\tau^{\Lnorm}\in\Acusp^{\Lnorm}(\GSp_{2n,K})_{\xi_K}$ outside $S_\infty\cup\Sigma_\ell\cup\operatorname{Ram}(\pi^{\Lnorm},K/F)$ such that $\tau^{\Lnorm}\otimes(\varkappa\circ\simil)$ has Iwahori invariants above $\ell$ for a totally real quadratic Hecke character $\varkappa$ of $K$, possibly ramified away from $\ell$.
\end{proposition}
\begin{proof}
Take $N$ from Proposition~\ref{prop:stable-generic-cyclic-base-change}(a).
For each $v\mid\ell$ choose a finite Galois $L_v/F_v$ such that $\phi_v|_{I_{L_v}}=1$ and the local central character of $\pi^u$ becomes unramified after pullback by the norm.
Proposition~\ref{prop:quartic-local-towers} allows these local conditions together with the stated splitting and disjointness conditions.

Iterate the cyclic result, retaining the places above $\ell$ in the exceptional set throughout.
The exceptional set need not contain the extra ramification of the quartic lifts.

The unitary twist $\pi_K^u$ of the resulting lift has tempered real components and $\cS_{\widetilde\phi_K}=1$.
Its classical standard parameter is trivial on Weil inertia above $\ell$ by the local compatibility just proved, and its central character is unramified there by the norm formula.
Proposition~\ref{prop:global-derived-iwahori} therefore gives a cuspidal replacement with derived Iwahori invariants and the same components away from $\ell$.

Apply Lemma~\ref{lem:derived-iwahori-twist} above $\ell$.
Write the local quadratic characters as Hilbert symbols $(d_w,\cdot)_w$ and choose a totally positive $d\in K^\times$ in all these square classes by weak approximation.
Then $\varkappa\coloneqq (d,\cdot)$ gives the required simultaneous twist.

Returning the replacement to L-normalization by $|\simil_K|^{a_G-W/2}$ preserves Iwahori invariants.
The untwisted replacement $\tau^{\Lnorm}$ has the prescribed spherical classes, even at any good places away from $\ell$ where $\varkappa$ ramifies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:BC-base-change}]
Part~(i) is Proposition~\ref{prop:stable-generic-cyclic-base-change}(b) applied to a single step $E/F$ and along towers.
Part~(ii) combines Proposition~\ref{prop:stable-generic-cyclic-base-change}(a) with Proposition~\ref{prop:stable-generic-solvable-refinement}.
\end{proof}

\section{Supplements}\label{s:supplements}
Lemmas~\ref{lem:finite-character-values} and~\ref{lem:quartic-source-change} and Corollary~\ref{cor:real-adjusted-packet-selection} are used in \cite{GSp}.
Corollary~\ref{cor:finite-weil-characters} justifies the choices of embeddings in \S\ref{ss:weil-central} and Proposition~\ref{prop:ordinary-local-source-alternative}.

Let $K$ be a number field, $L/\ql$ finite, and $\chi:\Gamma_K\to L^\times$ a continuous character of infinite image, unramified outside finitely many places.

\begin{lemma}[Frobenius values of a character]\label{lem:finite-character-values}
For finite $A\subset\lql^\times$ the primes with $\chi(\Frob_v)\in A$ have density zero.
\end{lemma}
\begin{proof}
For each open subgroup $U$ of $C\coloneqq \chi(\Gamma_K)$, Chebotarev bounds the upper density by $|A|/[C:U]$.
These indices are unbounded since $C$ is infinite profinite.
\end{proof}

Let $F$ be a number field and give $\mu_m$ the trivial action.
For an ordinary block embedding $\eta:{}^LH\to{}^LG$ with $m_\eta$ of finite image, put $R\coloneqq r_G\circ\eta$.
By Lemma~\ref{lem:spin-tensor}, $R|_{\widehat H}$ is multiplicity free.
For each highest weight $\lambda$, put $K_\lambda\coloneqq \overline F^{\Stab_{\Gamma_F}(\lambda)}$ and let $\chi_\lambda$ be the character of $W_{K_\lambda}$ in Lemma~\ref{lem:weil-orbit-comparison}.
For any other extension $R_0$ of $R|_{\widehat H}$ to ${}^LH$, denote the analogous character by $\chi_\lambda^0$.

\begin{corollary}[Finite order of the orbit characters]\label{cor:finite-weil-characters}
Every continuous $b\in Z^2(\Gamma_F,\mu_m)$ admits a continuous $c:\Gamma_F\to\mu_\infty\subset\C^\times$ with finite image such that
\[
 c(g)c(h)b(g,h)=c(gh).
\]

\BCpart{a} Each $\chi_\lambda:W_{K_\lambda}\to\C^\times$ has finite order.
It corresponds to an algebraic Hecke character of $K_\lambda$ of infinity type zero.
Its $\ell$-adic avatar has finite image.

\BCpart{b} For every continuous character $\chi:W_F\to\C^\times$,
\[
 R\simeq R_0\otimes\chi
 \quad\Longleftrightarrow\quad
 \chi|_{W_{K_\lambda}}=\chi_\lambda(\chi_\lambda^0)^{-1}
 \quad\text{for all }\lambda.
\]
For $E/F$ finite the restriction of each induced summand to ${}^LH_E$ decomposes over $W_E\backslash W_F/W_{K_\lambda}$.
\end{corollary}
\begin{proof}
Tate's theorem \cite[\S6.5, Theorem 4]{SerreWeightOne}, \cite[Theorem 5.4]{CalegariMazur} gives $H^2(\Gamma_F,\Q/\Z)=0$.
Identify $\mu_\infty$ with the discrete module $\Q/\Z$.
The resulting cochain $c$ has finite image by compactness.

At each step of \cite[\S8, (8.8)]{XuGlobal} let $K$ be the compositum of the block discriminant fields.
Lifting representatives of $\Gal(K/F)$ to the spin cover gives a cocycle in $Z^2(\Gal(K/F),\{\pm1\})$.
Apply the first assertion to its inflation.
Thus the Weil cochain $m_\eta$ can be chosen to factor through a finite Galois quotient, also for any finite composite.

\noindent\textup{(a)}\enspace On $U_\lambda$ the operators $R(w)$ and $I_w$ of Lemma~\ref{lem:weil-orbit-comparison} both have finite image as $w$ varies in $W_{K_\lambda}$.
Their scalar ratio $\chi_\lambda$ has finite order.
Apply global class field theory.

\noindent\textup{(b)}\enspace Compare the actions of $\widehat H\rtimes W_{K_\lambda}$ on $U_\lambda$ by Schur's lemma.
For instance, on the split group a single twist cannot carry $S^+\oplus S^-$ to $S^+\oplus(S^-\otimes\alpha)$ for $\alpha\ne1$.
The restriction assertion is Mackey's formula applied to $\Ind_{\widehat H\rtimes W_{K_\lambda}}^{\widehat H\rtimes W_F}(U_\lambda\otimes\chi_\lambda)$.
\end{proof}

Let $F$ be totally real and $J\subset\prod_i G_i$ the group with common multiplier, where each classical $G_i$ has scalar center and nontrivial derived group.
Let $\sigma^{\Lnorm}$ be discrete on $J(\A_F)$ and $\sigma^{\Cnorm}\coloneqq \sigma^{\Lnorm}|\simil|^{-a_J}$ cohomological for $\xi$.
Fix a discrete extension $\tensor_i\Sigma_i$ of $\sigma^{\Lnorm}$.

At a real place $\tau$, let $W_\tau$ be the diagonal scalar weight of $\xi_\tau$, and let $e_i\in Z_J(F_\tau)$ have $-I_i$ in position $i$ and $1$ elsewhere.
Define $p_{i,\tau}\in\Z/2\Z$ and $u_{i,\tau}$ by
\[
 \xi_\tau(e_i)=(-1)^{p_{i,\tau}},\qquad
 \Sigma_{i,\tau}(zI_i)=z^{u_{i,\tau}}\quad(z>0).
\]
For integers $w_{i,\tau}$ set
\[
 t_{i,\tau}\coloneqq a_{G_i}-\tfrac12(u_{i,\tau}+w_{i,\tau}).
\]
If $t_{i,\tau}$ is independent of $\tau$ for each $i$, write $t_i$ for this value and put $\sigma_i^{\Lnorm}\coloneqq \Sigma_i|\simil_i|^{t_i}$.

\begin{lemma}[Normalization at the real places]\label{lem:factor-real-normalization}
One can choose integers $w_{i,\tau}$ with
\[
 w_{i,\tau}\equiv p_{i,\tau}\pmod 2,\qquad
 \sum_i w_{i,\tau}=W_\tau.
\]
For any such choice, $\sum_i t_{i,\tau}=0$ and each $\Sigma_{i,\tau}|\simil_i|^{t_{i,\tau}}$ is L-cohomological.

If $u_{i,\tau}$ and $p_{i,\tau}$ are independent of $\tau$, we may choose $w_i,t_i$ independent of $\tau$.
Then the $\sigma_i^{\Lnorm}$ are globally L-cohomological and $(\tensor_i\sigma_i^{\Lnorm})|_{J(\A_F)}$ contains $\sigma^{\Lnorm}$.
\end{lemma}
\begin{proof}
Fix $\tau$ and suppress it in the subscripts. Evaluating at $\prod_i e_i$ and then on the positive scalars gives
\[
 W\equiv\sum_i p_i\pmod2,\qquad \sum_i u_i=2a_J-W.
\]
The first identity lets us adjust one representative $w_i$ by an even integer to give the required sum.
The second gives $\sum_i t_i=0$.

Since $\ker(\Gm\times G_{i,\der}\to G_i)=\langle(-1,-I_i)\rangle$, the $i$th derived factor of $\xi$ extends to a coefficient $\xi_i$ of scalar weight $w_i$.
Now
\[
 u_i+2t_i-2a_{G_i}=-w_i,\qquad
 \Sigma_i(-I_i)=\sigma^{\Cnorm}(e_i)=(-1)^{-w_i}.
\]
Thus $Z_{G_i}(\R)$ acts trivially on $(\Sigma_i|\simil_i|^{t_i-a_{G_i}})\otimes\xi_i$.

Restoring $\tau$, we have $\xi_\tau=(\tensor_i\xi_{i,\tau})|_J$ by agreement on the derived group and the diagonal scalars.
On the identity components the normalized representation of $J$ is a summand of the restricted product.
Moreover
\[
 \Lie J_\tau/\Lie K_{J,\tau}^\dagger
 \simeq\bigoplus_i\Lie G_{i,\tau}/\Lie K_{G_i,\tau}^\dagger.
\]
The cochain complex for this summand is a direct summand of the tensor product of the factor complexes.
Its cohomology is nonzero, so K\"unneth gives nonzero cohomology in each factor.

For parallel $u_i,p_i$ the formula for $\sum_i u_i$ makes $W$ parallel, so the same choices work at every $\tau$.
The twists globalize by the product formula and their product is trivial on $J(\A_F)$ since $\sum_i t_i=0$.
\end{proof}

\begin{remark}[Parity at different real places]\label{rem:failure-factorwise-parity}
Over a real quadratic field take
\[
 H\coloneqq \GL_2\times_{\det,\Gm,\det}\GL_2,\qquad
 \xi_{\tau_1}\coloneqq \mathbf1,\qquad \xi_{\tau_2}\coloneqq U_1\otimes U_2\otimes\simil^{-1},
\]
where $U_i$ is the defining two-dimensional representation of the $i$th factor.
The diagonal weight is zero at both places, but the parities are $(0,0)$ and $(1,1)$.
No pair $(w_1,w_2)$ works at both places.
Thus Lemma~\ref{lem:factor-real-normalization} need not give a global cohomological factorization.
\end{remark}

Assume $d=2$.
Put $(u_0,c_0,\sigma_\nu)\coloneqq (v_e,c_e,\bar\sigma)$ in Propositions~\ref{prop:common-quadratic-auxiliary}(c) and~\ref{prop:auxiliary-section-correction}, and $(u_0,c_0,\sigma_\nu)\coloneqq (u,c,\sigma)$ in Corollary~\ref{cor:cyclic-auxiliary-descent}.
In both cases $u_0\in Z(C)^{W_F}$ and $c_0^2=[u_0,1]$.
For $w\in W_E$ put $b_\nu(w)\coloneqq u_0^{(1-\nu(w))/2}$.
Then $b_\nu$ is the restriction of $z_e$ in the first case and of $b$ in the second.
For a quadratic character $\gamma$ put
\[
 \nu'\coloneqq \nu\gamma,\qquad g(w)\coloneqq (1-\gamma(w))/2,\qquad d_\gamma(w)\coloneqq u_0^{g(w)}.
\]

\begin{lemma}[Changing the quartic lift]\label{lem:quartic-source-change}\leavevmode\par\nobreak
\BCpart{a} Replacing $\nu$ by $\nu'$ multiplies $z_e$ in the first case, and $z_\nu,b$ in the second, by $d_\gamma$.
We have $\sigma_{\nu'}=\sigma_\nu\otimes\Omega_{d_\gamma}^{-1}$.
The corrected parameter over $E$ is unchanged, as are the real components if $\gamma_\infty=1$.

\BCpart{b} For every finite set $\Sigma$ of finite places unramified in $E/F$, we can take $\gamma_\infty=1$ with $\nu'$ unramified at every $v\in\Sigma$.
Thus for $S$ containing the ramification of $E/F$ we can choose two lifts with disjoint ramification outside $S$, even over disjoint rational primes if $S$ is a union of rational fibers.
\end{lemma}
\begin{proof}
\noindent\textup{(a)}\enspace Replacing $a(w)$ by $a(w)+2g(w)\pmod4$ introduces $c_0^{2g(w)}=[d_\gamma(w),1]$.
The inverse twist of the source cancels this factor.
Indeed, on $W_{E_w}$ at an unramified place,
\[
 \eta_0t_{b_{\nu'}}\phi_{\sigma_{\nu'},v}
 =\eta_0t_{b_\nu d_\gamma}t_{d_\gamma^{-1}}\phi_{\sigma_\nu,v}
 =\eta_0t_{b_\nu}\phi_{\sigma_\nu,v}.
\]

\noindent\textup{(b)}\enspace At $v\in\Sigma$ choose an unramified character $\nu_v^0$ with $(\nu_v^0)^2=\chi_{E/F,v}$ and globalize the quadratic ratios $\nu_v^0/\nu_v$ trivially at infinity via \cite[Chapter X, Theorem 5]{ArtinTate} (cf.\ \cite[Theorem 2.2]{WangGrunwald}).
Take $\Sigma$ to contain all primes of ramification of the first lift outside $S$, including the full rational fibers in the last assertion.
\end{proof}

In Proposition~\ref{prop:generic-packet-replacement} take $G=\GSp_{2m}$.
Suppose $\phi_y$ is a discrete-series parameter at a real place $y$ and $\tau_{y'}$ is tempered at every other real place $y'$.

\begin{corollary}[Changing a packet member at one real place]\label{cor:real-adjusted-packet-selection}
For any finite set $T$ of finite places we may prescribe $\tau'_v\in\widetilde\Pi_v$ at $v\in T$ and obtain a cuspidal $\tau'$ with the same infinitesimal and central characters as $\tau$ such that
\[
 \tau'_v\simeq\tau_v\quad(v\notin T\cup\{y\}),\qquad
 \tau'_y\in\widetilde\Pi_y.
\]
If $\tau|\simil|^t$ is cohomological for some $t\in\R$, then $\tau'|\simil|^t$ is cohomological for the same coefficient.

If $\phi_v|_{I_v}=1$ and $\omega_v$ is unramified for $v\in T$, we may choose the local members to have Iwahori invariants on $\Sp_{2m}$.
The twist $\tau'\otimes(\varkappa\circ\simil)$ has Iwahori invariants throughout $T$ for a totally real quadratic Hecke character $\varkappa$, possibly ramified away from $T$.
\end{corollary}
\begin{proof}
The global blocks restrict at $y$ to disjoint nonempty sums of irreducibles since $\phi_y$ is multiplicity free.
As $Z(\SO_{2m+1}(\C))=1$, localization gives an injection $\cS_{\widetilde\phi}\hra\cS_{\widetilde\phi_y}$.

For $\Sp_{2m}(\R)$, Shelstad's parametrization by the $2^m$ compact Weyl cosets \cite[\S2, \S4]{ArthurLefschetz}, \cite[Propositions III.6--III.7 and \S III.9]{LabesseReal} realizes all characters of $\cS_{\phi_y}\simeq(\Z/2\Z)^m$.
Passing to $\GSp_{2m}(\R)$ identifies the pairs interchanged by a negative multiplier and restricts the pairing to $\cS_{\widetilde\phi_y}$.
Every character of this subgroup still occurs \cite[Proposition 6.11 and Remark 6.12]{Xu-GSpGSO}.

Extend the character
\[
 x\longmapsto\prod_{v\in T}\frac{\langle x_v,\tau_v\rangle}{\langle x_v,\tau'_v\rangle}
\]
from $\cS_{\widetilde\phi}$ to $\cS_{\widetilde\phi_y}$.
Choose $\tau'_y$ whose pairing divided by that of $\tau_y$ realizes the extension.
Now~\eqref{eq:packet-replacement-condition} holds on $T\cup\{y\}$, and Proposition~\ref{prop:generic-packet-replacement} gives a cuspidal $\tau'$.
At $y$ the packet has fixed infinitesimal character, so Proposition~\ref{prop:real-infinitesimal-cohomology}(b) applies to $\tau'_y|\simil|^t$ whenever $\tau|\simil|^t$ is cohomological.
The other real components are unchanged.

For the last assertion use the local construction in Proposition~\ref{prop:global-derived-iwahori} to obtain $\Sp_{2m}(K_v)$-Iwahori invariants.
Apply Lemma~\ref{lem:derived-iwahori-twist} and globalize the Hilbert symbols by weak approximation as in Proposition~\ref{prop:stable-generic-solvable-refinement}.
\end{proof}


\begin{thebibliography}{BLGGT14}
\raggedright

\bibitem[AC89]{ArthurClozel} J.~Arthur and L.~Clozel, \emph{Simple algebras, base change, and the advanced theory of the trace formula}, Annals of Mathematics Studies \textbf{120}, Princeton University Press, Princeton, NJ, 1989.

\bibitem[AGIKMS]{AGIKMS} H.~Atobe, W.~T.~Gan, A.~Ichino, T.~Kaletha, A.~M\'inguez, and S.~W.~Shin, \emph{Local intertwining relations and co-tempered $A$-packets of classical groups}, preprint, 2024, \arxivref{2410.13504}.

\bibitem[AMR18]{AMR} N.~Arancibia, C.~M\oe glin, and D.~Renard, Paquets d'Arthur des groupes classiques et unitaires, \emph{Ann. Fac. Sci. Toulouse Math. (6)} \textbf{27} (2018), no.~5, 1023--1105. See Th\'eor\`eme~1.1 in \url{https://www.numdam.org/articles/10.5802/afst.1590/}.

\bibitem[Art89]{ArthurLefschetz} J.~Arthur, The $L^2$-Lefschetz numbers of Hecke operators, \emph{Invent. Math.} \textbf{97} (1989), no.~2, 257--290.

\bibitem[Art96]{ArthurRelations} J.~Arthur, On local character relations, \emph{Selecta Math. (N.S.)} \textbf{2} (1996), 501--579.

\bibitem[Art06]{ArthurNote} J.~Arthur, A note on $L$-packets, \emph{Pure Appl. Math. Q.} \textbf{2} (2006), no.~1, 199--217.

\bibitem[Art13]{ArthurBook} J.~Arthur, \emph{The endoscopic classification of representations: Orthogonal and symplectic groups}, American Mathematical Society Colloquium Publications \textbf{61}, Amer. Math. Soc., Providence, RI, 2013. Numbering follows the preprint of 30 May 2011, consistent with Ta\"ibi, Xu, and Shin.

\bibitem[AT09]{ArtinTate} E.~Artin and J.~Tate, \emph{Class field theory}, AMS Chelsea Publishing, Providence, RI, 2009.

\bibitem[AV16]{AdamsVoganContragredient} J.~Adams and D.~A.~Vogan, Jr., Contragredient representations and characterizing the local Langlands correspondence, \emph{Amer. J. Math.} \textbf{138} (2016), no.~3, 657--682.

\bibitem[BC11]{BC11} J.~Bella\"iche and G.~Chenevier, The sign of Galois representations attached to automorphic forms for unitary groups, \emph{Compos. Math.} \textbf{147} (2011), no.~5, 1337--1352.

\bibitem[BLGGT14]{BLGGT} T.~Barnet-Lamb, T.~Gee, D.~Geraghty, and R.~Taylor, Potential automorphy and change of weight, \emph{Ann. of Math. (2)} \textbf{179} (2014), 501--609.

\bibitem[BW00]{BorelWallach} A.~Borel and N.~Wallach, \emph{Continuous cohomology, discrete subgroups, and representations of reductive groups}, second edition, Mathematical Surveys and Monographs \textbf{67}, Amer. Math. Soc., Providence, RI, 2000.

\bibitem[BZ77]{BernsteinZelevinsky} I.~N.~Bernstein and A.~V.~Zelevinsky, Induced representations of reductive $\mathfrak p$-adic groups. I, \emph{Ann. Sci. \'Ec. Norm. Sup\'er. (4)} \textbf{10} (1977), no.~4, 441--472.

\bibitem[Cas80]{Casselman80} W.~Casselman, The unramified principal series of $\mathfrak p$-adic groups. I. The spherical function, \emph{Compos. Math.} \textbf{40} (1980), no.~3, 387--406.

\bibitem[Clo90]{ClozelPurity} L.~Clozel, Motifs et formes automorphes: applications du principe de fonctorialit\'e, in \emph{Automorphic forms, Shimura varieties, and $L$-functions}, Vol.~I, Perspectives in Mathematics \textbf{10}, Academic Press, Boston, MA, 1990, 77--159.

\bibitem[CM09]{CalegariMazur} F.~Calegari and B.~Mazur, Nearly ordinary Galois deformations over arbitrary number fields, \emph{J. Inst. Math. Jussieu} \textbf{8} (2009), no.~1, 99--177.

\bibitem[GSp]{GSp} A.~Kret and S.~W.~Shin, \emph{Construction of spin Galois representations}, companion preprint, Hexagon, 2026.

\bibitem[HD26]{HalleckDube} C.~Halleck-Dub\'e, \emph{The weighted fundamental lemma for non-split groups}, preprint, 2026, \arxivref{2611.26750v1}.

\bibitem[Hec81]{Hecke} E.~Hecke, \emph{Lectures on the theory of algebraic numbers}, Graduate Texts in Mathematics \textbf{77}, Springer-Verlag, New York--Berlin, 1981.

\bibitem[JS81]{JS81} H.~Jacquet and J.~A.~Shalika, On Euler products and the classification of automorphic forms II, \emph{Amer. J. Math.} \textbf{103} (1981), no.~4, 777--815.

\bibitem[Kal19]{KalethaRegular} T.~Kaletha, Regular supercuspidal representations, \emph{J. Amer. Math. Soc.} \textbf{32} (2019), 1071--1170.

\bibitem[Kot82]{KottwitzRational} R.~E.~Kottwitz, Rational conjugacy classes in reductive groups, \emph{Duke Math. J.} \textbf{49} (1982), no.~4, 785--806.

\bibitem[KS99]{KottwitzShelstad} R.~E.~Kottwitz and D.~Shelstad, \emph{Foundations of twisted endoscopy}, Ast\'erisque \textbf{255} (1999), \url{https://www.numdam.org/item/AST_1999__255__R3_0/}.

\bibitem[KS12]{KottwitzShelstadSigns} R.~E.~Kottwitz and D.~Shelstad, \emph{On splitting invariants and sign conventions in endoscopic transfer}, preprint, 2012, \arxivref{1201.5658v1}.

\bibitem[KS23]{KS-GSp} A.~Kret and S.~W.~Shin, Galois representations for general symplectic groups, \emph{J. Eur. Math. Soc.} \textbf{25} (2023), 75--152, \doi{10.4171/JEMS/1179}.

\bibitem[KS24]{KS-GSO} A.~Kret and S.~W.~Shin, Galois representations for even general special orthogonal groups, \emph{J. Inst. Math. Jussieu} \textbf{23} (2024), 1959--2050, \doi{10.1017/S1474748023000427}. Numbering follows the \href{https://math.berkeley.edu/~swshin/GSO.pdf}{author manuscript}.

\bibitem[KSZ21]{KSZ} M.~Kisin, S.~W.~Shin, and Y.~Zhu, \emph{The stable trace formula for Shimura varieties of abelian type}, Princeton University Press, to appear. Numbering follows the final manuscript \arxivref{2110.05381v2} (November 2026).

\bibitem[Lab99]{LabesseBC} J.-P.~Labesse, \emph{Cohomologie, stabilisation et changement de base}, Ast\'erisque \textbf{257} (1999), \url{https://www.numdam.org/article/AST_1999__257__R1_0.pdf}.

\bibitem[Lab08]{LabesseReal} J.-P.~Labesse, Introduction to endoscopy, in \emph{Representation theory of real reductive Lie groups}, Contemp. Math. \textbf{472}, Amer. Math. Soc., Providence, RI, 2008, 175--213. Numbering follows the Snowbird notes \url{https://www.math.utah.edu/~ptrapa/src2006/labesse.pdf}.

\bibitem[Lan79]{Lan79} R.~P.~Langlands, Stable conjugacy: definitions and lemmas, \emph{Canad. J. Math.} \textbf{31} (1979), no.~4, 700--725.

\bibitem[Lan97]{LanglandsAbelian} R.~P.~Langlands, Representations of abelian algebraic groups, \emph{Pacific J. Math.} \textbf{181} (1997), no.~3, 231--250.

\bibitem[LMW18]{LMW} B.~Lemaire, C.~M\oe glin, and J.-L.~Waldspurger, Le lemme fondamental pour l'endoscopie tordue: r\'eduction aux \'el\'ements unit\'es, \emph{Ann. Sci. \'Ec. Norm. Sup\'er. (4)} \textbf{51} (2018), no.~2, 281--369. Numbering follows \arxivref{1506.03383v1}.

\bibitem[LS87]{LanglandsShelstad} R.~P.~Langlands and D.~Shelstad, On the definition of transfer factors, \emph{Math. Ann.} \textbf{278} (1987), 219--271.

\bibitem[LS19]{LabesseSchwermer} J.-P.~Labesse and J.~Schwermer, Central morphisms and cuspidal automorphic representations, \emph{J. Number Theory} \textbf{205} (2019), 170--193.

\bibitem[LW17]{LW} B.~Lemaire and J.-L.~Waldspurger, Le lemme fondamental pour l'endoscopie tordue: le cas o\`u le groupe endoscopique elliptique non ramifi\'e est un tore, in \emph{Representation theory, number theory, and invariant theory}, Progr. Math. \textbf{323}, Birkh\"auser, Cham, 2017, 399--468. Numbering follows \arxivref{1511.08606v1}.

\bibitem[M\oe g11]{MoeglinMultiplicity} C.~M\oe glin, Multiplicit\'e $1$ dans les paquets d'Arthur aux places $p$-adiques, in \emph{On certain $L$-functions}, Clay Math. Proc. \textbf{13}, Amer. Math. Soc., Providence, RI, 2011, 333--374.

\bibitem[Mou17]{Moussaoui} A.~Moussaoui, Centre de Bernstein dual pour les groupes classiques, \emph{Represent. Theory} \textbf{21} (2017), 172--246.

\bibitem[MW95]{MoeglinWaldspurgerSpectral} C.~M\oe glin and J.-L.~Waldspurger, \emph{Spectral decomposition and Eisenstein series}, Cambridge Tracts in Mathematics \textbf{113}, Cambridge University Press, Cambridge, 1995.

\bibitem[MW16a]{MoeglinWaldspurgerI} C.~M\oe glin and J.-L.~Waldspurger, \emph{Stabilisation de la formule des traces tordue}, Vol.~1, Progr. Math. \textbf{316}, Birkh\"auser, Cham, 2016. Chapter~I numbering follows \arxivref{1401.4569v1}.

\bibitem[MW16b]{MoeglinWaldspurgerX} C.~M\oe glin and J.-L.~Waldspurger, \emph{Stabilisation de la formule des traces tordue}, Vol.~2, Progr. Math. \textbf{317}, Birkh\"auser, Cham, 2016. Chapter~VI numbering follows \arxivref{1406.2257v1} and Chapter~X numbering follows the \href{https://webusers.imj-prg.fr/~jean-loup.waldspurger/stabilisationXfinal.pdf}{author manuscript}.

\bibitem[Ng\^o10]{NgoFL} B.~C.~Ng\^o, Le lemme fondamental pour les alg\`ebres de Lie, \emph{Publ. Math. Inst. Hautes \'Etudes Sci.} \textbf{111} (2010), 1--169.

\bibitem[QS]{QS} A.~Kret and S.~W.~Shin, \emph{Coherent approximation on quasi-split symplectic eigenvarieties}, companion preprint, Hexagon, 2026.

\bibitem[Ser77]{SerreWeightOne} J.-P.~Serre, Modular forms of weight one and Galois representations, in \emph{Algebraic number fields: $L$-functions and Galois properties} (Proc. Sympos., Univ. Durham, Durham, 1975), Academic Press, London, 1977, 193--268.

\bibitem[Shi24]{ShinWeak} S.~W.~Shin, Weak transfer from classical groups to general linear groups, \emph{Essential Number Theory} \textbf{3} (2024), no.~1, 19--62.

\bibitem[Sor09]{Sorensen} C.~M.~Sorensen, Potential level-lowering for $\mathrm{GSp}(4)$, \emph{J. Inst. Math. Jussieu} \textbf{8} (2009), no.~3, 595--622.

\bibitem[Sor10]{SorensenHS} C.~M.~Sorensen, Galois representations attached to Hilbert--Siegel modular forms, \emph{Doc. Math.} \textbf{15} (2010), 623--670.

\bibitem[SR99]{SalamancaRiba} S.~A.~Salamanca-Riba, On the unitary dual of real reductive Lie groups and the $A_{\mathfrak q}(\lambda)$ modules: the strongly regular case, \emph{Duke Math. J.} \textbf{96} (1999), no.~3, 521--546.

\bibitem[Tad86]{Tadic86} M.~Tadi\'c, Classification of unitary representations in irreducible representations of general linear group (non-Archimedean case), \emph{Ann. Sci. \'Ec. Norm. Sup\'er. (4)} \textbf{19} (1986), no.~3, 335--382.

\bibitem[Tai16]{TaibiEigenvarieties} O.~Ta\"ibi, Eigenvarieties for classical groups and complex conjugations in Galois representations, \emph{Math. Res. Lett.} \textbf{23} (2016), no.~4, 1167--1220, \arxivref{1203.0225}.

\bibitem[Tai19]{TaibiInner} O.~Ta\"ibi, Arthur's multiplicity formula for certain inner forms of special orthogonal and symplectic groups, \emph{J. Eur. Math. Soc.} \textbf{21} (2019), 839--871. Numbering follows \arxivref{1510.08395v1}.

\bibitem[VZ84]{VoganZuckerman} D.~A.~Vogan, Jr., and G.~J.~Zuckerman, Unitary representations with non-zero cohomology, \emph{Compos. Math.} \textbf{53} (1984), 51--90.

\bibitem[Wal84]{WallachCuspidal} N.~R.~Wallach, On the constant term of a square integrable automorphic form, in \emph{Operator Algebras and Group Representations}, Vol.~II, Monographs and Studies in Mathematics \textbf{18}, Pitman, Boston, MA, 1984, 227--237.

\bibitem[Wal97]{WaldspurgerTransfer} J.-L.~Waldspurger, Le lemme fondamental implique le transfert, \emph{Compos. Math.} \textbf{105} (1997), no.~2, 153--236.

\bibitem[Wal06]{WaldspurgerUnweighted} J.-L.~Waldspurger, Endoscopie et changement de caract\'eristique, \emph{J. Inst. Math. Jussieu} \textbf{5} (2006), no.~3, 423--525.

\bibitem[Wal09a]{WaldspurgerTwistedFL} J.-L.~Waldspurger, \`A propos du lemme fondamental pond\'er\'e tordu, \emph{Math. Ann.} \textbf{343} (2009), no.~1, 103--174.

\bibitem[Wal09b]{WaldspurgerCharChange} J.-L.~Waldspurger, Endoscopie et changement de caract\'eristique: int\'egrales orbitales pond\'er\'ees, \emph{Ann. Inst. Fourier (Grenoble)} \textbf{59} (2009), no.~5, 1753--1818.

\bibitem[Wal14]{WaldspurgerVII} J.-L.~Waldspurger, \emph{Stabilisation de la formule des traces tordue VII: descente globale}, preprint, 2014, \arxivref{1409.0960}; incorporated in \cite{MoeglinWaldspurgerX}, Chapter~VII.

\bibitem[Wan14]{WangGrunwald} S.~Wang, \emph{Grunwald--Wang theorem, an effective version}, preprint, 2014, \arxivref{1401.0389v1}. Numbering follows this version.

\bibitem[Xu18]{Xu-GSpGSO} B.~Xu, $L$-packets of quasisplit $\mathrm{GSp}(2n)$ and $\mathrm{GO}(2n)$, \emph{Math. Ann.} \textbf{370} (2018), 71--189. Numbering follows \arxivref{1503.04897v4}.

\bibitem[Xu24]{XuArthurLocal} B.~Xu, Arthur packets for quasisplit $\mathrm{GSp}(2n)$ and $\mathrm{GO}(2n)$ over a $p$-adic field, \emph{Int. Math. Res. Not. IMRN} \textbf{2024}, no.~13, 10349--10409. Numbering follows \arxivref{2111.07591v3}.

\bibitem[Xu25]{XuGlobal} B.~Xu, Global $L$-packets of quasisplit $\mathrm{GSp}(2n)$ and $\mathrm{GO}(2n)$, \emph{Amer. J. Math.} \textbf{147} (2025), no.~2, 401--464. Numbering follows \arxivref{2103.15300v2}.

\bibitem[Zel80]{Zelevinsky80} A.~V.~Zelevinsky, Induced representations of reductive $\mathfrak p$-adic groups. II. On irreducible representations of $\mathrm{GL}(n)$, \emph{Ann. Sci. \'Ec. Norm. Sup\'er. (4)} \textbf{13} (1980), no.~2, 165--210.

\end{thebibliography}
\end{document}